\documentclass{article}

\usepackage[english]{babel}

\usepackage[letterpaper,top=2cm,bottom=2cm,left=3cm,right=3cm,marginparwidth=1.75cm]{geometry}

\usepackage{stmaryrd}
\usepackage[utf8]{inputenc}
\usepackage{listings}
\usepackage{soul}
\usepackage{tikz-cd}
\usepackage{tikz}
\usepackage{ragged2e}
\usetikzlibrary{arrows.meta, positioning, calc}
\usepackage{titlesec}
\usepackage{makecell}
\usepackage{braket}
\usepackage{bbm}
\usepackage{tabularx}
\usepackage{booktabs}
\usepackage{amsmath}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage{amssymb}
\usepackage{authblk}
\usepackage{array}
\usepackage{amsthm}
\usepackage{graphicx}  
\usepackage{subcaption} 
\usepackage{enumitem}
\usepackage{epigraph}    
\usepackage{aliascnt}
\usepackage{cleveref}
\usepackage{slashed}
\usepackage{mathrsfs}

\crefname{ex}{example}{examples}
\crefname{defn}{definition}{definitions}

\DeclareMathOperator{\Emb}{Emb}

\newcommand{\Bord}{\mathsf{Bord}}
\DeclareMathOperator{\Hol}{Hol}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hom}{Hom}
\newcommand{\Sh}{\mathsf{Sh}}

\setlist[enumerate]{
label=\textup{(\alph*)}, }

\titleformat{\section}
  {\normalfont\normalsize\bfseries} 
  {\thesection}                      
  {1em}                              
  {}                                 

\titleformat{\subsection}
  {\normalfont\small\bfseries}      
  {\thesubsection}                   
  {1em}                              
  {}                                 

\titleformat{\subsubsection}
  {\normalfont\small\bfseries}{\thesubsubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{2.2ex plus .7ex minus .4ex}{1.15ex plus .25ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .6ex minus .3ex}{.9ex plus .2ex}
\titlespacing*{\subsubsection}{0pt}{1.4ex plus .4ex minus .2ex}{.7ex plus .2ex}
\titlespacing*{\paragraph}{0pt}{1.15ex plus .4ex minus .2ex}{.65em}
\newaliascnt{lem}{thm}
\newtheorem{lem}[lem]{Lemma}
\aliascntresetthe{lem}
\newaliascnt{prop}{thm}
\newtheorem{prop}[prop]{Proposition}
\aliascntresetthe{prop}
\newaliascnt{cor}{thm}
\newtheorem{cor}[cor]{Corollary}
\aliascntresetthe{cor}
\newaliascnt{conj}{thm}
\newtheorem{conj}[conj]{Conjecture}
\aliascntresetthe{conj}

\theoremstyle{definition}
\newtheorem{defn}{Definition}[section]

\theoremstyle{remark}
\newtheorem{rem}{Remark}[section]
\newtheorem{ex}{Example}[section]
\theoremstyle{plain}

\title{Geometric Computation: Twin Helices and \\ the Algebra of Flow}

\author{Benjamin Kaminsky\footnote{benkaminskymath@gmail.com}}

\crefname{lem}{lemma}{lemmas}
\Crefname{lem}{Lemma}{Lemmas}
\crefname{prop}{proposition}{propositions}
\Crefname{prop}{Proposition}{Propositions}
\crefname{cor}{corollary}{corollaries}
\Crefname{cor}{Corollary}{Corollaries}
\crefname{conj}{conjecture}{conjectures}
\Crefname{conj}{Conjecture}{Conjectures}
\begin{document}
\maketitle

\begin{abstract}
This work constructs a manifold consisting of twin helices to investigate the existence of computational geometric bordisms, as part of the broader program of the Cobordism Hypothesis. We use these structures to define a class of deterministic computational substrates, termed \emph{Geometrically Computable Manifolds}, and study their geometric, algebraic, and computational properties. We show that, in a discrete regime, these manifolds encode arbitrary cyclic groups and support universal computation. This leads to a hypothesis concerning expressive transitions and structural constraints on verification and resources across distinct computational phases. We then analyze a regime in which abelian gauge computation is modeled with ordinary differential equations, linking the construction to continuous geometric dynamics. This signals a new research direction in physical mathematics at the intersection of geometry, gauge theory, and computability theory, termed \emph{Geometric Computability Theory}, in which computation is treated as a property of geometric compositions. This perspective opens avenues for future investigation, motivating the development of a constructive computational gauge theory with applications to Yang–Mills theory. As of this writing, no complete unified compositional semantics yet exists for the full range of these manifolds; future work will develop such a formalism.
\end{abstract}

\vspace{1em}


\newpage
\tableofcontents
\newpage

\section*{Introduction}
\phantomsection\label{sec:introduction}
\addcontentsline{toc}{section}{Introduction}

\epigraph{\textit{``In the long run, we hope that some theory of language expressiveness develops into a formal theory of the programming language design space.''}}{\textnormal{--- Mattias Felleisen, \textit{On the Expressive Power of Programming Languages} (1991)}}

\epigraph{\textit{``A twisted version of four-dimensional supersymmetric gauge theory is formulated...''}}{\textnormal{--- Edward Witten, \textit{Topological Quantum Field Theory} (1988)}}

The following work constructs a geometric model of computation. 

\medskip

The gap between computer science and physics has been a long-standing one. While various attempts to bridge this divide have been made, the two fields still tend to begin from rather different primitives. Familiar models of computation are typically formulated in terms of discrete states and transition rules, whereas fundamental physics makes essential use of continuous geometry, symmetry, fields, and transport. This raises a natural question: in what sense are physical processes themselves computational? Penrose and others have questioned whether every physically relevant phenomenon should admit an algorithmic description, while ordinary scientific practice routinely treats continuous systems through numerical and analytic approximation. But a physical substrate already possesses geometry, symmetry, admissible deformations, boundary data, and modes of composition. These structures constrain which states can exist, how information may be transported, and which transformations can be performed. We therefore ask whether computation can be defined directly through the geometry of a smooth substrate, with symbolic and field-theoretic descriptions appearing as different regimes of the same underlying construction.

\smallskip

Section~1 constructs a deterministic geometric substrate from manifolds built out of joined helices. This naturally leads to coherence conditions imposed by chirality, torsion, and gluing, and from these conditions emerges a class of symbolic flow manifolds. We then analyze their basic group-theoretic behavior and define admissible regularity constraints.

\smallskip

Section~2 introduces the main computational objects of the paper: the \emph{Geometrically Computable Manifold} and its associated state object, the \emph{geobit}. The goal is to reconcile semantic expressiveness in computation with the structural stability and reversibility of geometric processes. Instead of treating semantics syntactically, we recast it geometrically in terms of moduli spaces of helices and their categorical behavior under symbolic flow. This leads to a regime in which symbolic computation is expressed through geometry itself, and from this analysis, we arrive at a central motivating proposal of the paper: a generalized hypothesis concerning expressive transitions, structural closure, and the joint attainability of expressive, verification, and resource requirements.

\smallskip

Section~3 passes from the symbolic regime to continuous abelian computation. The quasi-fluidic model enlarges a discrete geometric state by compact phase variables and quantized winding data, producing a natural commutative transport layer. We study this regime using local lattice-gauge dynamics, stroboscopic readout, Lie groupoids, decorated path data, connections, curvature, and phase ledgers. The purpose is to show how a deterministic geometric computer can carry continuous information while retaining local composition and finite observable readouts. This section also develops the moduli-space viewpoint needed once the geometry itself becomes a variable of the computation.

\smallskip

Section~4 develops the non-abelian regime. Connections and curvature are promoted from auxiliary descriptions to computational data, while holonomy records history-dependent transport and persistent geometric memory. The resulting \emph{Algebra of Flow} describes the passage from commuting phase transport to order-sensitive composition, including the spinorial lift of helical frame geometry and an explicit control model with non-abelian $SU(2)$ holonomy through independent rotation controls, whose intrinsic dynamical realization remains open. We relate finite systems of graph holonomies to the representation theory underlying spin-network coordinates, examine the corresponding growth of physical expressive power, and formulate a constructive computational gauge theory in which boundary conditions, gluing, constraints, and controlled effects become part of the computational semantics.

\smallskip

Section~5 asks how this geometric computational structure may be organized as a field theory. We introduce \emph{Geometric Computational Field Theory} (GCFT) as a framework for computationally decorated bordisms, boundary states, gauge transport, and local-to-global composition. Beginning with Euclidean gauge histories and the proposed emergence of spacetime and gravitational excitations, we develop a conditional geometric reconstruction of the internal gauge symmetries $U(1)$, $SU(2)$, and $SU(3)$, together with their prospective matter and Higgs sectors. The classification problem is formulated as a program rather than a completed application of the Cobordism Hypothesis. We then distinguish this compositional framework from the additional requirements of quantum field theory, including dynamical weighting, gauge reduction, locality, positivity, unitarity, continuum limits, spectra, and anomaly cancellation. The section concludes with a tentative $\psi$-geometric interpretation of quantum theory and its outstanding reconstruction problems.

\smallskip

The overall progression of the paper is therefore from finite geometric state, to symbolic computation, to abelian phase transport, to non-abelian gauge computation, and finally to a candidate field-theoretic semantics. These regimes are not introduced as independent analogies. They are successive enlargements of the same basic question: what computational structures become available when the state and process space of a machine are generated by smooth geometry?

\smallskip

Our task here, by its nature, is a work of synthesis as much as rigor. If its scope sometimes appears unruly, or its exposition occasionally ventures beyond traditional boundaries, it is only because the questions at hand have historically resisted treatment by \emph{standard means}. I have aimed for clarity without sacrificing depth. So, if at times arguments feel \emph{unconventional}?

\smallskip

I hope that patient reading and engagement will reward the effort.

\smallskip

Ultimately, my intent is not to assert authority, but to invite the reader to explore together an unexpected landscape that may, in time, help reshape our understanding of computation itself.

\section{Twin Helical Manifolds}\label{sec:twin-helical-manifolds}

\subsection{Volumetric Helices}\label{sec:volumetric-helices}

Fix $R,H,\lambda,L>0$, an apex-center $p_*=(x_*,y_*,z_*)\in\mathbb{R}^3$, a phase $\varphi_0\in\mathbb{R}$, and signs $\chi,\omega\in\{-1,+1\}$. Define the conical helical spine by
\begin{equation}\label{eq:conical-helix-spine}
\gamma_{\chi,\omega}(t)
=
p_*+e^{-\lambda t}
\begin{pmatrix}
 R\cos(\chi\omega t+\varphi_0)\\
 R\sin(\chi\omega t+\varphi_0)\\
 -\omega H
\end{pmatrix},
\qquad 0\le t\le L.
\end{equation}
The parameter runs from base ($t=0$) toward apex ($t=L$).
The distance from the axis and the axial coordinate are
\[
 r(t)=R e^{-\lambda t},\qquad
 z(t)=z_*-\omega H e^{-\lambda t},
\]
so the spine lies on a right circular cone:
\[
 r(t)=\frac{R}{H}\,|z(t)-z_*|.
\]
The limiting cone vertex $p_*$ is approached only as $t\to\infty$; it is not included in a finite regular unit helix.

The curve is an orbit of the one-parameter similarity flow
\[
 S_s(p_*+v)
 =p_*+e^{-\lambda s}R_z(\chi\omega s)v,
 \qquad s\in\mathbb{R},
\]
where $R_z$ denotes rotation about the $z$-axis. The sign $\omega$ gives the direction of axial advance from base to apex, while $\chi$ denotes intrinsic handedness. For this family, $\operatorname{sgn}\tau=\chi$, where $\tau$ is signed Frenet torsion.

\begin{defn}[Volumetric Conical Helix]
\label{def:volumetric-helix}
Let $(T(t),N(t),B(t))$ be the Frenet--Serret frame of the regular spine \eqref{eq:conical-helix-spine}~\cite{Bishop1975Frames}. Choose a sufficiently small $b>0$, and let $a:[0,L]\to(0,\infty)$ be a smooth, nonincreasing cross-sectional radius satisfying
\[
 a(t)=b e^{-\lambda t}\quad(0\le t\le L-\delta),
 \qquad a'(L)=0,
\]
for some arbitrarily short terminal collar $0<\delta<L$.
The \emph{volumetric conical helix} is the image of
\[
 \Phi(t,s,\phi)
 =\gamma_{\chi,\omega}(t)
  +s\bigl(\cos\phi\,N(t)+\sin\phi\,B(t)\bigr),
\]
with
\[
 0\le t\le L,\qquad 0\le s\le a(t),
 \qquad 0\le\phi<2\pi.
\]
We require $b$ to be small enough that this tubular parametrization is embedded. The cross-sectional disk at $t=0$ is the \emph{base}; the terminal end at $t=L$ is the \emph{apex end}.
\end{defn}

Away from the short terminal collar, the cross-sectional thickness scales with the same factor $e^{-\lambda t}$ as the spine. This is the thickened conical geometry represented schematically in Fig.~\ref{fig:twin-helix-four-types}. Flattening $a'(L)$ in the collar permits a tangent-matched apical cap without altering the screw--dilation law of the centerline.

\begin{defn}[Apical Cap]
\label{def:apical-cap}
Write $a_L=a(L)$ and $(T_L,N_L,B_L)=(T(L),N(L),B(L))$.
The apical cap is the hemispherical surface
\[
 S_{\mathrm{cap}}(u,v)
 =\gamma_{\chi,\omega}(L)
  +a_L\sin u\,T_L
  +a_L\cos u\bigl(\cos v\,N_L+\sin v\,B_L\bigr),
\]
for $0\le u\le\pi/2$ and $0\le v<2\pi$.
\end{defn}

Because $a'(L)=0$, the cap and the tube have matching tangent planes along their common terminal circle. Tangent-plane matching alone gives a $C^1$ seam; when higher regularity is required, smooth this seam in a sufficiently small collar, as well as rounding any remaining base-edge corner. The resulting capped body is an embedded compact $3$-manifold with boundary, diffeomorphic to $D^3$, provided the tube and cap are chosen without self-intersection. Its distinguished core arc and base disk retain the geometric information relevant to subsequent gluing.

\begin{rem}\label{rem:volumetric-helix-embedding-conditions}
Choose the thickness below a tubular-neighborhood bound for the compact regular spine~\cite{Gray2004Tubes}, and require the apical cap to remain disjoint from the rest of the body. For fixed $L<\infty$, sufficiently small $b$ gives an embedded capped tube. The limiting cone vertex at $t=\infty$ lies outside the regular volumetric helix.
\end{rem}

\paragraph{Lie-algebraic structure of the helical flow.}
The one-parameter screw--dilation flow $S_s$ is generated by
\[
X=-\lambda D+\chi\omega J_z
\in\mathfrak{sim}(3),
\]
where $D$ generates uniform dilation about $p_*$ and $J_z$ generates rotation about the helical axis. Since $[D,J_z]=0$, the generator lies in the abelian subalgebra
$\operatorname{span}\{D,J_z\}\subset\mathfrak{sim}(3)$.
This distinguishes the conical helix from a cylindrical helix, whose centerline is an orbit of a screw motion in $SE(3)$, generated by a combination of axial translation and rotation. Thus the conical construction naturally belongs to similarity geometry rather than purely Euclidean rigid-motion geometry.

\subsection{Chirality and Alignment}\label{sec:chirality-and-alignment}

\begin{defn}[Chirality]
\label{def:chirality}

A subset \( O \subset \mathbb{R}^n \) is said to have \emph{chirality} if it is not properly congruent to its mirror image. Equivalently, \( O \) is chiral if for every reflection \( r \) across a hyperplane in \( \mathbb{R}^n \), there exists no proper isometry, i.e., orientation-preserving Euclidean motion (translations or rotations), \( g \) such that \( g(O) = r(O) \). We say that helices may possess either left-handed or right-handed chirality. For the conical family \eqref{eq:conical-helix-spine}, chirality is the sign $\chi=\operatorname{sgn}\tau$ of the signed Frenet torsion, with $\chi=-1$ left-handed and $\chi=+1$ right-handed. The axial orientation $\omega$ is independent of this label. In higher ambient dimension, the helical handedness is defined relative to its oriented three-dimensional carrier (or the corresponding framed three-plane data). Equivalences must transport that orientation data with the carrier; unrestricted proper ambient motions of the undecorated body alone need not preserve three-dimensional handedness.\footnote{Here, \emph{chirality} means literal geometric handedness of a helix: noncongruence with its mirror image under orientation-preserving motions of the oriented carrier. It should not be confused with fermionic chirality in relativistic quantum field theory, which refers to left- and right-handed spinor representations or \(\gamma^5\)-eigenspaces.}
\end{defn}

\begin{lem}[Matching-Phase Constraint for Offset Spirals\label{lem:matching-phase-constraint-for-offset-spirals}]
Let
\[
S_i(\theta)
=
C_i
+
a_i\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix},
\qquad i=1,2,
\]
be two Archimedean spirals in \(\mathbb{R}^2\), with distinct centers
\(C_1\neq C_2\) and equal pitch magnitude
\[
|a_1|=|a_2|=a>0.
\]
The spirals intersect at a common nonzero phase \(\theta\) if and only if
\[
a_2=-a_1
\]
and
\[
C_2-C_1
=
2a_1\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}.
\]
In particular, opposite signs of the radial coefficients are necessary but not sufficient: the relative displacement of the centers must also satisfy the displayed matching condition.
\end{lem}

\begin{proof}
Suppose first that the two spirals intersect at a common phase
\(\theta\neq 0\). Then
\[
S_1(\theta)=S_2(\theta),
\]
so
\[
C_1
+
a_1\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}
=
C_2
+
a_2\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}.
\]
Rearranging gives
\[
C_2-C_1
=
(a_1-a_2)\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}.
\]
Since \(C_1\neq C_2\), the right-hand side is nonzero, and therefore
\(a_1\neq a_2\). Because \(|a_1|=|a_2|\), it follows that
\[
a_2=-a_1.
\]
Substituting this relation yields
\[
C_2-C_1
=
2a_1\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}.
\]

Conversely, suppose that \(a_2=-a_1\) and that, for some
\(\theta\neq 0\),
\[
C_2-C_1
=
2a_1\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}.
\]
Then
\[
C_1
+
a_1\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}
=
C_2
-
a_1\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix},
\]
and hence
\[
S_1(\theta)=S_2(\theta).
\]
Thus the two spirals intersect at the common phase \(\theta\).
\end{proof}

\begin{figure}
    \centering
    \includegraphics[width=.5\linewidth]{Spirals.png}
    \label{fig:archimedean-spirals}
\end{figure}

\begin{rem}
\label{rem:matching-phase-versus-tangent-matching}

Matching phase does not by itself imply equality of the oriented tangent vectors. Define
\[
e_r(\theta)
=
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix},
\qquad
e_\theta(\theta)
=
\begin{pmatrix}
-\sin\theta\\
\cos\theta
\end{pmatrix}.
\]
Then
\[
S_i'(\theta)
=
a_i\bigl(e_r(\theta)+\theta e_\theta(\theta)\bigr).
\]
In the opposite-coefficient case \(a_2=-a_1\), one obtains
\[
S_2'(\theta)=-S_1'(\theta).
\]
Thus the two branches determine the same unoriented tangent line but carry opposite parameter orientations. Reversing the parametrization of one branch aligns the first derivatives. Matching second-order data requires additional jet conditions or an interpolating splice and does not follow from phase matching alone.
\end{rem}

\begin{cor}[Concentric Spiral Constraint\label{cor:concentric-spiral-constraint}]
Let \(S_1\) and \(S_2\) be Archimedean spirals with the same center,
\[
C_1=C_2,
\]
and equal pitch magnitude. A noncentral matching-phase intersection at some \(\theta\neq 0\) occurs if and only if
\[
a_1=a_2.
\]
Consequently, two concentric spirals of equal pitch magnitude can meet at a common nonzero phase only when their signed radial coefficients agree; in that case, the two parametrized spirals coincide.
\end{cor}

\begin{proof}
At a common phase \(\theta\), the intersection condition becomes
\[
(a_1-a_2)\theta
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}
=
0.
\]
For \(\theta\neq 0\), the vector
\[
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}
\]
is nonzero, so
\[
a_1=a_2.
\]
Conversely, if \(a_1=a_2\) and \(C_1=C_2\), then
\[
S_1(\theta)=S_2(\theta)
\]
for every \(\theta\).
\end{proof}

\begin{rem}
\label{rem:offset-spiral-global-placement}

The phase-matching condition therefore imposes a global placement constraint. For distinct centers, equal signed pitch is impossible, while opposite signed pitch permits an intersection only when the displacement
\(C_2-C_1\) lies on the corresponding one-parameter matching locus. For
concentric spirals, every noncentral matching-phase intersection forces equality of the signed pitches. These statements concern intersection and first-order alignment; the existence of a prescribed \(C^2\) splice is a separate jet-matching problem.
\end{rem}

\subsection{Twin Helical Manifolds}\label{sec:twin-helix-construction}

We now form pairs of volumetric helices by gluing them along their base disks.

\begin{defn}[Binary Orientation of a Helix]
\label{def:binary-orientation-of-a-helix}
Let $H$ have spine \eqref{eq:conical-helix-spine}, parameterized from base to apex by $t\in[0,L]$. Its axial orientation is
\[
 \omega(H):=\operatorname{sgn}\frac{dz}{dt}\in\{-1,+1\}.
\]
In the conical family,
\[
 \frac{dz}{dt}=\omega\lambda H e^{-\lambda t},
\]
so $\omega=+1$ means upward axial advance and $\omega=-1$ means downward axial advance. This is independent of the intrinsic chirality $\chi=\operatorname{sgn}\tau$. In particular, the azimuthal phase increases or decreases according to $\chi\omega$, so the base-to-apex parameter need not be an increasing angular coordinate. Later geometric regimes retain an additional rotational phase coordinate about the helical axis, distinct from this binary axial sign.
\end{defn}

\begin{defn}[Type 1 Twin Helix]
\label{def:type-1-twin-helix}
Fix $R,H,\lambda,L>0$ and $\varphi_0=0$.  Let
\[
 \gamma_A(t)=
 \begin{pmatrix}
 R e^{-\lambda t}\cos t\\
 R e^{-\lambda t}\sin t\\
 H(1-e^{-\lambda t})
 \end{pmatrix},
 \qquad 0\le t\le L,
\]
and let its reflection across the horizontal plane be
\[
 \gamma_B(t)=
 \begin{pmatrix}
 R e^{-\lambda t}\cos t\\
 R e^{-\lambda t}\sin t\\
 -H(1-e^{-\lambda t})
 \end{pmatrix}.
\]
Both spines start at the common base center $(R,0,0)$ and taper toward opposite axial directions. In the notation of \eqref{eq:conical-helix-spine}, their labels are
\[
 (\chi_A,\omega_A)=(+1,+1),\qquad
 (\chi_B,\omega_B)=(-1,-1).
\]
Thus the two unit helices have opposite intrinsic handedness and opposite axial orientation, as in Type~1 of Fig.~\ref{fig:twin-helix-four-types}. Their defining relation is the orientation-reversing reflection
\[
 \gamma_B=\Sigma_z\circ\gamma_A,
 \qquad \Sigma_z(x,y,z)=(x,y,-z),
\]
with a smooth embedded volumetric representative obtained by gluing the abstract base disks and, where necessary, choosing a compatible local smoothing or bridge.
\end{defn}

\paragraph{Forming the $\mathrm{THM}$.}
Let $H_A$ and $H_B$ be volumetric helices, and let
\[
B_A\subset \partial H_A,
\qquad
B_B\subset \partial H_B
\]
be their distinguished base disks. Given a diffeomorphism
\[
f:B_A\to B_B,
\]
the \emph{Twin Helical Manifold} associated to $(H_A,H_B,f)$ is the quotient
\[
H_{AB}
=
(H_A\sqcup H_B)/\sim,
\qquad
p\sim f(p)\quad (p\in B_A).
\]

This quotient defines the abstract manifold obtained by gluing the two helices along their bases. In the present paper, we typically take $f$ to be the identity in the natural cylindrical coordinates on the base disks. An embedded realization in $\mathbb{R}^3$ requires compatible boundary collars and clearance; for placements where this is feasible, we may interpolate between the two bases using a bridge.

\begin{defn}[Embedded Bridge Realization]
\label{def:embedded-bridge-realization}

Let $P_A$ and $P_B$ be the centers of the two base disks. Orient the joined spine by traversing helix $A$ from apex to base, then the bridge from $P_A$ to $P_B$, and then helix $B$ from base to apex. Let $\mathbf t_A,\mathbf t_B$ be the unit tangents of the parent spines in their original base-to-apex parametrizations, and let $\mathbf k_A,\mathbf k_B$ be their curvature vectors (derivatives of the unit tangents with respect to arc length) at the bases. Fix a positive parameter speed $\ell$ and prescribe the compatible endpoint jets
\[
\mathbf m_A=-\ell\,\mathbf t_A,\qquad
\mathbf m_B=\ell\,\mathbf t_B,\qquad
\mathbf a_A=\ell^2\mathbf k_A,\qquad
\mathbf a_B=\ell^2\mathbf k_B.
\]
Reversal of the first parent arc changes its tangent sign but not its curvature vector. The bridge spine is the quintic Hermite interpolant~\cite{deBoor1978Splines}
\[
\begin{aligned}
\Gamma_5(s)={}&h_{00}(s)P_A+h_{01}(s)P_B
+h_{10}(s)\mathbf m_A+h_{11}(s)\mathbf m_B\\
&+h_{20}(s)\mathbf a_A+h_{21}(s)\mathbf a_B,
\qquad s\in[0,1],
\end{aligned}
\]
with basis polynomials
\begin{align*}
h_{00}(s)&=1-10s^3+15s^4-6s^5, &
h_{01}(s)&=10s^3-15s^4+6s^5,\\
h_{10}(s)&=s-6s^3+8s^4-3s^5, &
h_{11}(s)&=-4s^3+7s^4-3s^5,\\
h_{20}(s)&=\tfrac12(s^2-3s^3+3s^4-s^5), &
h_{21}(s)&=\tfrac12(s^3-2s^4+s^5).
\end{align*}
\end{defn}

The interpolant matches the positions, first derivatives, and second derivatives:
\[
\begin{gathered}
\Gamma_5(0)=P_A,\quad \Gamma_5(1)=P_B,\qquad
\Gamma_5'(0)=\mathbf m_A,\quad \Gamma_5'(1)=\mathbf m_B,\\
\Gamma_5''(0)=\mathbf a_A,\quad \Gamma_5''(1)=\mathbf a_B.
\end{gathered}
\]
These are the $C^2$ spine-matching conditions of~\cref{prop:c2-helical-splice-criterion}, with a common local parameter speed on the adjoining arcs.

For offset configurations, an interpolating bridge may develop a hairpin or meet one of the parent tubes. A clearance adjustment can be sought in the form
\[
\widetilde{\Gamma}(s)=\Gamma_5(s)+\alpha s^3(1-s)^3\,\mathbf n,
\]
where $\mathbf n$ is a fixed transverse direction. Because the perturbation and its first two derivatives vanish at both endpoints, it preserves the prescribed $2$-jets. Choose $\alpha$, if possible, so that the bridge remains regular, embedded, and clear of the parent tubes.

Reparametrize a regular bridge by arc length $\sigma$, and use an orthonormal Bishop (rotation-minimizing) frame $(T,E_1,E_2)$ along it, satisfying
\[
\frac{dE_a}{d\sigma}=-\left\langle\frac{dT}{d\sigma},E_a\right\rangle T,
\qquad a=1,2.
\]
Its tubular coordinates are
\[
\Phi_{\mathrm{br}}(\sigma,r,\phi)
=\widetilde{\Gamma}(\sigma)+r\bigl(\cos\phi\,E_1(\sigma)+\sin\phi\,E_2(\sigma)\bigr),
\]
with $0\le r\le a_{\mathrm{br}}(\sigma)$ below a tubular-neighborhood bound. Choose the positive bridge radius to match the endpoint radius $2$-jets of the parent tubes in the common traversal coordinate, with compatible collar smoothing. The Bishop frame remains defined at points of vanishing curvature. With compatible endpoint framings and sufficiently regular tubular collars, the construction gives a $C^2$ embedded local join whenever the bridge is regular and has sufficient clearance.

\begin{rem}
\label{rem:bridge-versus-abstract-twin-helix}

The spline bridge is \emph{not} part of the abstract definition of a Twin Helical Manifold. It is one possible geometric realization when suitable clearance and endpoint matching can be achieved in $\mathbb{R}^3$. The gluing of the base disks determines the underlying manifold, while the particular bridge affects only the chosen embedded representative.
\end{rem}

We call any such glued object a \emph{Twin Helical Manifold} ($\mathrm{THM}$), or more informally, a \emph{Twin Helix}.

\begin{defn}[Twin Helical Manifold and Unit Helices]
\label{def:twin-helical-manifold-and-unit-helices}
A $\mathrm{THM}$ consists of two embedded helical tubes $\Sigma_\pm\subset M$ whose distinguished base disks are identified along an interface $B\simeq D^2$, with boundary circle $\partial B\simeq S^1$. The orientations and boundary collars (modeled locally on $D^2\times I$) are matched so that the glued object $\Sigma_+\cup_B\Sigma_-$ is a smooth submanifold (no cone angle or cusp). When a gauge connection is included, its local connection forms restrict smoothly across $B$ in compatible trivializations, and its curvature is bounded near the join (no measure concentration). The two helices composing a single $\mathrm{THM}$ are termed \textit{unit helices}, denoted $H_A$ and $H_B$.
\end{defn}

By combining different chiralities and orientations, we define a geometric family of four canonical manifolds, denoted $\mathrm{THM}_4$. This yields four distinct relational configuration states. On the decorated canonical family, retaining the two oriented carrier frames and a common reference axial direction, define the type map
\[
\operatorname{Type}(H_A,H_B,f)=(\chi_A\chi_B,\omega_A\omega_B)\in\{\pm1\}^2.
\]
Here the axial signs are read in the common reference framing, and the map is defined on the nondegenerate binary sectors. It is invariant under equivalences transporting the marked carrier and axial data, as well as exchange of the unit helices or a common reversal of either sign. The four types classify these relative labels, not the bare manifold or all rigid-motion orbits; axiality in the chart describes the canonical representatives. Physical changes of the relative labels are updates rather than observational equivalences.

However, our Type 2 twin helix has a small problem. A simple drawing shows that constructing a twin helix with the specified attributes becomes problematic in the previously defined $\mathbb{R}^3$ space. A closer investigation leads to the following conclusion.

\begin{table}[ht]
    \caption{Essential type chart for twin helical manifolds}
    \label{tab:essential-type-chart-for-twin-helical-manifolds}
    \centering
\begin{tabular}{|l|c|c|c|c|l|} 
    \hline
    \textbf{Type} & \textbf{Chirality} & \textbf{Orientation} & \textbf{Axiality} & \textbf{Mnemonic} & \textbf{Map $\Rightarrow$ $H_B$} \\
    \hline
    1 & Opposite & Opposite & Coaxial & Helical Orb & $\Sigma_z$\\
    2 & Opposite & Same & Coaxial & Twisted Pair & $\Sigma_y$ \\
    3 & Same & Opposite & Offset & Symmetrical Flow & $R_{y}(\pi),T$ \\
    4 & Same & Same & Offset & Co-propagating Twins & $R_{z}(\pi),T$ \\ 
    \hline
\end{tabular}
\end{table}

\begin{figure}[ht]
    \centering
    \begin{subfigure}{0.25\linewidth}
        \centering
        \includegraphics[width=\linewidth]{H1.png}
        \caption{Type 1}
        \label{fig:type-1-twin-helix}
    \end{subfigure}\hspace{2em}
    \begin{subfigure}{0.3\linewidth}
        \centering
        \includegraphics[width=\linewidth]{H2.png}
        \caption{Type 2}
        \label{fig:type-2-twin-helix}
    \end{subfigure}

    \vspace{1em} 

    \begin{subfigure}{0.25\linewidth}
        \centering
        \includegraphics[width=\linewidth]{H3.png}
        \caption{Type 3}
        \label{fig:type-3-twin-helix}
    \end{subfigure}\hspace{2em}
    \begin{subfigure}{0.3\linewidth}
        \centering
        \includegraphics[width=\linewidth]{H4.png}
        \caption{Type 4}
        \label{fig:type-4-twin-helix}
    \end{subfigure}

    \caption{The $\mathrm{THM}_4$ geometric family.} 
    \label{fig:twin-helix-four-types}
\end{figure}

\begin{lem}[Type-2 Intersection Lemma for the Canonical Coaxial Family]
\label{lem:type-two-intersection}
Let \(H_A\) and \(H_B\) be two coaxial helical centerlines parameterized by
\(t\in[0,1]\), with the same radial function \(r(t)\), the same axial
function \(z(t)\), the same number of turns \(N\), and opposite chirality. Suppose that their angular coordinates differ only by a constant phase offset. If
\[
N\geq \frac{1}{2},
\]
then, for every constant phase offset, the two centerlines intersect at some \(t\in[0,1]\).
\end{lem}

\begin{proof}
Write the angular phases with the common orientation $\omega$ as
\[
\alpha_A(t)=2\pi N\chi_A\omega t+\phi_A,\qquad
\alpha_B(t)=2\pi N\chi_B\omega t+\phi_B.
\]
Here $\chi_B=-\chi_A$, and both curves have the same positive radial
profile and axial coordinate. Relabeling if necessary, take
$\chi_A=-1$ and $\chi_B=+1$. Then
\[
\alpha_B(t)-\alpha_A(t)
=4\pi N\omega t+(\phi_B-\phi_A).
\]
As $t$ varies from $0$ to $1$, this continuous expression ranges over
an interval of length $4\pi N$, regardless of the sign of $\omega$.
If $N\ge\frac12$, the interval contains an integer multiple of
$2\pi$. At the corresponding parameter, the two angular coordinates
agree modulo $2\pi$; their radial and axial coordinates agree by
hypothesis, so the centerlines intersect.
\end{proof}

\paragraph{Type-2 helices and separation in \(\mathbb{R}^4\).}
The preceding lemma establishes an extrinsic obstruction for the canonical coaxial realization with matched radial and axial profiles: within this restricted family, a constant phase shift cannot separate the two centerlines in \(\mathbb{R}^3\). This obstruction is specific to the three-dimensional realization rather than to the abstract pairing itself.

Passing to \(\mathbb{R}^4\) supplies an additional normal direction in which the two branches may be separated while preserving the original helical geometry under projection to \(\mathbb{R}^3\). For example, one may place the two centerlines at distinct constant values of the fourth coordinate; the same construction applies to the corresponding volumetric tubes provided the separation exceeds their transverse thickness. Thus the fourth coordinate gives an explicit resolution of the intersection forced by the canonical Type-2 realization in
\(\mathbb{R}^3\). The oriented three-plane data are retained on the separated branches, with compatible joining geometry as required above. This construction preserves the canonical projected profiles; it is not a minimal-embedding theorem for all Type-2 placements.

\paragraph{From planar phase matching to spatial jet matching.}
The sign of the radial coefficient in the planar calculation is not handedness: changing $a$ to $-a$ is a proper rotation by $\pi$ about the center. The matching-phase constraint concerns equal parameter values, not arbitrary intersections. Passing from planar spirals (\ref{lem:matching-phase-constraint-for-offset-spirals}) to spatial helices introduces additional geometric data, but the order at which those data enter must be distinguished carefully. A direct \(C^1\) splice is controlled by tangent matching, while a direct \(C^2\) splice is controlled by the curvature vector. Torsion is a third-order invariant and becomes relevant only when one asks for \(C^3\) compatibility. Consequently, chirality alone does not determine whether two helical arcs admit a \(C^2\) splice: the answer depends on their complete endpoint \(2\)-jets.

\begin{prop}[Jet Criterion for a Direct \(C^2\) Splice]
\label{prop:c2-helical-splice-criterion}
Let
\[
\gamma_1:(-\varepsilon,0]\longrightarrow\mathbb{R}^3,
\qquad
\gamma_2:[0,\varepsilon)\longrightarrow\mathbb{R}^3
\]
be regular \(C^2\) curves, parameterized by arc length near \(0\). Assume that
\[
\gamma_1(0)=\gamma_2(0)=P.
\]
Define the piecewise curve
\[
\gamma(t)
=
\begin{cases}
\gamma_1(t), & t\leq 0,\\
\gamma_2(t), & t\geq 0.
\end{cases}
\]
Then \(\gamma\) is \(C^2\) at \(P\) if and only if
\[
T_1(0)=T_2(0)
\]
and
\[
\kappa_1(0)N_1(0)
=
\kappa_2(0)N_2(0).
\]
When both curvatures are nonzero, this is equivalent to
\[
T_1(0)=T_2(0),
\qquad
\kappa_1(0)=\kappa_2(0),
\qquad
N_1(0)=N_2(0).
\]
\end{prop}

\begin{proof}
Continuity at the joining point is exactly the condition
\[
\gamma_1(0)=\gamma_2(0).
\]
Since the curves are parameterized by arc length near the join,
\[
\gamma_i'(0)=T_i(0),
\]
so the piecewise curve is \(C^1\) precisely when
\[
T_1(0)=T_2(0).
\]
Likewise,
\[
\gamma_i''(0)=\kappa_i(0)N_i(0),
\]
and therefore the second derivatives agree precisely when
\[
\kappa_1(0)N_1(0)
=
\kappa_2(0)N_2(0).
\]
These are exactly the conditions for the piecewise curve to be \(C^2\) at the joining point.
\end{proof}

\begin{rem}
\label{rem:torsion-and-third-order-splicing}

Torsion is not part of the \(2\)-jet of a regular space curve and therefore does not enter the criterion for a \(C^2\) splice. For a unit-speed curve with nonzero curvature,
\[
\gamma'''
=
-\kappa^2T+\kappa' N+\kappa\tau B.
\]
Thus a direct \(C^3\) splice requires compatibility of the complete third-order Frenet data, including torsion.
\end{rem}

\begin{prop}[Klein Four-Group Action on $\mathrm{THM}_4$]
\label{prop:twin-helix-klein-four-action}

The group of transformations generated by the Chirality Swap (X) and Orientation Swap (Y) operators, which acts on the set of four canonical $\mathrm{THM}$ types, is isomorphic to the Klein four-group $V_4^{\mathrm{rel}}$ and acts simply transitively on the type set.
\end{prop}

\begin{proof}
Let \( H_{\text{types}} = \{\text{Type 1}, \text{Type 2}, \text{Type 3}, \text{Type 4}\} \), representing the four configurations of unit helices determined by combinations of chirality (Same vs Opposite) and orientation (Same vs Opposite).

Define the following transformations acting on \( H_{\text{types}} \):

\begin{itemize}
    \item Identity \( I \): Trivial transformation. \( I(T_i) = T_i \) for all \( T_i \in H_{\text{types}} \).

    \item Chirality Swap \( X \): Swap the chirality relationship (Same \( \leftrightarrow \) Opposite), while preserving orientation.

    \item Orientation Swap \( Y \): Swap the orientation relationship (Same \( \leftrightarrow \) Opposite), while preserving chirality.

    \item Composite \( Z = X \circ Y \): Acts by applying both swaps.
\end{itemize}

\noindent The action on the four manifold types proceeds as follows:

\begin{center}
\begin{tabular}{c|c|c|c}
Type & $(\text{Chirality}, \text{Orientation})$ & $X$ & $Y$ \\
\hline
$H_1$ & (O, O) & $H_3$ & $H_2$ \\
$H_2$ & (O, S) & $H_4$ & $H_1$ \\
$H_3$ & (S, O) & $H_1$ & $H_4$ \\
$H_4$ & (S, S) & $H_2$ & $H_3$
\end{tabular}
\end{center}

\noindent Composition rules:

\begin{align*}
Z &= X \circ Y = Y \circ X \\
Z(H_1) &= X(Y(H_1)) = X(H_2) = H_4 \\
Z(H_2) &= X(Y(H_2)) = X(H_1) = H_3 \\
Z(H_3) &= X(Y(H_3)) = X(H_4) = H_2 \\
Z(H_4) &= X(Y(H_4)) = X(H_3) = H_1
\end{align*}

\noindent All non-identity elements have order 2:
\[
X^2 = I, \quad Y^2 = I, \quad Z^2 = (X \circ Y)^2 = X^2 \circ Y^2 = I
\]

\noindent Pairwise compositions:
\[
X \circ Y = Z, \quad Y \circ X = Z \quad \Rightarrow \quad X \circ Y = Y \circ X
\]
\[
X \circ Z = X \circ (X \circ Y) = (X \circ X) \circ Y = I \circ Y = Y
\]
\[
Y \circ Z = Y \circ (X \circ Y) = (Y \circ Y) \circ X = I \circ X = X
\]

\noindent The set of transformations \( G = \{ I, X, Y, Z \} \) forms a group under composition. All elements have order 1 or 2, and the group is abelian. Thus, $G \cong V_4^{\mathrm{rel}}$. The action table shows that the four types form a torsor for this group.
\end{proof}

\begin{table}[ht]
    \centering
    \caption{Finite transformation groups of the $\mathrm{THM}_4$ register}
    \label{tab:twin-helix-group-progression}
\begin{tabular}{| >{\raggedright\arraybackslash}p{5cm} | c | >{\raggedright\arraybackslash}p{6cm} | l |}
    \hline
    \textbf{Group Structure} & \textbf{Order} & \textbf{Defined by...} & \textbf{Type} \\
    \hline
    $V_4^{\mathrm{rel}} \cong C_2 \times C_2$ & 4 & Chirality and orientation combinations of the 4 canonical $\mathrm{THM}_4$ types & abelian \\
    \hline
    $D_4 \cong (C_4) \rtimes C_2$ & 8 & Chirality flips + swapping identity of the two helices & non-abelian \\
    \hline
    $C_2^4$ & 16 & Independent flips of $(c_A, c_B, d_A, d_B)$ for each unit helix & abelian \\
    \hline
    $C_2^4 \rtimes C_2$ & 32 & Above + helix identity swapping symmetry & non-abelian \\
    \hline
\end{tabular}
\end{table}

\begin{table}[ht]
    \centering
    \caption{Generators of the microscopic transformation group}
    \label{tab:twin-helix-group-generators}
\begin{tabular}{|c|p{10cm}|}
    \hline
    \textbf{Generator} & \textbf{Action} \\
    \hline
    $c_1$ & Flip chirality of Helix A (left/right) \\
    $c_2$ & Flip chirality of Helix B (left/right) \\
    $d_1$ & Flip orientation of Helix A (up/down) \\
    $d_2$ & Flip orientation of Helix B (up/down) \\
    $S$ & Swap identity of Helix A and Helix B \\
    \hline
\end{tabular}
\end{table}

Table~\ref{tab:twin-helix-group-progression} lists related transformation groups, not a nested hierarchy of transport regimes. On the microscopic register $(C_2)^4$, the four independent flips generate the translation group of order $16$; helix exchange permutes the two chirality and the two orientation coordinates, giving $(C_2)^4\rtimes C_2$ of order $32$. The chirality flips together with exchange generate a subgroup $D_4$. The relative type action is a separate quotient action. These finite groups may also be computed using~\cite{GAP4}. Global axial rotation acts trivially on the binary register, and common horizontal reflection induces the simultaneous chirality and orientation flips on both units. Additional absolute phase or placement data would be necessary to distinguish further ambient transformations. Non-abelian configuration symmetry does not by itself imply non-abelian gauge transport.

\begin{defn}[Regularity and Admissibility of Geometric Computation]
\label{def:regularity-principle-for-geometric-computation}
\label{def:minimal-regularity-by-computational-regime}
A geometric computational state consists of an admissible manifold configuration together with a specified evolution law (flow, pulse update, or hybrid dynamics). Its active observables, evolution and interface composition must be well-defined on the admissible histories. The required regularity is determined by the structures used in the computation:
\begin{itemize}
    \item \textbf{Geometric observables.} A regular $C^1$ spine supplies tangent data, a $C^2$ spine supplies curvature, and a $C^3$ spine with nonzero curvature supplies signed Frenet torsion. A discrete label need not itself be differentiated.
    \item \textbf{Transport.} Continuous connection coefficients along piecewise smooth paths suffice for ordinary parallel transport; a $C^{k+1}$ connection has $C^k$ curvature in either the abelian or non-abelian case.
    \item \textbf{Evolution.} The active dynamics must be well-posed on their admissible domain, with continuation for the prescribed execution interval. Local Lipschitz continuity in the state variables is a sufficient local uniqueness condition for finite-dimensional ODEs; other dynamics require their own analytic hypotheses.
    \item \textbf{Composition and observation.} Interfaces must match the boundary data required by the relevant geometry and evolution law. When robust finite readouts are required, admissible sampled states must also be separated from readout thresholds by a suitable margin.
\end{itemize}
\end{defn}

\begin{rem}
\label{rem:regularity-across-computational-regimes}
Enriching the active geometric observables may increase the regularity requirements, but there is no intrinsic differentiability threshold separating abelian and non-abelian computation. Controlled defect events can be admitted by specifying their own compatibility and continuation rules.
\end{rem}

\section{Geometrically Computable Manifolds}\label{sec:geometrically-computable-manifolds}

We now begin the construction of a Turing Machine (``TM'') from a lattice of $\mathrm{THM}$. The feasibility of this approach rests on the fact that $\mathrm{THM}$, unlike most manifolds, provides a rich but controlled symmetry space. It is precisely because most well-known shapes in this metric (e.g., circles, tori, spheres) possess too much symmetry---not too little---that they fail to offer the structural asymmetry needed for computational behavior. The $\mathrm{THM}$ construction breaks this impasse.

\subsection{GCMs and Geobits}\label{sec:gcms-and-geobits}

\begin{defn}[Geometrically Computable Manifold]\label{def:geometrically-computable-manifold}
A \textbf{GCM} on a space is:
\[
\mathcal G \;=\; \bigl(\,\mathcal M,\;\{R_i\}_{i\in I},\;\{\pi_i:E_i\!\to\! R_i\}_{i\in I},\;\mathcal I,\;\mathsf{Ev}\,\bigr)
\]
consisting of:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=*]
\item \textbf{Smooth Manifold \(\mathcal M\).} A smooth manifold (often a finite working region, possibly with boundary). A finite or locally finite family of compact submanifolds \(\{R_i\}_{i\in I}\) (cells) covers the working region and provides locality (finite overlap pattern).

\item \textbf{State bundles and admissible states.} Each cell carries a smooth bundle $\pi_i:E_i\to R_i$ with finite-dimensional fibers. A \emph{global state} is a family of cellwise sections
\[
\sigma=(\sigma_i)_{i\in I}\in\mathcal X_{\mathcal G}
\subseteq\prod_{i\in I}\Gamma(E_i),
\]
subject to the specified interface compatibility and admissibility conditions. Discrete/symbolic, toroidal/phase, and integer-valued components may all live in the fibers. Independent symbolic registers are not required to agree across cell boundaries; for connected cells with constant finite register fibers $B_i$, the unconstrained symbolic state space is $\prod_i B_i$. When the bundle and section data satisfy ordinary descent, the family instead defines a section of a global bundle $E\to\mathcal M$.

\item \textbf{Interfaces \(\mathcal I\).} For each nonempty overlap \(R_i\cap R_j\), an interface map:
      \[
        I_{ij}:\;\bigl(\sigma_i,\,\sigma_j,\,\text{local data}\bigr)\longmapsto
        \bigl(\sigma_i',\,\sigma_j'\bigr),
      \]
attached to a portion of \(\partial R_i\cap\partial R_j\). Interfaces couple neighboring cells and enforce locality: updates at \(R_i\) depend only on \(\sigma\) over \(R_i\) and the states of finitely many neighboring cells coupled through those overlaps.\footnote{\emph{Locality} here is relative to the underlying substrate and its interfaces; it is not assumed to coincide with causal locality in a reconstructed Lorentzian spacetime.}

\item \textbf{Evolution \(\mathsf{Ev}\).} Either:
      \begin{itemize}
      \item discrete time: an update operator \(U:\mathcal X_{\mathcal G}\to\mathcal X_{\mathcal G}\) that is local with respect to \(\{R_i\}\), or
      \item continuous time: an evolution of admissible cellwise sections \((\sigma_t)\) satisfying \(\dot\sigma_t=\mathcal F_t[\sigma_t]\), for a local evolution operator (e.g. a finite cell stencil or a finite-order differential operator on sections), possibly with specified local drives and interface conditions;
      \end{itemize}
possibly accompanied by a base diffeomorphism \(\Phi_t:\mathcal M\to\mathcal M\). In either case, evolution is non-singular; it exists on the prescribed execution interval for admissible initial states, with continuation for arbitrarily long executions when required. Energy bounds are imposed when the particular model has an energy functional and requires such bounds.
\end{enumerate}
\end{defn}

\paragraph{What a GCM is.} A GCM is a manifold that can encode its computable properties. A single $\mathrm{THM}$ can qualify as a GCM. A lattice of $\mathrm{THM}$ is also a GCM---just with more computing capacity. We call \(\mathcal G\) a GCM when its evolution is local, interface-driven, and closed under composition: finite products of such systems and gluing along matched interfaces yield new systems of the same kind.

\begin{defn}[Geometric Bits --- Symbolic and Enriched]
Fix an ambient manifold region $M \subseteq \mathbb{R}^n$
and a twin helix template $H$, framed by a preferred axial
direction $\hat{z}$ and reference scale $r_0$. Let
$\operatorname{Emb}_{\mathrm{fr}}(H,M)$ denote the space of
admissible framed embeddings retaining the marked cores,
carrier frames, and geometric labels. Let $H_{\mathrm{ext}} \leq O(n)$ and $H_{\mathrm{int}}$ describe the ambient and internal transformation groups. Distinguish the group $K$ of observational redundancies, which preserves the designated readouts, from the group $\Gamma$ of admissible computational transformations.

\begin{enumerate}
\item \textbf{Symbolic geobit.} Define the symbolic geobit state set:
\[
\mathbf S_{\mathrm{sym}}
\;:=\;
\Bigl\{\, [e;\chi,\omega] \;\Bigm|\;
e\in \Emb^{\mathrm{fr}}(H,\mathcal M),\;
\chi=\chi(e),\;
\omega=\omega(e)\Bigr\}\Big/ K,
\]
where $[e;\chi,\omega]$ denotes a framed embedding decorated by the chirality and axial orientation labels of its marked unit helices, determined by their geometry in the canonical family. A symbolic geobit is an element of $\mathbf S_{\mathrm{sym}}$ with a specified symbolic readout. Admissible flips act on the microscopic configurations; they descend to the quotient when they preserve its equivalence relation. On the relative type labels the chirality and orientation flips induce the action $V_4^{\mathrm{rel}}$ of~\cref{prop:twin-helix-klein-four-action}.

\item \textbf{Enriched (quasi–fluidic) geobit.} To allow compact phase and quantized charges, extend the label by a finite–type fiber:
\[
P \;\cong\; (S^1)^{m}\times \mathbb Z^{p}\times F,
\]
where the $S^1$–coordinates encode bounded phases (e.g.\ axial angle), the $\mathbb Z$–coordinates encode twist/winding/linking numbers, and $F$ is a finite set of discrete tags (e.g.\ mode, parity). Set
\[
\mathbf S_{\mathrm{enr}}
\;:=\;
\Bigl\{\, [e;\chi,\omega,p] \;\Bigm|\;
e\in \Emb^{\mathrm{fr}}(H,\mathcal M),\;
\chi=\chi(e),\;
\omega=\omega(e),\;
p\in P
\Bigr\}\Big/ K,
\]
where the action of $K$ on the additional phase and charge data must also preserve the chosen observables. An enriched geobit is an element of $\mathbf S_{\mathrm{enr}}$. Its computational transformations are the admissible actions of $\Gamma$ that descend through the redundancy quotient. The symbolic case is recovered by taking $m=p=0$ and $F$ trivial.

\noindent
In both cases, the geobit is a structured state, not necessarily a group. The finite operations generated by chirality and orientation flips act on the retained data, with the canonical relative $V_4$ action in the symbolic unit. The enrichment by $P$ provides the quasi--fluidic degrees of freedom (compact phases and integer counters) used elsewhere in the text.
\end{enumerate}
\end{defn}

For the time being, we work only with $S_{\mathrm{sym}}$. Now, let:

\[
(H_1, H_2, H_3, H_4) \mapsto (00, 01, 10, 11)
\]

where each $H_n$ is a configuration from the $\mathrm{THM}_4$ symmetry schema defined in ~\cref{tab:essential-type-chart-for-twin-helical-manifolds}, preserving the order of the original type chart. We assign bit values based on symmetry: if the chirality and orientation of the unit helices are the same, assign bit value 1; if they differ, assign 0. This yields a total of 2 bits per $\mathrm{THM}_4$ configuration.

\begin{defn}[Readout Capacity of a Geobit\label{def:readout-capacity-of-a-geobit}]
Let $X$ be the finite microscopic state space of a GCM cell, and let
$$
\rho:X\longrightarrow B
$$
be a chosen finite readout map. The observable state alphabet is
$$
B_{\rho}:=\operatorname{im}(\rho),
$$
and the corresponding readout capacity is
$$
\operatorname{Cap}_{\rho}(X)
:= \log_2|B_{\rho}|.
$$
Thus, geobit capacity is not an intrinsic function of the symmetry group alone; it is a property of the pair $(X,\rho)$. If a group $K$ acts on $X$ by observational redundancies and $\rho$ is $K$-invariant, then $\rho$ factors through the orbit map
$$
X\longrightarrow X/K.
$$
When $\rho$ distinguishes all $K$-orbits,
$$
\operatorname{Cap}_{\rho}(X)
=\log_2|X/K|.
$$
By contrast, a group whose elements implement admissible updates is not quotiented out merely because it acts on $X$.
\end{defn}

\begin{ex}[Relational Readout of a Twin Helix]
\label{ex:relational-readout-of-a-twin-helix}

Let the microscopic symbolic state of a twin helix cell be
$$
X=C_2^4,
\qquad
\alpha=(C_A,O_A,C_B,O_B),
$$
where $C_A,C_B$ encode the chiralities of the two unit helices and $O_A,O_B$ encode their orientations. The microscopic state space has
$$
|X|=16,
\qquad
\log_2|X|=4.
$$
The canonical $\mathrm{THM}_4$ classification, however, records only the relative chirality and relative orientation of the two unit helices. Define
$$
\rho_{\mathrm{rel}}: C_2^4\longrightarrow C_2^2
$$
by
$$
\rho_{\mathrm{rel}}(C_A,O_A,C_B,O_B)=(C_A\oplus C_B,\;O_A\oplus O_B).
$$
Its image contains four relational states, corresponding to the four canonical twin helix types. Hence
$$
\operatorname{Cap}_{\rho_{\mathrm{rel}}}(X)=\log_2 4=2
$$
bits. The remaining two microscopic bits are not nonexistent; they are invisible to this relational readout. A finer observation map could retain them, while a coarser map could identify additional states.
\end{ex}

The distinction between state symmetries and observational redundancies is essential. Let $\Gamma$ denote a group of admissible transformations acting on $X$. Its elements may function as updates or gates, carrying one observable state into another. Such an action contributes to the transition structure of the geobit and should not ordinarily be divided out. A subgroup $K\leq \Gamma$ is quotiented only when its action represents a change of description that leaves every chosen observable unchanged:
$$
\rho(k\cdot x)=\rho(x)
\qquad
\text{for all }k\in K,\;x\in X.
$$
Accordingly, the relevant hierarchy is
$$
\text{microscopic state space}
\;\longrightarrow\;
\text{redundancy quotient}
\;\longrightarrow\;
\text{chosen readout alphabet},
$$
rather than a direct identification of capacity with group order. Commutativity does not by itself determine the number of distinguishable states. That number depends on the state space, the action, its stabilizers, and the chosen readout. The abelian/non-abelian distinction instead becomes important dynamically. In an abelian transport sector, successive based transport elements commute and can often be represented by independent phase or parity channels. This need not hold for arbitrary state-dependent updates. In a non-abelian transport sector, the order of based transports may matter, producing order-sensitive holonomy memory. Non-abelian structure therefore changes the algebra of computation, not by generically reducing the cardinality of the state alphabet, but by enriching the structure of admissible transitions and readouts.

\begin{rem}
\label{rem:twin-helix-embedding-dimension}

The embedding dimension of a specified family of decorated realizations is the least ambient dimension in which its required representatives can be embedded without self-intersection. The canonical Type-2 separation of Section~1 is a construction in $\mathbb R^4$, not a lower bound for arbitrary placements. Global rotations and common reflections preserve the relational readout; retaining absolute framing or phase would require a different readout. Hence the number of transformations in a symmetry group does not by itself increase symbolic capacity. Table~\ref{tab:geobit-comparison} compares geobits with their close cousin~\cite{NielsenChuang2010}.
\end{rem}

\begin{table}[ht]
\centering
\caption{Qubit vs.\ Geobit}
\label{tab:geobit-comparison}
\begin{tabular}{p{0.22\textwidth} p{0.32\textwidth} p{0.4\textwidth}}
\toprule
\textbf{Property} & \textbf{Quantum qubit} & \textbf{Geometric geobit} \\
\midrule
Pure state space & $\mathbb{C}P^{1}\cong S^{2}$ (Bloch sphere) &
Finite labels $\times$ continuous geometric parameters (e.g.\ chirality/orientation, phase) \\
\midrule
Dynamics & Unitaries (e.g.\ $SU(2)$ rotations) &
Geometric transformations (flips, rotations, deformations) \\
\midrule
Measurement/Readout & Born rule (probabilistic) &
Geometric probe/partition (deterministic given microstate) \\
\midrule
Accessible classical info & $\le 1$ bit per use&
Depends on chosen encoding and symmetries \\
\midrule
Elementary operations & Single-/two-qubit gates; entanglement via tensor product &
Local geometric updates; composition by connecting/gluing components \\
\midrule
Key feature & Coherence and entanglement central &
Robustness tied to analog stability \\
\bottomrule
\end{tabular}
\end{table}

\begin{defn}[Geometric Kets\label{def:geometric-kets}]
We refer to an individual geobit ket array as ``\textit{n}-geobit,'' directly paralleling the usage of qubit arrays with ket-style notation. Following the same notation, we employ a modified bra-ket notation.

Let the microstate of a twin helix cell be
\[
\alpha=(C_A,O_A,C_B,O_B)\in C_2^4.
\]
Where $C$ is chirality and $O$ is orientation. We write the \emph{state ket} $|\alpha\rangle:=|C_A\,O_A\,C_B\,O_B\rangle$. Intrinsic flips act by the Klein-four group
\[
V_4^{\mathrm{ori}}=\{e,\,s_A,\,s_B,\,s_As_B\},
\]
where $s_A$ flips $O_A$ and $s_B$ flips $O_B$, leaving the chirality coordinates unchanged. A 1-bit readout is any fixed function $r:C_2^4\to C_2$ (e.g.\ parity $r=o_A\oplus o_B$ or equality $r=[o_A=o_B]$).
\end{defn}

\begin{ex}[Update Step with $V_4^{\mathrm{ori}}$]
\label{ex:update-step-with-v-4}

Take parity readout $r=o_A\oplus o_B$ and the microstate
\[
|\alpha\rangle=|1\,1\,0\,1\rangle.
\]
Then $b=r(x)=1\oplus 1=0$. Suppose the next bit should be $b'=1$. Apply any toggler in $V_4^{\mathrm{ori}}$, e.g.\ $s_A$:
\[
s_A\cdot|\alpha\rangle \;=\; |1\,0\,0\,1\rangle,\qquad
r(s_A\cdot \alpha)=0\oplus 1=1=b'.
\]
(If instead $b'=b$, use a parity-preserver $e$ or $s_As_B$.) Optionally, a coarse projection $\pi:C_2^4\to C_2^2$ such as
\[
\pi(C_A,O_A,C_B,O_B)=(C_A\oplus C_B,\;O_A\oplus O_B)
\]
can be displayed as $|\pi(\alpha)\rangle$; for this relational projection both $s_A$ and $s_B$ descend to the same relative-orientation flip on $C_2^2$, while $s_As_B$ acts trivially on the relative types. This parity encoding uses $1$ for difference, the complement of the equality encoding of the type chart; a general microscopic update need not descend through a chosen readout. The resulting projected ket is $|11\rangle$. 
\end{ex}

\subsection{The Logic of Geometry} \label{sec:logic-of-geometry}

\begin{defn}[GCM Lattice]\label{def:gcm-lattice}
A \emph{GCM Lattice} or \emph{GL} is a finite or locally finite assembly of GCMs arranged over a graph. Formally, it is the data:
\[
GL \;=\;
\bigl(\,\mathcal L,\; G=(I,E),\; \{\mathcal G_i\}_{i\in I},\; \{\iota_i\},\;
\mathcal I^{\mathrm{lat}},\; \mathsf{Ev},\; \mu \,\bigr)
\]
with:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=*]
\item \textbf{Ambient region $\mathcal L$.}  Smooth manifold (often a bounded working region) into which cells will be embedded.

\item \textbf{Lattice graph $G=(I,E)$.} A finite or locally–finite graph (e.g.\ a box of $\mathbb Z^d$) with uniformly bounded degree; vertices index the cells, edges encode adjacency.

\item \textbf{Cells $\{\mathcal G_i\}$.} For each $i\in I$, a GCM
      \(\mathcal G_i=(\mathcal L_i,\{R^i_\alpha\},\{\pi_{i\alpha}:E_{i\alpha}\!\to\! R^i_\alpha\}_\alpha,\mathcal I_i,\mathsf{Ev}_i)\) as in~\cref{def:geometrically-computable-manifold}.

\item \textbf{Placements $\{\iota_i\}$.} Smooth embeddings
      \(\iota_i:\mathcal L_i\hookrightarrow \mathcal L\) with pairwise disjoint interiors. The support of cell $i$ is \(\mathrm{supp}(i):=\iota_i(\mathcal L_i)\).

\item \textbf{Lattice interfaces $\mathcal I^{\mathrm{lat}}$.} For each edge $(i,j)\in E$, a family of interface maps attached to
      portions of \(\partial\mathrm{supp}(i)\cap\partial\mathrm{supp}(j)\),
      \[
        I_{ij}:\; \bigl(\sigma_i,\,\sigma_j,\,\text{local flow data}\bigr)
        \;\longmapsto\;
        \bigl(\sigma_i',\,\sigma_j'\bigr),
      \]
      which are local (depend only on a finite stencil around $i,j$) and equivariant with respect to any chosen observational gauge redundancies; physical register flips need not be symmetries of the update law.

\item \textbf{Evolution $\mathsf{Ev}$.} On the admissible lattice state space $\mathcal X_{GL}\subseteq\prod_{i\in I}\mathcal X_{\mathcal G_i}$, with compatibility imposed by the lattice interfaces, take either (a) a discrete, synchronous update \(U:\mathcal X_{GL}\to\mathcal X_{GL}\), or (b) a continuous evolution of cellwise states \((\sigma_t)_{t\in\mathbb R}\) solving \(\dot\sigma_t=\mathcal F_t[\sigma_t]\) for a local coupled evolution operator compatible with all interfaces.  The discrete update or infinitesimal evolution law is local and well-defined on admissible initial states; strict finite propagation of a finite-time flow is an additional condition.

\item \textbf{Symbolic observation $\mu$.} A readout map \(\mu:\mathcal X_{GL}\to \Sigma^{N}\) that, at each cell $i$, selects a coding \(q_i:\mathcal X_{\mathcal G_i}\to \Sigma^{n_i}\) of its geobits; the total number of readout symbols is $N=\sum_{i\in I}n_i$ for a finite lattice; for a locally finite infinite lattice use the product of the cell alphabets, with finite local readouts.
\end{enumerate}
\end{defn}

We say that a GL is \emph{computationally coherent} if the geometric evolution descends through the symbolic readout. In discrete time, this means that there exists a map
\[
\Phi_s:\Sigma^N\longrightarrow\Sigma^N
\]
such that
\[
\mu\circ U=\Phi_s\circ\mu.
\]

For continuous evolution, let
\[
\varphi_t:\mathcal X_{GL}\longrightarrow\mathcal X_{GL}
\]
denote the flow map generated by \(\dot{\sigma}=\mathcal F_t[\sigma]\). Computational coherence means that, for the admissible times under consideration, there exist maps
\[
\Phi_t:\Sigma^N\longrightarrow\Sigma^N
\]
such that
\[
\mu\circ\varphi_t=\Phi_t\circ\mu.
\]
For autonomous dynamics, whenever the induced symbolic evolution is defined for all compatible times, these maps satisfy
\[
\Phi_{t+s}=\Phi_t\circ\Phi_s.
\]
For driven dynamics use the corresponding two-time evolution maps (or a fixed periodically repeated pulse).

For finite $N$, the alphabet $\Sigma^N$ is discrete; for infinite lattices the cell alphabets are discrete. Thus no differentiable evolution of the symbolic readout is assumed. Threshold crossings may instead produce discrete events, and in applications one may restrict the factorization condition to designated pulse or sampling times.

\begin{rem}
\label{rem:non-von-neumann-gcm-organization}

A GCM does not presuppose the stored-program organization of a classical von Neumann machine. Its state, local update law, and admissible interfaces are encoded in the same geometric system; there is no primitive distinction between program memory and data memory, nor any required fetch--decode--execute cycle. The geometry \emph{is} the computation. A single GCM may realize a finite-state process, while a GCM lattice supplies the spatial composition and unbounded family of local interactions required for cellular-automaton-type universality. Depending on the regime, the induced computation may be discrete, continuous, or hybrid, with symbolic behavior recovered through a specified readout.
\end{rem}

\begin{table}[ht]
\caption{Classical vs.\ Geometric Computation}
\label{tab:classical-vs-geometric-computation}
\begin{center}
\begin{tabular}{p{0.15\textwidth} p{0.3\textwidth} p{0.44\textwidth}}
\toprule
\textbf{Feature} & \textbf{Classical Computation} & \textbf{Geometric Computation} \\
\midrule
Basic substrate & Strings, tapes, registers, graphs of discrete symbols & Embedded geometric cells/manifolds arranged in a lattice or interface network \\
\midrule
Primitive state & Symbol/bit / finite register value & Local geometric state (e.g.\ chirality, orientation/phase, and optional topological counters) \\
\midrule
State space & Finite alphabet or discrete configuration space & Structured local fiber, typically discrete or hybrid: symbolic labels and, in richer regimes, continuous phase data and quantized invariants \\
\midrule
Elementary operations & Rewrite rules, gate updates, transition functions & Admissible geometric transformations, local interface updates, and symmetry-respecting deformations \\
\midrule
Dynamics & Discrete step semantics (FSM/TM/CA update) & Local evolution on geometric states: symbolic updates, driven pulses, or continuous flows with induced return maps \\
\midrule
Composition & Product of machines, circuit wiring, cellular adjacency & Gluing/coupling of cells through interfaces, adjacency graphs, and local geometric compatibility conditions \\
\midrule
Input & External symbol stream or initial tape/register contents & Boundary conditions, perturbations, forcing pulses, or initialized geometric configurations \\
\midrule
Output & Tape contents, accepting state, register readout & Readout of geometric observables via a chosen projection/partition of the state space \\
\midrule
Symmetry & Usually implicit or combinatorial & Explicit: finite groups in the symbolic regime, abelian phase symmetries and richer geometric symmetries beyond \\
\midrule
Constraint structure & Logical consistency and finite update rules & Smoothness constraints, and admissibility of local geometric moves \\
\midrule
Computational viewpoint & Computation is manipulation of discrete symbols & Computation is evolution of structured geometry, with symbolic data recovered as a readout of the substrate \\
\bottomrule
\end{tabular}
\end{center}
\end{table}

\begin{prop}\label{prop:rule-110-universality}
A one-dimensional GL of $\mathrm{THM}_4$ tiles indexed by $\mathbb Z$, with the local symbolic nearest-neighbor interface law below, simulates Rule~110 and supports its universal computations.
\end{prop}

\begin{proof}
Each cell contains a twin helix with two binary orientation labels
\[
(o_A,o_B)\in C_2\times C_2,
\]
and intrinsic orientation flips act by the Klein four-group
\[
V_4^{\mathrm{ori}}\;\cong\;C_2\times C_2 \;=\;\{e,\,s_A,\,s_B,\,s_As_B\},
\]
where $s_A$ flips $o_A$, $s_B$ flips $o_B$, and $s_As_B$ flips both.

\emph{Readout/encoding.} Fix the bit readout as the parity (XOR)
\[
r(o_A,o_B)\;:=\;o_A\oplus o_B \;\in\; \{0,1\}.
\]
Any fixed local encoding is acceptable; parity is chosen because $s_A$ or $s_B$ toggles $r$, while $s_As_B$ preserves $r$.

\emph{Cellular update.} Let $b_i^t:=r(o_{A,i}^t,o_{B,i}^t)$ be the bit at site $i$ and time $t$. Compute the Rule~110 local rule
\[
b_i^{t+1} \;=\; \delta(b_{i-1}^t,b_i^t,b_{i+1}^t),
\qquad
\delta=110\to 1,\;101\to 1,\;011\to 1,\;010\to 1,\;001\to 1,\;\text{else }0.
\]
Specify the deterministic local interface law by
\[
g_i^t=s_A^{\,b_i^t\oplus\delta(b_{i-1}^t,b_i^t,b_{i+1}^t)}\in V_4^{\mathrm{ori}}.
\]
Here the Boolean function is explicitly $\delta(a,b,c)=(b\lor c)\land\neg(a\land b\land c)$. Thus the interface preserves or toggles the parity according to its finite local input, with no additional choice of group element.
Apply the intrinsic update
\[
(o_{A,i}^{t+1},o_{B,i}^{t+1}) \;=\; g_i^t\cdot (o_{A,i}^t,o_{B,i}^t).
\]
This uses only nearest–neighbor bits to compute $b_i^{t+1}$ and a local $V_4^{\mathrm{ori}}$ action to realize it; hence, the induced dynamics on the readout $\{b_i^t\}_{i\in\mathbb Z}$ is exactly Rule 110.

By Cook's theorem~\cite{Cook2004Universality}, Rule~110 on the infinite lattice with the appropriate eventually periodic backgrounds simulates cyclic tag systems and hence universal Turing computation. Consequently the GL with the above symbolic interface semantics supports universal computation. A fixed finite lattice is only a finite-state system; the proposition specifies a symbolic realization, not an autonomous mechanical derivation of the interface law.
\end{proof}

\paragraph{Orientation as a geometric alphabet.} In a GCM, logic may be encoded geometrically rather than symbolically. The most basic mechanism is the orientation channel introduced in~\cref{def:binary-orientation-of-a-helix}. In the symbolic regime, only its binary axial readout is retained. The rotational phase about the preferred axis is a distinct orientation coordinate $\theta\in S^1$, from which finite \(n\)-ary readouts may be obtained. This enables a passage from binary logic to finite $n$--ary logic~\cite{Post1921ManyValued, Zadeh1965FuzzySets}. Fix a helical axis and let $\theta\in S^1\cong \mathbb{R}/2\pi\mathbb{Z}$ denote the corresponding orientation phase. For each integer $n\ge 2$, partition the circle into $n$ equal sectors and define the discrete readout
\[
b(\theta)\;:=\;\left\lfloor \frac{n\,\theta_{\mathrm{norm}}}{2\pi}\right\rfloor
\in \{0,1,\dots,n-1\},
\qquad
\theta_{\mathrm{norm}}\in[0,2\pi).
\]
This induces an $n$--valued logic on the orientation channel, which we call \emph{$\omega$--logic}. Equivalently, one may regard the underlying continuous phase as
\[
s(\theta)\;:=\;\frac{\theta_{\mathrm{norm}}}{2\pi}\in[0,1),
\]
with the discrete alphabet obtained by thresholding $s$ into $n$ bins. In this way, binary, ternary, quaternary, and higher $n$--ary logics all arise from the same geometric mechanism: a cyclic phase together with a chosen readout.

\begin{defn}[$\omega$--logic]
\label{def:omega-logic}

Let $n\ge 2$. The \emph{$n$--ary orientation logic} of a unit helix is the map
\[
\omega_n:S^1 \longrightarrow \{0,1,\dots,n-1\},
\qquad
\omega_n(\theta)
=
\left\lfloor \frac{n\,\theta_{\mathrm{norm}}}{2\pi}\right\rfloor.
\]
When $n=2$, this gives a binary phase alphabet (not the axial sign of~\cref{def:binary-orientation-of-a-helix}); when $n>2$ it gives finite $n$--ary logic; and if one retains $\theta$ itself rather than thresholding, one obtains the continuous $U(1)$ phase corridor. Table \ref{tab:n-logics} organizes a table of models.
\end{defn}

\begin{table}[ht]
\caption{The chart of $n$--logics (schematic)}
\label{tab:n-logics}
\begin{center}
\begin{tabular}{l l l l}
    \toprule
    \textbf{\shortstack[l]{Cross-sectional \\ Shape Freedom}} & \textbf{Join Symmetry} & \textbf{\shortstack[l]{Algebraic Closure \\ Group}} & \textbf{Result} \\
    \midrule
    High & $1$-fold ($360^\circ$) & $C_1$ & \shortstack[l]{Asymmetric geometric\\analog flow} \\
    \midrule
    Medium & $2$-fold ($180^\circ$) & $C_2$ & Classical Boolean logic \\
    \midrule
    Low & $n$-fold $(2\pi/n)$, $n>2$ & $C_n$ & Finite $n$--ary logic \\
    \midrule
    Minimal & Full rotational symmetry & $U(1)$ (Lie) & \shortstack[l]{Algebraic fuzzy\\analog flow} \\
    \bottomrule
\end{tabular}
\end{center}
\end{table}

\begin{figure}[ht]
  \centering
  \begin{subfigure}[b]{0.48\textwidth}
  \includegraphics[width=\textwidth]{extremelogiccloverresults-2.png}
  \caption{Expressiveness in binary vs.\ hexadecimal}
  \label{fig:expressiveness-in-binary-vs-hexadecimal}
  \end{subfigure}
  \hfill
  \begin{subfigure}[b]{0.48\textwidth}
  \includegraphics[width=\textwidth]{crossectionlogicresults.png}
  \caption{$n$--logical gluing maps for 3-, 4-, and 5--ary logic}
  \label{fig:n-logical-gluing-maps-for-3-4-and-5-ary-logic}
  \end{subfigure}
  \caption{Cross-sectional shape families and the $n$--logic tradeoff.}
  \label{fig:n-logics-composite}
\end{figure}

\paragraph{A spectrum of physical logic.}
The chart describes candidate geometric realizations rather than a classification of all dynamics. The finite cyclic entries count exact rotational matches when the cross-section has the specified symmetry; the chosen phase readout may have a different arity. A $C_1$ shape has only the identity exact rotational match, but admits shape-dependent deformations (asymmetric geometric analog flow). More general geometric transformations, including admissible diffeomorphisms of $M$, extend beyond this classification of rotational matching symmetries.
From the computational point of view, low-order cyclic logics such as $C_2$ or $C_4$ occupy a particularly stable region: they retain enough discrete algebraic structure to support verification and symbolic composition, while still allowing genuinely geometric realizations. At one extreme, the continuous $U(1)$ limit becomes an abelian phase medium; at the other, trivial rotational symmetry leaves the possibility of asymmetric geometric analog flow under deformation laws. In this sense, Boolean and low-order finite logic form a kind of \emph{logical habitable zone} for physically stable symbolic computation.

Hence, even in an idealized, noiseless world, $n$-ary logical computers are ``sandwiched'' between two analog extremes. For $n$-ary logic, the cross-section of the $\mathrm{THM}$ can be a smooth disk with at least $n$ distinguished points on its boundary that realize the requisite ``logical angularities.'' The primary family consists of sinusoidal perturbations (``clovers'') that can be globally smooth and are easily visualized in polar coordinates---see~\cref{fig:n-logical-gluing-maps-for-3-4-and-5-ary-logic}. However, one can readily imagine richer forms that realize the required angular structure. Figure~\ref{fig:expressiveness-in-binary-vs-hexadecimal} illustrates such alternatives and compares expressiveness across different logical regimes.

\paragraph{Geometric Logic Conservation Principle.}
The passage from $C_2$ to larger cyclic groups and finally to $U(1)$ exhibits a \emph{systematic tradeoff}: increasing rotational symmetry restricts the available shape space while admitting more exact rotational matches. Low-order discrete matching can furnish finite symbolic readouts, subject to the chosen dynamics and readout margins. Thus the algebraic capacity of a geometric interface and the freedom of its underlying configuration space need not increase together. This is a structural principle rather than an additive conservation law; the finite-cutoff calculation in \cref{prop:symmetry-collapse-cross-sectional-expressiveness} makes one aspect of the tradeoff precise.

\begin{rem}
\label{rem:symmetry-and-logical-ambiguity}
 The essential point is that symmetry constrains the space of admissible configurations and, when respected by the dynamics, can furnish invariant computational data. Breaking a symmetry may introduce new distinguishable geometric states while reducing the exact matching symmetries of an interface. Although we are only in the initial regime of computation, we will eventually encounter increasingly general forms of geometric analog computation in which discrete logic may persist as a readout of continuous geometric processes.
\end{rem}

\begin{defn}[Geometric Expressiveness at Finite Cutoff]
\label{def:geometric-expressiveness-at-finite-cutoff}

Let $\mathcal F_K$ denote the space of real trigonometric polynomials of degree at most $K$,
\[
r(\theta)=a_0+\sum_{k=1}^{K}\bigl(a_k\cos(k\theta)+b_k\sin(k\theta)\bigr),
\]
interpreted as smooth $2\pi$--periodic radial functions. Let $\mathcal F_{n,K}\subseteq \mathcal F_K$ be the subspace of functions invariant under rotation by $2\pi/n$:
\[
r(\theta+2\pi/n)=r(\theta)\qquad\forall\,\theta.
\]
The \emph{relative geometric expressiveness} at symmetry level $n$ and cutoff $K$ is
\[
E_K(n)\;:=\;\frac{\dim(\mathcal F_{n,K})}{\dim(\mathcal F_K)}.
\]
\end{defn}

\begin{prop}[Symmetry Collapses Cross-sectional Expressiveness]\label{prop:symmetry-collapse-cross-sectional-expressiveness}
For a fixed cutoff $K$,
\[
\dim(\mathcal F_{n,K}) \;=\; 2\Bigl\lfloor \frac{K}{n}\Bigr\rfloor + 1,
\qquad
E_K(n)
=
\frac{2\lfloor K/n\rfloor+1}{2K+1}.
\]
In particular, for fixed $K$, $E_K(n)$ is nonincreasing with $n$, and
\[
E_K(n)\to \frac{1}{2K+1}
\qquad\text{as } n\to\infty.
\]
At the level of smooth functions (without cutoff), full rotational symmetry forces the radial function to be constant; hence the cross-section is a circle.
\end{prop}

\begin{proof}
If
\[
r(\theta)=a_0+\sum_{k=1}^{K}\bigl(a_k\cos(k\theta)+b_k\sin(k\theta)\bigr)
\]
satisfies $r(\theta+2\pi/n)=r(\theta)$ for all $\theta$, then only those Fourier modes with frequency divisible by $n$ may remain. Hence the allowed modes are $k=0,n,2n,\dots,\lfloor K/n\rfloor n$, giving
\[
\dim(\mathcal F_{n,K}) = 1 + 2\Bigl\lfloor \frac{K}{n}\Bigr\rfloor.
\]
Since $\dim(\mathcal F_K)=2K+1$, the formula for $E_K(n)$ follows immediately. In the full smooth category, invariance under all rotations implies that only the constant Fourier mode survives, so the radial profile is constant, and the cross-section is a circle.
\end{proof}

\paragraph{Progression to algebraic analog flow.} This is the essential phenomenon as the size of the rotational symmetry group grows. Even as the symmetry group becomes continuous, the system's logic remains identical to its geometry. This is the core idea behind geometric computation, and why such systems are not limited to discrete operations.

\begin{defn}[$\chi$--logic]
\label{def:chi-logic}

Let $\mathcal{C}$ be a class of framed geometric configurations equipped with a continuous \emph{chiral observable}
\[
\kappa:\mathcal{C}\longrightarrow \mathbb{R},
\]
where $\kappa$ may be realized, for example, by signed torsion, signed twist density, or another orientation-sensitive local invariant. The associated \emph{chirality logic} is the map
\[
\chi:\mathcal{C}\longrightarrow \{-1,0,+1\},
\qquad
\chi(x):=\operatorname{sgn}(\kappa(x)).
\]
Thus:
\begin{itemize}
    \item $\chi(x)=+1$ denotes a right-handed configuration,
    \item $\chi(x)=-1$ denotes a left-handed configuration,
    \item $\chi(x)=0$ denotes the non-chiral or degenerate locus where the chiral invariant vanishes.
\end{itemize}
When the value $0$ is admitted as a stable readable state, $\chi$--logic is ternary. When the degenerate locus is excluded from the admissible state space, $\chi$--logic reduces to a binary left/right channel.
\end{defn}

\paragraph{The role of chirality.}
Unlike the orientation phase, chirality is not naturally a cyclic $n$--ary coordinate. Geometrically, a change of handedness requires the sign change of an orientation-sensitive invariant, such as signed torsion or local twist density. If
\[
\kappa:\mathcal C\longrightarrow\mathbb R
\]
denotes such an invariant on the configuration space $\mathcal C$, then
\[
\chi(x):=\operatorname{sgn}\kappa(x)\in\{-1,0,+1\}
\]
defines a natural stratification
\[
\mathcal C=\mathcal C_-\sqcup\mathcal C_0\sqcup\mathcal C_+,
\]
where $\mathcal C_\pm$ are the left- and right-handed sectors and $\mathcal C_0$ is the degenerate locus on which the chiral invariant vanishes. Any continuous interpolation between opposite-handed sectors must intersect $\mathcal C_0$.

For the canonical twin helix register, only the nondegenerate sectors are taken as stable states,
\[
\chi\in\{-1,+1\},
\]
while $\chi=0$ represents a transition or boundary stratum rather than an additional persistent symbol. Thus $\chi$--logic should be understood primarily as a signed geometric grading, rather than as an $n$--ary phase alphabet analogous to $\omega$--logic. Together with the binary orientation distinction, it supplies the two independent $\mathbb Z_2$ labels underlying the canonical $\mathrm{THM}_4$ structure. At the same time, in continuous regimes it records whether admissible deformations and gluings preserve, reverse, or pass through a degeneration of handedness.

\subsection{The EVT Hypothesis and the Structure of Physical Computation}\label{sec:evt-hypothesis-and-physical-computation}

We now formulate a proposed constraint on the design of physical computational systems. The central question is not merely which functions a machine can evaluate, but how the geometry of a physical substrate determines the states, transformations, histories, and readouts available to it.

In GCT, computation is treated as a process carried by a geometric substrate. Configurations serve as states, admissible deformations and transports serve as transformations, interfaces supply input and output conditions, and composition is realized through gluing. This places the present discussion within the broader process-theoretic correspondence among physics, topology, logic, and computation described by Baez and Stay~\cite{Baez_2010}.

Gauge structure enters at this level rather than being appended after the computational model has already been specified. A connection determines parallel transport along paths, and its curvature controls the infinitesimal generation of holonomy \cite{AmbroseSinger1953, SchreiberWaldorf2009Transport}. Accordingly, groups such as
\[
C_n,
\qquad
U(1),
\qquad
SU(2),
\qquad
SU(3)
\]
are not treated here as unexplained labels placed upon an otherwise independent substrate. They describe different closure and transport structures that the admissible geometry may realize.

Strictly speaking, a gauge group is not by itself the complete physical state space. The realized states also depend on the representation, bundle, boundary conditions, admissible controls, and quotient by gauge. It is the richness of this complete process structure, rather than the name or dimension of a group alone, that determines the expressive power of the physical computer.

\begin{defn}[Physical Computational Substrate]
\label{def:physical-computational-substrate}

A \emph{physical computational substrate} is a system
\[
\mathfrak{S}
=
\bigl(
X,\mathsf{P},\mathsf{I},\mathsf{R}
\bigr),
\]
where:

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \(X\) is a space of admissible physical configurations;

\item \(\mathsf{P}\) is a class of admissible transformations,
trajectories, or boundary-to-boundary histories between configurations;

\item \(\mathsf{I}\) is a class of finite preparation, control, and
boundary specifications;

\item \(\mathsf{R}\) is a family of observable readouts defined on the
resulting configurations or histories.
\end{enumerate}

The \emph{reachable behavior} of \(\mathfrak{S}\) consists of the states, histories, and observable input--output relations generated from admissible data in \(\mathsf{I}\) by processes in \(\mathsf{P}\).
\end{defn}

This definition is intentionally broad. In a finite symbolic machine,
\(X\) may be a discrete state set and \(\mathsf{P}\) a transition
system. In an analog or gauge-theoretic machine, \(X\) may be a continuous configuration or moduli space, while \(\mathsf{P}\) may contain flows, parallel transports, or field histories. The physical expressive power of the substrate depends on the total reachable behavior generated by these structures.

\paragraph{Expressive power.}
The expressiveness of a geometric substrate is measured comparatively by the processes it can realize. Enlarging the space of configurations is not enough: the enlargement must be examined through the transformations, gluing laws, and observables of the resulting geometry.

\begin{defn}[Physical Expressive Power]
\label{def:physical-expressive-power}

Let \(\mathfrak{S}_0\) and \(\mathfrak{S}_1\) be physical computational substrates with specified classes of admissible encodings and translations.

We say that
\[
\mathfrak{S}_1
\succeq_{\mathrm{E}}
\mathfrak{S}_0
\]
if every reachable process and observable input--output relation of
\(\mathfrak{S}_0\) can be represented in \(\mathfrak{S}_1\) by a
uniform translation preserving the relevant interfaces, composition laws, and readouts.

The extension from \(\mathfrak{S}_0\) to \(\mathfrak{S}_1\) is \emph{macro-expressive} when \(\mathfrak{S}_1\) additionally realizes reachable transformations, histories, compositions, or observable distinctions that cannot be eliminated by any translation in the chosen class.
\end{defn}

Physical expressive power is therefore relational. It is not identified with the cardinality of \(X\), the dimension of a Lie group, the number of locally distinguishable symbols, or computational universality alone. These may contribute to expressive power, but only insofar as they enlarge the reachable process semantics.

An extension is merely \emph{micro-expressive} when it enriches the local coordinates, labels, or geometric realizations while remaining uniformly reducible to the original process structure. For example, refining the coordinate description of a phase field does not necessarily introduce a new transport operation.

By contrast, new continuous degrees of freedom, new composition orders, new path-dependent transports, new boundary couplings, or new topological sectors may be macro-expressive when they create global behaviors that cannot be represented within the previous regime without loss of structure.

\paragraph{The design space of physical expressiveness.}
The transition between computational regimes need not be governed by a single parameter. We distinguish four directions in which the native process structure can be enlarged:
\begin{itemize}[leftmargin=*]
\item \textbf{Algebraic:} the admissible composition and transport laws, as in the passage from commuting phase transport to noncommuting matrix transport.
\item \textbf{Geometric:} the admissible shapes, curvature and sensitivity to deformation, as in the relaxation of rotational symmetry or of flatness.
\item \textbf{Dynamical:} the reachable processes under the admissible equations, preparations and controls, as in the passage from free to interacting fields.
\item \textbf{Topological:} the admissible global sectors, boundary identifications and gluing data, as in the inclusion of nontrivial bundle classes.
\end{itemize}
We organize the comparative profile schematically as
\[
\mathcal E(\mathfrak S)=
(\mathcal E_{\mathrm{alg}},\mathcal E_{\mathrm{geom}},
 \mathcal E_{\mathrm{dyn}},\mathcal E_{\mathrm{top}}).
\]
These are directions of comparison, not independent scalar coordinates. An actual comparison requires the translation and preservation conditions of \cref{def:physical-expressive-power}; where admissible translations contain identities and compose, they induce a preorder (and a partial order after quotienting by mutual reducibility). A gain in one direction may coexist with a restriction in another. Observational resolution specifies which distinctions are accessible and is held fixed or explicitly compared, rather than identified with the underlying physical freedom. The four computational regimes developed in this paper trace a particular route through this design space. Macro-expression identifies irreducibility relative to the chosen translation class, in the spirit of the distinction between simulation and structural expressibility in~\cite{Felleisen1991ExpressivePower}; it does not by itself predict a loss of verification.

\paragraph{Global verifiability.}
The local geometry of a physical computation may be entirely legible while its global behavior is not determined by the available interface data. We distinguish the sufficiency of those data from the existence of an effective procedure for extracting their consequences.

\begin{defn}[Structural and Algorithmic Verifiability]
\label{def:global-algorithmic-verifiability}
Let $\mathcal B$ be a class of admissible physical histories of a substrate $\mathfrak S$, let $q:\mathcal B\to\Omega$ record specified preparation, boundary, control, and observable data available for certification, and let $\mathcal Q$ be a fixed family of properties $Q:\mathcal B\to\{0,1\}$.

A property $Q$ is \emph{structurally verifiable} relative to $q$ when it is constant on the fibers of $q$, or equivalently when there is a function $\overline Q:q(\mathcal B)\to\{0,1\}$ satisfying
\[
Q=\overline Q\circ q.
\]
It is \emph{algorithmically verifiable} when, in addition, the accessible data and property specifications admit finite effective descriptions and $\overline Q$ can be evaluated by a uniform terminating procedure on admissible descriptions, without having to execute the physical history to obtain its output. This requirement is relative to the specified representation; it does not forbid mathematical simulation.

The corresponding profiles are
\[
\begin{aligned}
\mathcal V^{\mathrm{str}}_{\mathcal Q,q,\mathcal B}(\mathfrak S)
 &=\{Q\in\mathcal Q: Q\text{ factors through }q\},\\
\mathcal V_{\mathcal Q,q,\mathcal B}(\mathfrak S)
 &=\{Q\in\mathcal Q: Q\text{ is algorithmically verifiable relative to }q\}.
\end{aligned}
\]
The latter is contained in the former. The same factorization criterion applies to more general output spaces than $\{0,1\}$.
\end{defn}

The distinction is as physical as it is mathematical. If two admissible histories have identical preparation and interface data but different values of a designated global invariant, no calculation using only those data can distinguish them. If the invariant does descend to the accessible description, its effective computation is a further question; its resource cost is a further question still. The structural and algorithmic profiles are both property-relative, and the verification requirements will specify which is intended. Local rule checking and post-execution inspection need not provide either form of advance certification. Conserved quantities, complete invariants, integrability, topological protection, and restrictions on holonomy or boundary data may restore particular guarantees.

\paragraph{Compositional sufficiency.}
An isolated invariant need not remain sufficient when its carrier is inserted into a larger computation. For a class of admissible processes with specified boundary interfaces, let $q$ assign a reduced description to each process. We call $q$ \emph{compositionally sufficient} for the designated observations if, for any two processes $f,g$ with the same interfaces,
\begin{equation}\label{eq:evt-contextual-sufficiency}
q(f)=q(g)\quad\Longrightarrow\quad
 R(h\circ f\circ k)=R(h\circ g\circ k)
\end{equation}
for all admissible surrounding processes $h,k$ and designated readouts $R$, including the identity context. Here the contexts must be compatible with both processes; admissibility itself must also be preserved when it is part of the observable semantics. More general gluing contexts may replace sequential composition. This condition says that the reduced data suffice for the specified contextual observations. A quotient process algebra additionally requires that its equivalence relation be a congruence; contextual sufficiency alone does not assert that the particular labels of $q$ compose. When an effective description is required, the representations and the cost of forming, combining and reading them must also be specified.

\paragraph{Tractability.}
Verifiability asks whether the specified data determine a property and, in the algorithmic case, whether a uniform certificate can be obtained. Tractability asks what resources are required to construct, execute, control, simulate, or verify the corresponding process.

\begin{defn}[Tractability]
\label{def:tractability}

Let \(\mathfrak{S}\) be a physical computational substrate equipped with a resource model \(\mathfrak{R}\).

The \emph{tractability profile}
\[
\mathcal{T}_{\mathfrak{R}}(\mathfrak{S})
\]
records those admissible constructions, computations, predictions, and verification problems that can be carried out within the bounds designated as feasible by \(\mathfrak{R}\).
\end{defn}

Depending on the substrate, the resource model may include time, memory, energy, control precision, sample complexity, error tolerance, and preparation complexity. Polynomial time and space provide one important specialization in digital computation, but physical tractability is not exhausted by standard asymptotic complexity. A formally short analog computation may require exponentially increasing precision; an algebraically simple control may require physically inaccessible energy or stability; a verifiable process may require an impractically large certificate.

Human comprehensibility is also treated as an additional cognitive tractability criterion, particularly in programming-language design and formal verification. It should not, however, be identified with algorithmic complexity. A process may be efficiently executable but difficult to represent, explain, or audit, and the converse may also occur.

We consequently treat
\[
\mathcal{E}(\mathfrak{S}),
\qquad
\mathcal{V}(\mathfrak{S}),
\qquad
\mathcal{T}(\mathfrak{S})
\]
as comparative profiles rather than universal scalar quantities. Within a fixed family of substrates, questions, and resource models, these profiles may be normalized or represented by monotones. The EVT Hypothesis concerns the structural relation among them.

With these notions fixed, we can now state the hypothesis.

\begin{conj}[{\bfseries Expressiveness/Verifiability/Tractability (``EVT'') Hypothesis}\label{conj:evt-hypothesis}]
The conjecture formally comprises two parts:
\begin{enumerate}[label=(\Alph*)]
    \item \textbf{Expressive Transitions and Structural Closure.} The expressive power of a physical computational system is governed by the algebraic, geometric, dynamical, and topological structures through which its processes are realized and composed. We conjecture that there are physically meaningful families of expressive transitions across which economical, compositionally sufficient descriptions of physical behavior cannot be uniformly maintained under fixed observational and resource requirements. In such families the preservation of global verifiability demands new descriptive structure or increasing resources, rather than merely a change of coordinates.

    \item \textbf{Expressiveness/Verifiability/Tractability Trilemma.} For computational systems with specified operational semantics, the simultaneous pursuit of \emph{expressiveness} (geometric or semantic generality), \emph{verifiability} (algebraic checkability or formal assurance), and \emph{tractability} (algorithmic or computational efficiency) is conjectured to encounter structural obstructions to joint attainability.

\emph{\textbf{Requirements on expressiveness, verifiability, and tractability that can be realized in pairs may nevertheless be structurally incompatible when imposed simultaneously.}} The conjecture is a research hypothesis about independently designated classes of designs and requirements: within each proposed specialization, no admissible design satisfies all three requirements, even though each pair can be satisfied. Its mathematical content depends upon the admissible computational operations, verification requirements, and resource constraints of the system.
\end{enumerate}
\end{conj}

\textbf{This is the central motivating hypothesis of this work.} The geometric tradeoff in~\cref{prop:symmetry-collapse-cross-sectional-expressiveness} motivates its extension from our geometric setting to physical computation more broadly. The two parts are general research hypotheses; their precise mathematical predictions are made in specified comparison classes.

\paragraph{Order-theoretic reading of the trilemma.}
Fix a comparison class $\mathcal{S}$ and independently specified requirements $e_*,v_*,t_*$ on its expressive, verification, and resource profiles. Write
\[
\begin{aligned}
\mathcal{S}_E&=\{S\in\mathcal{S}: S\text{ meets }e_*\},\\
\mathcal{S}_V&=\{S\in\mathcal{S}: S\text{ meets }v_*\},\\
\mathcal{S}_T&=\{S\in\mathcal{S}: S\text{ meets }t_*\}.
\end{aligned}
\]
The conjectured obstruction in a specified comparison is
\[
\mathcal{S}_E\cap\mathcal{S}_V\cap\mathcal{S}_T=\varnothing,
\qquad
\mathcal{S}_i\cap\mathcal{S}_j\ne\varnothing
\quad(i\ne j;\ i,j\in\{E,V,T\}).
\]
The requirements may be order bounds or concrete structural guarantees; they need not be numerical thresholds. Pairwise attainability distinguishes a genuinely three-way obstruction from an already incompatible pair. The requirements and comparison class must be fixed independently of the predicted obstruction, and a jointly admissible design would refute that specialization. The existence of a Pareto boundary alone does not establish the conjecture. Neither does a single known obstruction establish a general law. The broad trilemma is a research hypothesis, with each proposed specialization predicting the displayed conditions for its independently designated class and requirements; no universal quantification over all computational systems is asserted. We seek the structural mechanisms that exclude a jointly attainable region, not a universal scalar conservation law.

\paragraph{The first half of the EVT Hypothesis concerns expressive transitions in physical substrate classes.}
What happens when a physical system acquires a new mode of composition? The question is not merely whether there are more configurations, but whether the geometry can generate processes and invariant distinctions that were absent in the preceding regime. The central concern is the relation between those distinctions and the data by which they can be certified.

Microstates and macrostates describe the configurations of a system. A microstate is a particular geometric, algebraic, or dynamical configuration, whereas a macrostate is an equivalence class under a specified symmetry or observational relation. Micro-expression and macro-expression instead describe the processes available to the system. In brief,
\[
\text{microstates/macrostates}\quad\text{describe what exists,}
\]
whereas
\[
\text{micro-/macro-expression}\quad\text{describe what can be done.}
\]
This distinction is particularly important for geometry: a large configuration space may have an economical algebra of transport, whereas a relatively small collection of degrees of freedom may generate a much richer family of histories through their mutual composition.

\paragraph{The cost of structural closure.}
The relevant question is not whether an old description becomes inadequate, but whether the new regime still admits an economical description satisfying \cref{eq:evt-contextual-sufficiency}. Let $\mathsf D(\mathfrak S)$ be an independently specified class of admissible, compositionally sufficient descriptions for the chosen interface and observation requirements. Given a nonnegative cost model $\mathfrak R$, write
\begin{equation}\label{eq:evt-description-cost}
K_{\mathfrak R}(\mathfrak S)=
\inf_{q\in\mathsf D(\mathfrak S)}\operatorname{Cost}_{\mathfrak R}(q),
\end{equation}
with infimum $+\infty$ if no admissible description exists. Depending on the physical question, this cost may measure interface dimension, finite certificate length, precision or the resources required for compositional evaluation. The allowed encodings, regularity and effectiveness requirements are essential: unrestricted set-theoretic encodings would make a dimension or register-count comparison meaningless.

A testable specialization of Part~(A) fixes two families $\mathfrak S_0(n),\mathfrak S_1(n)$ indexed by a common measure of compositional size $n$, a designated expressive enlargement, a shared comparison of observation tasks and interfaces, and a cost model before predicting the obstruction. One possible strong prediction is
\begin{equation}\label{eq:evt-closure-scaling}
\sup_n K_{\mathfrak R}(\mathfrak S_0(n))<\infty,
\qquad
\sup_n K_{\mathfrak R}(\mathfrak S_1(n))=\infty.
\end{equation}
Uniformly bounded descriptions in the enlarged family would defeat this prediction. For a genuine growth prediction, finite-cost descriptions should exist at every finite size in both families; nonexistence at some size is a distinct obstruction. The bounds in this example concern optimal cost at each size; a single uniform effective construction of these descriptions would be an additional requirement. Neither macro-expression alone nor a collision in the fibers of a fixed readout proves this lower bound. The general hypothesis directs attention toward families in which such a separation is conjectured, without asserting it for every enlargement. Integrability, symmetry reduction, topological protection and complete invariants are of particular interest precisely because they may preserve structural closure in highly expressive regimes.

\paragraph{Expressive enlargement through transport.}
In the symbolic regime, finite rotational closure gives discrete channels of composition. In the quasi-fluidic regime of \cref{def:quasi-fluidic-regime}, continuous $U(1)$ transport adds phase and curvature data while retaining commutativity. The next transition is qualitatively different: in a non-abelian transport regime, the order of based transports becomes part of the computational history. Independent rotation controls furnish a model of this phenomenon in \cref{prop:non-abelian-holonomy-from-independent-helical-rotation}; the obstruction to retaining its character readouts under abelian reduction is established in \cref{prop:obstruction-to-abelianizing-holonomy-readouts}. The subgroup chain $C_n\hookrightarrow U(1)\hookrightarrow SU(2)\hookrightarrow SU(3)$ provides a particularly instructive algebraic direction: roots of unity embed in the phase circle, the circle in the diagonal torus of $SU(2)$, and $SU(2)$ in a block of $SU(3)$. These embeddings compare available transport operations; an enlargement of physical dynamics requires admissible realizations and compatible readouts as well. Passing from $C_n$ to $U(1)$ does not, by itself, lose the completeness of individual loop holonomies. The gauge hierarchy is a hierarchy of candidate compositional structures, not a ranking of all dynamics carried by these groups.

\paragraph{Growth of the holonomy moduli.}
Consider a finite connected graph $\Gamma$ with $r=|E|-|V|+1$ independent cycles. Assign a group element of $G$ to each independently oriented edge, with the inverse assigned to its reversal. Choosing a spanning tree allows the tree transports to be fixed to the identity by vertex gauge transformations. The remaining $r$ transports are defined up to simultaneous conjugation by the residual gauge transformation at the root. The space of gauge-equivalence classes is consequently
\[
\mathcal M_G(\Gamma)\cong G^r/G.
\]
These are unconstrained link configurations, not necessarily solutions of a particular field equation. For $r\geq 2$, the principal strata have dimensions
\[
\begin{array}{c|ccc}
G&U(1)&SU(2)&SU(3)\\\hline
\dim\mathcal M_G(\Gamma)&r&3(r-1)&8(r-1).
\end{array}
\]
In the abelian case conjugation is trivial; in the two non-abelian cases a generic tuple has only a finite central stabilizer, so the quotient removes $\dim G$ dimensions. Singular or reducible strata require separate treatment. The map retaining the individual conjugacy classes has target $(G/\operatorname{Ad}G)^r$. On the regular principal strata of the two non-abelian examples it has generic fiber dimension
\[
\Delta_G(r)=(r-1)\dim G-r\operatorname{rank}G,
\]
since the regular conjugacy-class parameters vary independently on an open set of tuples with central common stabilizer. Thus $\Delta_{SU(2)}(r)=2r-3$ and $\Delta_{SU(3)}(r)=6r-8$, while $\Delta_{U(1)}(r)=0$ by triviality of conjugation. This is a dimension count of relational data missed by a \emph{particular} readout on unrestricted link assignments, not a lower bound for all admissible certification schemes or dynamically reachable strata. Already on a finite graph, the enlargement of transport data introduces relational degrees of freedom that cannot be counted simply as independent scalar loop registers. The quasi-fluidic gauge groupoid in \cref{def:qf-core-lie-groupoid-the-gauge-action-groupoid} provides the abelian counterpart of this construction.

\paragraph{A structural obstruction to global readout.}
Let $U,V\in SU(2)$ be two loop holonomies at a common basepoint. The individual characters and the commutator character
\[
q(U,V)=(\tr U,\tr V),\qquad B(U,V)=\tr(UVU^{-1}V^{-1})
\]
are invariant under simultaneous conjugation. With $\sigma_1,\sigma_3$ the Pauli matrices, compare
\[
(U,V)=(i\sigma_3,i\sigma_3),\qquad (U',V')=(i\sigma_3,i\sigma_1).
\]
Both have $q=(0,0)$, while the first commutator is $I$ and the second $-I$, yielding $B=2$ and $B=-2$. No function of the individual characters alone can recover $B$. In a commuting transport sector, by contrast, the commutator character is identically $2$. In particular, one can compare the diagonal $U(1)$ subgroup of $SU(2)$ with the full group using the same two-dimensional character. The property $B=2$ is structurally verifiable in the former but not in the latter with this readout. This is a concrete loss for a fixed description in the sense of \cref{def:global-algorithmic-verifiability}.

What has been lost can be identified precisely. Set $x=\tr U$, $y=\tr V$, and $z=\tr(UV)$. The Fricke trace identity gives
\begin{equation}\label{eq:evt-fricke-character}
B=x^2+y^2+z^2-xyz-2.
\end{equation}
It follows by applying $W^{-1}=(\tr W)I-W$ to the two unimodular matrices and using cyclicity of the trace. The mixed character $z$ restores the missing information. Neither a computational complexity bound nor an undecidability result is needed: the obstruction is the insufficiency of the original observables under composition. It is the extra relational geometry that must be retained, restricted, or resolved. The mixed character gives an economical repair in this example; the example therefore motivates, but does not prove, the minimum-cost prediction of Part~(A). This illustrates the transport-compatible obstruction of \cref{prop:obstruction-to-abelianizing-holonomy-readouts} without identifying non-abelianity with a universal loss of verifiability.

\paragraph{The obstruction to global gauge fixing.}
A second phenomenon occurs at the level of the configuration space itself. Under the hypotheses of Singer's theorem, local gauge choices cannot be assembled into a global continuous section of the gauge-orbit projection~\cite{Singer1978Gribov}. The obstruction is topological; it is not a statement that gauge-invariant quantities cannot be computed. Rather, a global description based on a single continuous choice of representative is unavailable, and one must work with local charts and their transition data or directly with invariant and quotient constructions. This is the kind of local-to-global problem for which the groupoid and moduli-space formalisms of GCT are intended.

\paragraph{From transport algebra to physical excitation sectors.}
Why should this matter to physics? In a gauge theory the transport algebra participates directly in the dynamics. In a matrix convention absorbing the coupling into the connection, the curvature is
\[
F=dA+A\wedge A.
\]
The second term vanishes for an abelian connection but gives commutator couplings for a non-abelian one. In four-dimensional pure Maxwell theory the field equations are linear; the pure Yang--Mills field, in contrast, has intrinsic nonlinear self-interaction. This changes not only the variety of transport histories but the kinds of collective configurations that the dynamics can sustain.

The contrast between QED and QCD is especially instructive. The color degrees of freedom of $SU(3)$ do not simply give eight independently observable particles in place of the photon. Confinement organizes the strong interaction into color-neutral sectors, including mesons and baryons. Even in the pure-gauge theory without quarks, lattice Yang--Mills calculations predict a spectrum of glueballs~\cite{MorningstarPeardon1999}. There is no corresponding self-bound massive particle spectrum in free Maxwell theory. Full QED with charged matter is not a free theory, and has composite states of its own; it is the pure-gauge comparison that isolates the role of gauge-field self-coupling.

This is a particularly striking physical manifestation of expressive enlargement: richer internal transport and interaction can generate new collective excitation sectors while restricting the observable realization of the underlying degrees of freedom. The particle spectrum is not a monotone of the dimension of a gauge group; it also depends on the dynamics, matter representations, vacuum, and boundary conditions. Nor is a spectral result derived here from the GCM construction. Our contention is that the capacity of the substrate to generate and organize such sectors is part of its physical expressive power, and that a description sufficient in a simpler transport regime need not certify the resulting composite behavior. The conditional reconstruction of internal gauge symmetry in \cref{sec:standard-model-gauge-factors} develops the geometry behind this question.

\paragraph{Changing the dynamics while retaining the gauge group.}
The gauge group is only one component of the design space. Consider pure Chern--Simons theory and pure Yang--Mills theory on a three-dimensional spacetime $M$, with the same compact gauge group, say $SU(2)$, and no sources or physical boundary degrees of freedom. In a local trivialization their actions take the familiar forms
\begin{align*}
S_{\mathrm{CS}}[A]&=\frac{k}{4\pi}\int_M\tr\left(A\wedge dA+\frac23 A\wedge A\wedge A\right),\\
S_{\mathrm{YM}}[A]&=\frac{1}{2g^2}\int_M\tr(F_A\wedge *F_A),
\end{align*}
with an invariant trace pairing and the appropriate signature convention for Yang--Mills. Globally the Chern--Simons action requires the usual bundle and level data. The classical bulk equations are $F_A=0$ and $D_A*F_A=0$, respectively. The former is metric-independent and has no local propagating bulk modes, while the latter admits propagating field degrees of freedom in Lorentzian signature. Chern--Simons quantization nevertheless carries rich topological information~\cite{Witten1989Jones}. Its flat classical transport factors through ordinary homotopy; general Yang--Mills transport need not, as made precise in \cref{prop:obstruction-to-homotopy-reduction}. The distinction is not between a small and a large gauge group, but between different restrictions on the geometry and dynamics of the same transport algebra.

The contrast between TQFT and dynamical QFT thus reveals a second way of adjusting the expressive structure of physical computation. Removing flatness admits distinctions that ordinary homotopy cannot retain, while restricting to a topological sector can preserve rich global composition in a reduced description. We are not asserting an embedding of the full quantum theories or a universal complexity ranking between them. Rather, the contrast with QED and QCD illustrates why algebraic, geometric, dynamical and topological expressiveness must be distinguished. What interests us is how these directions interact, and which mathematical structures allow computation to remain legible as we move through this design space.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    x=1cm, y=1cm,
    >=Latex,
    axis/.style={->, thick},
    flow/.style={->, semithick, shorten <=5pt, shorten >=5pt},
    proj/.style={densely dashed, gray!70},
    pt/.style={circle, fill=black, inner sep=1.6pt},
    lab/.style={font=\small, align=center},
    note/.style={font=\footnotesize, align=center, inner sep=2pt}
]

\def\xU{1.5}  \def\xSUtwo{4.6}  \def\xSUthree{7.8}
\def\yLow{1.2} \def\yHigh{5.0}

\coordinate (Acs) at (\xU,\yLow);         
\coordinate (Cs)  at (\xSUtwo,\yLow);     
\coordinate (Mx)  at (\xU,\yHigh);        
\coordinate (Ym2) at (\xSUtwo,\yHigh);    
\coordinate (Ym3) at (\xSUthree,\yHigh);  

\draw[axis] (0,0) -- (10.4,0)
    node[anchor=north east, lab, align=right, yshift=-3pt]
    {Algebraic\\expressive\\freedom};
\draw[axis] (0,0) -- (0,6.6)
    node[above, lab] {Geometric and\\dynamical freedom};

\node[lab, below=4pt] (AcsL) at (Acs) {Abelian CS};
\node[lab, below=4pt] (CsL)  at (Cs)  {Chern--Simons};

\draw[proj] (\xU,0)       -- (AcsL.south);
\draw[proj] (\xSUtwo,0)   -- (CsL.south);
\draw[proj] (\xSUthree,0) -- (Ym3);
\draw[proj, shorten <=5pt, shorten >=5pt] (Acs) -- (Mx);

\foreach \x/\g in {\xU/U(1), \xSUtwo/SU(2), \xSUthree/SU(3)}
    \draw (\x,0) -- (\x,-0.08) node[below, lab] {$\g$};

\draw[flow] (Mx) -- (Ym2)
    node[midway, below, note] {Change\\transport algebra};
\draw[flow] (Ym2) -- (Ym3)
    node[midway, below, note] {Further algebraic\\enrichment};

\draw[flow] (Cs) -- (Ym2)
    node[midway, right, note, align=left, xshift=2pt]
    {Relax flatness;\\change dynamics at\\fixed gauge group};

\foreach \p in {Acs, Cs, Mx, Ym2, Ym3}
    \node[pt] at (\p) {};

\node[lab, above=4pt] at (Mx)  {Maxwell\\(QED sector)};
\node[lab, above=4pt] at (Ym2) {Yang--Mills};
\node[lab, above=4pt] at (Ym3) {Yang--Mills\\(QCD sector)};

\end{tikzpicture}
\caption{Directions of expressive enlargement in physical computation. Horizontal movement changes the gauge group, and hence the algebra of transport; vertical movement changes the geometric and dynamical constraints while keeping the gauge group fixed. The diagram is schematic: it represents qualitative directions in the expressive design space, not a quantitative ordering or literal embedding of field theories.}
\label{fig:expressive-design-space-gauge}
\end{figure}

\paragraph{The second half of the EVT Hypothesis sheds light on the odd ``dual nature'' observed in functional programming languages.} On the one hand, languages with strong static typing offer stronger compile-time reasoning principles (e.g.\ type safety and, in suitable fragments, parametricity), at the cost of meta-linguistic restrictions during construction (Haskell). On the other hand, dynamically typed languages can expose considerable meta-linguistic expressiveness at construction time (macros, reflection), while leaving many guarantees to dynamic checks, testing, and contracts (Scheme). Neither typing discipline alone determines the availability of these features.

Bridging attempts proceed along multiple axes: \emph{gradual typing}~\cite{SiekTaha2006GradualTyping} and related typed/untyped interoperability (Typed Racket) permit incremental typing and enforce suitable boundary obligations dynamically, and \emph{staging}~\cite{TahaSheard1997MultiStage} (MetaOCaml) separates compile-time code generation from runtime execution. From the proof-theoretic direction (Coquand), strongly normalizing dependent type theories recover termination guarantees by restricting unrestricted recursion. From the pragmatic language research side, (Felleisen) shows how large untyped codebases can be migrated toward sound types via occurrence typing and higher-order contracts---at the cost of explicit blame and potential runtime overhead---an archetypal EVT tradeoff between meta-linguistic freedom and verifiability~\cite{TobinHochstadtFelleisen2006Interlanguage}. Here, the goal is not to re-formalize the trilemma, but to show how the second half of the EVT manifests concretely in real language design. When expressive features are pushed far enough, the same structural tension repeatedly reappears in practice through a small number of recognizable engineering symptoms:

\paragraph{The limits of expressive semantics.} These bridges are inherently delicate. When many powerful features coexist, three recurring pressure points tend to appear:
\begin{enumerate}\itemsep3pt
\item \textbf{Static complexity.} Extremely rich type features (GADTs, type families, dependent types) can make unrestricted inference undecidable in particular calculi, forcing annotations or restrictions; combining dependency with effects or staging requires careful control of phase separation.
\item \textbf{Compile-time liveness.} Macros or multi-stage generation can diverge at compile time; expressive compile-time evaluators reintroduce fixed-point phenomena.
\item \textbf{Runtime boundaries.} Sound contract-based typed/untyped interoperability can preserve specified type-safety guarantees, but introduces dynamic checks, blame, and possible overhead. The costs depend on the contract discipline and representation.
\end{enumerate}
These are recurring manifestations of the tension motivating the EVT Trilemma. A language may retain reflective composition but give up completeness of inference; it may retain the demanded guarantee but require more elaborate proof artifacts or compilation procedures. The question posed by Part~(B) is whether, for independently fixed requirements on expressive operations, verification guarantees, and resources, every such redistribution of the burden fails to meet at least one requirement. Individual failure modes do not establish a trilemma until the pairwise attainability and joint obstruction have been demonstrated.

\paragraph{The Von Neumann curtain.} One reason the underlying physical tradeoff has been difficult to isolate is that its essential features have long been hidden in plain sight---embedded in the very architecture of classical computation we all use in our day-to-day lives! The Von Neumann model deliberately collapses program and data into a common memory space: the same substrate can store instructions, manipulate data, generate
new code, and in sufficiently unrestricted settings modify its own future behavior. This gives general-purpose computers their \emph{extraordinary} expressive flexibility via an endless array of syntax-based programming languages.

The price is that local transparency does not scale automatically to global guarantees. Individual instructions may be simple and directly inspectable, while the behavior of the complete machine becomes increasingly difficult to certify once mutable state, indirect control flow, reflection, concurrency, and unbounded composition are allowed. Global reasoning is often recovered by introducing structure: types, protected memory, module boundaries, ownership rules, restricted effects, contracts, or other disciplines that constrain how the machine may use its expressive freedom.

At the opposite extreme, a substrate whose admissible states, operations, and transitions are fixed by a sufficiently rigid algebra may become much easier to predict and verify, precisely because many possible behaviors have been ruled out in advance. In such a restriction, what is gained in global checkability is purchased by narrowing the reachable behavior space. The ``Von Neumann curtain'' is therefore the fact that we have spent most of the history of computation looking at this tradeoff from inside one exceptionally expressive architecture, where its costs are so familiar that they appear to be properties of computation itself rather than consequences of a particular way of organizing a physical computer.

\paragraph{The Turing tarpit.} The tradeoff does not assert a single conservation equality. As we will see, there exist regimes in both classical (language-based) and physical (geometric) computation with both low expressiveness \emph{and} low verifiability---the infamous ``Turing tarpit''. A space where everything is theoretically possible but practically inexpressible. The second half of the EVT is best read as a \emph{no-free-lunch principle} with phases: in the conjectured boundary regions, meeting increasingly demanding expressive and verification requirements can come at the expense of tractability for humans and machines. Before this extreme limit is reached, there lie transitional corridors in which small feature additions \emph{can} cause qualitative shifts in what can be expressed, verified, and/or computed.

Because these tradeoffs depend on ambient structure, the EVT treats the structural constraints of each model or architecture rather than postulating a single global invariant across all substrates. In a Von Neumann setting, some of the most important local regularities are \emph{cognitive} and \emph{conventional}: programming idioms, abstractions, and composition patterns supply local disciplines for reasoning, while reflective or unrestricted features can invalidate those disciplines. \textbf{Pushing against the conjectured boundary may yield systems that remain formally expressive and verifiable in principle but become progressively less usable in human social, cognitive, and physical engineering practice}.\footnote{The full account of how the EVT Trilemma manifests in macroscopic programming practice is given in~\cite{Kaminsky2026EVT}. This outlines connections to resource theory and can be read as a companion piece.}

\paragraph{Removing barriers to viewing computation.} Regarding tractability, the present paper intentionally abstracts away many ordinary engineering bottlenecks. In an idealized geometric regime, one may treat the substrate as reconfigurable enough that the sharp distinction between hardware and program becomes less natural than it is in fixed Von Neumann architectures. This does \emph{not} remove physical resource limits; rather, it allows the expressiveness/verifiability relation to be studied more directly, without immediately collapsing into familiar questions about instruction sets, compilers, and implementation overhead. For this reason, although the full trilemma must be stated as such, we do not pursue tractability in equal depth here. Physical feasibility nevertheless remains an independent requirement, including bounds on energy, preparation, precision, and control. An exact geometric construction need not be feasible to realize.

So in our GCM-based setting, the expressiveness/verifiability relationship can be studied more transparently because there is \emph{no fixed separation between logic and memory} of the usual Von Neumann sort. A GL is an idealized \textit{non}-Von Neumann substrate defined directly in geometric and algebraic terms. By fusing logic and language into a single analog-geometric object, one can \emph{see} how the operational semantics deforms the computational substrate, and model how the algebraic closure group constrains the geometry with every increasing bit!

\paragraph{The mathematicians' bargain.} This tension between expressive freedom and structural discipline is not unique to programming languages; it is a recurring theme whenever algebraic power begins to dominate geometric intuition. As Baez~\cite{baez2022gettingnoetherstheorem} writes in \textit{Getting to the Bottom of Noether’s Theorem:}
\begin{center}
\begin{minipage}{0.8\textwidth}
``Atiyah~\cite{Atiyah2002Mathematics} warned us of the dangers of algebra: \textit{`` ...algebra is to the geometer what you might call the Faustian offer. As you know, Faust in Goethe’s story was offered whatever he wanted (in his case the love of a beautiful woman), by the devil, in return for selling his soul. Algebra is the offer made by the devil to the mathematician. The devil says: I will give you this powerful machine, it will answer any question you like. All you need to do is give me your soul: give up geometry and you will have this marvellous machine}.''
\em
\end{minipage}
\end{center}

Baez notes that ``While this is sometimes true, algebra is more than a computational tool: it lets us \emph{express} concepts in a very clear and distilled way.'' We agree that the finest mathematics arises when algebra and geometry are brought into balance. But our contention here is that computation is one of the settings in which this balance becomes unusually unforgiving. Within an ordinary formal background such as ZFC, geometry and algebra can coexist without tension; but once a geometric system is required to \emph{compute}, the act of doing so (in our case---the geometric gluing constraints discussed in~\cref{sec:logic-of-geometry}) \textit{enforces constraints} on \textit{how} the flow can be structured. The bargain, in this case, is not rhetorical but structural, and the devil shall not be cheated.

\paragraph{But why geometry?}
Why approach the structure of computation through geometry rather than through the familiar tools of computer science?

First, differential geometry, topology, and gauge theory provide native languages for flow, locality, transport, gluing, invariants, defects, and boundary composition. These structures are not metaphors imposed on computation after the fact; they are mechanisms by which a physical substrate stores and transforms information.

Second, physical computers are constrained by more than syntactic decidability. Finite precision, noise, energy, time, stability, measurement back-action, causal structure, and control limitations determine which formal processes can actually be realized and read. A physical selection principle should therefore be stated at a level that applies to discrete, analog, geometric, and hybrid substrates.

Third, physical computation exposes restrictions that are not primarily recursion-theoretic. The adequacy of a certificate may depend on the geometry of an interface, the completeness of a holonomy invariant, the topology of a quotient, or the stability of a control law. Even when a property is determined and effectively computable, the precision and resources needed to establish it may make its certification infeasible. It is the joint behavior of these requirements that gives the trilemma its physical significance.

This does not diminish the interest of the EVT Hypothesis for computer science or the philosophy of natural laws. Versions of the underlying tension have appeared in many domains. Four examples illustrate why a computational selection principle should encompass more than computability and conventional complexity theory:

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \textbf{Geometric numerical integration.}
For Hamiltonian systems with symmetry satisfying the relevant reduced nonintegrability hypotheses, exact preservation of energy, symplectic structure, and momentum by an equivariant integrator severely restricts the numerical update: it must reproduce the exact dynamics up to time reparametrization and a symmetry phase~\cite{GeMarsden1988}. Generality of the dynamics, exact invariant preservation, and freedom to choose a practical approximate update are therefore constrained by geometry itself.

\item \textbf{Geometric control theory.}
The controllable nonholonomic integrator $\dot x=u$, $\dot y=v$, $\dot z=xv-yu$ cannot be asymptotically stabilized at the origin by smooth time-independent state feedback~\cite{Brockett1983}. Rich reachability and guaranteed stabilization do not coexist within this restricted feedback architecture; time-dependent or other enlarged control classes offer alternatives. The obstruction is topological, not recursion-theoretic.

\item \textbf{Supersymmetric localization.}
Supersymmetry permits suitable protected observables to be computed through a deformation of the action by a supercharge-exact term, retaining the observable while reducing the functional integral. Pestun's localization of gauge theories on $S^4$ gives matrix-model representations for partition functions and certain supersymmetric Wilson loops~\cite{Pestun2012}. Here a special algebraic structure recovers computational control without requiring the full space of field histories to be evaluated directly.

\item \textbf{Fault-tolerant quantum computation.}
A finite-dimensional quantum code that detects arbitrary errors on individual subsystems cannot support a universal set of transversal encoded gates~\cite{EastinKnill2009}. Universality, exact error detection, and the restricted transversal implementation architecture are incompatible in the sense of the theorem; universality requires additional mechanisms beyond that architecture. The limitation concerns encoding and composition rather than the complexity of a particular decision problem.
\end{itemize}

These four examples do not establish the EVT as a general theorem. Exact invariant preservation, stabilization, protected observables, and error detection illustrate domain-specific guarantees; numerical update freedom and restricted implementation architectures are not themselves complexity bounds. The examples motivate comparisons in which expressive operations, guarantees, and admissible computational resources must be specified together.

For the purposes of the present program, the most compelling applications of a \emph{computational} selection principle lie in \emph{quantum gravity} and \emph{non-perturbative gauge theory}, where one seeks to extract dynamics from large, ongoing physical computations (experiments or simulations) under resource and precision constraints. The ambition of the EVT Hypothesis is to identify structural constraints on \emph{how} such processes can behave and what can be recovered from them, rather than to presuppose a particular quantization scheme.

In this manner, it is proposed as a \emph{selection principle} for the behavior and modeling of computational processes: physical computation---discrete or analog---is not substrate-independent magic. In GCT we approach it as a \emph{geometrically constrained flow}, enriched by gauge structure where the substrate admits it, with invariant quantities and resource profiles whose joint attainability is the subject of the conjecture. From this viewpoint, the structures that make computation possible (\emph{how} we compute) are as consequential as the extensional outcomes (\emph{what} we compute). A physical theory of computation should, at a minimum, account for the constraints of the substrate that makes it possible.

\section{Abelian Gauge Dynamics and Phase Geometry}\label{sec:abelian-gauge-dynamics-and-phase-geometry}

Recent work on the computational richness of fluid dynamics provides a useful jumping-off point. Tao's universality program for the incompressible Euler equations shows that apparently compact local differential laws may support a remarkably large class of embedded dynamical behavior~\cite{Tao2018EulerUniversality}. Cardona et al. sharpened this connection by constructing a Turing-complete stationary Euler flow on a Riemannian \(S^3\) \cite{Cardona_2021}. These results make an important distinction visible: the formal simplicity of a differential equation does not imply simplicity of its global solution space, nor does the existence of a solution theory by itself specify which features of those solutions should be regarded as computational states, transitions, or outputs.

The present section develops the first continuous regime of GCT with this distinction in mind. We introduce the \emph{quasi-fluidic band}, in which a discrete geometric state is enlarged by compact abelian phase variables and quantized winding data. The resulting substrate is continuous, but its computational semantics remains organized by local interfaces, admissible transport, invariant structure, and specified readouts. In the simplest realization, the active continuous degree of freedom is a \(U(1)\)-valued phase, so that transport remains abelian and may be summarized by phase differences, winding ledgers, and curvature fluxes.

The role of differential equations in this regime is therefore important but deliberately separated from the definition of computation. A differential law specifies which histories of the substrate are dynamically admissible. The GCM structure specifies which features of those histories carry information, which local histories may be composed, which quantities survive deformation, and which observables constitute a readout. Schematically,
\[
\text{differential law}
\longrightarrow
\text{admissible histories}
\longrightarrow
\text{compositional geometric structure}
\longrightarrow
\text{readout}.
\]
The computation is identified with the latter structural organization of admissible histories, rather than with the task of reproducing the entire solution field.

This separation will become increasingly important later. In the abelian regime, the relevant structural data can often be compressed into phases and integer ledgers. In the non-abelian regime of \cref{sec:non-abelian-geometric-computation}, the same principle is promoted to ordered transport, curvature, and holonomy. In \cref{sec:geometric-computational-field-theory}, histories themselves become inputs to a bordism- and field-theoretic semantics.

\paragraph{Computational geometric bordisms.}\label{sec:computational-geometric-bordisms}
As a motivating example, consider the classic experiment in which a hose filled with running water is placed across a vibrating speaker. The resulting jet forms a visible oscillating pattern: the driving frequency controls coil tightness, amplitude controls the spiral radius, and phase controls the initial offset. This is an instructive caricature of the quasi-fluidic regime: periodic forcing induces an effective $U(1)$-phase along a geometric substrate, and the observable shape provides a coarse readout of that phase. In the language adopted later in~\cref{def:quasi-fluidic-regime}, the phase offset belongs to the $T$-layer ($S^1$ data), while winding/twist counts correspond to quantized $Z$-invariants; discrete readouts arise from coarse partitions of these quantities. Helical and twisted structures appear here not as an aesthetic choice, but as energetically natural carriers of phase and twist under periodic driving. The vibrating-hose experiment, illustrated in~\cite{brusspup2013water},\footnote{Regarding an unconventional reference, the point is purely pedagogical: it visualizes phase, winding, and coarse readout in a physical system.} may be viewed as an analogue of a \emph{computational geometric bordism}: a smooth evolution between prescribed configurations under boundary and driving conditions. The bordism is internal to the evolving flow; its computational content is carried by the stable geometric readouts, rather than by the full PDE solution. See~\cref{app:topological-kleene-field-theories-and-computational-geometric-bordisms} for the bordism formalism.

\paragraph{Bit from it.}
In the spirit of Barbour's reversal of Wheeler's ``it from bit'' principle~\cite{Barbour2015BitFromIt}, GCT begins with physical geometric configurations rather than taking information as ontologically primitive. The geobit is specified by the distinguishable properties of the underlying geometry and a chosen readout. Concretely, one fixes an observable or coarse-graining
\[
\rho:\Sigma \longrightarrow B,
\]
where $\Sigma$ is the (possibly structured) microstate space of the GCM and $B$ is a finite label set used for symbolic computation. Once $\rho$ is fixed, information becomes an objective property of the pair $(\Sigma,\rho)$: the dynamics may be fully deterministic on $\Sigma$, yet the induced evolution on $B$ depends on which features are chosen as readable and which are treated as hidden or irrelevant.

As in physics, the choice of observables determines which aspects of the underlying state are accessible. Symbolic regimes arise when the operative degrees of freedom are purely discrete (a finite $B$ with static invariants), while the quasi-fluidic regime appears when one enlarges the local fiber to include compact abelian phases and quantized topological counters (the $B/T/Z$ structure of~\cref{def:quasi-fluidic-regime}). Geometric deformation then permits interpolation between discrete and continuous logic \emph{without} introducing probabilistic amplitudes.

The quasi-fluidic regime should therefore not be understood as an attempt to remove differential dynamics from continuous computation. Rather, it separates the dynamics of the carrier from the semantics of the computation carried by it. Earlier symbolic constructions used externally prescribed pulses and local update schedules acting on finite geometric labels. The quasi-fluidic mode promotes part of this control structure into the geometry itself: compact phases evolve continuously, integer quantities record isolated winding events, and finite readouts extract stable information from the resulting histories. Differential equations may govern these histories, but the computational content is specified by the invariant structures and interface relations selected from them.

\subsection{A New Kind of Computation}\label{sec:a-new-kind-of-computation}

The distinction between a differential law and the computational semantics carried by its solutions can be stated geometrically. Let
\[
\pi:E\longrightarrow \Sigma
\]
be a smooth field bundle. A regular finite-order differential equation may be represented by a differential relation
\[
\mathcal{E}\hookrightarrow J^kE
\]
inside the \(k\)-jet bundle of \(E\). A section
\[
\phi:\Sigma\longrightarrow E
\]
is a solution when its jet prolongation satisfies
\[
j^k\phi(\Sigma)\subseteq\mathcal{E}.
\]
Higher prolongations
\[
\mathcal{E}^{(r)}
\subseteq
J^{k+r}E
\]
encode the differential consequences of the original equation. Formal integrability asks, roughly, whether this tower of prolongations closes compatibly rather than producing new hidden differential constraints at successive orders; standard criteria for nonlinear systems were developed by~\cite{Goldschmidt1967}.

This geometric viewpoint already moves substantially beyond identifying a PDE with a coordinate formula. More recently, Khavkine and Schreiber have reconstructed the formal theory of differential equations inside synthetic differential geometry, where the jet construction acquires a comonadic formulation and formally integrable PDEs may be treated intrinsically in a setting that also accommodates higher and stacky geometry~\cite{KhavkineSchreiber2017}. Their construction is motivated in part by the eventual treatment of locally variational field theories, including higher gauge fields. The lesson relevant here is not that PDEs disappear, but that differential equations themselves may be treated as geometric objects rather than as privileged coordinate syntax.

GCT makes a further, orthogonal separation. The differential relation
\(\mathcal{E}\) specifies the dynamically admissible histories, but it
does not by itself specify their computational interpretation. For boundary data \(B_0,B_1\), write schematically
\[
\operatorname{Sol}_{\mathrm{adm}}
\bigl(
\mathcal{E};B_0,B_1
\bigr)
\]
for the space of admissible solution histories connecting them. A GCM then equips such histories with additional structure: distinguished interfaces, allowed local transformations, equivalence relations, protected quantities, and readouts. A computational observable is a map of the form
\[
R:
\operatorname{Sol}_{\mathrm{adm}}
\bigl(
\mathcal{E};B_0,B_1
\bigr)
\longrightarrow
\mathcal{O},
\]
where \(\mathcal{O}\) may be finite, phase-valued, integer-valued, or, in later regimes, a gauge-invariant moduli or holonomy space.

Thus, two dynamically distinct solutions need not represent distinct computations:
\[
\phi_1\sim_R\phi_2
\qquad\Longleftrightarrow\qquad
R(\phi_1)=R(\phi_2).
\]
Conversely, a computationally meaningful distinction need not be a pointwise property of the field. It may be carried by a winding number, a boundary transition, a defect event, an accumulated phase, or a global transport invariant. In this sense, the relevant computational object is not the full solution space alone, but its organization by admissible composition and observable quotient:
\[
\operatorname{Sol}_{\mathrm{adm}}(\mathcal{E})
\longrightarrow
\operatorname{Sol}_{\mathrm{adm}}(\mathcal{E})/{\sim_R}
\longrightarrow
\mathcal{O}.
\]

We refer to this separation as \emph{computation by structure}. The differential law answers
\[
\text{\emph{Which histories are dynamically permitted?}}
\]
while the GCM semantics answers
\[
\text{\emph{Which permitted histories compose as computations, and
what information do they carry?}}
\]
Neither question replaces the other.

This distinction is particularly important for continuous media. The results of Tao and of Cardona et al. show that Euler dynamics may support extremely rich embedded computation. Such results demonstrate that a compact differential law can generate a solution space with nontrivial computational content. They do not, however, imply that every variable of the fluid is itself a computational register, or that computation is best identified with reconstructing the complete Euler solution. A computational interpretation still requires a choice of stable states, admissible controls, interfaces, and readouts.

\paragraph{The paradox of analog logic flow.}
Historically, analog and fluidic devices exploited continuous physics to implement nontrivial transformations. Their central difficulty is not simply that a governing equation may possess singular solutions. Continuous computation also raises questions of well-posedness, stability, conditioning, sensitivity to initial data, and the robustness of the chosen readout. A physical trajectory may remain perfectly well defined while becoming computationally ambiguous because nearby states cease to be distinguishable under the intended encoding.

If
\[
\rho:\Sigma_{\mathrm{state}}\longrightarrow B
\]
is a finite readout, then the relevant stability question is not only whether nearby trajectories remain nearby in the full state space, but whether perturbations preserve their observable class. A small geometric displacement may cross a readout boundary and induce a large change in the symbolic output. Analog fragility is therefore often a failure of the map from continuous dynamics to stable computational semantics rather than a literal failure of the underlying physics.

GCT responds by building the computational layer from invariant and compositional structure. A GCM update is a local admissible transformation at an interface, driven by specified boundary perturbations, pulses, or couplings. The ambient evolution may be described by ODEs or PDEs, but the computational semantics is carried by what may change, what must remain invariant, how local histories may be composed, and which quantities are retained by the readout. This is the sense in which the theory shifts emphasis from \emph{solving the whole equation} to \emph{controlling the structure of its admissible histories}.

The analytic obligations nevertheless remain. A proposed realization must still possess whatever existence, uniqueness, regularity, stability, continuation, and boundary-compatibility properties are required for its update laws to be well defined. Recasting computation geometrically does not remove these problems; it prevents them from being conflated with the separate question of what the resulting dynamics computes.

This structural viewpoint is also compatible with a broader movement in applied mathematics toward local interaction laws and networked descriptions of complex systems. Goriely and collaborators, for example, have modeled biological propagation through coupled local interaction mechanisms rather than treating the global phenomenon as a single undifferentiated state variable~\cite{Thompson2020Protein}. The relevance to GCT is methodological: complicated global behavior can be organized by local coupling structure even when continuous differential dynamics remain present underneath. The purpose is not to oppose PDE modeling, but to expose the compositional structure that a global equation alone does not identify.

\paragraph{Boundaries in Quasi-Fluidic GCMs.} The passage from local differential dynamics to compositional computation requires boundary structure. A local differential law does not determine how independently specified regions may be assembled: one must also specify which boundary data are admissible, which traces of the fields are retained at an interface, and when two local histories are compatible under gluing.

Let \(M_1\) and \(M_2\) be neighboring regions meeting along an interface \(Y\). For a differential relation \(\mathcal{E}\), denote by
\[
\mathcal{B}_{\mathcal{E}}(Y)
\]
the relevant space of admissible boundary data on \(Y\). Depending on the equation and variational problem, these data may consist of field values, normal derivatives, finite jets, connection data, conserved fluxes, or some constrained subset thereof. Two local histories
\[
\phi_1\in\operatorname{Sol}_{\mathrm{adm}}(\mathcal{E};M_1),
\qquad
\phi_2\in\operatorname{Sol}_{\mathrm{adm}}(\mathcal{E};M_2)
\]
may be glued only when their induced boundary data agree under the chosen interface identification.

Schematically, compatible histories therefore form a fiber product
\[
\operatorname{Sol}_{\mathrm{adm}}(\mathcal{E};M_1)
\times_{\mathcal{B}_{\mathcal{E}}(Y)}
\operatorname{Sol}_{\mathrm{adm}}(\mathcal{E};M_2).
\]
When the relevant analytic gluing problem is well-posed, such compatible data determine a history on
\[
M_1\cup_Y M_2.
\]
This is the differential-geometric counterpart of the GCM interface law: composition is permitted only when the structures exposed at the common boundary are compatible.

In finite-order problems, these compatibility conditions may be expressed through traces of finite jets. This parallels the jet-matching conditions already encountered in \cref{sec:twin-helical-manifolds} for smooth helical splices, but now the jets belong to fields or state sections rather than only to embedded centerlines. Formal prolongation provides the natural language for checking whether such local differential constraints remain compatible at higher order.

The quasi-fluidic regime isolates a particularly controlled instance of this general picture. The boundary data retained by a cell consist of a finite symbolic sector, compact abelian phase variables, and quantized topological counters. Local evolution remains deterministic and nonsingular, while interfaces couple these data through equivariant maps. We now make this phase boundary precise.

\begin{defn}[Quasi–Fluidic Computation and Regime Phases]\label{def:quasi-fluidic-regime}
Given a GCM, we say it operates in the \textit{quasi–fluidic regime} if each region $R_i$ carries a finite–dimensional state fiber:
\[
\mathcal{X}_i \;\cong\; B_i \times T_i \times Z_i,
\]
as in \cref{def:geometrically-computable-manifold} with the following structure:
\begin{enumerate}[label=\textup{(QF\arabic*)}, leftmargin=*]
\item \textbf{Discrete core (symbolic).} $B_i$ is finite, typically $B_i\cong (C_2)^{k_i}$; in the twin helix unit one has $k_i=4$ for chirality/orientation bits.

\item \textbf{Phase layer.} $T_i$ is a continuous but compact abelian Lie group (a torus), $T_i\cong (S^1)^{m_i}\simeq U(1)^{m_i}$, encoding axial phase(s), orientation angles, or other bounded ``analog'' degrees of freedom.

\item \textbf{Quantized invariants.} $Z_i$ is a finitely generated abelian group (e.g.\ $\mathbb Z^{p_i}$), recording twist/winding/linking numbers or other topological charges.

\item \textbf{Abelian phase transport and gauge equivariance.} The active continuous phase transport is abelian. Local phase-frame changes act on the $T$-coordinates and corresponding link data, as in the lattice gauge model below; interface laws and continuous evolution must be equivariant for the specified gauge action. The discrete $B$-sector admits its own local interface updates, and independent physical register flips are not required to be redundancies or to commute with the update law.

\item \textbf{Flow coupling.} The ambient flow $\{\mathsf{Ev}_t\}$ transports the $T$–coordinates continuously (phase evolution) and can modify $Z$ only by isolated, energy–threshold events (phase slips) prescribed by the interface rules; $B$ updates by specified local symbolic rules or sampled readouts compatible with the interfaces. No non-abelian monodromy is present.

\item \textbf{Non–singularity and bounded energy.} Trajectories have no finite–time blow-ups; curvature/torsion remain bounded; state updates at interfaces are well defined for all $t$.
\end{enumerate}

A system is symbolic when $m_i=0$ and $Z_i$ is static; it is purely fluidic when $B_i$ is trivial and non-abelian holonomy appears. The quasi–fluidic band sits between these: it combines a finite discrete core with $U(1)$–type phases and integer topological counters, with abelian continuous transport.
\end{defn}

The \(B/T/Z\) decomposition should therefore be read not merely as a taxonomy of state variables, but as a choice of boundary data adapted to composition. The \(B\)-sector records finite locally readable labels, the \(T\)-sector records compact phase data that may be transported continuously across interfaces, and the \(Z\)-sector records discrete invariants that remain constant on smooth strata and change only at prescribed threshold events. The purpose of this decomposition is to retain enough information for neighboring histories to be glued without requiring the complete microscopic solution on either side of the interface.

\paragraph{Composition of GCMs.} In the symbolic regime, interfaces exchange finite readouts and induce local discrete updates. In the quasi-fluidic regime, the same compositional principle persists, but the interface data are enlarged to include compact phases and quantized invariants. Composition is therefore controlled by compatibility of the relevant $B/T/Z$ boundary data rather than by a purely discrete transition table. Reconfiguration corresponds to changing the admissible interface maps, coupling parameters, or boundary conditions, while preserving the local gluing rules of the GCM.

\subsection{Abelian Lattice Gauge Dynamics in the Quasi--Fluidic Mode}\label{sec:abelian-lattice-gauge-dynamics}

In the QF band, the appropriate ``computational'' physics we should work with is not a discrete logic model as in the symbolic band but \emph{abelian lattice gauge dynamics}: compact phases transported and coupled locally, with evolution governed by a bounded local energy and (optionally) a driven-damped relaxation law. This section is \emph{interpretive}; it provides a stable dynamical model for analyzing QF behavior, without elevating differential equations to the definition of geometric computability.

\paragraph{Lattice variables (QF state).}Let $\Gamma=(V,E)$ be the interaction graph of a GL (cells/modules are vertices, interfaces are edges).
For each cell $i\in V$, we take an internal phase (orientation layer)
\[
\theta_i \in U(1)\cong \mathbb{R}/2\pi\mathbb{Z},
\]
and for each interface $(i,j)\in E$ we take a \emph{link phase} (a discrete connection 1--form)
\[
A_{ij}\in \mathbb{R}/2\pi\mathbb{Z},\qquad A_{ji}=-A_{ij},
\]
equivalently $U_{ij}:=\exp(iA_{ij})\in U(1)$. (If one wishes to remain in the finite cyclic subband, replace $U(1)$ by $C_N$ and interpret all equations below as a continuous approximation to a stroboscopically driven $C_N$ update.)

\paragraph{Gauge redundancy.}A $U(1)$ gauge transformation is a choice of angles $\alpha_i\in\mathbb{R}/2\pi\mathbb{Z}$ at each cell,
\[
\theta_i \mapsto \theta_i+\alpha_i,
\qquad
A_{ij} \mapsto A_{ij}+\alpha_i-\alpha_j,
\]
under which the \emph{gauge--invariant phase difference}
\[
\Delta_{ij} \;:=\; \theta_i-\theta_j-A_{ij}\quad (\mathrm{mod}\;2\pi)
\]
is unchanged. In this sense, ``independence of local modules'' is a choice of gauge/frame, while couplings are encoded invariantly by $\Delta_{ij}$.

\paragraph{Local energy (interface functional).}A minimal gauge--invariant energy on $\Gamma$ is
\begin{equation}\label{eq:qf-interface-energy}
\mathcal{E}(\theta,A)
\;=\;
\sum_{(i,j)\in E} J_{ij}\,\bigl(1-\cos(\Delta_{ij})\bigr)
\;+\;
\sum_{p\in \mathsf{P}} \kappa_p\,\bigl(1-\cos((dA)_p)\bigr),
\end{equation}
where $J_{ij}\ge 0$ are interface couplings and $\mathsf{P}$ is a chosen set of plaquettes (2--cells) with discrete curvature
\[
(dA)_p \;:=\; \sum_{(i,j)\in \partial p} s_{p,ij}\,A_{ij}\quad (\mathrm{mod}\;2\pi),
\qquad s_{p,ij}\in\{\pm1\}
\]
the oriented sum around $\partial p$.  The first term penalizes a mismatch between neighboring phases modulo the link variable; the second penalizes nonzero curvature (``flux'')~\cite{Kogut1979LatticeGauge}.

\paragraph{Gradient--flow dynamics.}A simple well-behaved evolution law is driven by gradient flow on the compact state space:
\begin{equation}\label{eq:qf-gradient-flow}
\dot{\theta}_i \;=\; -\gamma_\theta \,\frac{\partial \mathcal{E}}{\partial \theta_i} \;+\; \eta_i(t),
\qquad
\dot{A}_{ij} \;=\; -\gamma_A\,\frac{\partial \mathcal{E}}{\partial A_{ij}} \;+\; \eta_{ij}(t),
\end{equation}
with mobilities $\gamma_\theta,\gamma_A>0$ and external drives $\eta_i(t),\eta_{ij}(t)$ (global pulses, boundary forcing, or localized injections). Concretely, the Euler--Lagrange components are
\begin{align}
\frac{\partial \mathcal{E}}{\partial \theta_i}
&=\sum_{j\sim i} J_{ij}\,\sin(\Delta_{ij}),
\label{eq:qf-phase-energy-derivative}\\
\frac{\partial \mathcal{E}}{\partial A_{ij}}
&=-J_{ij}\,\sin(\Delta_{ij})
\;+\;
\sum_{p\ni (i,j)} \kappa_p\, s_{p,ij}\,\sin((dA)_p),
\label{eq:qf-link-energy-derivative}
\end{align}
For a finite lattice with vanishing drives, \eqref{eq:qf-gradient-flow} dissipates the mismatch and curvature energy:
\[
\frac{d\mathcal E}{dt}=-\gamma_\theta\sum_i\left|\frac{\partial\mathcal E}{\partial\theta_i}\right|^2
-\gamma_A\sum_e\left|\frac{\partial\mathcal E}{\partial A_e}\right|^2\leq0,
\]
where each independent link is counted once. Zero mismatch and zero curvature are energetically favored, but convergence to them is not guaranteed: other critical points may occur. Smooth autonomous evolution on the finite compact phase space is complete, in keeping with the QF ``no blow-ups'' philosophy.

\begin{rem}[Scope and Interpretation]
\label{rem:scope-and-interpretation}

Equations \eqref{eq:qf-interface-energy}--\eqref{eq:qf-gradient-flow} are not proposed as fundamental laws of GCT; they are a \emph{normal form} for the abelian corridor: local couplings, compact phases, gauge redundancy, and dissipative relaxation. In particular, continuous flows of this type do \emph{not} implement jump--style updates by themselves; any discrete ``computational'' layer is induced later by readout/partitioning (return maps).
\end{rem}

\paragraph{Auxiliary geometric ODE variables.}To retain an explicit connection to helix geometry, one may attach slowly varying, bounded geometric parameters to each cell,
\begin{align}
\label{eq:qf-plaquette-phase-slip}
r_i(t) &\in \mathbb{R}_{>0} && \text{(effective radius/scale),} \\
\tau_i(t) &\in \mathbb{R} && \text{(effective twist rate),} \\
\mathcal{L}_i(t) &\in \mathbb{R}_{>0} && \text{(effective length)}
\end{align}
and couple them to \emph{local energy density} and/or \emph{local phase current}. A simple choice is:
\begin{align}
\dot r_i &= -\lambda_r\,(r_i-r_0)\;+\;\alpha_r \sum_{j\sim i}\bigl(1-\cos(\Delta_{ij})\bigr),
\label{eq:qf-radius-relaxation}\\
\dot \tau_i &= -\lambda_\tau\,(\tau_i-\tau_0)\;+\;\alpha_\tau \sum_{j\sim i}\sin(\Delta_{ij}),
\label{eq:qf-twist-relaxation}\\
\dot{\mathcal{L}}_i &= -\lambda_L\,(\mathcal{L}_i-\mathcal{L}_0)\;+\;\alpha_L\, r_i\,|\tau_i|,
\label{eq:qf-length-relaxation}
\end{align}
with $\lambda_\bullet>0$ ensuring relaxation to baseline values $(r_0,\tau_0,\mathcal{L}_0)$ and $\alpha_\bullet$ setting coupling strength.  These equations encode the informal idea that mismatch/coupling stress can thicken the effective geometry \eqref{eq:qf-radius-relaxation}, phase transport can bias twist \eqref{eq:qf-twist-relaxation}, and geometry co-scales \eqref{eq:qf-length-relaxation}. One may also let the mobilities in \eqref{eq:qf-gradient-flow} depend on $\tau_i$ (twist as a local ``clock'' factor), e.g.\ $\gamma_\theta=\gamma_\theta(\tau_i)$, without changing the gauge structure.

\paragraph{Synchronization limit: Kuramoto reduction.}A useful special case of the QF phase dynamics is obtained by restricting to nearest-neighbor coupling on the $U(1)$ phase layer and passing to a co-rotating frame. In that case, the local phase evolution reduces to a Kuramoto-type system~\cite{Acebron2005, Kuramoto1984}

\[
\frac{d\theta_i}{dt}
=
\Omega_i
+
K\sum_{j\sim i}\sin(\theta_j-\theta_i),
\]
where $\theta_i\in S^1$ is the phase of cell $i$, $\Omega_i$ is its intrinsic frequency, and $K$ is the coupling strength. 

This should be understood as a \emph{synchronization limit} of the abelian gauge dynamics, not as the full semantics of quasi--fluidic computation. Physically, it describes the tendency of neighboring helices to phase-lock under local coupling; computationally, it captures the emergence of a shared clock or coherent phase carrier across a region of the lattice. In particular, when the $U(1)$ corridor is used only as a transport layer, Kuramoto synchronization provides a natural mechanism by which continuous phase variables may stabilize before a stroboscopic readout is applied.

Equivalently, if the local energy is taken to be of XY type,
\[
E(\theta)=\sum_{(i,j)\in E(\Lambda)}\kappa_{ij}\bigl(1-\cos(\theta_i-\theta_j)\bigr),
\]
then the dissipative phase flow
\[
\dot{\theta}_i=-\frac{\partial E}{\partial \theta_i}
\]
recovers the Kuramoto form above up to the choice of sign convention and the addition of the drift terms $\Omega_i$. Thus, the Kuramoto system is a familiar, physically interpretable subcase of the general QF lattice dynamics.

\begin{ex}[Plaquette Phase Slip and Integer Counter Update]
\label{ex:plaquette-phase-slip-and-integer-counter-update}
Let $p$ be an oriented plaquette in the lattice, and let
\[
\Delta_e
=
\theta_{s(e)}-\theta_{t(e)}-A_e
\qquad (\mathrm{mod}\ 2\pi)
\]
denote the gauge--invariant phase difference on each oriented boundary link $e\in\partial p$. Along a continuous trajectory, choose continuous real lifts $\widetilde{\Delta}_e(t)\in\mathbb{R}$ and define the lifted circulation
\[
\widetilde{\Gamma}_p(t)
:=
\sum_{e\in\partial p}
s_{p,e}\,\widetilde{\Delta}_e(t),
\qquad
s_{p,e}\in\{\pm1\}.
\]
Because each $\Delta_e$ is gauge invariant, so is $\widetilde{\Gamma}_p$ once its initial lift has been fixed.

At every time, decompose the lifted circulation uniquely as
\[
\widetilde{\Gamma}_p(t)
=
\Gamma_p(t)+2\pi z_p(t),
\]
where
\[
\Gamma_p(t)\in(-\pi,\pi],
\qquad
z_p(t)\in\mathbb{Z}.
\]
The compact circulation $\Gamma_p$ equals $-(dA)_p$ modulo $2\pi$ with our convention for $\Delta_e$; the integer $z_p$ is a branch counter relative to the chosen initial lift.

As long as $\widetilde{\Gamma}_p(t)$ remains within a single branch interval, $z_p$ is constant and the evolution lies entirely in the smooth phase layer. Suppose, however, that an applied drive causes $\widetilde{\Gamma}_p$ to cross a branch boundary at a time $t_\ast$. Then the principal phase wraps by $2\pi$, while the integer counter changes by one:
\[
z_p(t_\ast^+)-z_p(t_\ast^-)
=
\begin{cases}
+1,
& \dot{\widetilde{\Gamma}}_p(t_\ast)>0,\\[4pt]
-1,
& \dot{\widetilde{\Gamma}}_p(t_\ast)<0.
\end{cases}
\]
The compact quantity
\[
\exp\!\bigl(i\widetilde{\Gamma}_p(t)\bigr)
=
\exp\!\bigl(i\Gamma_p(t)\bigr)
\]
remains continuous throughout the event; the discrete change occurs in the lifted winding ledger $z_p$. This is a \emph{phase slip}.

In the phase--only reduction $A_e=0$, the continuously lifted circulation lies in $2\pi\mathbb Z$ by telescoping of the cell phases, and therefore remains constant. A distinct winding ledger is obtained from the principal representative on each individual edge:
\[
w_p(t)=\frac{1}{2\pi}\sum_{e\in\partial p}s_{p,e}\,
\operatorname{Arg}\!\left(e^{i(\theta_{s(e)}-\theta_{t(e)})}\right)\in\mathbb Z,
\]
where $\operatorname{Arg}$ takes values in $(-\pi,\pi]$ and the fixed edge orientations are used. Away from the branch boundaries this is the signed degree of the boundary phase interpolation along shortest arcs (with the source-minus-target convention above); it is locally constant, but may jump by $\pm1$ at an isolated transverse crossing by one edge. At the branch boundary the shortest-arc interpolation is ambiguous. Interpreting such a winding change as vortex passage or nucleation in a continuum realization requires additional interpolation and defect-core data. Both ledgers record threshold events in the continuous $T$--layer, but they are different constructions.
\end{ex}

\begin{rem}[Smooth Core and Thresholded Boundary Events]
\label{rem:smooth-core-and-thresholded-boundary-events}

The strict smooth QF core is obtained by restricting to trajectories for which the designated counters ($z_p$ for lifted flux or $w_p$ for phase-only winding) remain fixed and the readouts avoid branch boundaries. Allowing the isolated events of \cref{ex:plaquette-phase-slip-and-integer-counter-update} enlarges this core by adjoining transitions between integer-labeled strata. Such phase slips do not by themselves introduce non-abelian holonomy: the structure group remains $U(1)$, but the chosen branch-dependent readouts no longer remain in a single stratum. This thresholded extension supplies the natural bridge from abelian phase transport to vortex and defect dynamics.
\end{rem}

\paragraph{Recovery of discrete readouts.} The QF dynamics above are continuous (compact phases with local energy and gradient flow). As such, they do \emph{not} natively implement jump--style updates. The bridge back to classical symbolic computation is therefore \emph{stroboscopic}: we sample the system once per pulse and apply a \emph{discretized readout} (a quantizer) to obtain an induced update on a finite alphabet. In this sense, discrete computation in the QF band is a \emph{return--map phenomenon}, not an ODE phenomenon.

\begin{defn}[Pulse Times and Stroboscopic Map]
\label{def:pulse-times-and-stroboscopic-map}

Fix a pulse period $\Delta t>0$ and define $t_n:=n\Delta t$. Let $P:\mathcal L_{\mathrm{QF}}\to\mathcal L_{\mathrm{QF}}$ denote the time--$\Delta t$ map on the global QF state space $\mathcal L_{\mathrm{QF}}$ induced by one pulse:
\[
P \;:=\; \mathsf{Ev}_{\Delta t}.
\]
We write $x^n\in\mathcal L_{\mathrm{QF}}$ for the post--pulse state at time $t_n$, so $x^{n+1}=P(x^n)$.
\end{defn}

Because the abelian corridor carries gauge redundancy, any robust readout should be phrased in terms of \emph{gauge--invariant local observables}. In the lattice--gauge normal form, the basic invariants are:
\[
\Delta_{ij}=\theta_i-\theta_j-A_{ij}\;\;(\mathrm{mod}\;2\pi)
\qquad\text{and}\qquad
(dA)_p=\sum_{(i,j)\in\partial p}s_{p,ij}A_{ij}\;\;(\mathrm{mod}\;2\pi).
\]
We therefore define a cellwise observable $y_i=y_i(x)$ as a finite list of such invariants in a bounded neighborhood (e.g.\ the $\Delta_{ij}$ on links incident to $i$, and optionally nearby plaquette fluxes $(dA)_p$).

\begin{defn}[Discretized Readout/Quantizer]
\label{def:discretized-readout-quantizer}

Fix a finite alphabet $B$ and a (piecewise constant) quantizer
\[
Q:\;\mathcal{Y}\longrightarrow B,
\]
where $\mathcal{Y}$ is the range of local invariants $y_i$.  The induced discrete configuration for a state $x\in\mathcal L_{\mathrm{QF}}$ is
\[
b=\mathrm{Read}(x)\in B^{V},
\qquad
b_i:=Q\bigl(y_i(x)\bigr).
\]
For example, one may partition $S^1$ into arcs and threshold a chosen invariant angle, or partition the flux $(dA)_p$ into bins. The specific partition is a modeling choice.
\end{defn}

\begin{defn}[Local QF Return Maps and Induced Symbolic Dynamics]\label{def:local-qf-return-maps-and-induced-symbolic-dynamics}
Let
\[
P:\mathcal L_{\mathrm{QF}}\longrightarrow\mathcal L_{\mathrm{QF}}
\]
be the time-\(\Delta t\) stroboscopic map introduced above. Finite-range coupling of the infinitesimal evolution law does not, by itself, imply that the exact finite-time map \(P\) has strictly finite propagation.

We therefore say that a pulse is \emph{finite-propagating} if, for every cell \(i\), there exists a finite neighborhood \(N(i)\) such that the post-pulse state at \(i\) depends only on the pre-pulse states in
\(N(i)\):
\[
x_i^{n+1}
=
U_i\!\left(
\{x_j^n\}_{j\in N(i)}
\right),
\qquad
x_i^n\in X,
\]
where \(X\) is the local compact state space. If the lattice and update law are translation invariant, one may take \(U_i=U\). Under this additional finite-propagation hypothesis, the stroboscopic dynamics is a continuous-alphabet cellular automaton.

Let the discretized readout be a surjection
\[
\operatorname{Read}:\mathcal L_{\mathrm{QF}}\longrightarrow B^V.
\]
An autonomous symbolic return map \(F_B:B^V\to B^V\) exists precisely when the stroboscopic evolution preserves the readout fibers:
\[
\operatorname{Read}(x)=\operatorname{Read}(y)
\quad\Longrightarrow\quad
\operatorname{Read}(Px)=\operatorname{Read}(Py).
\]
When this holds, the induced map is uniquely determined by
\[
F_B\circ\operatorname{Read}=\operatorname{Read}\circ P,
\qquad
F_B=\operatorname{Read}\circ P\circ\operatorname{Lift},
\]
where \(\operatorname{Lift}:B^V\to\mathcal L_{\mathrm{QF}}\) is any section of the readout; the expression is independent of the section. If \(V\) and \(B\) are finite and \(P\) is bijective (as for a complete smooth ODE flow at finite time), exact global descent forces \(F_B\) to be bijective as well.

For an effectively irreversible sampled update, instead choose a proper \emph{forward-admissible readout domain}
\[
\mathcal L_{\mathrm{adm}}=\bigsqcup_{b\in B^V}U_b
\subsetneq\mathcal L_{\mathrm{QF}},
\]
where the nonempty readable regions \(U_b\) have disjoint guard-banded interiors and satisfy \(\operatorname{Read}|_{U_b}=b\). Require, at sampling times,
\[
P(U_b)\subseteq U_{F_B(b)}
\qquad(b\in B^V),
\]
with the images separated from the destination threshold boundaries by a prescribed positive margin. Thus \(P(\mathcal L_{\mathrm{adm}})\subseteq\mathcal L_{\mathrm{adm}}\), but equality and surjectivity of the restricted map are not required. The continuous trajectory between samples may pass through the excluded threshold collars. This permits a non-injective finite symbolic update despite invertibility of the ambient flow, provided an appropriate trapping-domain construction exists.
\end{defn}

\begin{rem}[What is ``Computed''?]
\label{rem:what-is-computed}

In the QF corridor, the continuous dynamics are the physical substrate, and symbolic computation appears only after stroboscopic sampling and a specified discretized readout. The infinitesimal dynamics may be local even when the exact finite-time flow is not strictly finite-propagating. A genuine cellular-automaton description therefore requires either an explicitly local pulse scheme or the finite-propagation hypothesis of~\cref{def:local-qf-return-maps-and-induced-symbolic-dynamics}. For finite \(B^V\), exact global descent of a bijective time map yields only reversible symbolic updates. Non-injective sampled updates instead use forward-admissible, guard-banded readout regions as in~\cref{def:local-qf-return-maps-and-induced-symbolic-dynamics}; the gradient-flow model in~\eqref{eq:qf-gradient-flow} motivates possible trapping regions but does not itself establish a particular logic gate.
\end{rem}

\paragraph{The $U(1)$ Corridor and an E/V Paradox.}\label{sec:the-u1-corridor-and-an-e-v-paradox} Within the quasi-fluidic band, the $\omega$-logic layer may be represented either by a finite cyclic alphabet $C_N$ or by a continuous phase $U(1)$. The continuous $S^1$ limit is compact and abelian, and illustrates how different directions of the expressiveness profile in \cref{def:physical-expressive-power} can coexist with distinct observational constraints:

\begin{itemize}
\item \textbf{Restricted transport expressiveness.} Pure $U(1)$ phase composition is commutative: for any permutation $\pi$, $\prod_j e^{i\theta_j}=\prod_j e^{i\theta_{\pi(j)}}$. The final based holonomy therefore cannot distinguish reorderings of the same constituent transports. This limits native transport semantics, not the complexity of the underlying abelian dynamics, which may be nonlinear or support symbolic computation through state-dependent control.

\item \textbf{Nonuniform readout robustness.} For a nontrivial finite arc partition $Q:S^1\to B$, let $\partial Q$ be its threshold set and $m(\theta)=d_{S^1}(\theta,\partial Q)$. A perturbation smaller than $m(\theta)$ preserves the readout, but $\inf_{\theta\in S^1}m(\theta)=0$. Thus an unrestricted phase alphabet has no uniform positive readout margin. Guard-banded sampled states can restore robustness, as in~\cref{def:local-qf-return-maps-and-induced-symbolic-dynamics}.
\end{itemize}

\paragraph{Transition, not destination.} For these reasons, the $U(1)$ phase limit is best regarded as a \emph{critical corridor}: visually orderly and algebraically tractable, yet potentially brittle without discretized readout and limited in its native compositional expressiveness. It serves as a staging layer for robust computation on $B$ and as a boundary marker before the onset of genuinely non-abelian (fluidic/gauge) transport.

\subsection{Application of Lie Groupoids in Geometric Computation}
\label{sec:application-of-lie-groupoids-in-geometric-computation}

In gauge theory, geometric data are assigned to fibers over a base manifold, and a connection determines how these data are transported and compared along paths. Such comparisons have specified source and target points, with composition defined only when endpoints agree. For a principal $G$-bundle $P\to M$, this structure is naturally organized by the gauge groupoid
\[
\mathcal{G}(P)=(P\times P)/G\rightrightarrows M,
\]
whose arrows represent equivariant identifications between fibers, while a connection supplies parallel transport and its associated holonomy. Lie groupoids provide the corresponding smooth framework, originating in the differential-geometric work of Ehresmann~\cite{Ehresmann1959} and developed further by Pradines~\cite{Pradines1966}; see also~\cite{Mackenzie2005LieGroupoids}.

Informally, a Lie groupoid consists of smooth manifolds of objects and morphisms, with smooth structural maps (source, target, identity, inversion, and composition), where the source and target maps are submersions. Unlike a single global symmetry group, a Lie groupoid allows the available transformations to depend on their source and target, and morphisms compose only when their endpoints match. This makes Lie groupoids a natural framework for the reversible transport and local symmetry of GCMs. The additional admissibility conditions governing computational updates and boundary interfaces are specified by the chosen geometric and compositional structures.

We begin with a general decorated formalism, and then specialize it to the quasi-fluidic abelian regime.

\begin{defn}[S--decorated Groupoid]
\label{def:s-decorated-groupoid}

Let $(S,*)$ be a monoid with unit $e$, and let $\mathbf{B}S$ denote the one-object category whose endomorphism monoid is $S$. An \emph{$S$--decorated groupoid} is a pair $(\mathcal{G},d)$ consisting of a small groupoid $\mathcal{G}$ together with a functor
\[
d:\;\mathcal{G}\longrightarrow \mathbf{B}S.
\]
Equivalently, each morphism $f\in \mathrm{Mor}(\mathcal{G})$ is assigned a label $d(f)\in S$ such that
\[
d(g\circ f)=d(g)*d(f),
\qquad
d(\mathrm{id}_x)=e
\]
for all composable $f,g$ and all objects $x$. Since functors preserve isomorphisms, every decoration of an arrow lies in the unit group $S^\times\subseteq S$.
\end{defn}

\begin{defn}[Morphisms of S--decorated Groupoids]
\label{def:morphisms-of-s-decorated-groupoids}

A morphism
\[
(\mathcal{G},d)\longrightarrow (\mathcal{H},\delta)
\]
of $S$--decorated groupoids is a functor $F:\mathcal{G}\to\mathcal{H}$ such that
\[
\delta\circ F=d.
\]
This defines the category $\mathrm{DecGrpd}_S$ of $S$--decorated groupoids.
\end{defn}

\begin{rem}
\label{rem:decorated-groupoid-terminology}

The use of the term ``decorated'' follows modern geometric and categorical usage~\cite{Penner1987Decorated,fong2015decoratedcospans}. The point is to enrich a base compositional structure with auxiliary data while preserving functorial composition. In the present context, the decorations record geometric or computational quantities associated with paths, interfaces, or local transformations.
\end{rem}

\paragraph{General decorated path data.}
Let $M$ be a smooth manifold (or a stratified manifold when needed), and let $\mathcal{S}$ denote a specified collection of geometric or computational structures on $M$---for example, twist counts, phase accumulation, chirality labels, or local field values. The classical fundamental groupoid remembers only path homotopy classes. In geometric computation, however, one often needs a refinement that also records such auxiliary data.

\begin{defn}[Decorated Fundamental Groupoid]
\label{def:decorated-fundamental-groupoid}

Let $M$ be a smooth manifold and let $S$ be a monoid. An \emph{$S$--decorated fundamental groupoid} of $M$ is an $S$--decorated groupoid
\[
(\Pi_1^\ast(M),d)
\]
whose underlying groupoid $\Pi_1^\ast(M)$ is chosen from a path groupoid naturally associated to $M$ (for example, the ordinary fundamental groupoid, or the thin fundamental groupoid when differential invariants are to be preserved), and whose decoration functor
\[
d:\Pi_1^\ast(M)\to \mathbf{B}S
\]
records the specified geometric data along paths. Composition is induced by path concatenation together with the monoid law in $S$.
\end{defn}

\begin{rem}
\label{rem:ordinary-versus-thin-path-groupoids}

When the decoration depends only on ordinary homotopy classes, one may work with the usual fundamental groupoid $\Pi_1(M)$. When the decoration depends on differential data such as connection holonomy or thin geometric transport, one should instead use the thin fundamental groupoid $\Pi_1^{\mathrm{thin}}(M)$, since such invariants are constant under thin homotopy but need not factor through ordinary homotopy classes.
\end{rem}

\paragraph{A geometric model for the twin helix.}
For geometric computation, a finite twin helix module is best modeled as a regular neighborhood of an embedded arc. Topologically, this gives
\[
\mathrm{THM} \;\cong\; D^2\times I \;\cong\; B^3.
\]
Thus, the underlying space is contractible: its ordinary homotopy type is trivial, and the undecorated fundamental groupoid carries no nontrivial loop information.

It means that the computationally relevant structure of a twin helix module is not encoded by the bare topology of the carrier space, but by the additional geometric data placed on it: phase fields, twist laws, chirality assignments, framings, and interface rules. In the symbolic and general decorated setting, one may attach labels such as chirality or twist to paths in this contractible space. In the quasi-fluidic abelian reduction developed later in this chapter, chirality is no longer treated as an actively updated path label, but instead as a choice of orientation convention for link variables.

\begin{ex}[Decorated Loops in a Finite Module]
\label{ex:decorated-loops-in-a-finite-module}

Let
\[
\mathrm{THM} \;\cong\; D^2_{(r,\varphi)}\times I_z,
\]
and choose a phase 1-form on the cross-sectional angular direction, smooth away from the polar axis and extending smoothly across it when the whole disk is used,
\[
A \;=\; \Omega(r,\varphi,z)\,d\varphi.
\]
For fixed $(r,z)$, let $\gamma_{r,z}$ denote the loop obtained by traversing once around the circle of radius $r$ in the cross-section $D^2\times \{z\}$. As a loop in the contractible manifold $\mathrm{THM}$, $\gamma_{r,z}$ is null-homotopic in the ordinary sense. Nevertheless, it may carry nontrivial geometric data.

For example, taking
\[
S = U(1)\times C_2,
\]
one may define a decoration on an appropriate refined path groupoid (for example, the thin fundamental groupoid) by
\[
d([\gamma_{r,z}])
\;:=\;
\left(
\exp\!\Bigl(i\!\int_{\gamma_{r,z}} A\Bigr),\;
\chi(\gamma_{r,z})
\right),
\]
where the first component records the accumulated phase and the second records a multiplicative $C_2$-valued transport decoration, when supplied by the chosen geometric structure~\cite{Barrett1991Holonomy}. Such a decoration must satisfy $\chi(\mathrm{id}_x)=1$, $\chi(\gamma_2\circ\gamma_1)=\chi(\gamma_2)\chi(\gamma_1)$, and be well-defined on the chosen path classes. A fixed handedness label of the carrier is instead object data, not by itself a path functor. The resulting decorated class
\[
([\gamma_{r,z}],\,d([\gamma_{r,z}]))
\]
is computationally nontrivial even though the underlying ordinary homotopy class of $\gamma_{r,z}$ is trivial.

Thus, in a finite twin helix module, the computational content lives in the decoration rather than in the bare fundamental groupoid.
\end{ex}

\begin{rem}
\label{rem:general-versus-abelian-decorations}

This is precisely why the general decorated picture and the later quasi-fluidic abelian reduction must be kept distinct. In the symbolic/general setting, chirality may legitimately appear as part of the decoration target $S$, and one works with a refined path groupoid because ordinary homotopy forgets too much. In the specialized $U(1)$ phase regime, by contrast, chirality is frozen into an orientation convention, and the active structure reduces to abelian phase transport.
\end{rem}

\paragraph{Why Lie groupoids appear in the QF regime.}
The preceding decorated picture is intentionally broad. In the quasi-fluidic regime, however, the relevant structure simplifies dramatically. The active degree of freedom is no longer a freely manipulated chirality/twist label, but an abelian phase field. The correct object is therefore not a general decorated path groupoid, but a Lie groupoid encoding \emph{gauge redundancy} of local $U(1)$ phase assignments on a lattice.

To provide a rigorous setting for this maximal abelian regime, we explicitly construct the corresponding Lie groupoid.

\begin{defn}[S--decorated Lie Groupoid]
\label{def:s-decorated-lie-groupoid}

If $\mathcal{G}\rightrightarrows M$ is a Lie groupoid and $S$ is a Lie group, an \emph{$S$--decorated Lie groupoid} is a smooth functor
\[
d:\mathcal{G}\to \mathbf{B}S,
\]
where $\mathbf{B}S$ is the one--object Lie groupoid with endomorphism group $S$.
\end{defn}

\begin{defn}[Underlying Lattice/Graph Datum]\label{def:underlying-lattice-graph-datum}
Fix a finite connected graph
\[
\Gamma=(V,E),
\]
for example, a finite patch of a $GL$, where $V$ is the set of sites and $E$ the set of undirected adjacency links. Choose an orientation on each undirected edge, written as a subset
\[
E^{+}\subseteq \vec E,
\]
so that every edge $\{i,j\}\in E$ appears exactly once as either $e:i\to j$ or $\bar e:j\to i$ in $E^+$. Write $s(e),t(e)\in V$ for the source and target of an oriented edge $e$.
\end{defn}

\begin{defn}[Core Configuration Space in the QF Regime]\label{def:core-configuration-space-in-the-qf-regime}
The quasi-fluidic core state of the lattice is a \emph{link phase assignment}
\[
M_{\mathrm{QF}} \;:=\; U(1)^{E^{+}}
\;\cong\; (S^1)^{|E^{+}|}.
\]
An element $U\in M_{\mathrm{QF}}$ is a family $U=(U_e)_{e\in E^{+}}$ with $U_e\in U(1)$. The value on the oppositely oriented edge is determined by inversion:
\[
U_{\bar e} \;:=\; U_e^{-1}.
\]
\end{defn}

\begin{rem}[Chirality as Orientation Convention]\label{rem:chirality-as-orientation-convention}
In this quasi-fluidic interpretation, chirality is \emph{not} a separate state coordinate. Instead, the handedness of the underlying helix selects (or suggests) a preferred orientation for reading the link phase; reversing that convention replaces $U_e$ with $U_e^{-1}$. Thus, the earlier symbolic chirality label is absorbed into the orientation convention on each link and disappears from gauge-invariant observables.
\end{rem}

\begin{defn}[Gauge Group and Action on Link Phases]\label{def:gauge-group-and-action-on-link-phases}
Let the site gauge group be
\[
G_{\mathrm{QF}} \;:=\; U(1)^{V}.
\]
For $g=(g_i)_{i\in V}\in G_{\mathrm{QF}}$ and $U=(U_e)_{e\in E^{+}}\in M_{\mathrm{QF}}$, define the action
\[
g\cdot U\in M_{\mathrm{QF}}
\]
by the standard link transformation law
\[
(g\cdot U)_e \;:=\; g_{s(e)}\,U_e\,g_{t(e)}^{-1},
\qquad e\in E^{+}.
\]
\end{defn}

\begin{defn}[QF Core Lie Groupoid: the Gauge Action Groupoid]\label{def:qf-core-lie-groupoid-the-gauge-action-groupoid}
The quasi-fluidic core Lie groupoid is the action groupoid
\[
\mathcal{G}_{\mathrm{QF}}
\;:=\;
G_{\mathrm{QF}} \ltimes M_{\mathrm{QF}}
\rightrightarrows
M_{\mathrm{QF}}.
\]
An arrow is a pair $(g,U)$ with $g\in G_{\mathrm{QF}}$ and $U\in M_{\mathrm{QF}}$. The source and target maps are
\[
s(g,U)=U,
\qquad
t(g,U)=g\cdot U,
\]
and composition is
\[
(h,\,g\cdot U)\circ(g,U)=(hg,\,U),
\qquad h,g\in G_{\mathrm{QF}}.
\]
For finite $\Gamma$, this is a finite-dimensional Lie groupoid.
\end{defn}

\begin{rem}[Gauge Invariants Live on the Quotient Stack]\label{rem:gauge-invariants-live-on-the-quotient-stack}
The physically meaningful quantities in the quasi-fluidic abelian regime are gauge--invariant functions on $M_{\mathrm{QF}}$ (equivalently, functions on the quotient stack
\[
[M_{\mathrm{QF}}/G_{\mathrm{QF}}]).
\]
The groupoid $\mathcal{G}_{\mathrm{QF}}$ records \emph{gauge redundancy}, that is, equivalences of description rather than physical time evolution. Dynamics---for example, the gradient flow of a local gauge-invariant energy built from plaquette terms---is additional structure: a $G_{\mathrm{QF}}$--equivariant flow on $M_{\mathrm{QF}}$ that descends to the quotient. We treat this dynamical layer separately from the gauge groupoid itself; see also~\cite{costa2018liegroupoidsclassicalfield} as a reference.
\end{rem}

The viewpoint adopted here is therefore two-tiered. At the general level, decorated groupoids package the local geometric and combinatorial data relevant to symbolic or hybrid computation. At the quasi-fluidic abelian level, this broad picture reduces to a concrete lattice $U(1)$ gauge groupoid whose arrows encode only local phase-frame redundancy. This distinction is intentional: transcendental or geometric data may decorate computation in general, whereas the $U(1)$ corridor isolates the simplest smooth abelian core on which the later return-map and phase-ledger constructions are built.

\paragraph{A warning on the Homotopy Hypothesis.}
It would be amiss not to mention the Grothendieck Homotopy Hypothesis~\cite{grothendieck2021pursuingstacks}, but equally important not to overstate what follows from it. The classical principle concerns the equivalence between homotopy types and suitable
\(\infty\)-groupoidal models of those homotopy types. It does
\emph{not} imply that arbitrary differential, geometric, dynamical, or computational decorations are themselves determined by the underlying homotopy type.

This distinction is essential in GCT. A connection, framing, phase field, chirality assignment, holonomy, interface law, or local computational constraint may distinguish two geometric systems whose underlying spaces have the same ordinary homotopy type. When such data factor through homotopy, the usual homotopy-theoretic classification is sufficient. When they do not, the correct object is not a new ``homotopy type'' in the classical sense, but a homotopy type equipped with \emph{additional structure}---for example a thin, Lie, decorated, or higher groupoid, a bundle with connection, or an appropriate higher-geometric stack. Accordingly, decorated groupoids in this paper should not be read as a replacement for regular homotopy types.

\begin{defn}[Homotopy Computation]\label{def:homotopy-computation}
Fix a GCM lattice in the quasi-fluidic regime with configuration space \(M_{\mathrm{QF}}\), pulse map
\[
P:M_{\mathrm{QF}}\to M_{\mathrm{QF}},
\]
and readout
\[
\mathrm{Read}:M_{\mathrm{QF}}\to B^{V}.
\]
A \emph{homotopy computation} is a finite or continuous state evolution
\[
\gamma:[0,1]\longrightarrow M_{\mathrm{QF}}
\]
such that \(\gamma\) is generated by admissible local dynamics of the model (for example, gradient flow segments, pulse updates, or their hybrid composition), together with its induced readout trajectory
\[
\mathrm{Read}\circ \gamma:[0,1]\to B^{V}.
\]

Two homotopy computations \(\gamma_0,\gamma_1:[0,1]\to M_{\mathrm{QF}}\) with the same endpoints are said to be \emph{computationally equivalent} if there exists a homotopy
\[
H:[0,1]\times[0,1]\longrightarrow M_{\mathrm{QF}}
\]
such that:
\begin{enumerate}
    \item for each fixed \(u\in[0,1]\), the path \(t\mapsto H(t,u)\) is again an admissible computation,
    \item \(H(t,0)=\gamma_0(t)\) and \(H(t,1)=\gamma_1(t)\),
    \item the relevant observable data are preserved along the deformation (for example, the same decorated invariants, or the same induced symbolic readout up to the chosen notion of equivalence).
\end{enumerate}
\end{defn}

\paragraph{Interpretation.} This definition is intentionally regime-dependent. In the symbolic regime, a homotopy computation reduces to a path through a finite transition graph. In the quasi-fluidic regime, it is a path in the continuous phase configuration space \(M_{\mathrm{QF}}\), typically observed only through the stroboscopic return map and the readout \(\mathrm{Read}\). Thus, the same underlying idea---computation as an admissible path modulo invariant-preserving deformation---specializes to both discrete and continuous settings.

\begin{rem}
\label{rem:homotopy-computation-interpretation}

The point of the terminology is not that every computation is literally a topological homotopy, but that admissible evolutions in configuration space form path-like objects whose equivalence is controlled by the invariants one chooses to preserve. In the abelian quasi-fluidic corridor, these are typically gauge-invariant phase observables and their induced symbolic readouts.
\end{rem}

\paragraph{Lie algebroid chart and Atiyah's linearization of flow.}
Readers from differential geometry may reasonably ask why we do not take Lie algebras and Lie brackets as the primary algebraic language throughout. The short answer is that our computational semantics is organized by \emph{global, composable transport data} (paths, holonomy, winding/phase, and gluing across interfaces), and these are most naturally encoded at the groupoid level rather than by infinitesimal generators. Nothing here rejects the Lie-algebraic viewpoint; rather, it appears as a \emph{linearization chart}. Given a Lie groupoid $\mathcal{G}\rightrightarrows M$, its infinitesimal object is the Lie algebroid
\[
A(\mathcal{G}) \;:=\; \ker(ds)\big|_{M}\ \longrightarrow\ M,
\qquad
\rho := dt\big|_{A(\mathcal{G})}:A(\mathcal{G})\to TM,
\]
whose bracket on sections encodes first-order commutator information of local bisections. This is the many-object analogue of ``Lie algebra = infinitesimal Lie group''~\cite{Weinstein1996Groupoids}. Thus, whenever one restricts to a sufficiently smooth regime where a genuine local symmetry pseudogroup governs evolution, one can pass from the groupoid semantics to an algebroid bracket calculus.

\paragraph{Atiyah’s gauge-theoretic instance.}In particular, for a principal $G$--bundle $P\to M$, the gauge groupoid $(P\times P)/G\rightrightarrows M$ has associated Lie algebroid
\[
A \;\cong\; TP/G \;\to\; M,
\]
fitting into the short exact ``Atiyah sequence''
\[
0\ \to\ \mathrm{ad}(P)\ \to\ TP/G\ \to\ TM\ \to\ 0,
\]
introduced by Atiyah in his study of connections. This is precisely the setting in which the Lie bracket formalism is maximally effective: it governs infinitesimal deformations of connections and local curvature evolution~\cite{Atiyah1957}.

\paragraph{Why we do not build the theory around brackets.}The point of the ``Algebra of Flow'' emphasized here (\ref{sec:algebra-of-flow}, \ref{sec:euclidean-gauge-computation-and-emergent-spacetime}) is that many of the invariants relevant to computation are inherently global and persist under operations for which infinitesimal linearization is either insufficient or not stable. Accordingly, we treat Lie algebroids (and brackets) as a \emph{derived} local chart available in the upcoming fluidic/gauge regimes, while keeping the groupoid/decorated-path level as the primitive semantic layer. Unlike Lie algebras, Lie algebroids need not integrate to global Lie groupoids without additional conditions; integrability is controlled by explicit obstructions~\cite{CrainicFernandes2003}. This reinforces the methodological choice: our semantics is formulated on the global/compositional side, with infinitesimal calculus used when (and only when) the regime admits it.

\paragraph{Boundary of the groupoid formalism: CJS and Floer flow categories.}
The decorated Lie groupoids introduced above encode reversible transport, gauge equivalence, and path-dependent geometric data. Their arrows are invertible, as required for a groupoid, and the passage to the thin fundamental groupoid permits connection-dependent quantities such as holonomy to be retained even when ordinary homotopy is trivial. This should be distinguished from the categorical structure appearing in Morse--Floer theory. There the relevant arrows are not equivalences but directed trajectories between critical configurations. If \(x\) and \(y\) are critical points of a Floer functional, the corresponding morphism object is a compactified moduli space \(\overline{\mathcal M}(x,y)\) of flow trajectories, whose boundary strata are assembled from broken trajectories,
\[
\partial\overline{\mathcal M}(x,z)
\supseteq
\bigcup_y
\overline{\mathcal M}(x,y)\times
\overline{\mathcal M}(y,z).
\]
Such data are naturally organized by a \emph{flow category}, rather than by a groupoid.

The ordinary Floer chain complex retains only a severe algebraic compression of the trajectory geometry: in particular, zero-dimensional moduli spaces supply the coefficients of the Floer differential. Cohen, Jones, and Segal proposed that, when the compactified trajectory spaces admit sufficiently coherent stable framings, the entire flow category may instead determine a stable homotopy type whose ordinary homology recovers Floer homology \cite{CohenJonesSegal1995, Cohen2019Floer}. This should be regarded as a \emph{homotopy refinement problem}, rather than as a universally missing object (in particular, see \cref{app:higher-dimensional-algebra}). Stable homotopy refinements have been constructed in important settings, notably Seiberg--Witten Floer theory \cite{Manolescu2003}, and recent work of Abouzaid and Blumberg gives a stable \(\infty\)-categorical formulation in which flow categories and flow bimodules produce Floer homotopy types, including an implementation for Hamiltonian Floer theory \cite{AbouzaidBlumberg2024}.

For the present construction, the dividing line is therefore explicit. The decorated Lie groupoid records \emph{transport through a geometric configuration}; it does not by itself encode the full moduli spaces of dynamically admissible histories between critical configurations. A Floer-type refinement of geometric computation would require an additional directed layer in which admissible histories form compactified moduli spaces, broken histories supply their boundary strata, and suitable orientation, framing, or bordism data survive gluing. Only at that stage would a comparison with the Cohen--Jones--Segal construction, or with a corresponding Floer homotopy type, become mathematically substantive.

\subsection{Connections and Phase Ledgers on a Trivial Helical Bundle}\label{sec:connections-and-phase-ledgers}

The finite twin--helix module used in the basic construction is locally modeled by a regular neighborhood of an embedded arc, and is therefore topologically
\[
D^2\times I \;\cong\; B^3.
\]
Thus, as a $D^2$--bundle over the interval $I$, the local helical model is topologically trivial. In particular, there is no intrinsic bundle monodromy in the $D^2$ fibers. This does \emph{not} mean that the geometry is computationally trivial. Rather, it means that the bundle class itself does not carry the information relevant to computation, but that additional geometric structure is placed on this trivial scaffold: chosen phase fields, connections, deformations, and local interface rules.

This is the correct abelian analogue of the Aharonov--Bohm (AB) viewpoint~\cite{aharonov1959significance}. In the AB effect, the underlying space may be locally simple while the physically meaningful information is carried by phase accumulation of a $U(1)$ connection around loops. The same lesson applies here: even on a topologically trivial helical module, one may impose a phase field on the transverse circular directions in each cross-section, and the resulting loop integral defines a nontrivial $U(1)$ response. Thus, the relevant invariant in the present setting is not topological twisting of the bundle, but phase accumulation determined by the chosen geometric control data.

We therefore use the above product structure to isolate the abelian structure that will persist in later sections: an $S^1$--valued phase accumulated around transverse circles in a fixed cross-section. In modern language, this is most naturally described by a $U(1)$ connection on a trivial circle bundle over such loops (equivalently, a Hermitian line bundle with unitary connection). However, in the present discussion only the elementary notions of phase, curvature, and holonomy are required. As an organizational comparison, the product structure also means that local differential data may be written globally in coordinates; in this limited sense, one avoids the extra cocycle bookkeeping that would arise on a genuinely nontrivial fibration.

Fix a longitudinal parameter value $z_0\in I$, and work in the transverse disk
\[
D^2\times \{z_0\}.
\]
For each positive radius $r$ for which the circle
\[
\gamma_r(\theta) \;:=\; (r,\theta,z_0),\qquad \theta\in[0,2\pi],
\]
lies in the interior of the disk, let
\[
A \;:=\; \Omega(r,\theta)\,d\theta
\]
be a $U(1)$ connection one--form on the punctured transverse slice. If the whole disk is used, require smooth extension in Cartesian coordinates across $r=0$ (for example, $\Omega=r^2 f(x,y)$ with $f$ smooth). Define the associated phase ledger by
\[
U(r)
\;:=\;
\exp\!\Bigl(i\!\int_{\gamma_r} A\Bigr)
\;=\;
\exp\!\Bigl(i\!\int_0^{2\pi}\Omega(r,\theta)\,d\theta\Bigr)
\;\in\; U(1).
\]

\begin{prop}[Radial Shear Identity]
\label{prop:radial-shear-identity}

Let
\[
A:=\Omega(r,\theta)\,d\theta
\qquad\text{and}\qquad
F:=dA=\partial_r\Omega(r,\theta)\,dr\wedge d\theta
\]
on the punctured transverse slice $D^2\times\{z_0\}$. For $0<r_1<r_2$, let $\gamma_{r_1}$ and $\gamma_{r_2}$ denote the circles of radii $r_1$ and $r_2$, and let
\[
\mathcal{A}_{r_1,r_2}:=[r_1,r_2]\times S^1
\]
denote the annulus between them. Then
\[
U(r_2)\,U(r_1)^{-1}
\;=\;
\exp\!\Bigl(i\!\!\int_{\mathcal{A}_{r_1,r_2}} F\Bigr).
\]
Equivalently, the relative phase between the two radii is determined by the curvature flux through the annulus. In particular, if $\partial_r\Omega\equiv 0$ (no radial shear), then $F=0$ on the annulus and $U(r)$ is independent of $r$.
\end{prop}

\begin{proof}
By definition,
\[
U(r_k)=\exp\!\Bigl(i\!\int_{\gamma_{r_k}}A\Bigr),\qquad k=1,2.
\]
Hence
\[
U(r_2)\,U(r_1)^{-1}
=
\exp\!\Bigl(i\!\int_{\gamma_{r_2}}A - i\!\int_{\gamma_{r_1}}A\Bigr)
=
\exp\!\Bigl(i\!\int_{\partial\mathcal{A}_{r_1,r_2}}A\Bigr).
\]
Applying Stokes' theorem on the annulus gives
\[
\int_{\partial\mathcal{A}_{r_1,r_2}}A
=
\int_{\mathcal{A}_{r_1,r_2}} dA
=
\int_{\mathcal{A}_{r_1,r_2}} F,
\]
which proves the identity. If $\partial_r\Omega\equiv 0$, then $F=0$ and therefore the phase ledger $U(r)$ is constant in $r$.
\end{proof}

\begin{ex}[Gluing and Composition of Relative Phase Ledgers]
\label{ex:gluing-and-composition-of-relative-phase-ledgers}

Let
\[
A_1=[r_0,r_1]\times S^1,
\qquad
A_2=[r_1,r_2]\times S^1,
\]
be two annular regions equipped with \(U(1)\) connection one-forms
\[
A^{(1)}=\Omega_1(r,\theta)\,d\theta,
\qquad
A^{(2)}=\Omega_2(r,\theta)\,d\theta,
\]
defined in compatible boundary trivializations. Suppose the outer boundary of \(A_1\) is identified with the inner boundary of \(A_2\), and that the connection data agree smoothly along the common circle. Then the glued annulus
\[
A_{\mathrm{gl}}
=
A_1\cup_{\,\{r_1\}\times S^1}A_2
\]
inherits a \(U(1)\) connection \(A_{\mathrm{gl}}\).

For \(k=0,1,2\), let
\[
\gamma_{r_k}(\theta)=(r_k,\theta),
\qquad
U_k
:=
\exp\left(
i\int_{\gamma_{r_k}}A_{\mathrm{gl}}
\right).
\]
The relative phase ledgers across the two component annuli are
\[
L_1:=U_1U_0^{-1},
\qquad
L_2:=U_2U_1^{-1}.
\]
The relative ledger across the glued annulus is
\[
L_{\mathrm{gl}}
:=
U_2U_0^{-1}.
\]
These satisfy
\[
L_{\mathrm{gl}}
=
L_2L_1,
\]
since
\[
U_2U_0^{-1}
=
\left(U_2U_1^{-1}\right)
\left(U_1U_0^{-1}\right).
\]

Let
\[
F^{(1)}=dA^{(1)},
\qquad
F^{(2)}=dA^{(2)},
\qquad
F_{\mathrm{gl}}=dA_{\mathrm{gl}}.
\]
By Stokes' theorem,
\[
L_1
=
\exp\left(
i\int_{A_1}F^{(1)}
\right),
\qquad
L_2
=
\exp\left(
i\int_{A_2}F^{(2)}
\right),
\]
and therefore
\[
L_{\mathrm{gl}}
=
\exp\left(
i\int_{A_{\mathrm{gl}}}F_{\mathrm{gl}}
\right)
=
\exp\left(
i\int_{A_1}F^{(1)}
\right)
\exp\left(
i\int_{A_2}F^{(2)}
\right).
\]
Equivalently,
\[
\int_{A_{\mathrm{gl}}}F_{\mathrm{gl}}
=
\int_{A_1}F^{(1)}
+
\int_{A_2}F^{(2)}.
\]

Thus, in the abelian \(U(1)\) corridor, curvature contributions add under radial gluing, while the corresponding relative phase changes multiply. Absolute loop holonomies multiply only under concatenation of the underlying paths, not merely from gluing the regions that contain them.
\end{ex}

\subsection{Lancret's Ghost?}\label{sec:lancret-s-ghost}

\begin{figure}[ht]
    \centering
    \includegraphics[width=0.7\linewidth]{Gorielymoduli.jpeg}
    \caption{Homology, Helicity, and Hyperbolicity: a geometric ``Rosetta Stone.'' \textit{(Image Courtesy of Alain Goriely,``Helices'' 2006)}}
    \label{fig:helical-phase-ledger}
\end{figure}

Helices are mathematical objects rich in dynamical variables---as explored in this section---whose properties interact synergistically but without the constraints of maximal symmetry. This flexibility has arguably obscured their structural significance. A helix is not merely a curve in space, but a framed, oriented $1$--manifold carrying both axial and cyclic data. As earlier sections suggest, maximal symmetry tends to suppress geometric expressiveness, whereas physically useful computation requires enough asymmetry to support nontrivial state encoding and controlled transitions. Helices can dance with ones and zeros, but a sphere will never lie.

The helix presents a unique challenge in mathematical physics: despite its ubiquity in nature---from DNA to protein folding, to solitons---it resists easy classification. The standard helix relies on \emph{transcendental} functions (e.g., $\gamma(t) = (a \cos t, a \sin t, bt)$) and as a result, it falls outside the traditional scope of algebraic geometry, which deals natively with polynomial varieties. In this sense, the helix constitutes something of a disciplinary orphan: too smooth for pure combinatorics, too transcendental for algebraic geometry, and too continuous for discrete computation. Yet, for a theory of physical computation---especially one grounded in constructible geometric objects---this specific structure must take center stage.

\paragraph{Emergence of helices in nature.} Helices occur constantly in physics, chemistry, and biology precisely because they integrate two forms of structure at once: cyclic phase and longitudinal transport. This tension may even be computationally significant. Recent work on the internal representations of large language models~\cite{kantamneni2025languagemodelsusetrigonometry} suggests that gradient-based optimization can give rise to helical or helix-like internal organization for arithmetic tasks. Though such findings do not admit a universal interpretation, they at least reinforce the plausibility that helices are not merely common physical shapes, but natural carriers of computation whenever cyclic and linear degrees of freedom must be coordinated.

And while helices offer remarkable efficiency for encoding computational structure, it is essential to note that not all helices in nature are used for computation, nor do they dominate large-scale architectures. Helical forms excel at packing information, facilitating transmission, and exploiting symmetry at small scales (e.g., DNA and chiral molecules). However, at larger scales, nature often favors other symmetries---branching, fractal, planar, or modular structures---driven by stability, energetic, and functional constraints. Thus, the computational potential of helices arises not from their ubiquity but from their ability to coordinate the localization and propagation of information under appropriate conditions.

\paragraph{The helical moduli problem.}
Lancret’s theorem (1802) already hints that ``being helical'' is not a local accident: a space curve $\gamma\subset \mathbb{R}^3$ is a general helix iff the Frenet invariants satisfy $\tau/\kappa \equiv C$. Equivalently, helices are integral curves of a geometric constraint in the $3$-jet bundle of immersed curves~\cite{Barros1997Lancret, Saunders1989JetBundles}. In our setting, however, the computational objects are \emph{thickened} and \emph{decorated}: a helical \emph{spine} carries a framed tubular neighborhood (cross-section data), marked boundary ports for gluing, and (in higher regimes) connection/holonomy data. The natural ``moduli space'' is therefore not a single finite-dimensional manifold, but a quotient of an infinite-dimensional configuration space by reparametrization and symmetry. Once one allows variation in framing, cross-section, pitch, chirality, and coupling data, the resulting parameter spaces become extremely large.

\begin{defn}[Helical Moduli Stack, Working Model]
\label{def:helical-moduli-stack-working-model}

Fix a smooth compact \emph{template} helical body $H$ (e.g.\ a capped tube with marked base disk and chosen framing class) and a regularity class $C^k$ (or Sobolev $H^s$) appropriate to the regime. Let $\mathrm{Emb}^{k}_{\mathrm{fr}}(H,\mathbb{R}^m)$ be the space of framed $C^k$-embeddings, and let $\mathrm{Diff}^{k}_{\mathrm{fr}}(H)$ act by reparametrization (preserving the marked boundary structure), together with the subgroup $K_{\mathrm{fr}}\le E(m)$ of rigid motions compatible with the retained oriented carrier and framing data, preserving the designated observables. We define the moduli \emph{stack}
\[
\mathfrak{M}^{k}_{H} \;:=\; \Big[\mathrm{Emb}^{k}_{\mathrm{fr}}(H,\mathbb{R}^m)\big/\big(K_{\mathrm{fr}}\times \mathrm{Diff}^{k}_{\mathrm{fr}}(H)\big)\Big],
\]
and its coarse moduli space $M^{k}_{H}$ as the corresponding orbit space when it is well-behaved. Allowing variable cross-sections amounts to fibering this construction over a shape space of embedded disks (or contours), which increases the functional degrees of freedom.
\end{defn}

This formulation is concrete enough to state what must be constructed: local models (Banach/Fr\'echet charts depending on $k$ or $s$), a stratification by singular phenomena (self-contact, self-intersection, knotting/linking type, degeneration to the torus-like and straight-rod limits), and gluing maps induced by the marked boundary ports. In particular, the difficulty is not naming the quotient; it is extracting computable invariants from it in a way that is stable under deformation and compatible with composition~\cite{EbinMarsden1970Diffeomorphisms}.

Once one treats computation or physics as \emph{local-to-global} with observables defined locally on helical pieces and composed by gluing, a natural direction is the development of an integration/pushforward formalism on a stratified quotient object. The analogue of a path integral or partition function in geometric computation may then be formulated as a functorial assignment built from (a) passage to moduli (quotienting by symmetry), and (b) a gluing law that behaves like a Fubini theorem for composition. Developing such an ``integration on moduli of helical histories'' is a natural point at which derived/stacky and constructible techniques may enter, much as they do in Kontsevich-style theories of integration over highly singular, infinite-dimensional parameter spaces~\cite{Metzler2003Stacks}.

\paragraph{Overlooked but important reading on helicity.}
For a continuum–mechanics foundation on why helices are generic energy minimizers (and how curvature/torsion couple), see Goriely~\cite{Goriely2017Growth}; for a crisp, canonical derivation of when minimizers are helical with pitch/radius set by constraints, see Chouaieb et al.~\cite{Chouaieb2006Helices}. Developable–ribbon energetics and torsion–curvature locking---which motivate “channel” formation in cross–sections---are captured by Starostin van~der~Heijden~\cite{StarostinVanDerHeijden2007Mobius}. On the geometric side that is often missed, Adachi~\cite{Adachi2009Foliation} provides a leading example of how (helical) Killing fields and foliations structure flows, aligning with our base–join transport picture. Ferr{\'a}ndez Izquierdo’s recent monograph~\cite{FerrandezIzquierdo:2025} will also provide a focused, modern treatment of helical geometries to unify these threads for newcomers.

For all we know? Perhaps the key to modern quantum theory lurks quietly in the diagrams of a century-old German treatise~\cite{Loria1902Spezielle} on transcendental curves---waiting for someone to notice that helices and hyperboloids speak a universal geometric tongue.

\section{Non-Abelian Geometric Computation}\label{sec:non-abelian-geometric-computation}

The abelian regime presents a remarkably economical picture of physical computation. A continuous geometric system may accumulate phase, retain winding information, and distinguish different paths while preserving a commutative algebra of transport. Yet this economy has a limit. Consider the familiar example of rotations in three-dimensional space: rotating an object about one axis and then another generally produces a different result from performing the same rotations in reverse. The individual transformations have not changed; what matters is their order of composition. In mathematical physics, Yang--Mills theory and non-abelian geometric phases provide a far-reaching generalization of this phenomenon. Internal transport is no longer adequately summarized by a single accumulated scalar phase, and the history of composition becomes part of the relevant geometric information.

For a theory of computation built from geometry, this raises a more fundamental problem than the introduction of additional continuous variables. If two individually admissible operations cannot be freely interchanged, then knowing the invariant content of each operation separately need not determine the invariant content of their composite. Local descriptions may remain perfectly well defined while their global assembly retains information that no independent collection of scalar phase ledgers captures. The challenge is therefore to formulate computation in a setting where ordered histories, geometric constraints, and invariant readouts coexist without sacrificing compositional consistency.

\begin{figure}[htbp]
    \centering
    \begin{subfigure}[b]{0.48\textwidth}
        \centering
        \includegraphics[width=\linewidth]{BPST.png}
        \caption{BPST instanton~\cite{Belavin1975BPST}: 
        a two-dimensional slice of a gauge-connection component, exhibiting a gauge-dependent two-lobed profile. Image: \protect\href{https://commons.wikimedia.org/w/index.php?oldid=734696844} {Tazerenix, Wikimedia Commons} (2021), 
        \protect\href{https://creativecommons.org/licenses/by-sa/4.0/} {CC BY-SA 4.0}, unmodified.}
        \label{fig:bpst-instanton}
    \end{subfigure}
    \hfill
    \begin{subfigure}[b]{0.48\textwidth}
        \centering
        \includegraphics[width=\linewidth]{swave.png}
        \caption{Complex quantum wave: a superposition of oscillations, illustrating the intertwined, helical modes of computation.}
        \label{fig:complex-wave}
    \end{subfigure}
    \caption{Gauge-theoretic examples motivating the proposed Type 3 and Type 1 $\mathrm{THM}$ normal forms, respectively.}
    \label{fig:v5-representations}
\end{figure}

\subsection{Gauge Transport and Computational Memory}
\label{sec:gauge-transport-and-computational-memory}

The quasi--fluidic regime of the preceding section is governed primarily by abelian phase transport and finite local readouts.  We now pass to the \emph{fully fluidic} regime, in which the state of a geometric computer is transported through a bundle of local configurations, which may be topologically trivial. The appropriate language is therefore that of connections, curvature, holonomy, and their associated invariant data.

\paragraph{Gauge-geometric state space.}
Let
\[
\pi:P\longrightarrow B
\]
be a principal \(G\)-bundle over a computably presented base \(B\), where
\(B\) represents the working region of the geometric substrate.  Let
\(\mathsf F\) be a finite-dimensional \(G\)-space describing the internal
geometric variables carried by a twin helix cell, and let
\[
E:=P\times_G\mathsf F\longrightarrow B
\]
be the associated state bundle.

A principal connection on \(P\) determines parallel transport between fibers.  In a local trivialization \(s:U\to P\), it is represented by a gauge potential
\[
A=s^{*}\omega\in\Omega^{1}(U;\mathfrak g),
\]
with curvature
\[
F_A
=
dA+A\wedge A
\in
\Omega^{2}(U;\mathfrak g).
\]
Globally, \(F_A\) is the corresponding adjoint-bundle-valued curvature two-form.

The connection specifies how local states may be transported; its curvature measures the infinitesimal obstruction to path-independent transport. A flat connection
\(F_A=0\) may still possess nontrivial global holonomy when \(B\) is not
simply connected, while a connection with \(F_A\neq0\) can exhibit local path dependence even when its structure group is abelian.  Curvature therefore records local geometric memory, whereas holonomy records the accumulated transport around finite paths and cycles.

Within GCT, a \emph{join} in this regime is no longer merely a symbolic identification of interfaces.  It carries a transport map induced by the connection.  Sequential composition of joins is therefore represented by composition of parallel transports.

\paragraph{Parallel transport and the interface groupoid.}
Let
\[
\Pi^{\mathrm{thin}}_1(B)
\]
denote the thin fundamental groupoid of \(B\).  Its objects are points of
\(B\), and its morphisms are paths modulo thin homotopy.  A connection
\(A\) defines a parallel-transport functor
\[
\mathsf{PT}_A:
\Pi^{\mathrm{thin}}_1(B)
\longrightarrow
\operatorname{Iso}(E),
\]
where \(\operatorname{Iso}(E)\) is the groupoid whose objects are fibers
\(E_x\) and whose arrows are the transport isomorphisms between them.

We restrict this construction to the paths and boundary data admitted by the geometric computer.

\begin{defn}[Interface Transport Groupoid]
\label{def:interface-transport-groupoid}
The \emph{interface transport groupoid}
\[
\mathcal J_A
\]
is the subgroupoid generated by parallel transports along admissible interface paths.  Its objects are the boundary-state fibers associated with admissible interfaces, and a morphism
\[
J:X\longrightarrow Y
\]
is an admissible reversible transport from the state fiber \(X\) to the state fiber \(Y\).

Composition in \(\mathcal J_A\) is serial execution of transport, and path reversal determines inverse morphisms.  Noninvertible operations such as coarse-graining, measurement, dissipation, or irreversible effects belong to the broader GCT process semantics and are not assumed to lie in \(\mathcal J_A\).
\end{defn}

For a path
\[
\gamma:x\longrightarrow y,
\]
we write
\[
U_\gamma
:=
\mathsf{PT}_A([\gamma])
\]
for its parallel transport.  After choosing local frames, this is represented by the familiar path-ordered exponential
\[
U_\gamma
=
\mathcal P
\exp\!\left(
-\int_\gamma A
\right),
\]
using forward transport in the convention $\nabla=d+A$. For a based loop \(\gamma:x\to x\), the transport lies in the isotropy group
\[
\operatorname{Aut}_{\mathcal J_A}(X_x),
\]
and, in a chosen gauge, is represented by an element of \(G\).

\begin{defn}[Effective Holonomy Group]
\label{def:effective-holonomy-group}

For \(x\in B\), the \emph{effective holonomy group} of the connection at
\(x\) is
\[
\Hol_x(A)
:=
\left\{
U_\gamma
\;\middle|\;
\gamma:x\to x
\right\},
\]
with the appropriate closure when required.  It is the subgroup of the structure group actually generated by closed admissible transports based at \(x\).
\end{defn}

The distinction between the nominal structure group \(G\) and the realized group \(\Hol_x(A)\) is essential.  A non-abelian structure group does not imply that a particular connection realizes noncommuting transport: the connection may reduce to an abelian subgroup.  The computationally relevant question is therefore whether the \emph{effective holonomy} is non-abelian.

\paragraph{Path dependence and relative holonomy.}
Two admissible transports can follow different geometric routes while having the same initial and terminal interfaces.  Such parallel arrows cannot themselves be multiplied as though they were elements of a single group.  Their difference is instead measured by closing them into a loop.

\begin{defn}[Relative Join Holonomy]
\label{def:relative-join-holonomy}
Let
\[
P,Q\in\Hom_{\mathcal J_A}(X,Y)
\]
be two admissible transports having the same source and target.  Their \emph{relative join holonomy}, based at \(X\), is
\[
\Delta_X(P,Q)
:=
Q^{-1}\circ P
\in
\operatorname{Aut}_{\mathcal J_A}(X).
\]
Equivalently, one may base the comparison at \(Y\):
\[
\Delta_Y(P,Q)
:=
P\circ Q^{-1}
\in
\operatorname{Aut}_{\mathcal J_A}(Y).
\]
The two representatives are related by conjugation,
\[
\Delta_Y(P,Q)
=
P\circ
\Delta_X(P,Q)
\circ
P^{-1}.
\]
Hence their conjugacy classes carry the same invariant information.
\end{defn}

Thus
\[
\Delta_X(P,Q)=\id_X
\]
if and only if the two transports agree.  Nontrivial relative holonomy records path dependence.  It may occur already for an abelian connection with nonzero curvature.

This observation separates two notions that will play different roles below:
\[
\boxed{
\text{path dependence}
\neq
\text{noncommutativity}.
}
\]
Curvature can make transport path-dependent without making transport order-sensitive.

\paragraph{The join commutator.}
Order sensitivity is detected only after the relevant transports have been made into based cycles.

\begin{defn}[Join Commutator]
\label{def:join-commutator}
Let
\[
X\in\operatorname{Ob}(\mathcal J_A),
\qquad
J_1,J_2
\in
\operatorname{Aut}_{\mathcal J_A}(X).
\]
The \emph{join commutator} of \(J_1\) and \(J_2\) is
\[
[J_1,J_2]_X
:=
J_1\circ J_2\circ J_1^{-1}\circ J_2^{-1}
\in
\operatorname{Aut}_{\mathcal J_A}(X).
\]

The joins commute precisely when
\[
[J_1,J_2]_X=\id_X,
\]
or equivalently
\[
J_1\circ J_2
=
J_2\circ J_1.
\]

We call the transport at \(X\) \emph{order-sensitive} if there exist based join cycles \(J_1,J_2\) such that
\[
[J_1,J_2]_X\neq\id_X.
\]
\end{defn}

This construction is covariant under change of base object.

\begin{prop}[Covariance of the Join Commutator]
\label{prop:covariance-of-the-join-commutator}
Let
\[
K:X\longrightarrow Y
\]
be an isomorphism in \(\mathcal J_A\), and define
\[
J_i^K
:=
K\circ J_i\circ K^{-1}
\in
\operatorname{Aut}_{\mathcal J_A}(Y).
\]
Then
\[
[J_1^K,J_2^K]_Y
=
K\circ[J_1,J_2]_X\circ K^{-1}.
\]
Consequently, the condition
\[
[J_1,J_2]_X=\id_X
\]
is independent of the chosen representative, and the conjugacy class
\[
\bigl[[J_1,J_2]_X\bigr]
\]
is invariant under transport of the base object.
\end{prop}

\begin{proof}
Associativity and cancellation give
\[
\begin{aligned}
\relax[J_1^K,J_2^K]_Y
&=
(KJ_1K^{-1})
(KJ_2K^{-1})
(KJ_1^{-1}K^{-1})
(KJ_2^{-1}K^{-1})\\
&=
K
(J_1J_2J_1^{-1}J_2^{-1})
K^{-1}\\
&=
K[J_1,J_2]_XK^{-1}.
\end{aligned}
\]
\end{proof}

After choosing a local frame, based cycles are represented by ordinary holonomies \(U_{\gamma_i}\in G\), and the categorical commutator becomes
\[
[U_{\gamma_1},U_{\gamma_2}]
=
U_{\gamma_1}
U_{\gamma_2}
U_{\gamma_1}^{-1}
U_{\gamma_2}^{-1}.
\]
A gauge transformation conjugates this element.  Thus the statement that the commutator is trivial is gauge invariant, as are class functions of the commutator.

\begin{rem}[Path Dependence versus Order Sensitivity]
\label{rem:path-dependence-versus-order-sensitivity}
The two constructions measure genuinely different phenomena.

For two routes
\[
P,Q:X\longrightarrow Y,
\]
the condition
\[
\Delta_X(P,Q)\neq\id_X
\]
records path dependence.  This can occur in a \(U(1)\) theory.

By contrast,
\[
[J_1,J_2]_X\neq\id_X
\]
records the order dependence of two-based transport cycles.  This requires a non-abelian effective holonomy group.

Accordingly, abelian curvature may already store geometric context, while a nontrivial join commutator supplies the additional resource of order-sensitive transport.
\end{rem}

\paragraph{Curvature and the generation of holonomy.}
The relationship between curvature and holonomy is not merely heuristic.  Infinitesimally, the curvature determines the leading failure of parallel transport around sufficiently small loops to close trivially.  Globally, the Ambrose--Singer theorem identifies the Lie algebra of the holonomy group with the algebra generated by curvature transported back to a common base point~\cite{AmbroseSinger1953}.

Schematically,
\[
\mathfrak{hol}_x(A)
=
\operatorname{span}
\left\{
\operatorname{Ad}_{U_\eta^{-1}}
F_y(u,v)
\;\middle|\;
\eta:x\to y,\;
u,v\in T_yB
\right\},
\]
with the usual interpretation in the principal bundle.

Thus curvature provides the infinitesimal generators from which the effective holonomy algebra is assembled.  In particular,
\[
\Hol_x(A)\ \text{abelian}
\quad\Longrightarrow\quad
[J_1,J_2]_X=\id_X
\]
for every pair of based join cycles, whereas the existence of
\[
[J_1,J_2]_X\neq\id_X
\]
directly witnesses a non-abelian realized holonomy sector.

Notice that neither nonzero curvature nor nontrivial topology alone forces this conclusion.  A \(U(1)\) connection may have nonzero curvature and nontrivial global holonomy while all transports still commute.  Handles, defects, and curvature enlarge the possible memory channels; noncommutativity appears only when the effective transport group itself is non-abelian.

\paragraph{Holonomy as computational memory.}
For a closed admissible path \(\gamma\), the \emph{holonomy}
\[
U_\gamma
=
\mathcal P
\exp\!\left(
\oint_\gamma A
\right)
\]
stores the cumulative result of transport around the cycle.  Under a change of gauge at the base point,
\[
U_\gamma
\longmapsto
g(x)U_\gamma g(x)^{-1},
\]
so the matrix representative is not itself an invariant.  Its conjugacy class and class functions are.

In a representation
\[
\rho:G\longrightarrow GL(V),
\]
the Wilson-loop observable
\[
W_\rho(\gamma)
:=
\tr\!\bigl(\rho(U_\gamma)\bigr)
\]
is the standard example~\cite{PhysRevD.10.2445}.  In GCT, this supplies a natural gauge-invariant readout of a closed execution cycle.

The computational interpretation is therefore:

\begin{enumerate}[leftmargin=*,itemsep=2pt]
    \item \textbf{Registers as cycles.}
    Distinguished loops or interface cycles carry holonomy data
    \(\{[U_{\gamma_k}]\}\).

    \item \textbf{Updates as transport.}
Control fields, deformations, and gluings modify the connection or the admissible path system and therefore modify the associated transports.

    \item \textbf{Relative memory as path comparison.}
    Distinct routes between the same interfaces are compared by
    \(\Delta_X(P,Q)\).

    \item \textbf{Order-sensitive memory as commutator.}
    Noncommuting closed transports are detected by
    \([J_1,J_2]_X\).

    \item \textbf{Observable output.}
Gauge-invariant readouts are extracted from conjugacy classes, characters, Wilson-loop traces, characteristic classes, spectral indices, or other invariant functions of the transport data.
\end{enumerate}

The essential progression is therefore
\[
\text{connection}
\longrightarrow
\text{parallel transport}
\longrightarrow
\text{relative holonomy}
\longrightarrow
\text{join commutator}.
\]
The first two stages already occur in abelian phase geometry.  The final stage detects the genuinely non-abelian resource: the output of a composite transport may depend on the order in which admissible cycles are executed.

\paragraph{From Berry phase to Wilczek--Zee transport.}
The preceding construction has a standard realization in adiabatic geometry.  Suppose the relevant internal states form a Hermitian vector bundle
\[
E\longrightarrow B.
\]
For an isolated nondegenerate state, the adiabatic eigenspace is a line bundle, and its Berry connection has effective structure group \(U(1)\) \cite{Berry1984QuantalPhase}.  Its holonomies are phases and therefore commute.

If instead an \(m\)-dimensional eigenspace remains degenerate over a region of parameter space, the adiabatic connection takes values in
\(\mathfrak u(m)\), producing Wilczek--Zee transport
\cite{WilczekZee1984Appearance}.  Such a connection \emph{may} have non-abelian holonomy.  For \(m=2\),
\[
U(2)
\cong
\frac{SU(2)\times U(1)}{\mathbb Z_2},
\]
so after separating the central phase, the traceless part supplies an
\(SU(2)\)-type transport sector.

Neither rank \(m\geq2\) nor degeneracy alone guarantees noncommuting holonomies: the realized connection may still reduce to an abelian subgroup.  Symmetries, couplings, boundary conditions, and controlled deformations of the twin helix substrate determine whether the effective holonomy is genuinely non-abelian.  In particular, anisotropy may either split an existing degeneracy or participate, together with couplings and constraints, in selecting a protected multidimensional subspace.  The operational criterion remains
\[
[J_1,J_2]_X\neq\id_X.
\]

\paragraph{Chern--Weil readouts.}
Holonomy records transport around particular cycles.  Chern--Weil theory supplies a complementary mechanism for compressing curvature into stable global invariants~\cite{BoTu82}.

Let
\[
p:\mathfrak g^{\otimes k}\longrightarrow\mathbb R
\]
be an \(\operatorname{Ad}\)-invariant polynomial.  Then
\[
p(F_A,\ldots,F_A)
\]
is a closed \(2k\)-form, and its de Rham cohomology class is independent of the chosen connection.  Familiar examples include representatives of Chern and Pontryagin classes.  In particular, expressions of the form
\[
\tr(F_A\wedge F_A)
\]
encode four-dimensional characteristic data.

From the computational viewpoint, this provides a canonical instance of \emph{curvature-as-readout}:
\[
\text{local curvature data}
\longrightarrow
\text{closed characteristic form}
\longrightarrow
\text{deformation-stable global class}.
\]
The characteristic class does not retain the full connection or all of its holonomy data; it is instead a controlled compression into a stable global sector label.

Chern--Simons forms provide the corresponding transgression data.  In a local presentation,
\[
d\,\operatorname{CS}_{2k-1}(A)
=
p(F_A,\ldots,F_A),
\]
so a Chern--Simons quantity may be regarded as a boundary or history-dependent ledger whose change records the characteristic density swept out by a higher-dimensional interpolation.  This relationship will reappear below when histories are treated as bordisms.

\paragraph{Topological memory channels.}
A twin helix configuration may also carry order-parameter fields independent of the connection itself.  For example, an internal orthonormal frame can determine a unit vector field
\[
n:B_0\longrightarrow S^2
\]
on an appropriate region \(B_0\subseteq B\).  Depending on the relevant order-parameter space and spatial dimension, familiar topological sectors include
\[
\pi_1(S^1)\cong\mathbb Z,
\qquad
\pi_2(S^2)\cong\mathbb Z,
\qquad
\pi_3(S^2)\cong\mathbb Z.
\]
These correspond respectively to vortex or phase winding, skyrmion-type degree, and Hopf-type linking of preimages.

These homotopy classes should not themselves be identified with non-abelian gauge transport.  A skyrmion or Hopf sector is a statement about the topology of an order-parameter map, whereas non-abelianity is a statement about composition in the effective holonomy group.  When the texture is coupled to the gauge connection, however, the two structures may interact: a topological sector can constrain admissible connections, defects, boundary conditions, and hence the possible holonomy readouts.

GCT therefore distinguishes at least three sources of persistent memory:
\[
\begin{array}{rcl}
\text{curvature} &:& \text{local obstruction to path independence},\\[2mm]
\text{holonomy} &:& \text{finite cyclic transport memory},\\[2mm]
\text{topological class} &:& \text{deformation-stable sector memory}.
\end{array}
\]
None of these should be collapsed into the others.

\paragraph{Expressive consequence.}
The passage from \(U(1)\) phase transport to non-abelian holonomy enlarges the available process algebra by introducing order-sensitive composition.  Relative holonomy already distinguishes paths; a nontrivial join commutator additionally distinguishes the order of closed operations.

This supplies a natural candidate witness for the increase in expressiveness discussed in~\cref{def:physical-expressive-power}, as one now jumps across within~\cref{tab:n-logics} from algebraic fuzzy analog flow on one end toward asymmetric geometric analog flow on the other, when the additional geometric freedom is used to realize noncommuting transport. The claim must nevertheless be interpreted in the relational sense of the EVT framework: noncommuting transport does not prove that an arbitrary classical universal machine cannot simulate the corresponding matrix calculations.  Rather, it demonstrates that a translation which is required to preserve the native geometric interfaces, transport composition, and gauge-invariant readouts cannot simply collapse the non-abelian regime back to the abelian phase semantics without discarding structure.

\begin{ex}[Spectral Flow as a Computable Readout]
\label{ex:spectral-flow-as-a-computable-readout}
Let \(B\) be a closed odd-dimensional Riemannian spin manifold, let
\[
E\longrightarrow B
\]
be a Hermitian vector bundle, and let $A_t$, $0\leq t\leq1$, be a smooth family of unitary connections, periodic either strictly or up to a specified unitary gauge identification. Fix the spin geometry and use the corresponding twisted spin Dirac operators
\[
D_{A_t}:\Gamma(S_B\otimes E)\longrightarrow\Gamma(S_B\otimes E),
\]
where $S_B$ is the spinor bundle. Assume the family is smooth across its identified endpoints, with discrete spectrum, invertible endpoints and only isolated regular zero crossings for the signed-crossing description.

The spectral flow
\[
\operatorname{sf}\{D_{A_t}\}_{t\in S^1}
\in\mathbb Z
\]
is the signed number of eigenvalues crossing zero during one control cycle.

The periodic family, with the specified endpoint gauge identification when applicable, determines the corresponding bundle
\[
\widetilde E
\longrightarrow
B\times S^1
\]
and the operator
\[
\mathcal D
=
\frac{\partial}{\partial t}
+
D_{A_t}.
\]
The spectral-flow index theorem gives
\[
\operatorname{sf}\{D_{A_t}\}_{t\in S^1}
=
\operatorname{ind}(\mathcal D).
\]
The Atiyah--Singer theorem \cite{Atiyah1963Index} then expresses this integer topologically (using the product spin geometry and the compatible index orientation):
\[
\operatorname{ind}(\mathcal D)
=
\int_{B\times S^1}
\left[
\widehat A\bigl(T(B\times S^1)\bigr)
\operatorname{ch}(\widetilde E)
\right]_{\dim B+1}.
\]

For a strictly periodic family of connections on a fixed bundle, with the spin geometry fixed, the loop of connections contracts in the affine space of connections, so its spectral flow vanishes. The nonzero characteristic numbers below instead use gauge-twisted endpoint identifications; the resulting bundle over $B\times S^1$ need not be a pullback from $B$.

In the simplest abelian case, take
\[
B=S^1,
\qquad
B\times S^1=T^2,
\]
and let
\[
L\longrightarrow T^2
\]
be a complex line bundle with curvature \(F\).  For the corresponding family of one-dimensional twisted spin Dirac operators,
\[
\operatorname{sf}\{D_{A_t}\}
=
\left\langle c_1(L),[T^2]\right\rangle
=
\frac{1}{2\pi}
\int_{T^2}F
\in\mathbb Z,
\]
with the conventional normalization of the connection understood. Thus a periodic control cycle produces an integer readout determined by the first Chern class.

For a non-abelian example, let
\[
\dim B=3
\]
and let
\[
\widetilde E\longrightarrow B\times S^1
\]
carry an \(SU(r)\)-connection.  The degree-four gauge contribution is governed, up to the chosen trace and sign convention, by the instanton number
\[
k
=
\frac{1}{8\pi^2}
\int_{B\times S^1}
\tr(F\wedge F)
\in\mathbb Z.
\]
When the remaining tangent-bundle contribution is fixed or trivial in the regime under consideration, this characteristic number determines the corresponding gauge contribution to the index and hence to the spectral-flow readout.

Spectral flow therefore provides an explicit example of analytic compression where an integer index provides an invariant of a continuous family of operators. The integer may be obtained either from signed eigenvalue crossings or from the appropriate characteristic class on the mapping torus.  It is the spectrum of the family
\(\{D_{A_t}\}\), rather than the spectrum of a single holonomy matrix,
that undergoes spectral flow.
\end{ex}

\begin{rem}[Holonomy and Spectral Flow]
\label{rem:holonomy-and-spectral-flow}

Holonomy and spectral flow are distinct but complementary readouts. Holonomy assigns a transport automorphism, or invariantly its conjugacy class, to a closed path.  Spectral flow assigns an integer to a closed family of self-adjoint operators.  Curvature enters the former through parallel transport and the latter through the characteristic forms appearing in the index density.
\end{rem}

\paragraph{Hamiltonian and contact presentations.}
The gauge description above does not require the fully fluidic state space to be symplectic.  In regimes that additionally admit a Hamiltonian formulation, however, the same process semantics \emph{can} be expressed in standard symplectic and contact language.

Let
\[
(X,\omega)
\]
be a symplectic phase space with Hamiltonian \(H\), and let
\[
\Sigma=H^{-1}(c)
\]
be a regular energy hypersurface of contact type.  Thus, in a neighborhood of \(\Sigma\), suppose
\[
\omega=d\lambda
\]
and
\[
\alpha:=\lambda|_\Sigma
\]
is a contact form; equivalently, the associated Liouville vector field is transverse to \(\Sigma\).  The Reeb vector field \(R_\alpha\) is defined by
\[
\alpha(R_\alpha)=1,
\qquad
d\alpha(R_\alpha,\cdot)=0
\]
\cite{McDuffSalamon-SymplTop,Geiges-Contact}.

Since the restriction of \(X_H\) to a regular energy hypersurface lies in its characteristic line field, one has, for an appropriate choice of orientation,
\[
X_H|_\Sigma
=
fR_\alpha
\]
for a nonvanishing function \(f\), positive after compatible orientation conventions.  Closed Hamiltonian characteristics are therefore reparametrized periodic Reeb trajectories.

In such a presentation, robust periodic execution cycles in GCT may be studied using the action, index, and orbit invariants familiar from contact and Floer geometry.  Symplectic field theory provides a much richer algebraic structure built from such Reeb data \cite{EliashbergGiventalHofer-SFT}.  We do not assume that machinery here.  The point is instead that whenever a fully fluidic GCM admits a Hamiltonian/contact realization, its periodic computational cycles have a standard geometric interpretation for those readers familiar with Hofer-style dynamics. The contact/Reeb description is best viewed as a \emph{change of mathematical presentation under additional hypotheses}, not an extra ontological postulate of GCT.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{p{0.36\textwidth} | p{0.54\textwidth}}
\toprule
\textbf{Computational notion}
&
\textbf{Gauge-geometric realization}
\\
\midrule
Local state description
&
Choice of local section, frame, or gauge representative
\\
\hline
Admissible interface update
&
Parallel transport along an interface path
\\
\hline
Sequential execution
&
Composition of transport morphisms
\\
\hline
Alternative execution paths
&
Parallel arrows compared by relative holonomy
\\
\hline
Closed execution cycle
&
Based loop and its holonomy
\\
\hline
Order-sensitive execution
&
Nontrivial join commutator
\\
\hline
Local geometric memory
&
Curvature and its gauge-covariant transport data
\\
\hline
Persistent cyclic memory
&
Holonomy conjugacy class
\\
\hline
Gauge-invariant scalar readout
&
Class function such as a Wilson-loop trace
\\
\hline
Global sector readout
&
Characteristic class, index, or related topological invariant
\\
\hline
Equivalent local descriptions
&
Gauge-related representatives preserving invariant observables
\\
\bottomrule
\end{tabular}
\caption{Computational semantics of gauge transport.  The correspondence
is operational: local representatives may depend on a chosen frame,
whereas observable output is extracted from gauge-invariant functions or
equivalence classes of the resulting transport.}
\label{tab:gauge-transport-computation}
\end{table}

\paragraph{The Wu--Yang dictionary and its computational extension.}
The gauge-geometric ingredients used above are standard.  In the Wu--Yang picture~\cite{WuYang1975}, the gauge potential is a local representative of a connection, the field strength is its curvature, gauge transformations relate local representatives, and nonintegrable phase factors are parallel transports or holonomies.  The same language underlies the modern treatment of monopoles, instantons, calorons, and other nonperturbative gauge configurations.

Within GCT, these standard gauge-theoretic constructions acquire operational roles when the geometric substrate is treated as a computational process:
\[
\begin{aligned}
\text{connection}
&\longleftrightarrow
\text{transport/update law},
\\
\text{curvature}
&\longleftrightarrow
\text{local path-dependent context},
\\
\text{parallel transport}
&\longleftrightarrow
\text{admissible interface update},
\\
\text{relative holonomy}
&\longleftrightarrow
\text{comparison of execution paths},
\\
\text{join commutator}
&\longleftrightarrow
\text{order-sensitive composition},
\\
\text{holonomy class}
&\longleftrightarrow
\text{persistent cyclic memory},
\\
\text{transition function}
&\longleftrightarrow
\text{interface gluing rule},
\\
\text{characteristic class}
&\longleftrightarrow
\text{global sector invariant}.
\end{aligned}
\]

The resulting hierarchy clarifies what is meant here by \emph{curvature as computation}.  Curvature is not itself an instruction set, and a non-abelian gauge group is not automatically a computer. Rather, the connection specifies admissible transport, curvature controls its infinitesimal path dependence, topology supplies additional global sectors, and holonomy records the accumulated result of closed transport.  When the effective holonomy becomes non-abelian, the join commutator adds an intrinsically order-sensitive layer of composition.

The fully fluidic regime therefore differs from the quasi--fluidic
\(U(1)\) corridor not merely by possessing more continuous degrees of
freedom, but by admitting a richer compositional geometry:
\[
\boxed{
\text{phase}
\;\longrightarrow\;
\text{transport}
\;\longrightarrow\;
\text{curvature}
\;\longrightarrow\;
\text{holonomy}
\;\longrightarrow\;
\text{noncommuting composition}.
}
\]
This ordered transport structure is the starting point for the non-abelian Algebra of Flow developed in the following subsection.

\subsection{The Algebra of Flow}
\label{sec:algebra-of-flow}

The preceding section established that geometric computation may be organized by transport, curvature, and holonomy, with the join commutator distinguishing genuinely order-sensitive composition. We now return to the geometry of the twin helix itself. The question is no longer merely how non-abelian transport is represented, but how the geometric degrees of freedom of a helical substrate can supply the transformations from which such transport is constructed.

There are two related mechanisms. First, relaxing rotational symmetry enlarges the available cross-sectional geometry, admitting anisotropies, distinct angular channels, and additional couplings. Second, the moving orthonormal frame of a helix naturally takes values in \(SO(3)\), whose spinorial double cover is \(SU(2)\). When the corresponding rotation directions become independently controllable, they provide the algebraic ingredients for noncommuting transport.

These mechanisms should be distinguished. Breaking the rotational symmetry of a cross-section does not itself produce a non-abelian connection, and the existence of an
\(SU(2)\) spinorial lift does not itself establish nontrivial
Yang--Mills curvature. Nevertheless, together they identify a natural geometric route from helical form to a non-abelian algebra of admissible operations.

\paragraph{Cross-sectional symmetry and geometric freedom.}
Recall the cross-sectional shape families introduced in \cref{sec:logic-of-geometry}. A circular cross-section is invariant under every rotation about its central axis. A general smooth cross-section need not possess this symmetry.

To quantify the distinction, consider the space of smooth, strictly positive radial profiles
\[
\mathcal S
:=
\left\{
r\in C^\infty(S^1,\mathbb R)
\;\middle|\;
r(\theta)>0
\right\}.
\]
Each profile determines a star-shaped embedded contour
\[
\Gamma_r(\theta)
=
r(\theta)
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix}.
\]
The positivity condition ensures that this parametrization defines a regular simple closed curve. The space
\(\mathcal S\) is an infinite-dimensional smooth
configuration space, modeled on the Fréchet space
\(C^\infty(S^1,\mathbb R)\).

A radial profile admits a Fourier expansion
\[
r(\theta)
=
a_0+
\sum_{k=1}^{\infty}
\left(
a_k\cos(k\theta)
+
b_k\sin(k\theta)
\right),
\]
where the coefficients decay sufficiently rapidly to represent a smooth function.

Full rotational invariance requires
\[
r(\theta+\varphi)=r(\theta)
\qquad
\text{for every }\varphi\in S^1,
\]
and therefore forces
\[
r(\theta)=a_0.
\]
Thus, within this family, continuous rotational symmetry reduces the cross-sectional shape space to a one-dimensional family of circles.

By contrast, imposing only finite rotational symmetry of order \(n\) requires
\[
r\left(\theta+\frac{2\pi}{n}\right)
=
r(\theta),
\]
which permits every Fourier harmonic whose index is divisible by \(n\). Even this restricted space remains infinite-dimensional in the unrestricted smooth category.

At finite cutoff $K$, \cref{prop:symmetry-collapse-cross-sectional-expressiveness} gives the fraction of retained angular modes,
\[
E_K(n)=\frac{2\lfloor K/n\rfloor+1}{2K+1}.
\]
For $n>K$, only the zero mode remains. The cutoff measures geometric configuration freedom, not computational macro-expressiveness: the dimension of the shape space alone does not determine the range of admissible computations.

\paragraph{Fourier selection rules and transport channels.}
The Fourier calculation has a second interpretation. Suppose a linearized transport or coupling operator
\[
L:\mathcal H\longrightarrow\mathcal H
\]
acts on an angular function space \(\mathcal H\) and commutes with a \(C_n\) rotation operator \(T_n\):
\[
LT_n=T_nL.
\]
Then \(L\) preserves the isotypic decomposition of
\(\mathcal H\) under the \(C_n\) action.

In the Fourier basis, this means that matrix elements between angular modes vanish unless
\[
m\equiv m'\pmod n.
\]
Equivalently, the operator decomposes into blocks indexed by angular momentum modulo \(n\).

This is the familiar origin of symmetry selection rules. A residual rotational symmetry restricts which angular channels can couple, while symmetry breaking permits additional off-diagonal couplings. The corresponding calculation for cross-sectional flow fields is recorded in \cref{app:fourier-mode-calculations}.

Importantly, block diagonalization does not imply that all operators acting within a block commute. A multidimensional isotypic component may support noncommuting internal transformations. The selection rule determines which channels may interact; the algebra of the permitted interaction operators determines whether their compositions commute.

Thus the passage
\[
SO(2)
\longrightarrow
C_n
\longrightarrow
\{e\}
\]
describes a progressive relaxation of spatial rotational constraints. It should not be confused with a change from an internal \(U(1)\) gauge group to \(SU(2)\). The two structures are mathematically related through the available geometric controls, but they are distinct group actions.

\paragraph{The moving-frame origin of \(SU(2)\).}
The second mechanism is intrinsic to the helical spine. A regular space curve with nonvanishing curvature carries a Frenet--Serret frame
\[
R(s)
=
\begin{pmatrix}
T(s)&N(s)&B(s)
\end{pmatrix}
\in SO(3),
\]
where \(s\) is arc length and the frame is positively oriented.

The Frenet--Serret equations are
\[
\begin{aligned}
T'&=\kappa N,\\
N'&=-\kappa T+\tau B,\\
B'&=-\tau N,
\end{aligned}
\]
with curvature \(\kappa(s)\) and torsion \(\tau(s)\).

In matrix form,
\[
R^{-1}\frac{dR}{ds}
=
\Omega(s)
=
\begin{pmatrix}
0&-\kappa&0\\
\kappa&0&-\tau\\
0&\tau&0
\end{pmatrix}.
\]
Writing \(J_a\) for the standard generators of
\(\mathfrak{so}(3)\), we obtain
\[
\Omega(s)
=
\tau(s)J_1+\kappa(s)J_3.
\]

Thus the differential geometry of a helix directly supplies two rotational directions, associated with torsion and curvature. They belong to the Lie algebra
\[
\mathfrak{so}(3),
\]
whose simply connected covering group is
\[
\operatorname{Spin}(3)\cong SU(2).
\]

The standard double covering
\[
p:SU(2)\longrightarrow SO(3)
\]
has kernel
\[
\ker p=\{\pm I\},
\]
and consequently
\[
SO(3)\cong SU(2)/\{\pm I\}.
\]

In the fundamental representation, the covering map is characterized by
\[
U(\mathbf v\cdot\boldsymbol{\sigma})U^\dagger
=
\bigl(p(U)\mathbf v\bigr)
\cdot\boldsymbol{\sigma},
\]
where
\[
\boldsymbol{\sigma}
=
(\sigma_1,\sigma_2,\sigma_3)
\]
denotes the triple of Pauli matrices.

\begin{prop}[Spinorial Lift of Helical Frame Transport]
\label{prop:spinorial-lift-of-helical-frame-transport}
Let
\[
\gamma:I\longrightarrow\mathbb R^3
\]
be a unit-speed \(C^3\) curve with nonvanishing curvature, and let
\[
R:I\longrightarrow SO(3)
\]
be its Frenet--Serret frame.

After choosing a lift of the initial frame, there exists a unique lifted path
\[
\widetilde R:I\longrightarrow SU(2)
\]
such that
\[
p\circ\widetilde R=R.
\]

With the standard Pauli-matrix convention,
\[
\widetilde R^{-1}
\frac{d\widetilde R}{ds}
=
-\frac{i}{2}
\left(
\tau(s)\sigma_1+\kappa(s)\sigma_3
\right).
\]

If the frame traces a closed loop in \(SO(3)\), the endpoint of its lifted path differs from the initial lift by an element of \(\{\pm I\}\). The sign detects the corresponding class in
\[
\pi_1(SO(3))\cong\mathbb Z_2.
\]
\end{prop}

\begin{proof}
The map
\[
SU(2)\longrightarrow SO(3)
\]
is a covering map, so the path-lifting property gives a unique lift once its initial value is specified.

Under the standard Lie-algebra identification, an infinitesimal spatial rotation with angular velocity
\[
\boldsymbol\omega
=
(\omega_1,\omega_2,\omega_3)
\]
is represented in \(\mathfrak{su}(2)\) by
\[
-\frac{i}{2}
\boldsymbol\omega\cdot\boldsymbol{\sigma}.
\]
The Frenet--Serret matrix \(\Omega\) corresponds to the angular-velocity vector
\[
\boldsymbol\omega=(\tau,0,\kappa).
\]
Substitution gives the asserted lifted generator.

For a closed frame loop, the two endpoints of the lift project to the same element of \(SO(3)\), and therefore differ by an element of the covering kernel \(\{\pm I\}\). This distinction agrees with the two homotopy classes of loops in \(SO(3)\).
\end{proof}

The proposition identifies a natural spinorial representation of helical frame transport. A full \(2\pi\) spatial rotation returns an ordinary frame to its original orientation, while its lifted action on the fundamental spin representation is
\[
\widetilde R(2\pi)=-I.
\]
The lift returns to \(+I\) after a \(4\pi\) rotation.

This double-cover structure is not imposed as an independent symmetry of the twin helix. It arises from the ordinary rotational geometry of its moving frame.

There is, however, an essential limitation. The differential form
\[
R^{-1}dR
\]
is a pure-gauge frame connection wherever the frame is globally defined. Its spinorial lift
\[
\widetilde R^{-1}d\widetilde R
\]
satisfies the Maurer--Cartan equation and has vanishing curvature. The existence of the spin lift therefore does not by itself generate a nonflat \(SU(2)\) gauge field.

Moreover, the moving frame of the single conical helix defined in \eqref{eq:conical-helix-spine} has variable curvature and torsion, but their ratio satisfies Lancret's condition $\tau(s)/\kappa(s)=q$ for a constant $q$. Its lifted Frenet--Serret generator consequently takes the form
\[
-\frac{i}{2}\kappa(s)(q\sigma_1+\sigma_3).
\]
Generators at different points of the spine are thus proportional to the same element of $\mathfrak{su}(2)$ and commute. The spinorial evolution remains in a single one-parameter subgroup: screw--dilation changes the magnitude of the generator, not its Lie-algebra direction.

The additional ingredient required for non-abelian computation is independent control over distinct rotation directions, together with a connection for which their associated transports do not reduce to a single commuting subgroup.

\paragraph{Independent geometric controls and non-abelian curvature.} The twin helix construction provides several candidate mechanisms for such control: variations in curvature and torsion, cross-sectional anisotropy, coupling between the two helical strands, and boundary conditions which select distinct internal transport channels.

To exhibit the algebraic mechanism explicitly, consider a two-dimensional control region
\[
D\subset\mathbb R^2
\]
with coordinates \((u,v)\), equipped with a rank-two Hermitian state bundle. The two control directions are taken to act through independent spinorial rotation generators.

Choose an \(\mathfrak{su}(2)\)-valued connection
\[
\mathcal A
=
-\frac{i}{2}
\left(
a\sigma_1\,du+
b\sigma_3\,dv
\right),
\qquad
a,b\in\mathbb R\setminus\{0\}.
\]
We use the convention
\[
\nabla=d+\mathcal A,
\qquad
\mathcal F
=
d\mathcal A+\mathcal A\wedge\mathcal A.
\]

The two generators are motivated by the torsion and curvature directions appearing in the lifted Frenet--Serret equations. The connection is an explicit controlled model; its realization by a particular twin helix interaction law remains a separate dynamical requirement.

\begin{prop}[Non-Abelian Holonomy from Independent
Helical Rotation Channels]
\label{prop:non-abelian-holonomy-from-independent-helical-rotation}
Let \(D\subset\mathbb R^2\) be a connected, simply connected open control region, and let
\[
\mathcal A
=
-\frac{i}{2}
\left(
a\sigma_1\,du+b\sigma_3\,dv
\right)
\]
be the connection defined above, with
\(a,b\neq0\).

Then
\[
\mathcal F
=
\frac{iab}{2}
\sigma_2\,du\wedge dv
\neq0,
\]
and the holonomy Lie algebra is
\[
\mathfrak{hol}(\mathcal A)
=
\mathfrak{su}(2).
\]
Consequently, the holonomy group is \(SU(2)\).
\end{prop}

\begin{proof}
The connection coefficients are constant, so
\[
d\mathcal A=0.
\]
The curvature is therefore determined by the commutator of the two connection components:
\[
\mathcal F_{uv}
=
[\mathcal A_u,\mathcal A_v].
\]
Using
\[
[\sigma_1,\sigma_3]=-2i\sigma_2,
\]
we obtain
\[
\begin{aligned}
\mathcal F_{uv}
&=
\left[
-\frac{ia}{2}\sigma_1,
-\frac{ib}{2}\sigma_3
\right]\\
&=
\frac{iab}{2}\sigma_2.
\end{aligned}
\]

The curvature initially supplies the
\(\sigma_2\) direction. Parallel transport of
curvature along the two control directions supplies the remaining generators.

Indeed, the gauge-covariant derivatives satisfy
\[
D_u\mathcal F_{uv}
=
[\mathcal A_u,\mathcal F_{uv}]
=
\frac{ia^2b}{2}\sigma_3,
\]
and
\[
D_v\mathcal F_{uv}
=
[\mathcal A_v,\mathcal F_{uv}]
=
-\frac{iab^2}{2}\sigma_1.
\]

Since \(a,b\neq0\), these three directions span
\[
\operatorname{span}_{\mathbb R}
\{i\sigma_1,i\sigma_2,i\sigma_3\}
=
\mathfrak{su}(2).
\]

By the Ambrose--Singer description of the holonomy algebra, curvature values transported to a common base point generate the holonomy Lie algebra. The displayed covariant derivatives arise as infinitesimal variations of those transported curvature values, and therefore belong to that algebra.

It follows that
\[
\mathfrak{hol}(\mathcal A)
=
\mathfrak{su}(2).
\]
Since the control region is simply connected, the holonomy group is connected. Its Lie algebra is the full \(\mathfrak{su}(2)\), so the holonomy group is \(SU(2)\).
\end{proof}

This proposition supplies an explicit non-abelian transport model using the same two rotation directions that arise naturally in the helical moving-frame description.

It should not be interpreted as asserting that every twin helix generates this connection. Rather, it establishes that independently controlled spinorial frame directions admit a nonflat connection whose holonomy is genuinely non-abelian.

The geometric realization problem is now precise: determine which admissible deformations, couplings, and boundary controls of the twin helix induce connections of this type, and which restrictions on those controls preserve or reduce the resulting holonomy group.

\paragraph{The algebra of noncommuting execution.}
The distinction from the abelian regime can be seen directly in the fundamental representation.

Consider two \(SU(2)\) transformations
\[
U_1=\exp(i\alpha\sigma_1),
\qquad
U_3=\exp(i\beta\sigma_3).
\]
Using the Pauli-matrix relations, one obtains
\[
U_1U_3-U_3U_1
=
2i\sin\alpha\sin\beta\,\sigma_2.
\]
For generic values of \(\alpha,\beta\), the two execution orders therefore differ.

When these transformations are realized as based holonomies, their group commutator
\[
[U_1,U_3]
=
U_1U_3U_1^{-1}U_3^{-1}
\]
is a nontrivial instance of the join commutator introduced in \cref{def:join-commutator}.

By contrast, for scalar phase transports
\[
u_1=e^{i\alpha},
\qquad
u_2=e^{i\beta},
\]
one always has
\[
u_1u_2=u_2u_1.
\]
An abelian connection may distinguish different paths through curvature or global monodromy, but it cannot distinguish the order of two based transports through their group commutator.

The passage to non-abelian holonomy therefore changes the algebra of admissible composition. It introduces ordered operations whose collective behavior is not determined merely by multiplying independent scalar phases.

\paragraph{Joint holonomy as computational information.}
A further distinction concerns the information retained by gauge-invariant readouts.

For an individual closed transport cycle, the conjugacy class
\[
[U_\gamma]
\]
or a character such as
\[
\tr(U_\gamma)
\]
provides a gauge-invariant observable.

For several cycles based at the same interface, however, the individual conjugacy classes need not determine the gauge-invariant relations among their transports. Under a simultaneous gauge transformation,
\[
(U_1,\ldots,U_m)
\longmapsto
(gU_1g^{-1},\ldots,gU_mg^{-1}).
\]
The relevant invariant object is therefore the simultaneous-conjugation class
\[
[(U_1,\ldots,U_m)]
\in
G^m/G.
\]

In particular, two holonomies may possess identical individual trace data while their ordered products are distinguishable.

For example, let
\[
U=\exp(i\alpha\sigma_1),
\]
and compare
\[
V_{\parallel}
=
\exp(i\beta\sigma_1),
\qquad
V_{\perp}
=
\exp(i\beta\sigma_3).
\]
Then
\[
\tr(V_{\parallel})
=
\tr(V_{\perp})
=
2\cos\beta,
\]
but
\[
\tr(UV_{\parallel})
=
2\cos(\alpha+\beta),
\]
whereas
\[
\tr(UV_{\perp})
=
2\cos\alpha\cos\beta.
\]

Thus the individual cycle readouts agree, while the composite readouts generally differ. The relative orientation of the internal transport channels carries additional gauge-invariant information.

This provides a useful computational distinction. A collection of loop registers cannot always be treated as independent scalar memories. Their mutual transport relations may themselves form part of the readable state.

A related, independently developed example of gauge-theoretic computational semantics occurs in measurement-based quantum computation~\cite{WongRaussendorfCzech2024}: the computational output is encoded in holonomy, and gauge transformations organize the adaptation of measurement bases to previous outcomes. This is a quantum computational setting, distinct from the deterministic transport model developed here, but it demonstrates that gauge transport can carry computational meaning rather than merely constitute the object of a calculation.

\paragraph{A precise obstruction to abelianization.}
The preceding phenomenon has a direct connection to the notion of physical macro-expressiveness introduced in \cref{def:physical-expressive-power}. However, the nonexistence of a semantics-preserving translation must be established relative to a specified class of translations. Noncommuting matrix operations are not, by themselves, beyond ordinary classical simulation. We therefore isolate the particular obstruction relevant to transport-preserving comparisons.

\begin{defn}[Transport-Compatible Abelianization]
\label{def:transport-compatible-abelianization}
Let \(H\) be a realized based holonomy group with a specified family of gauge-invariant readouts
\[
\mathcal R=\{r_\lambda:H\to\mathcal O_\lambda\}.
\]

A \emph{transport-compatible abelianization} consists of an abelian group \(A\), a group homomorphism
\[
\phi:H\longrightarrow A,
\]
and functions
\[
\overline r_\lambda:
A\longrightarrow\mathcal O_\lambda
\]
such that
\[
r_\lambda
=
\overline r_\lambda\circ\phi
\]
for every \(r_\lambda\in\mathcal R\).

Thus the translation preserves composition and every designated readout. This is a restricted class of the semantics-preserving translations considered in the general definition of physical expressive power.
\end{defn}

\begin{prop}[Obstruction to Abelianizing Holonomy Readouts]
\label{prop:obstruction-to-abelianizing-holonomy-readouts}
Let
\[
H\subseteq SU(2)
\]
be a realized holonomy group containing elements \(U,V\) with
\[
[U,V]\neq I.
\]
Suppose the designated readouts include the fundamental character
\[
\chi(W)=\tr(W),
\qquad W\in H.
\]

Then no transport-compatible abelianization of \(H\) exists that preserves this character on every element of \(H\).
\end{prop}

\begin{proof}
Suppose such an abelianization exists, with
\[
\phi:H\longrightarrow A,
\]
where \(A\) is abelian.

Because \(\phi\) preserves multiplication,
\[
\phi([U,V])
=
[\phi(U),\phi(V)]
=
e_A.
\]
But
\[
\phi(I)=e_A
\]
as well.

If the fundamental character factors through \(\phi\), then
\[
\chi([U,V])=\chi(I).
\]

In the fundamental representation of
\(SU(2)\), every element has eigenvalues
\(e^{i\theta}\) and \(e^{-i\theta}\).
Consequently,
\[
\tr(W)=2
\quad\Longleftrightarrow\quad
W=I.
\]

Since
\[
[U,V]\neq I,
\]
we obtain
\[
\tr([U,V])\neq2=\tr(I),
\]
contradicting the assumed factorization. Therefore no such abelianization exists.
\end{proof}

More generally, for any realized holonomy group $H$, a transport-compatible abelianization exists exactly when every designated readout is constant on cosets of the commutator subgroup $[H,H]$. Necessity follows because any homomorphism to an abelian group kills $[H,H]$; sufficiency follows by taking the canonical quotient $H\to H/[H,H]$ and the induced readouts. This criterion applies to finite as well as continuous holonomy groups; it concerns the specified transport-preserving translation class.

This result identifies a genuine compositional distinction between the two regimes. An abelian transport model cannot simultaneously preserve the multiplication law and all character readouts of a non-abelian \(SU(2)\) holonomy system.

It does not follow that an ordinary Turing machine, matrix computer, or suitably enriched abelian system cannot simulate the corresponding behavior by a different encoding. Rather, the proposition identifies the obstruction encountered when the admissible translation must preserve the native transport algebra and its readouts.

\paragraph{Curvature and homotopy reduction.}
The preceding obstruction concerns the algebra of transport. A second obstruction concerns its geometric sensitivity, and does not require a change of gauge group. We return to the distinction between ordinary and thin path groupoids in \ref{rem:ordinary-versus-thin-path-groupoids}.

\begin{prop}[Obstruction to Homotopy Reduction]
\label{prop:obstruction-to-homotopy-reduction}
Let $A$ be a smooth connection on a principal $G$-bundle over a smooth manifold $M$, with $G$ a Lie group. Its parallel transport functor on thin homotopy classes of smooth paths with sitting instants,
\[
\operatorname{Hol}_A:\Pi_1^{\mathrm{thin}}(M)\longrightarrow G\text{-}\mathbf{Tor},
\]
where the target consists of $G$-torsors and equivariant isomorphisms, factors through the ordinary fundamental groupoid $\Pi_1(M)$ if and only if $F_A=0$.
\end{prop}
\begin{proof}
Parallel transport is thin-homotopy invariant for any smooth connection~\cite{SchreiberWaldorf2009Transport}. If $F_A=0$, flat local trivializations give homotopy invariance of transport with fixed endpoints: the pullback connection on a homotopy square is flat and has trivial holonomy on its boundary. Conversely, if transport factors through ordinary homotopy, every contractible loop acts trivially on its basepoint fiber. In a local trivialization, the holonomy of a small coordinate parallelogram with tangent vectors $u,v$ and side parameter $\varepsilon$ is $\exp\bigl(\pm\varepsilon^2F_A(u,v)+O(\varepsilon^3)\bigr)$ (the sign depends on orientation and transport convention). Trivial holonomy for all such loops forces $F_A(u,v)=0$ at every point. Piecewise smooth paths may be reparametrized with sitting instants without changing their transport.
\end{proof}

This is the standard flatness criterion for homotopy-invariant transport, expressed here in computational terms. With full fiber transport as the designated semantics, permitting curvature introduces path distinctions that cannot be eliminated through ordinary homotopy. With a coarser readout those distinctions may disappear. Together with \cref{prop:obstruction-to-abelianizing-holonomy-readouts}, this provides two independent tests of relative macro-expression: the adequacy of abelianization and the adequacy of homotopy reduction. An abelian nonflat connection and a flat connection with non-abelian global monodromy already separate the two issues. Neither test is a lower bound on the minimum cost of verification in \cref{eq:evt-description-cost}.

\paragraph{Geometric freedom and physical expressiveness.}
We can now distinguish three levels of the construction.

\begin{itemize}
    \item \textbf{Kinematic freedom.}
Relaxing rotational symmetry enlarges the space of cross-sectional shapes and admits additional angular modes, anisotropies, and coupling patterns. The Fourier calculation quantifies this freedom at finite cutoff.

    \item \textbf{Representation structure.}
    The orthonormal moving frame of a helix takes values in
    \(SO(3)\), and its spinorial lift takes values in \(SU(2)\).
This supplies a mathematically natural two-dimensional complex representation of helical rotations.

    \item \textbf{Dynamical transport.}
When independent admissible controls generate a connection whose effective holonomy is non-abelian, the resulting operations acquire order-sensitive composition. At this level, relative holonomies, join commutators, and jointly gauge-invariant readouts become computationally significant.
\end{itemize}

These levels may be summarized as
\[
\begin{gathered}
\text{cross-sectional symmetry breaking}
\\
\Downarrow
\\
\text{additional geometric control channels}
\\[3pt]
\text{helical moving frame}
\longrightarrow
SO(3)
\longleftarrow
SU(2)
\\
\Downarrow
\\
\text{spinorial transport representation}
\\
\Downarrow
\\
\text{independently controlled connection}
\\
\Downarrow
\\
\text{non-abelian holonomy and ordered composition}.
\end{gathered}
\]

The arrows involving the moving frame and spin double cover are established geometric constructions. The passage from available geometric controls to a particular nonflat connection is a dynamical realization problem. The explicit connection of \cref{prop:non-abelian-holonomy-from-independent-helical-rotation} demonstrates the mathematical possibility of this passage, without asserting that every $\mathrm{THM}$ realizes it.

To clarify the role of degenerate internal state spaces, we note that an isolated rank-one adiabatic band carries abelian Berry transport, whereas a degenerate rank-\(m\) subbundle permits a \(U(m)\)-valued Wilczek--Zee connection, as discussed above. For \(m=2\), the traceless transport sector is naturally
\(\mathfrak{su}(2)\)-valued.
Degeneracy permits such transport, but does not force its effective holonomy to be non-abelian. Likewise, cross-sectional anisotropy can supply mixing terms, but may also split degeneracies unless additional symmetries or constraints protect the relevant subspace. Physical consequences of these moduli are explained in \cref{par:cross-section-particle-pheno}.

\paragraph{Computational consequences.}
The principal distinction between the abelian and non-abelian regimes is therefore not a universal ranking of predictability, complexity, or computational speed.

Abelian continuous systems can possess complicated and even chaotic dynamics. Conversely, non-abelian systems may be integrable or admit strong invariant constraints. Neither geometric complexity nor noncommutativity alone implies algorithmic undecidability.

What changes is the native compositional structure. In a commuting phase sector, the order of based holonomy operations is immaterial. In a non-abelian sector, a computation may depend on the ordered history of its transport operations, even when each individual operation has a simple local description. From the standpoint of verification, this makes the choice of observable data especially important. Separate local readouts may fail to distinguish globally different compositions, while suitable joint holonomy invariants can retain the relevant differences.

The expressiveness profile of \cref{def:physical-expressive-power} distinguishes geometric freedom, representation structure and the dynamically realized transport algebra. The abelianization and homotopy-reduction obstructions show how changes along different directions can invalidate a particular reduced semantics. The EVT Hypothesis (\ref{conj:evt-hypothesis}) asks whether economical compositionally sufficient descriptions can be maintained across such transitions. The admissible translation class, protected invariants, readouts and resource model must be specified to turn that question into a mathematical prediction.

\paragraph{From transport algebra to graph coordinates.}
The resulting algebra does not require the complete smooth connection to be retained as a computational register. For a chosen finite family of admissible paths, one may record their transport matrices, impose gauge equivalence at shared endpoints, and study invariant functions of the resulting graph-level data.

This provides the natural bridge from the moving-frame description of helices to graph holonomies and their representation-theoretic decomposition. The next subsection develops precisely this finite reduction, relating the transport structure to the standard mathematics of spin-network coordinates.

\subsection{From Helical Holonomy to Spin-Network Coordinates}
\label{sec:spin-network-coordinates}

Although our program does not aim to adjudicate debates over quantum gravity, aspects of the geometric computation model do resonate with the combinatorial, categorical, and background-independent \emph{perspectives} emphasized in Loop Quantum Gravity~\cite{SMOLIN_2004}.

The relationship is most naturally expressed through their shared use of holonomy, representation theory, and combinatorial descriptions of geometric states. Although the two frameworks differ in their foundational assumptions, the passage from continuous geometric transport to graph-based observables provides a useful mathematical point of contact.

In GCT, the underlying twin-helical geometry remains smooth, with information carried by admissible flows, connections, and their associated holonomies. By selecting a finite graph of interfaces and transport paths, one can retain a discrete combinatorial description of this continuous structure. Assigning holonomies to edges and imposing gauge compatibility at vertices leads naturally to the representation-theoretic data familiar from spin networks, including edge labels and intertwiners~\cite{Penrose1971AngularMomentum,RovelliSmolin1995SpinNetworks}. Spin-foam constructions provide a related language for histories interpolating between such boundary data.

The distinction is one of interpretation. We do not assume that the graph constitutes the fundamental geometry, nor that its representation labels already define a quantum theory. Rather, spin-network coordinates arise as a finite, gauge-invariant presentation of selected geometric transport data. This leaves open the possibility that discrete quantum-geometric observables emerge as stable effective structures of an underlying continuous substrate, rather than being imposed at the microscopic level.\footnote{Also: ``Spacetime is doomed.'' --- NAH \cite{Arkani-Hamed2013}}

\paragraph{Helix-adapted graph reduction.}
Let
\[
\pi:P\longrightarrow B
\]
be a principal \(G\)-bundle over a working region \(B\), where \(G\) is a compact Lie group, and let
\[
A\in\Omega^1(P;\mathfrak{g})
\]
be a connection. Choose a finite oriented graph
\[
\Gamma=(V,E)
\]
embedded in \(B\), with edges following admissible transport channels of the GCM lattice and vertices located at interfaces or junctions. Unlike the chosen closed loops used for Wilson-loop readouts, the edges of
\(\Gamma\) are generally open paths. Closed transport cycles are
obtained by composing these edges.

After choosing a frame in the fiber over each vertex, write $P_e(A)$ for forward parallel transport in the convention $\nabla=d+A$, represented by $\mathcal P\exp(-\int_e A)$ in a local trivialization. For the graph link convention used here, set
\[
h_e(A):=P_e(A)^{-1}\in G.
\]
Thus $h_e$ represents transport from the target frame back to the source frame; closed-loop character readouts can be taken with the corresponding loop orientation.
The connection therefore determines a finite graph configuration
\[
\operatorname{Hol}_{\Gamma}(A)
=
\bigl(h_e(A)\bigr)_{e\in E}
\in G^E.
\]

\begin{prop}[Graph-Holonomy Reduction]
\label{prop:graph-holonomy-reduction}
Let \(P\to B\), \(A\), and \(\Gamma=(V,E)\) be as above. There is a graph-holonomy map
\[
\operatorname{Hol}_{\Gamma}:
\mathcal{A}(P)
\longrightarrow
G^E,
\qquad
A\longmapsto
\bigl(h_e(A)\bigr)_{e\in E},
\]
where \(\mathcal{A}(P)\) denotes the space of connections on \(P\).

With the convention that a vertex gauge transformation
\[
g=(g_v)_{v\in V}\in G^V
\]
acts on an edge holonomy by
\[
h_e
\longmapsto
g_{s(e)}h_e g_{t(e)}^{-1},
\]
the graph-holonomy map is equivariant with respect to the restriction of the continuum gauge action to the vertices. It therefore induces a map of quotient groupoids
\[
[\mathcal{A}(P)/\mathcal{G}(P)]
\longrightarrow
[G^E/G^V].
\]
\end{prop}

\begin{proof}
Inverse parallel transport along an edge produces a \(G\)-equivariant map from its target fiber to its source fiber. Choosing frames at those fibers identifies this map with an element \(h_e(A)\in G\). Changing the frames by \(g_{s(e)}\) and \(g_{t(e)}\) changes the group element according to
\[
h_e(A)
\longmapsto
g_{s(e)}h_e(A)g_{t(e)}^{-1}.
\]
This is precisely the vertex gauge action on \(G^E\), establishing equivariance.
\end{proof}

\begin{rem}
\label{rem:graph-holonomy-choice-dependence}

The map depends on the chosen graph and on the chosen vertex frames. It is a finite graph-level reduction of the connection data, not a claim that finitely many holonomies determine a continuum connection. The frame dependence is removed by passing to the quotient groupoid \([G^E/G^V]\).
\end{rem}

The reduction is compatible with refinement. If an edge is decomposed as a concatenation
\[
e=e_2\circ e_1,
\]
then parallel transport satisfies
\[
h_e(A)
=
h_{e_1}(A)h_{e_2}(A).
\]
Thus a refinement of the helix-adapted graph replaces a coarse holonomy by an ordered product of finer holonomies. This is the precise sense in which geometric composition descends to graph transport.

\paragraph{Spin-network coordinates.}
The classical graph configuration space is \(G^E\), equipped with the vertex gauge action of \(G^V\). Its standard kinematical quantization is the Hilbert space
\[
\mathcal{H}_{\Gamma}
:=
L^2\left(G^E,d\mu_{\mathrm{Haar}}^{\otimes E}\right),
\]
with the gauge-invariant subspace
\[
\mathcal{H}_{\Gamma}^{\mathrm{inv}}
:=
L^2\left(G^E,d\mu_{\mathrm{Haar}}^{\otimes E}\right)^{G^V}.
\]
A Wilson loop is a special gauge-invariant function obtained by taking a class function of the holonomy around a closed cycle. Spin-network functions provide a basis for the full gauge-invariant graph space, including configurations with many edges and junctions.

\begin{prop}[Spin-Network Expansion]
\label{prop:spin-network-expansion}
Let \(G\) be a compact Lie group and let \(\Gamma=(V,E)\) be a finite oriented graph. The Peter--Weyl theorem gives an orthonormal basis of
\(\mathcal{H}_{\Gamma}^{\mathrm{inv}}\) indexed by:

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item an irreducible unitary representation
\[
\rho_e:G\longrightarrow U(V_{\rho_e})
\]
assigned to each edge \(e\in E\);

\item an invariant tensor
\[
\iota_v
\in
\operatorname{Inv}
\left(
\bigotimes_{e:t(e)=v}V_{\rho_e}
\otimes
\bigotimes_{e:s(e)=v}V_{\rho_e}^{*}
\right)
\]
assigned to each vertex \(v\in V\).
\end{enumerate}

The corresponding spin-network function is obtained by taking the matrix coefficients
\[
\rho_e(h_e)
\]
on each edge and contracting their indices at every vertex using the intertwiners \(\iota_v\).

For \(G=SU(2)\), the irreducible representations are indexed by
\[
j_e\in\frac{1}{2}\mathbb{N},
\]
so a basis element is conventionally denoted
\[
\bigl(\Gamma,\{j_e\},\{\iota_v\}\bigr).
\]
\end{prop}

\begin{proof}
By the Peter--Weyl theorem,
\[
L^2(G)
\cong
\widehat{\bigoplus}_{\rho\in\widehat{G}}
V_{\rho}\otimes V_{\rho}^{*}.
\]
Taking one copy for each edge gives a decomposition of \(L^2(G^E)\) into tensor products of representation spaces and their duals. The action of \(G^V\) acts independently on the indices incident at each vertex. Passing to the invariant subspace therefore selects precisely the invariant tensors, or intertwiners, at the vertices.
\end{proof}

The representation label \(j_e\) should not be confused with the spectrum of a particular holonomy \(h_e\). A holonomy is a group element, whereas \(j_e\) labels an irreducible Fourier mode in the Peter--Weyl decomposition of functions on the group. The spin-network description is therefore a representation-theoretic expansion of the graph-holonomy state space, not a direct assignment of one spin to each holonomy eigenphase.

\paragraph{Four-valent vertices and quantum tetrahedra.}
Suppose the helix-adapted graph contains a four-valent vertex \(v\). For \(G=SU(2)\), the gauge-invariant vertex data lie in the intertwiner space
\[
\mathcal{I}_v
=
\operatorname{Inv}
\left(
V_{j_1}\otimes
V_{j_2}\otimes
V_{j_3}\otimes
V_{j_4}
\right),
\]
where orientations have been suppressed using the self-duality of finite-dimensional \(SU(2)\) representations. This is the standard intertwiner space associated with a quantum tetrahedron.

The chosen interface graph supplies the four-valence. The representation labels and intertwiner arise from the \(SU(2)\) quantization of its holonomy variables. This construction is distinct from the finite
\[
V_4\cong C_2\times C_2
\]
symmetry of the symbolic twin helix register. The two structures may coexist in a coarse cell, but \(V_4\) does not by itself generate the
\(SU(2)\) intertwiner or determine the spin labels.

In this sense, the quantum tetrahedron enters GCT conditionally: once a four-valent transport graph and an \(SU(2)\) gauge sector are present, the standard graph quantization assigns an intertwiner space of tetrahedral type. The helix geometry supplies a possible microscopic origin for the transport graph, but the quantum-geometric interpretation belongs to the subsequent representation-theoretic quantization.

\paragraph{Computational bordisms and spin-foam carriers.}
A history of graph configurations may be represented by a two-dimensional cell complex
\[
\mathcal{F},
\]
whose faces trace the evolution of graph edges, whose edges trace the evolution of graph vertices, and whose vertices record elementary changes of the interface structure. Gluing successive histories corresponds to composition of the resulting two-complexes.

This gives a natural interface with spin-foam constructions \cite{Baez1998SpinFoam}. After quantization, one may label the faces of
\(\mathcal{F}\) by irreducible representations and its edges by
intertwiners. However, a genuine spin-foam model requires more than the underlying two-complex and its labels: one must additionally specify face, edge, and vertex amplitudes, together with a measure or refinement prescription. These weights are not determined merely by the existence of the helix geometry or by products of Wilson-loop class functions.

Accordingly, a computational bordism supplies a candidate geometric carrier for a spin foam, but the passage
\[
\text{GCM history}
\longrightarrow
\text{spin-foam amplitude}
\]
requires an additional quantization and weighting rule. Establishing such a rule is a problem for the future development of Geometric Computational Field Theory.

\begin{rem}[Status of the Correspondence]
\label{rem:gauge-and-computation-correspondence-status}

The mathematically established correspondence in this section is conditional but precise:

\[
\begin{aligned}
&\text{a GCM connection and a chosen helix-adapted graph}\\
&\hspace{2cm}\Longrightarrow
\text{graph holonomies in }G^E,\\[3pt]
&\text{compact-group quantization and gauge reduction}\\
&\hspace{2cm}\Longrightarrow
\text{a spin-network basis}.
\end{aligned}
\]

This does not yet prove that spin networks are uniquely determined coarse invariants of all helix configurations, nor that the quantum kinematics of LQG emerge without an additional quantization step. It does show that once the continuous geometric dynamics are reduced to a finite system of gauge transports, spin-network coordinates arise by a standard and non-arbitrary mathematical procedure.

Gauge invariance should likewise be distinguished from background independence. Passing from \(G^E\) to its \(G^V\)-invariant sector removes dependence on local gauge frames. Full background independence would additionally require control of graph embeddings, graph refinement, and diffeomorphism equivalence.
\end{rem}

\paragraph{Summary.}
The role of spin networks in GCT is not to replace the underlying manifold by fundamental discrete atoms. Rather, they provide representation-theoretic coordinates for the gauge-invariant holonomy data extracted from a chosen network of geometric transport channels. The helix lattice supplies the continuous geometry and interface structure; graph reduction supplies finite holonomies; and compact-group quantization supplies the discrete spin labels and intertwiners. Spin foams may then describe quantized histories of these graph data, provided an additional amplitude prescription is supplied.

These examples are not members of one uniform solution class. What they share is a local-to-global mechanism: ordinary gauge potentials are defined chartwise, while the computationally relevant information is carried by their compatibility, transport, curvature, and placement inside a global configuration space.

\subsection{On the Expressive Power of Physical Computation}\label{sec:on-the-expressive-power-of-physical-computation}

To unify the computational regimes developed thus far, we collect several gauge-theoretic solutions exhibiting recurring mechanisms of phase and matrix holonomy: periodicity, compactification twists, unstable saddles, and ordered transport.

\begin{itemize}
    \item \textbf{Calorons.} Periodic instantons on $\mathbb{R}^3\times S^1$, whose Euclidean time compactification enforces a helical/phase structure along the circle~\cite{KraanVanBaal1998Periodic}.
    \item \textbf{Twisted solutions.} Gauge fields on compactified or cylindrical backgrounds with nontrivial boundary conditions; the twist enforces a globally enforced phase (or matrix) winding~\cite{tHooft1979MagneticFlux}.
    \item \textbf{Sphalerons.} Unstable saddle points in electroweak theory; they sit atop energy barriers and encode large, topological reconfigurations (holonomy changes) along interpolation paths~\cite{KlinkhamerManton1984Saddle}.
    \item \textbf{Topologically twisted constructions.} Lower–dimensional/topologically twisted reductions where the effective degrees of freedom are organized by holonomy classes and cohomological data~\cite{Witten1988Topological}.
    \item \textbf{Non-abelian plane waves.} Null gauge-field solutions can support noncommuting based holonomies, as illustrated below in \cref{ex:the-computational-consequences-of-non-abelian-plane-waves}.
\end{itemize}

Taken together, these exemplars highlight three recurring themes: (a) \emph{periodic/compactified directions} that act as helical axes (calorons, twisted sectors), (b) \emph{unstable saddles} that mediate large holonomy moves (sphalerons), and (c) \emph{order-sensitive non-abelian transport} (plane waves). In what follows, we leverage exactly these mechanisms---now encoded by holonomy class functions on chosen loops---to motivate the usage of geometric computation. They exemplify different directions of the physical expressiveness profile: periodicity constrains geometry, saddle transitions concern reachable dynamics and topological sectors, and noncommuting transport concerns the algebra of composition (\ref{def:physical-expressive-power}, \ref{prop:obstruction-to-homotopy-reduction}).

\paragraph{Local connection data and descent.}
Let
\[
\pi:P\longrightarrow M
\]
be a principal \(G\)-bundle over a smooth manifold \(M\), where \(G\) is a compact Lie group. Choose an open cover
\[
M=\bigcup_{i\in I}U_i
\]
and local sections of \(P\) over the \(U_i\). On an overlap
\(U_i\cap U_j\), the two local trivializations are related by a
transition function
\[
g_{ij}:U_i\cap U_j\longrightarrow G.
\]
On triple overlaps, the transition functions satisfy the cocycle condition
\[
g_{ij}g_{jk}=g_{ik}.
\]
A connection is represented locally by one-forms
\[
A_i\in\Omega^1(U_i;\mathfrak{g})
\]
satisfying
\[
A_j
=
g_{ij}^{-1}A_i g_{ij}
+
g_{ij}^{-1}dg_{ij}
\]
on \(U_i\cap U_j\). Their curvatures
\[
F_i=dA_i+A_i\wedge A_i
\]
obey
\[
F_j=g_{ij}^{-1}F_i g_{ij}.
\]

Thus the local potentials are not independent fields. They are representatives of a single global connection reconstructed by descent. The transition functions encode changes of local frame, while gauge-invariant information must descend through these changes of description. In the language of GCT, the individual chart representatives are local computational states, the transition functions are interface data, and the global connection is the coherent state obtained after the interface constraints have been satisfied.

A pair of joined unit helices may provide a concrete geometric cover by chart domains \(U_A\) and \(U_B\), but the gluing of their underlying base regions does not by itself produce a nontrivial gauge bundle. Nontrivial bundle topology resides in the homotopy class of the transition data. For example, the standard clutching description of an
\(SU(2)\) bundle over \(S^4\) uses a transition function on the
equatorial \(S^3\),
\[
g:S^3\longrightarrow SU(2),
\]
whose degree lies in
\[
\pi_3(SU(2))\cong\mathbb{Z}.
\]
The integer degree determines the second Chern class and hence the instanton sector~\cite{Belavin1975BPST,ADHM1978}. The helix-interface analogy is therefore an analogy at the level of chartwise gluing and transport: to obtain an instanton sector, one must additionally specify topologically nontrivial gauge descent data.

\paragraph{Ambient gauge group and effective holonomy.}
A connection \(A\) determines parallel transport along admissible paths and hence a holonomy functor
\[
\operatorname{Hol}_A:
\Pi_1^{\mathrm{thin}}(M)
\longrightarrow
G\text{-}\mathbf{Tor}.
\]
After choosing a frame over a base point \(x\in M\), closed paths based at \(x\) generate the holonomy group
\[
\operatorname{Hol}_x(A)\subseteq G.
\]

The ambient structure group does not by itself determine the computational regime. Even when \(G\) is non-abelian, the effective holonomy may lie in a common abelian subgroup
\[
\operatorname{Hol}_x(A)\subseteq H\subseteq G,
\qquad
[H,H]=\{e\}.
\]
In that case, the transport visible to the chosen family of paths remains effectively abelian. Conversely, genuinely order-sensitive transport requires both
\[
\operatorname{Hol}_x(A)
\ \text{non-abelian}
\]
and a readout capable of distinguishing the relevant ordered compositions. Non-abelianity is therefore a structural possibility, not by itself a complete computational semantics.

This distinction is especially important after gauge reduction. Open parallel transports retain endpoint-frame data and transform covariantly. Closed-loop holonomies transform by conjugation, so gauge-invariant readouts are class functions such as Wilson-loop traces. Passing from framed transport to class functions may identify processes that were distinct before quotienting. The observable computation is therefore determined not only by the connection, but by the pair
\[
\bigl(\text{admissible transport},\text{chosen invariant readout}\bigr).
\]

\paragraph{Finite-action histories with boundary.}
Let \(X\) be a compact oriented Riemannian \(4\)-manifold whose boundary is decomposed as
\[
\partial X
=
\overline{Y}_0\sqcup Y_1,
\]
where \(Y_0\) is the incoming boundary and \(Y_1\) is the outgoing boundary. Let
\[
P\longrightarrow X
\]
be a principal \(G\)-bundle, and fix boundary connections
\[
A_0\in\mathcal{A}(P|_{Y_0}),
\qquad
A_1\in\mathcal{A}(P|_{Y_1}).
\]
Write
\[
\mathcal{G}_0(P)
=
\left\{
u\in\mathcal{G}(P)
\ \middle|\
u|_{\partial X}=\operatorname{id}
\right\}
\]
for the group of gauge transformations fixed at the boundary.

The anti-self-dual boundary-value moduli space is
\[
\mathcal{M}_{\mathrm{ASD}}(X;A_0,A_1)
:=
\frac{
\left\{
\mathbb{A}\in\mathcal{A}(P)
\ \middle|\
F_{\mathbb{A}}^{+}=0,\;
\mathbb{A}|_{Y_0}=A_0,\;
\mathbb{A}|_{Y_1}=A_1
\right\}
}{
\mathcal{G}_0(P)
}.
\]
When nonempty, this space records gauge-equivalence classes of finite-action histories connecting the prescribed boundary data. It defines an admissibility relation, not a claim that arbitrary endpoint connections admit an elliptic boundary-value solution or a well-posed forward initial-value evolution. A single instanton number does not specify such a history completely: different points or components of the moduli space may carry the same topological charge.

For the product cylinder
\[
X=Y\times[0,1],
\]
choose temporal gauge and write the four-dimensional connection as a path \(A(t)\) of connections on \(Y\), interpreting the endpoint data in the induced trivializations (the temporal-gauge transformation need not be fixed at both boundaries). Then
\[
F_{\mathbb{A}}
=
F_{A(t)}
+
dt\wedge\dot{A}(t).
\]
With the product metric and a fixed orientation convention, the anti-self-duality equation
\[
F_{\mathbb{A}}^{+}=0
\]
becomes
\[
\dot{A}(t)
=
-*_Y F_{A(t)}.
\]
This is the negative \(L^2\)-gradient-flow equation for the Chern--Simons functional. Thus a four-dimensional instanton history may be viewed as a trajectory in the reduced configuration space of three-dimensional connections.

The relevant computational object is therefore not merely a field configuration at one instant, but a boundary-to-boundary process
\[
[A_0]
\longrightarrow
[A_1]
\]
represented by a class in an appropriate moduli space. Boundary readouts determine which such histories are operationally distinguishable.

\paragraph{Chern--Simons transgression as a boundary ledger.}
Fix an invariant pairing on \(\mathfrak{g}\) normalized so that the corresponding characteristic number is integral on closed four-manifolds. For a connection \(A\) on a closed oriented three-manifold \(Y\), define
\[
\operatorname{CS}(A)
=
\frac{1}{8\pi^2}
\int_Y
\operatorname{tr}
\left(
A\wedge dA
+
\frac{2}{3}A\wedge A\wedge A
\right).
\]
Under a large gauge transformation, \(\operatorname{CS}(A)\) changes by an integer. Hence it is naturally an \(\mathbb{R}/\mathbb{Z}\)-valued functional unless a boundary framing or lift has been fixed.

For a connection \(\mathbb{A}\) on \(X\), define its relative four-dimensional charge by
\[
Q(\mathbb{A})
=
\frac{1}{8\pi^2}
\int_X
\operatorname{tr}
\left(
F_{\mathbb{A}}\wedge F_{\mathbb{A}}
\right).
\]
When the boundary trivializations are fixed, the transgression identity gives
\[
Q(\mathbb{A})
=
\operatorname{CS}(A_1)
-
\operatorname{CS}(A_0),
\]
up to the sign determined by the orientation and trace conventions. Without fixed lifts, the equality is understood modulo
\(\mathbb{Z}\). On a closed four-manifold, the same integral gives the
corresponding characteristic number
\[
Q(\mathbb{A})\in\mathbb{Z}.
\]

This is the precise sense in which Chern--Simons data form a boundary ledger: a four-dimensional curvature history produces a three-dimensional record of the net sector change. The charge
\(Q(\mathbb{A})\) grades the process, but it is not a complete
description of the process. In computational language, it is a stable global output associated with a history rather than a gate table that uniquely determines the intermediate evolution.

If two compatible histories
\[
\mathbb{A}_{01}
\quad\text{on}\quad
X_{01}:Y_0\longrightarrow Y_1
\]
and
\[
\mathbb{A}_{12}
\quad\text{on}\quad
X_{12}:Y_1\longrightarrow Y_2
\]
are glued along their common boundary data; then their characteristic charges add:
\[
Q(\mathbb{A}_{02})
=
Q(\mathbb{A}_{01})
+
Q(\mathbb{A}_{12}).
\]
Equivalently, the Chern--Simons contributions telescope:
\[
\operatorname{CS}(A_2)-\operatorname{CS}(A_0)
=
\bigl(
\operatorname{CS}(A_2)-\operatorname{CS}(A_1)
\bigr)
+
\bigl(
\operatorname{CS}(A_1)-\operatorname{CS}(A_0)
\bigr).
\]
This additivity supplies a genuine compositional law for sector-changing histories.

\paragraph{The core mechanism of regimes.} At the level of \emph{computational role}, effectively abelian transport provides order-insensitive phase accumulation, useful for storage, transmission, and recurrence; this does not preclude active computation through state-dependent updates. Non-abelian transport adds order-sensitive composition, permitting mixing and routing whose transport readouts may distinguish different ordered histories. In the highest regime---\emph{emergent gauge}---admissible field histories can additionally carry topologically graded transition data. There, the relevant logical content is carried not only by the states themselves but by the global manner in which one state is connected to another, so that transition processes---for example, sphaleron-type~\cite{Manton_2019} barrier crossings---become part of the computation itself. The working hypothesis of GCT is not that every Yang--Mills~\cite{YangMills1954} solution is
literally a twin helix but that helical geometry supplies a constructive family of carriers for the same basic mechanisms that recur throughout gauge theory: cyclic transport, path ordering, curvature-supported memory, descent, and topologically graded interpolation.\footnote{And as to why the Universe chooses to \textit{express itself} this way? The author kindly asks that such questions be directed \emph{elsewhere} (cf.~\cite{Penrose1989Emperor}).}

\begin{table}[htbp]
    \centering
    \caption{Computational regimes in GCT and the geometric structures that realize them.}
    \label{tab:computational-regimes}
    \renewcommand{\arraystretch}{1.2}
    \footnotesize
    \begin{tabularx}{\textwidth}{|
        >{\raggedright\arraybackslash}p{0.14\textwidth}|
        >{\raggedright\arraybackslash}X|
        >{\raggedright\arraybackslash}X|
        >{\raggedright\arraybackslash}X|
        >{\raggedright\arraybackslash}X|}
    \hline
    \textbf{Regime}
    & \textbf{Computational signature}
    & \textbf{Primary state carrier}
    & \textbf{Topological role}
    & \textbf{Representative physical exemplars} \\
    \hline

    \textbf{Symbolic}
    & Discrete, stable, addressable states; local read/write behavior; robust storage.
    & Local occupation values, boundary conditions, or effectively commuting observables.
    & Topology is present but inactive; it serves as a fixed background structure rather than as the active computational variable.
    & Classical bits, digital memory, effectively abelian electromagnetic storage modes. \\
    \hline

    \textbf{Quasi-fluidic}
    & Cyclic or clocked evolution; recirculating transport; finite memory carried through repeated traversal of a loop.
    & Holonomy, phase accumulation, or other history-bearing data associated with motion around a compact direction.
    & Topological content is accumulated and reassembled over a cycle rather than expressed as a single isolated transition.
    & Calorons, periodic instantons, finite-temperature Yang--Mills configurations with nontrivial holonomy. \\
    \hline

    \textbf{Fluidic}
    & Distributed continuous transformation; order-sensitive mixing; non-commutative transport across an extended medium.
    & Flow profile, relative ordering of non-commuting updates, chiral or braided propagation patterns.
    & Topology is secondary to transport dynamics; the main effect is transformation by extended flow rather than sector change.
    & non-abelian plane waves, helical or twisted Yang--Mills solutions, propagating chiral field configurations. \\
    \hline

    \textbf{Gauge}
    & Global, history-dependent update between sectors; computation by topological event rather than by local rewriting.
    & Bundle class, winding data, Chern-type invariants, or other global sector labels.
    & Topology is primary and active: the computation is identified with tunneling, obstruction crossing, or sector change.
    & Instantons, sphalerons, vacuum tunneling configurations, topological transition events. \\
    \hline
    \end{tabularx}
\end{table}

\paragraph{Interpretation of the regime labels.} The classifications in~\cref{tab:computational-regimes} are \emph{computational} rather than group-theoretic. They do not assert that all examples in a given column are abelian or non-abelian as gauge fields. Instead, they classify the \emph{role} played by the configuration in the computational picture.

In particular, calorons are genuinely non-abelian Yang--Mills configurations, but they are placed in the quasi-fluidic regime because their operative structure is cyclic and holonomy-driven: state is transported around a compact
\(S^1\) direction, and memory is encoded by recurrence and phase accumulation.
By contrast, instantons appear in the gauge regime when the emphasis is on isolated topological sector change.

\begin{ex}[The Computational Consequences of Non-Abelian Plane Waves]
\label{ex:the-computational-consequences-of-non-abelian-plane-waves}

As a motivating example, consider Coleman's non-abelian plane-wave family~\cite{Coleman1977Nonabelian}, in null coordinates $(u,v,x,y)$ with flat Lorentzian metric $-2\,du\,dv+dx^2+dy^2$. Take the $\mathfrak{su}(2)$-valued connection
\[
A=(xP+yQ)\,du,\qquad P=p\,i\sigma_1,\quad Q=q\,i\sigma_3,
\qquad p,q\in\mathbb R\setminus\{0\}.
\]
Since $A\wedge A=0$, its curvature is
\[
F=P\,dx\wedge du+Q\,dy\wedge du.
\]
For the ansatz $A=\Phi(u,x,y)\,du$ independent of $v$, the source-free Yang--Mills equation reduces to the transverse Laplace equation $(\partial_x^2+\partial_y^2)\Phi=0$, which the linear profile satisfies. The null curvature obeys
\[
L=-\frac14\operatorname{tr}(F_{\mu\nu}F^{\mu\nu})=0,
\]
although $F\ne0$. This is the familiar vanishing of the local Lagrangian density for null waves (cf.~\cite{KastrupCanonicalLagrangian}).

Choose based rectangles at $x=y=u=0$ and fixed $v$, traversing the transverse segment first, then the $u$-segment, and returning along the other two sides. In the forward convention $\nabla=d+A$, their holonomies are
\[
U_x=\exp(-P\,\Delta x\,\Delta u),\qquad
U_y=\exp(-Q\,\Delta y\,\Delta u).
\]
Because $[P,Q]\ne0$, sufficiently small nonzero generic rectangles yield $U_xU_y\ne U_yU_x$. A vanishing local scalar density therefore need not imply trivial or commuting transport. The based paths and their ordered concatenations, rather than arbitrary superpositions of distinct Yang--Mills solutions, supply the compositional data in this example. It is a local exact classical field model, not a finite-energy localized particle solution or a derivation of the $\mathrm{THM}$ geometry.
\end{ex}

\subsection{Constructive Computational Gauge Theory}\label{sec:constructive-computational-gauge-theory}

We feel that it is a useful exercise to frame gauge theory (and, by extension, quantum gravity) as a problem of \emph{expressiveness} versus \emph{verifiability}. If we allow ``all histories'' (arbitrary geometries, gauge redundancy, unbounded recursion in the construction of spacetimes), amplitudes can become ill-defined and intractable. If we clamp down too hard, we lose physically relevant states and dynamics. 

Our proposal for a constructive computational gauge theory therefore occupies a middle ground. The aim is not to quantize every admissible geometry at the outset, nor to reduce the theory to a purely topological field theory. Instead, we seek a typed, resource-sensitive, total-core, effect-controlled calculus of geometric histories in which admissibility, composition, constraint propagation, and observable readout are made explicit.

At its most basic level, boundary/interface data play the role of types; computational geometric bordisms play the role of terms; and gluing is composition. In a four-dimensional realization, the boundary objects will often be three-dimensional. Still, the construction itself is not tied to a preferred spacetime dimension or to an already-emergent Lorentzian metric. The relevant boundary data may include bundle and connection data, framing, discrete topological labels, allowed mode or defect sectors, constraint data, and a chosen family of readouts. This gives a compositional semantics familiar from TQFTs but designed to scale beyond purely verifiable/topological settings (e.g., Chern-Simons~\cite{ChernSimons1974}). Readers are asked to consider the correspondences in~\cref{tab:field-theory-quantum-gravity-correspondences}.

\begin{table}[ht]
    \centering
    \caption{Constructive semantic structures and their geometric role}
    \label{tab:field-theory-quantum-gravity-correspondences}
    \renewcommand{\arraystretch}{1.2}
    \begin{tabularx}{\textwidth}{l|X}
        \textbf{Semantic Structure} & \textbf{Geometric/Gauge-Theoretic Role} \\
        \hline
        Types &
        Boundary/interface data: geometry, bundle data, constraints, mode or defect
        sectors, and declared readouts \\
        \hline
        Terms &
        Computational geometric bordisms carrying admissible geometric and gauge data \\
        \hline
        Composition &
        Gluing of compatible histories along matched boundary/interface data \\
        \hline
        Linear/resource discipline &
        No implicit duplication or erasure of declared boundary resources; explicit
        accounting of charge, flux, and other conserved data \\
        \hline
        Total core &
        Termination and well-defined evaluation of the restricted semantic core;
        not quantum-amplitude normalization \\
        \hline
        Dependent constraints &
        Gauge, diffeomorphism, regularity, charge-sector, and interface-compatibility
        conditions carried as part of admissibility \\
        \hline
        Descent/coherence &
        Compatibility of local geometric data on overlaps, including higher gluing
        conditions and obstruction data \\
        \hline
        Effects and handlers &
        Controlled coarse-graining, renormalization, noise, approximation, and change
        of scale or presentation \\
        \hline
        Readout &
        Gauge-invariant or otherwise quotient-stable observables extracted from a
        completed history \\
        \hline
        Type extensions &
        Enlargement of the admissible theory by new matter, defect, topology-changing,
        or nonperturbative sectors \\
    \end{tabularx}
\end{table}

\paragraph{Types.}
The proposed helical primitives (\ref{def:twin-helical-manifold-and-unit-helices}) provide one concrete family of generators of histories: smooth geometric carriers equipped with orientation, chirality, framing, phase, and, in higher regimes, connection and holonomy data. This marries the ``continuous versus discrete'' tension: spectra and curvature are continuous objects; quantum numbers arise as stable, counted winding data.

A type is therefore best understood as a \emph{geometric interface specification}. Schematically, one may write
\[
\Sigma = (Y,\sigma),
\]
where $Y$ is the underlying boundary/interface manifold and $\sigma$ denotes the additional structure required by the computational regime under consideration. This structure may include a principal bundle or associated state bundle, restricted connection data, framing, winding or charge labels, admissible mode sectors, defect data, regularity conditions, and a specified family of observable readouts.

Thus a type is more than a boundary condition in the ordinary functional-analytic sense. It declares what geometric structures may consistently enter or leave a region and what information about them is retained by the computational semantics.

Where a boundary supports a finite or controlled internal mode space $\mathcal V_{\Sigma}$, that mode space should be regarded as part of the type data. This becomes important in the non-abelian regime, because gluing may then induce an interaction map of the schematic form
\[
\Gamma_f :
\mathcal V_{\Sigma_1}\otimes \mathcal V_{\Sigma_2}
\longrightarrow
\mathcal V_{\Sigma_3},
\]
so that the geometry of the interface constrains which combinations of modes are actually composable.

\paragraph{Terms.}
A \emph{term} is a computational geometric bordism in the sense of \cref{def:computational-geometric-bordism}, equipped with a declared typing judgment. Thus,
\[
W:\Sigma_{\mathrm{in}}\longrightarrow\Sigma_{\mathrm{out}}
\]
denotes a compact geometric history whose boundary restrictions recover the declared input and output types and whose interior carries the required computational structure.

Terms are therefore not symbolic expressions standing in for geometry. They are geometric histories viewed operationally as processes between typed interfaces. In the symbolic or quasi-fluidic regimes such a history may be a controlled phase-carrying cylinder, junction, or lattice region. In the fluidic and gauge regimes it may carry nontrivial curvature, ordered holonomy, defect data, or changing moduli.

Crucially, a well-typed term need not yet be a dynamically realized history. We distinguish:
\[
W:\Sigma_{\mathrm{in}}\to\Sigma_{\mathrm{out}}
\qquad
\text{(kinematic / well-formed history)},
\]
\[
W\models\mathcal E
\qquad
\text{(history satisfying the chosen dynamical equations)},
\]
and
\[
\operatorname{Read}(W)\in\mathcal O
\qquad
\text{(observable or computational readout)}.
\]
The differential or variational law determines which well-formed histories are dynamically admissible; the computational semantics determines how such histories compose and what information they carry.

\paragraph{Composition.}
\emph{Composition} is gluing. Given
\[
W_1:\Sigma_0\longrightarrow\Sigma_1,
\qquad
W_2:\Sigma_1\longrightarrow\Sigma_2,
\]
with compatible boundary data, their sequential composition is obtained by identifying the common interface:
\[
W_2\circ_{\Sigma_1}W_1:
\Sigma_0\longrightarrow\Sigma_2.
\]
Parallel composition is given by disjoint union.

The gluing condition is stronger than agreement of the underlying topological boundaries. The geometric, gauge, mode, defect, and constraint data exposed on the common interface must also be compatible. Composition therefore expresses the physical statement that the outgoing admissible structure of one region becomes the incoming admissible structure of the next.

At the level of observables, composition must preserve the declared equivalence relation on boundary data. In an abelian regime this may amount to preserving total phase, flux, or winding. In a non-abelian regime the relevant readouts may instead be conjugacy classes of holonomy or class functions such as Wilson-loop traces.

\paragraph{Moduli semantics.}
Gauge theories should not generally be modeled by spaces of representatives alone. Gauge transformations and other automorphisms are part of the semantic structure. Accordingly, for a boundary type $\Sigma$ we write schematically
\[
\mathfrak M(\Sigma)
\]
for the corresponding moduli groupoid or stack of admissible boundary data modulo the appropriate redundancies.

Likewise, a term $W$ determines a moduli object $\mathfrak M(W)$ together with restriction maps
\[
\mathfrak M(\Sigma_{\mathrm{in}})
\xleftarrow{\;s\;}
\mathfrak M(W)
\xrightarrow{\;t\;}
\mathfrak M(\Sigma_{\mathrm{out}}).
\]
Thus a geometric process is represented semantically not merely by a function between state spaces, but by a correspondence between boundary moduli.

Composition of histories is then reflected schematically by a fiber product over the shared boundary data,
\[
\mathfrak M(W_2\circ W_1)
\simeq
\mathfrak M(W_1)
\times_{\mathfrak M(\Sigma_1)}
\mathfrak M(W_2),
\]
with the ordinary fiber product replaced by an appropriate homotopy or derived fiber product when gauge automorphisms or higher coherence data make this necessary. The point is not to place the full syntax inside homotopy type theory, but to allow the denotational semantics to retain the groupoid or stack structure actually required by gauge redundancy. This separation between geometric/prequantum data and subsequent quantization is consonant with the higher-geometric approach of \cite{Schreiber2014LinearHomotopy}.

\paragraph{Descent and coherence.}
Local compatibility must extend beyond pairwise gluing. Let
\[
W=\bigcup_i U_i
\]
be a cover by computational regions. Local geometric data on $U_i$ must agree on overlaps $U_i\cap U_j$, and the corresponding transition data must satisfy the required coherence conditions on triple and higher overlaps. For an ordinary principal bundle, for example, transition functions satisfy
\[
g_{ij}g_{jk}g_{ki}=e
\]
on triple intersections. In higher gauge settings, analogous compatibility may itself hold only up to specified higher morphisms.

We therefore treat descent as a genuine semantic obligation. A collection of locally well-typed computations does not automatically define a global computation; the local data must descend to a coherent global object. Presheaf and sheaf language provide the ordinary version of this requirement, while moduli stacks and higher groupoids retain the automorphism and coherence data lost by a coarse quotient.

\paragraph{A restricted dynamical gluing criterion.}
The preceding descent statement concerns geometric and gauge data. For a history to be a solution of a differential equation, one must additionally match the analytic data on its interface. The following elementary criterion specifies one regime in which the distinction can be made exact.

\begin{prop}[Finite-Order Gluing of Classical Solution Histories]
\label{prop:finite-order-gluing-of-classical-solutions}
Let $W=W_1\cup_Y W_2$ be a smooth manifold obtained by identifying collared boundaries along a common smooth hypersurface $Y$. Fix a smooth field bundle $E\to W$ and a local differential relation $\mathcal E\subseteq J^kE$ of finite order $k\geq1$. Suppose $\phi_i$ are $C^k$ sections on the closed pieces $W_i$, solve $j^k\phi_i\in\mathcal E$ on their interiors, and have matching $k$-jets along $Y$ under the specified collar and bundle identifications. Then the piecewise section $\phi=\phi_1\cup_Y\phi_2$ is $C^k$ on $W$ and satisfies $j^k\phi\in\mathcal E$ everywhere, provided $\mathcal E$ is closed in the relevant jet topology. Conversely, every global $C^k$ solution restricts to such compatible local solutions.
\end{prop}

\begin{proof}
Matching the normal and tangential derivatives through order $k$ in the common collar charts is precisely the $C^k$ pasting criterion. Consequently $\phi$ is a well-defined $C^k$ section with $j^k\phi|_{W_i}=j^k\phi_i$. The differential relation holds away from $Y$ by hypothesis and extends to $Y$ by continuity of the $k$-jet and closedness of $\mathcal E$. Restriction of a global solution gives the converse.
\end{proof}

For gauge fields, the statement is applied after specifying compatible bundle identifications and connection data on the collars; gauge equivalences must be retained in the corresponding moduli groupoid. This result does not assert that arbitrary independently prescribed boundary conditions admit solutions, that the resulting gauge boundary-value problem is well-posed, or that weak solutions or bubbling limits obey the same pasting criterion. Those stronger analytic statements remain separate obligations of the dynamical GCFT sector.

Several distinct guardrails govern the constructive core. They should not be confused with physical consequences that must be derived only at later stages.

\paragraph{Linearity and resource discipline.}
\emph{Linearity} is used here in the resource-sensitive sense: declared boundary data cannot be copied or discarded implicitly \cite{Girard1987LinearLogic,Wadler1990LinearTypes}. A composition must account explicitly for where charge, flux, mode content, or other tracked resources enter and leave.

This discipline is useful for enforcing conservation bookkeeping at interfaces, but it does not by itself derive a physical conservation law, quantum no-cloning, or unitarity. Those require additional physical structure. A conservation law must be included as a constraint or invariant of the model; linearity ensures that the corresponding resource cannot silently disappear from the formal composition.

\paragraph{Totality.}
By \emph{totality} we mean that the restricted \emph{core evaluator} terminates and returns a well-defined semantic value on every well-formed core term. Schematically,
\[
\operatorname{Eval}_{\mathrm{core}}(W)
\]
must terminate and return the declared boundary object, invariant, or computable readout.

This is a property of the formal calculus, not a claim that nature is finite and not a statement that a quantum amplitude is normalized. The total fragment is the portion of the semantics for which one intends to prove compositionality, constraint preservation, and effective evaluation without importing the entire analytic burden of continuum QFT. Processes whose evaluation requires uncontrolled limits, divergent expansions, or non-total search lie outside this core until they are supplied with additional certified structure.

\paragraph{Effective evaluation of controlled holonomy.}
A continuous state space does not by itself prevent effective readout. The relevant question is whether a specified connection and path admit algorithms with certified approximation errors. The following result isolates a non-abelian fragment of the constructive core without assuming that an arbitrary Yang--Mills solution is computable.

\begin{prop}[Effective Wilson-Holonomy Readout]
\label{prop:effective-wilson-holonomy-readout}
Let $G$ be a compact matrix Lie group with a specified finite-dimensional unitary representation $\rho:G\to U(d)$. Let $\gamma:[0,1]\to M$ be a based piecewise-$C^1$ loop, and let $A$ be a connection whose pullback along $\gamma$, expressed in a computably presented trivialization along the loop with identified endpoint frames, gives
\[
K(t)=\rho_*\bigl(A_{\gamma(t)}(\dot\gamma(t))\bigr)\in\mathfrak u(d).
\]
Assume that $K$ is uniformly computable on each smooth segment, with an effective modulus of continuity and a computable uniform bound $\lVert K(t)\rVert\leq M_0$. Then, for every positive rational $\varepsilon$, a terminating algorithm produces a complex rational approximation $w_\varepsilon$ such that
\[
\left|w_\varepsilon-\operatorname{tr}\rho\!\left(\operatorname{Hol}_A(\gamma)\right)\right|<\varepsilon.
\]
The target trace is invariant under gauge transformations acting at the base point by conjugation. If a real-valued function of this trace is computable and its value is supplied with a certified positive margin from a finite readout threshold, the corresponding threshold decision is also computable.
\end{prop}

\begin{proof}
In the chosen trivialization, parallel transport solves the matrix equation $U'(t)=-K(t)U(t)$, $U(0)=I$. The ordered integral (Dyson) expansion is
\[
U(1)=I+\sum_{j=1}^{\infty}(-1)^j
\int_{0\leq t_j\leq\cdots\leq t_1\leq1}
K(t_1)\cdots K(t_j)\,dt_j\cdots dt_1.
\]
The operator norm of the tail beyond order $N$ is bounded by
\[
\sum_{j=N+1}^{\infty}\frac{M_0^j}{j!},
\]
which can be made effectively smaller than any prescribed rational tolerance. Each retained iterated integral is computable to arbitrary precision by effective uniform continuity on the finitely many smooth segments. Since $|\operatorname{tr}T|\leq d\lVert T\rVert$, the resulting approximation to $\operatorname{tr}U(1)$ has a certified error bound. A gauge transformation changes a based-loop holonomy by conjugation, leaving its trace unchanged. Finally, if the selected real readout is at distance at least $\delta>0$ from every decision threshold, an approximation with error below $\delta/2$ determines its readout class.
\end{proof}

The result is deliberately restricted: the required effective descriptions and bounds are part of the input, not consequences of bare smoothness, compactness, or gauge invariance. It proves computability of specified finite-dimensional holonomy readouts, not computability of general moduli, continuum limits, gauge-fixing operations, or nonperturbative Yang--Mills solutions. Nor does it guarantee finite-time threshold decisions when the observable may lie exactly on a readout boundary.

\paragraph{Effects and handlers.}
Processes that change the scale or presentation of a geometric computation are treated as explicit \emph{effects} rather than silently incorporated into the core semantics. Examples include coarse-graining, renormalization, stochastic or noisy coupling, controlled approximation, and changes of resolution \cite{Moggi1991Notions,PlotkinPretnar2009Handlers}.

A handler acts on a well-typed geometric history and produces another well-typed history together with a declaration of what observable information has been preserved, modified, or discarded. Thus a handler is not merely a rewrite of geometry; it is a certified transformation between semantic descriptions.

\begin{ex}[Coarse-Graining as a Handled Effect.]
\label{ex:coarse-graining-as-a-handled-effect}

Let
\[
W:\Sigma_{\mathrm{in}}\to\Sigma_{\mathrm{out}}
\]
contain microscopic helical loops
\[
\gamma_1,\ldots,\gamma_k
\]
in some interior region. A coarse-graining handler replaces this subterm by an effective history $W_{\mathrm{eff}}$ together with a certificate relating the chosen boundary readouts.

In an abelian regime this may require preservation of total phase, winding, or flux. In a non-abelian regime it may require preservation of specified class functions of holonomy, for example Wilson-loop traces. More generally, one may permit a controlled error bound
\[
d_{\mathcal O}
\left(
\operatorname{Read}(W),
\operatorname{Read}(W_{\mathrm{eff}})
\right)
\leq \varepsilon.
\]
The coarse-graining is therefore a semantics-controlled transformation rather than an arbitrary geometric simplification.
\end{ex}

\paragraph{Soundness obligations for handlers.}
To prevent the effect layer from collapsing into informal manipulation, any declared handler---RG flow, coarse-graining, noise model, or controlled approximation---must satisfy an explicit contract:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \textbf{Functoriality.}
Handling must commute with sequential composition up to the declared equivalence.
\item \textbf{Monoidality.}
Handling must respect parallel composition so that independently prepared subsystems are not coupled implicitly.
\item \textbf{Gauge and descent compatibility.}
The transformation must respect the relevant gauge/diffeomorphism equivalences and map coherent local data to coherent effective data.
\item \textbf{Observable control.}
The handler must state which readouts are preserved exactly, which are preserved only up to equivalence, and which acquire controlled error.
\item \textbf{Resource and defect accounting.}
Any creation, removal, or transfer of tracked degrees of freedom must be explicit; lost energy, charge, flux, or topological content must appear as declared residual or defect data rather than disappearing silently.
\item \textbf{Dynamical compatibility.}
If the handler is claimed to send physical histories to effective physical histories, the relation between the microscopic equation $\mathcal E$ and the effective equation $\mathcal E_{\mathrm{eff}}$ must itself be specified.
\end{enumerate}

\paragraph{Dependent types.}
Gauge, diffeomorphism, regularity, charge-sector, and interface conditions may be carried as dependent typing data \cite{MartinLof1984}. A boundary object is then admissible only together with the data or certificate required to satisfy its declared constraint structure.

The intended benefit is mechanical propagation of constraints through composition. But well-typedness is not proof that the physical theory is gauge complete or anomaly-free. The formal task is instead to prove a subject-reduction-style statement: if the input histories satisfy the declared constraints and the gluing rule is admissible, then the composite continues to satisfy them.

\paragraph{Coherence and obstruction data.}
Global consistency conditions should be represented separately from ordinary resource typing. A computation may be locally admissible yet fail globally because transition data do not descend, because a characteristic or obstruction class is nontrivial, or because a proposed quantum measure cannot be made gauge invariant.

The constructive core may therefore track explicit obstruction data and, where available, a chosen trivialization of those obstructions. What it may certify is that the \emph{declared} coherence conditions of the geometric model are satisfied.

This should not be identified with quantum anomaly cancellation. In a genuine quantum field theory, anomalies are obstructions to the consistent quantization or functorial composition of the quantum theory, and additional data may be required to cancel or absorb them \cite{Schreiber2014LinearHomotopy}. The relationship between geometric coherence obstructions and physical quantum anomalies is therefore a theorem to be earned, not a consequence of typing alone.

\paragraph{Prequantum semantics and the quantization boundary.}
The construction above is intentionally prequantum. It specifies geometric histories, their moduli, their composition, and their invariant readouts. It does not yet assign quantum amplitudes to histories.

A later quantization step, if one exists for a chosen sector, should be treated as an additional functorial construction. Schematically, the correspondence
\[
\mathfrak M(\Sigma_{\mathrm{in}})
\xleftarrow{\;s\;}
\mathfrak M(W)
\xrightarrow{\;t\;}
\mathfrak M(\Sigma_{\mathrm{out}})
\]
might be sent to a linear operation of the form
\[
\mathcal Q(W):
\mathcal H_{\Sigma_{\mathrm{in}}}
\longrightarrow
\mathcal H_{\Sigma_{\mathrm{out}}},
\]
or, in a pull--push presentation,
\[
\mathcal Q(W)
\sim
t_!\!\left(K_W\otimes s^*(-)\right),
\]
where $K_W$ contains whatever dynamical weight, action, measure, or generalized cohomological data the chosen quantization requires. This schematic form marks the additional weighting data required to pass from geometric process semantics to a quantum realization.

The separation is important. Sheafification or descent may construct globally compatible histories from local data, and evaluation may extract gauge-invariant readouts from those histories. Still, neither operation by itself supplies a quantum measure, interference law, positivity structure, or unitary evolution. These remain part of the later reconstruction problem developed in \cref{sec:from-geometric-semantics-to-quantum-field-theory}.

\paragraph{Type extensions and topology change.}
Not every enlargement of the theory should be represented as an ordinary effect. Some extensions change the class of admissible objects or morphisms themselves. New matter sectors, new classes of stable defects, different boundary categories, and genuine topology-changing processes may therefore require \emph{type extensions} rather than handlers acting inside a fixed calculus.

This distinction is particularly important for topology change \cite{AspinwallGreeneMorrison1993,
AspinwallGreeneMorrison1994}. A coarse-graining handler may rewrite one representative of a fixed semantic process, but a topology-changing history can enlarge the bordism class through which composition is defined. Such an extension must therefore specify new admissible types and morphisms together with the new gluing, coherence, and obstruction conditions they satisfy.

The same principle applies to nonperturbative sectors: they should be added only when the extended theory supplies an explicit semantic role and compatible composition law, rather than being inserted as unconstrained new histories.

\paragraph{Stated goals.} Practically, the workflow is therefore: specify typed boundary data; construct a computational geometric bordism; verify the kinematic and constraint judgments; impose the chosen dynamical law where appropriate; compose compatible regions by gluing; evaluate the total core semantics and declared readouts; and only then apply controlled handlers or type extensions when the physical problem demands them.

Our aim is a language \textit{expressive} enough to describe nontrivial gauge transport, curvature, defects, changing moduli, and eventually field-theoretic dynamics, yet \textit{restricted} enough that well-formedness, core termination, composition, descent, constraint preservation, and observational equivalence can be proved rather than assumed.

Extensions---including matter content, nonperturbative sectors, and topology change---are then added modularly as controlled effects or type extensions, together with new proof obligations as the expressive power of the theory is widened. In this sense, constructive computational gauge theory is intended to provide a semantics in which geometric processes may be calculated, composed, and certified without pretending that the full analytic and quantum theory has already been constructed.

\paragraph{Constructive and compositional precedents.}
Several established frameworks provide complementary precedents for the present programme. Constructive quantum field theory develops rigorous analytic methods for constructing field-theoretic models and recovering quantum structures from Euclidean data \cite{OsterwalderSchrader1973,OsterwalderSchrader1975,GlimmJaffe1987QuantumPhysics}. Algebraic quantum field theory instead emphasizes local observable algebras and their compatibility across spacetime regions \cite{HK64,Baez1992Algebraic}, while factorization algebras develop a complementary local-to-global organization of classical and quantum observables \cite{CG17}.

Our proposal differs from these approaches in taking admissible geometric processes, typed boundaries, transport, and composition as the initial semantic data. The objective is not to replace the analytic constructions of quantum field theory with formal syntax, but to establish a computational-geometric calculus in which well-formedness, gluing, and invariant preservation can be verified prior to any subsequent quantum reconstruction.

\paragraph{On QFT and foundational description.}
We do not dispute the empirical success of quantum field theory, nor its central role as a unifying mathematical framework in modern physics. For present purposes, however, we treat QFT not as a primitive ontology, but as a highly developed local-to-global description of continuous physical processes. Its essential structures---local fields and observables, symmetry, gauge transport, composition across regions, and controlled change of description across scales---provide a canonical template for smooth non-commutative analog computation. At the same time, in strongly coupled and nonperturbative regimes, these structures are not generally captured by a single globally transparent continuum construction; perturbation theory, regularization, renormalization, effective field theory, and lattice methods instead provide complementary presentations of the same underlying physical content.

Our proposal therefore begins one layer earlier. Rather than taking quantum fields, functional measures, or probabilistic amplitudes as primitive, we begin from a constructive geometric substrate in which local admissible operations, transport, and gluing are specified directly. Gauge-theoretic and probabilistic descriptions are then expected to arise as stable coarse-grained readouts of this underlying process. QFT is thus retained as an indispensable effective language and structural guide; the claim is only that the computational-geometric architecture it captures may admit a more primitive realization than the continuum quantum formalism itself. If successful, such a formulation could also have a practical methodological benefit in the EVT (\ref{conj:evt-hypothesis}) sense: by encoding admissibility, composition, and invariant preservation directly into the substrate, it may shift part of the burden from brute-force calculation and after-the-fact consistency checks toward verification by construction, making difficult nonperturbative and multiscale problems more \emph{tractable} for both human and machine-assisted analysis.

\paragraph{Compactness modulo gauge.} A fundamental analytic precedent for controlling geometric degeneration is Uhlenbeck compactness. For connections over a compact $n$-dimensional manifold, suitable uniform $L^p$ bounds on curvature, with $p>n/2$, yield weak subsequential compactness modulo gauge \cite{Uhlenbeck1982Connections}. The critical four-dimensional case is more delicate. Under the appropriate Yang--Mills or anti-self-duality hypotheses, sequences with bounded $L^2$ curvature energy may develop concentration at finitely many points. After suitable gauge transformations, convergence can be recovered away from these points, while the lost curvature energy and topological information must be accounted for by bubbling or ideal-connection data \cite{Sedlacek1982YangMills}.

This distinction is essential for constructive computational gauge theory. Gauge fixing does not eliminate every form of geometric degeneration, and a limiting connection alone need not retain the complete invariant content of the original sequence. In our proposed semantics, such limits motivate a handled effect that records both the surviving geometric data and any additional defect information. Preservation of specified boundary observables must then be established as a separate compatibility condition.

Compactness, however, must not be confused with computability. These theorems provide subsequential limits under analytic hypotheses; they do not generally supply algorithms for finding those limits or effective convergence rates. Constructive evaluation additionally requires computable representations, effective estimates, and certified control of the selected observables. We therefore require two distinct forms of discipline: analytic compactness to control geometric degeneration, and effectivity to make the resulting semantics computational rather than merely existential.

\noindent\paragraph{From external lattices to a helix-adapted cellular gauge calculus.} Lattice gauge theory~\cite{Oeckl2005DiscreteGaugeTheory} discretizes a continuum by assigning group elements to links and curvature data to plaquettes, with an appropriate continuum-limit problem.

By contrast, GCM lattices are of a different kind. The ``lattice'' is a geometry-adapted $1$--skeleton generated by the distinguished transport channels and holonomy loops of the helix geometry itself; nodes correspond to join interfaces, edges carry group-valued transport data, and faces carry curvature flux. Rather than imposing a mesh independently of the computational substrate, the cell structure is selected from the manifold's own geometric, group--theoretic, and topological data. The objective is then to recover spectral gaps and forbidden transitions from the intrinsic geometry rather than from an arbitrary discretization.\footnote{“It’s nice to have a framework where you can only have one Lagrangian, but it would be even nicer to have some reason that this particular algebra would inevitably appear as an answer to some question.’’ ---E. Witten~\cite{IntlCentreForTheoreticalPhysics2014Conversation}}

\begin{itemize}
\item \textbf{State space.}
A presheaf or stack of local moduli~\cite{MacLaneMoerdijk1992Sheaves} over a helix-adapted cover; descent or sheafification enforces compatibility and produces globally admissible states.

\item \textbf{Evaluation.}
The typed core evaluates declared gauge-invariant observables or computational readouts on globally compatible states. This evaluation is required to be total on the core fragment, but it is not identified with quantum-amplitude normalization.

\item \textbf{Scale change.}
Refinement and coarse-graining are explicitly handled transformations of the cover and moduli data, accompanied by certificates specifying the readouts or effective structures they preserve.
\end{itemize}

\begin{ex}[Sheafification/Evaluation on an Intrinsic Helical Chain]
\label{ex:sheafification-evaluation-on-an-intrinsic-helical-chain}

Let $X=U_1\cup U_2\cup U_3$ be a helical working region whose open sets are centered on three consecutive chosen transverse holonomy loops $\gamma_1,\gamma_2,\gamma_3$, with overlaps $U_{12}=U_1\cap U_2$ and $U_{23}=U_2\cap U_3$, and no triple overlap. Assume these opens as coming from the geometry of the GCM itself, rather than from an externally imposed cubic grid.

Let $\mathcal{M}(U)$ be the presheaf assigning to each open set $U\subseteq X$ the groupoid of $U(1)$-connections on the trivial line bundle over $U$, with gauge transformations as arrows, together with the induced Wilson-loop values on the selected loops contained in $U$.  A local section over $U_i$ is represented by a connection $A_i$ and its holonomy
\[
u_i:=\Hol_{\gamma_i}(A_i)\in U(1).
\]

The local data glue precisely when the restrictions align to gauge overlaps:
\[
A_2|_{U_{12}} = A_1|_{U_{12}} + g_{12}^{-1}dg_{12},
\qquad
A_3|_{U_{23}} = A_2|_{U_{23}} + g_{23}^{-1}dg_{23}.
\]
After descent (or stackification), the global state is a compatible glued connection with its transition data, rather than merely a triple $(u_1,u_2,u_3)$ of loop values; write
\[
A\in \Gamma(X,\mathcal{M}^{\#}).
\]

Choose a common basepoint $p$ and connecting paths $c_i:p\to p_i$ to the basepoints $p_i$ of the three loops, and form $\gamma_{\mathrm{out}}$ by concatenating the loops brought back to $p$ along these connectors.  In the abelian corridor, the functoriality of holonomy gives
\[
\Hol_{\gamma_{\mathrm{out}}}(A)=u_3u_2u_1.
\]
Thus, the intrinsic lattice calculus does not ``sum over histories'' on an external mesh; it first constructs the global section by gluing local moduli, and only then evaluates the observable.

The constructive evaluator is the gauge-invariant map
\[
\mathrm{ev}_X:\Gamma(X,\mathcal{M}^{\#})\longrightarrow U(1),
\qquad
\mathrm{ev}_X(A):=\chi\!\left(\Hol_{\gamma_{\mathrm{out}}}(A)\right),
\]
where in the simplest abelian case one may take $\chi(z)=z$, or more generally a thresholded readout to a finite alphabet.

This also exhibits the effect-handler viewpoint.  A coarse-graining handler may replace the pair $(U_1,U_2)$ by a single effective region $U_{12}$ with effective holonomy
\[
u_{12}:=u_2u_1.
\]
The rewritten term has local data $(u_{12},u_3)$, but the boundary observable is unchanged:
\[
\chi(u_3u_{12})=\chi(u_3u_2u_1).
\]
Hence, coarse-graining is not an informal simplification; it is a semantics-preserving rewrite certified by preservation of the boundary class function.

In the non-abelian lift, use forward transports $P_{c_i}$ and loop holonomies $U_i$ at $p_i$. The transported elements $\widehat U_i=P_{c_i}^{-1}U_iP_{c_i}$ all act in the fiber over $p$, giving
\[
U_{\mathrm{out}}=\widehat U_3\widehat U_2\widehat U_1,
\qquad
\mathrm{ev}_X(A)=\tr_{\rho}(\widehat U_3\widehat U_2\widehat U_1).
\]
A gauge change conjugates all three transported elements by the same basepoint transformation, leaving the trace invariant. The result generally depends on the chosen connectors and their ordering, which are therefore part of the composition data. A coarse-graining that preserves this based product preserves the indicated readout.
\end{ex}

\begin{rem}[Why Not Classical $\mathbb R$?]
\label{rem:limitations-of-exact-real-computation}

In the fluidic/gauge band, one is tempted to model directly over the classical continuum. However, unrestricted real computation (cf.~\ref{app:comparison-with-real-quantum-computation}) admits hyper–Turing power and brittle pathologies (exact tests, branch–on–sign over nonrobust inputs, oracle–like primitives). This undermines the two pillars we require: \emph{executability} (every step is effectful but total) and \emph{verifiability} (small perturbations do not change the decision class). Our constructive stance preserves smooth geometry while preventing hidden oracles.
\end{rem}

\noindent\paragraph{Geometric reals?}
We separate \emph{semantics} (smooth reasoning) from \emph{execution} (effective approximation):

\begin{enumerate}[leftmargin=*,itemsep=3pt]
\item \textbf{Computable reals} \(\mathbb{R}_{\mathrm{comp}}\). Externally, numerical data (couplings, boundary values, readouts) live as computable reals given by fast Cauchy names (or, when possible, algebraic numbers with exact arithmetic). Equality is replaced by interval refinement; separation proofs guard branching. This is the target of all executable algorithms~\cite{Weihrauch2000ComputableAnalysis}.
\item \textbf{Synthetic/smooth reals.} \(\mathbb{R}_{\mathrm{syn}}\) internally, differential reasoning uses the smooth reals of a well–adapted SDG model (Kock–Lawvere axiom~\cite{Kock2006SDG}, nilpotent \(d\varepsilon=0\)), so vector calculus and curvature remain first–class without appeal to pointwise limits.\footnote{Any well–adapted model suffices; no commitment to a specific topos is needed, but an implementation is provided in~\cref{sec:classification-of-geometric-computational-field-theories} for convenience.}
\item \textbf{A bridge.} A semantic–to–execution functor sends internal smooth expressions (curvatures, class functions on holonomy) to external names in \(\mathbb{R}_{\mathrm{comp}}\), with \emph{proof obligations} discharged by our effect handlers (for limits/coarse–graining).
\end{enumerate}

The two-level scalar semantics retains smooth continuum reasoning alongside effective computation. Parameters are measured to finite precision, and algorithms require effective representations. Thus we use rationals/algebraics/\(\mathbb{R}_{\mathrm{comp}}\) for execution, while \(\mathbb{R}_{\mathrm{syn}}\) supplies calculus internally. This pragmatic split aligns with the observation (cf.~\cite{Szudzik_2012}) that physical models do not require arbitrary reals to be \emph{expressed} or \emph{simulated}, even if smooth structure is invaluable for \emph{reasoning}.

\paragraph{Design axioms: equality, limits, and effects.}
We enforce three constraints in the core calculus:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \textbf{No exact branching on undecidable predicates.} Tests are certified by separation bounds (or deferred as obligations).
\item \textbf{Limits are effects.} Completion, closure, and renormalization are algebraic effects with handlers that carry witnesses of convergence/stability.
\item \textbf{Gauge invariants only.} Readouts are class functions of holonomy (e.g.\ traces), ensuring stability under small perturbations and gauge changes.
\end{itemize}

\begin{rem}[Effective Computability of Continuum Quantities]
\label{rem:disclaimers-on-classical-qft}
Our setting concerns analog geometrodynamics on a noncompact configuration space. Gaps (i.e., mixing rates, spectral edges of transfer generators) are typically defined by nested \(\sup/\inf\) over unbounded domains. In general, these constants need not be uniformly computable from the defining data. We therefore (a) state results in terms of \emph{semi–decidable} or \emph{effectively approximable} quantities, or (b) confine genuinely noncomputable constants to effectful interfaces outside the core (they cannot influence totality/normalization proofs). The present model cannot resolve the Clay Yang--Mills existence and mass-gap problem~\cite{JaffeWitten2000YangMillsProblem}, which requires a rigorous construction of four-dimensional \emph{quantum} Yang--Mills theory and proof of a positive mass gap.
\end{rem}

\paragraph{Analytic obligations and intended advantage.}
A viable constructive realization must still establish the relevant Yang--Mills PDE results---including existence and regularity of admissible solutions, gauge fixing, a priori energy and curvature estimates, boundary compatibility, compactness modulo gauge, and control of bubbling or defect formation---together with stability and convergence under refinement.  The proposed advantage is instead organizational.  Rather than attacking the continuum theory as a single global configuration-space problem, GCFT decomposes it into typed local histories with explicit boundary data, gauge equivalences, and gluing laws, so that one may seek estimates and compactness statements that are stable under composition and propagate from local regions to larger histories.  In this sense, the analytic task substantially differs from the standard Yang--Mills mass-gap problem: the Clay problem asks directly for the construction of a nontrivial four-dimensional quantum Yang--Mills theory with a positive mass gap, whereas the computational program inserts an intermediate regulated and compositional layer and asks whether the required continuum and spectral estimates can be assembled from uniformly controlled local data.  If this decomposition fails to simplify or localize the necessary estimates, then the constructive apparatus supplies only a reorganization of the problem rather than a shortcut to its solution.

\paragraph{On finite information and intuitionist physics.}
We concur with the operational point that experimental data carry finite information, and that uncountable precision should not be a primitive of algorithms, as brought up by~\cite{Gisin_2019}. Where we differ is methodological: we retain a smooth internal semantics (\(\mathbb{R}_{\mathrm{syn}}\)) to keep geometry local and functorial, while ensuring that \emph{every} externally visible quantity is realized in \(\mathbb{R}_{\mathrm{comp}}\) with certified error control. Thus, the continuum remains a modeling tool; computation proceeds on effectively presentable numbers.

Choosing a constructive base allows us to retain the familiar analytic language where needed while ensuring that each step of the formalism remains executable. The framework developed here treats physical dynamics as smooth, often chiral/transcendental flow, while treating topology and quantization as mechanisms of coarse-graining that project this flow onto the discrete structures accessible to observation. In this sense, the continuum substrate and the discrete emergent layer are not competitors but complementary levels of description. What we call ``physical computation'' is the geometric process that occurs at their interface, with the joint constraints on its behavior and certification being the subject of the EVT Hypothesis (\ref{conj:evt-hypothesis}). Nothing in the present approach depends on sub-Planckian assumptions, nor do we take uncountable structure as primitive in the dynamics. We hope that the fully constructive classification outlined in \cref{sec:classification-of-geometric-computational-field-theories} provides a more precise setting in which longstanding questions, including those surrounding Yang--Mills, can be reformulated and studied. A high-level road map of open construction and analytic problems toward the Yang--Mills mass gap in computational gauge theory is outlined below:
\begin{enumerate}
    \item \textbf{Define computational semantics for gauge theory.}
Define a typed, resource-sensitive, total-core, effect-controlled calculus whose types encode boundary/interface data (3-geometries with gauge labels) and whose terms encode computational geometric bordisms (4-dimensional histories composed by gluing).

    \item \textbf{Build computable geometric bundles.}
Give the calculus a denotational semantics in terms of computably presented bundles, connections, parallel transport, and their gauge moduli, formulated in a constructive/synthetic differential setting where appropriate. This preserves the differential structure while requiring effective evaluation on the designated constructive core.

    \item \textbf{Assess the scaling limit to continuum Yang--Mills.}
Prove that families of regulated computational models approximate continuum Yang--Mills in a controlled scaling limit. Concretely, a ``differential computational jet calculus'' would provide local error bounds under refinement, while the corresponding gauge-invariant observables---including Wilson loops and, after the appropriate quantum reconstruction, correlation functions---must converge to those of continuum Yang--Mills (see~\cref{app:higher-dimensional-algebra}).

    \item \textbf{Prove the gap and its stability.}
Establish a spectral gap (a uniform lower bound on excitation energies) for the constructive model using the required energy estimates, compactness modulo gauge, and spectral analysis; then show that this lower bound survives the scaling limit, yielding a continuum mass gap. Here, the constructive setting aims to organize the global problem through local-to-global invariants, admissible gluing, and certified control of the regulated models, without replacing the analytic compactness and continuum estimates required by Yang--Mills theory.
\end{enumerate}

\paragraph{Geometric interpretation of the Yang--Mills mass gap.}
The Yang--Mills mass-gap problem poses a particularly sharp test. For a four-dimensional quantum Yang--Mills theory with a compact simple gauge group, the question is whether the physical Hamiltonian possesses a strictly positive spectral gap above its vacuum:
\[
\Delta_{\mathrm{YM}}
:=
\inf\bigl(
\operatorname{spec}(H_{\mathrm{phys}})
\setminus\{E_0\}
\bigr)-E_0
>0.
\]
The gap concerns the energy spectrum of gauge-invariant physical excitations, not a discrete separation between geometric configurations, topological sectors, or computational readout values. Classical connections may vary continuously without implying the existence of arbitrarily low-energy physical particles.

From the perspective of GCFT, the problem is therefore to explain how continuous, non-abelian geometric dynamics can produce a positive minimum excitation energy after the relevant gauge constraints and physical reconstruction have been imposed. The underlying connection admits continuously varying curvature and holonomy, but the spectrum of admissible physical excitations need not inherit this continuity down to zero energy. Under appropriate spectral assumptions, a positive gap is reflected in exponential decay of connected Euclidean correlation functions of suitable gauge-invariant observables, with a finite correlation length set by the lightest physical excitation.

Such behavior cannot be inferred from noncommuting holonomy or geometric closure alone. A genuine derivation must recover the relevant nonperturbative dynamics, the generation of a physical mass scale, and a positive-energy spectrum in the continuum and infinite-volume limits. This motivates a program in which the spectrum and correlations of physical excitations are reconstructed from admissible geometric histories, rather than postulated as primitive properties of an abstract field operator.
\section{Geometric Computational Field Theory }\label{sec:geometric-computational-field-theory}

The constructive calculus developed above is formulated at the level of typed geometric histories, gluing operations, and gauge-invariant readouts. To connect this formal architecture with familiar physical spacetime, however, one must explain how its Euclidean computational presentation relates to causal evolution, metric structure, and the effective Lorentzian theories used in physics. Our constructions are not introduced as an additional fundamental ontology, but as controlled presentations of the same underlying gauge computation to show how Lorentzian spacetime, gravitational response, and particle-like excitations may emerge as effective semantics of a deeper Euclidean geometric process.

\subsection{Euclidean Gauge Computation and Emergent Spacetime}\label{sec:euclidean-gauge-computation-and-emergent-spacetime}

\paragraph{Euclideanization and clocking.}
The physical Yang--Mills mass gap concerns a relativistic quantum field theory on Minkowski spacetime $\mathbb{R}^{1,3}$, whereas our constructive model is formulated on a \emph{Euclidean} 4-manifold. The problem of time in canonical quantum gravity is well known: the Hamiltonian constraint obstructs the identification of an external evolution parameter with physical time, leading in the Wheeler--DeWitt formalism to a seemingly ``frozen'' global state~\cite{isham1992canonicalquantumgravityproblem}. We do not attempt to resolve this problem here. Rather, GCT distinguishes mathematical parameters used to organize admissible geometric histories from physical time defined relationally through internal clocking and observable correlations.

The fourth Euclidean coordinate supplies an additional geometric direction for separating the intersecting canonical Type-2 profiles while retaining their oriented three-dimensional carrier data without identifying that direction with Lorentzian time or imposing a preferred temporal foliation. Formally, suitable analytic field-theoretic descriptions are related by Wick rotation $t\mapsto -i\tau$. The reflection and translation direction $\tau$ used for Euclidean reconstruction belongs to the effective field-theoretic presentation, and need not coincide with the fourth embedding coordinate of an individual helical configuration.

Operationally, pulses and flow propagation organize geometric evaluations, while stable recurrent subsystems may furnish internal clocks through their phases and correlated readouts. Lorentzian observables are recovered, where the necessary reconstruction conditions hold, from Euclidean correlation functions satisfying the Osterwalder--Schrader axioms, including reflection positivity and the growth hypotheses of the corrected reconstruction theorem~\cite{OsterwalderSchrader1973,OsterwalderSchrader1975}. In our calculus, ``Wick rotation'' is a controlled effect: analytic continuation of suitable classical data and quantum reconstruction from admissible Euclidean correlation functions are distinct operations. Euclidean evaluation (including existence and compactness questions for classical histories) does not by itself provide the quantum correlation functions required for reconstruction. In the flat effective regime, the reflection structure and Euclidean covariance required by reconstruction must be supplied at the level of the observable theory; for more general backgrounds the requisite time-reflection and evolution structures must be specified separately. This retains the computational advantages of a 4D Euclidean setting while providing a conditional route to physical predictions in $\mathbb{R}^{1,3}$, without presupposing a universal background clock.

In a reconstructed flat-spacetime regime, the effective theory must admit Poincar\'e covariance, with the connected spacetime symmetry group
\[
\mathcal P_{+}^{\uparrow}
=\mathbb R^{1,3}\rtimes SO^{+}(1,3),
\]
and its universal cover
\[
\widetilde{\mathcal P}_{+}^{\uparrow}
=\mathbb R^{1,3}\rtimes SL(2,\mathbb C)
\]
for the action on spinorial sectors. In particular, the Euclidean spin group $\operatorname{Spin}(4)\cong SU(2)\times SU(2)$ must be distinguished from the connected Lorentzian spin group $\operatorname{Spin}^{+}(1,3)\cong SL(2,\mathbb C)$. These symmetries are reconstruction requirements, not additional primitive symmetries of the substrate or predictions of microscopic Lorentz violation. On a general curved effective spacetime, the corresponding requirement is local Lorentz covariance of the orthonormal-frame description, rather than global Poincar\'e symmetry.

\paragraph{Euclidean gravity.} The Euclidean computational substrate should not be confused with a functional integral over arbitrary Riemannian metrics. The latter encounters the well-known conformal-factor problem: the Euclidean Einstein--Hilbert action is unbounded below under unrestricted conformal variations~\cite{GibbonsHawkingPerry1978}. In GCFT the metric is an emergent datum; whether the effective geometric measure or admissibility conditions control this instability remains a separate question. Positivity of a substrate evaluator is not itself positivity of the effective gravitational action.

\paragraph{The landscape of twistor theory.} If spacetime is to emerge from a more primitive geometric structure, it is natural to ask to what extent its conformal and metric properties can be reconstructed from alternative geometric data. Twistor theory, originating in the work of Penrose and collaborators~\cite{PenroseMacCallum1973Twistor}, provides a particularly striking precedent. Rather than taking spacetime points as primitive, the twistor construction represents them through incidence relations in a complex geometric space. In the flat Lorentzian setting, the relevant conformal spin group is $\mathrm{Spin}^{+}(2,4)\cong SU(2,2)$.

The nonlinear graviton correspondence permits the local reconstruction of anti-self-dual complex conformal geometry from a family of rational curves
\[
L_x\cong\mathbb{CP}^{1},
\qquad
N_{L_x/Z}\cong\mathcal{O}(1)\oplus\mathcal{O}(1),
\]
in a complex three-dimensional twistor space $Z$ \cite{AtiyahDunajskiMason2017Twistor}. Spacetime points correspond to members of this family, while their conformal incidence relations are encoded by intersections of the corresponding curves. Appropriate reality conditions are required to recover a real geometry, and additional structure is needed to select a metric within the conformal class.

The reconstruction extends to field-theoretic data: the Penrose transform relates sheaf cohomology to solutions of linear massless field equations, while the Ward correspondence relates suitably constrained holomorphic bundles to (anti-)self-dual Yang--Mills connections \cite{Ward1977Twistor}. The significance for GCFT is that spacetime geometry and gauge fields need not be reconstructed by treating their conventional local variables as primitive. One may instead seek a geometric presentation in which their emergence follows from incidence, compatibility, and global reconstruction conditions.

Finally, the relationship between geometric, gauge-theoretic, and categorical presentations finds a particularly rich expression in the geometric Langlands program (cf.~\cite{kapustin2007electricmagneticdualitygeometriclanglands}). Here, dualities between gauge theories reveal mathematical structures that may be obscured in any single presentation of the underlying theory. Similar considerations motivate twistor approaches to scattering amplitudes; see, e.g., the mathematical discussion in \cite{woit2022notestwistormathbfp1}. From the perspective of GCT, these developments suggest that the computational content of a physical theory need not be tied to a privileged geometric or algebraic presentation. We propose to interpret such dualities as equivalences of computational presentations wherever the relevant observables, boundary data, and compositional structures can be shown to correspond. While the present work does not establish such correspondences, it motivates the broader principle that physical computation should respect these categorical re-factorizations.

The computational significance of cohomology lies in its capacity to reorganize local analytic data into global geometric information, exposing compatibility conditions and obstructions that may be less accessible in a direct differential formulation. Neither this cohomological reformulation nor the introduction of continuous complex geometry, however, establishes general algorithmic verifiability or licenses physical hypercomputation. Finite-information constraints~\cite{Bousso2002} remain relevant to the physical realization of such computations.

\paragraph{Calabi--Yau geometry and canonical metrics.} A separate reconstruction problem concerns the emergence of metric structure from geometric and topological constraints. Calabi--Yau geometry provides a distinguished example in which the existence of a metric is governed by global geometric data. On a compact K\"ahler manifold with $c_1(X)=0$ in real cohomology, Yau's theorem \cite{yau1978ricci} establishes the existence of a unique Ricci-flat K\"ahler metric in each K\"ahler class.

For a Calabi--Yau $n$-fold with holomorphically trivial
canonical bundle, the resulting metric has restricted
geometric transport characterized by
\[
\operatorname{Hol}(g)\subseteq SU(n)\subset U(n),
\]
with equality in the first inclusion when the holonomy
does not reduce further. In complex dimension three,
full $SU(3)$ holonomy provides a particularly important
example of non-abelian transport subject to strong
geometric constraints. The reduction of holonomy preserves
both the K\"ahler form and a parallel holomorphic volume
form, illustrating how additional invariant structure
may arise without abelianizing the underlying transport.
The relevance to GCFT lies in the possibility of characterizing a metric through the structures and constraints it must satisfy, rather than prescribing its local coefficients independently. If an appropriate complex or K\"ahler structure can be established on a space of geometric computational configurations, one may ask whether its admissibility conditions determine a distinguished metric or family of metrics.

An analogous existence problem arises in gauge theory. The Donaldson--Uhlenbeck--Yau correspondence relates slope-polystable holomorphic vector bundles on compact K\"ahler manifolds to Hermitian Yang--Mills connections \cite{Donaldson1985StableBundles,UhlenbeckYau1986HYM}, satisfying
\[
F_A^{0,2}=0,
\qquad
i\Lambda_\omega F_A
=\lambda\,\mathrm{id}_E.
\]
Here, a condition of stability on the holomorphic bundle determines the existence of a solution to a nonlinear differential equation. Such correspondences are particularly relevant to constructive computational gauge theory, where the existence of admissible geometric histories may depend upon global compatibility and stability conditions.

The associated moduli problems also admit powerful cohomological descriptions through Hodge theory, intersection pairings, and period maps. Degenerations of Calabi--Yau moduli can produce nontrivial monodromy, including Picard--Lefschetz transformations \cite{CandelasEtAl1991}, illustrating that the global geometry of a family can retain information not apparent in any individual local presentation. Related extensions beyond the K\"ahler setting involve torsion and geometric flows~\cite{picard2019calabi}.

Although these structures are familiar from string theory, their relevance here is independent of string compactification. Neither Ricci-flatness nor special holonomy implies abelian gauge dynamics or general integrability. Rather, Calabi--Yau geometry motivates the search for canonical geometric structures on constrained computational moduli, whose existence and physical significance remain to be established.

\paragraph{Hyperk\"ahler geometry and protected gauge moduli.} The preceding reconstruction problems intersect naturally in hyperk\"ahler geometry. A hyperk\"ahler manifold $(\mathcal{M},g,I,J,K)$ carries three covariantly constant complex structures satisfying the quaternionic relations
\[
I^2=J^2=K^2=IJK=-1,
\]
with corresponding K\"ahler forms
\[
\omega_I=g(I\cdot,\cdot),\qquad
\omega_J=g(J\cdot,\cdot),\qquad
\omega_K=g(K\cdot,\cdot).
\]
Its Ricci-flat metric is compatible with a $\mathbb{CP}^{1}$-family of complex structures,
\[
I_{\mathbf{a}}=aI+bJ+cK,
\qquad a^2+b^2+c^2=1,
\]
whose holomorphic symplectic data are assembled by the associated twistor space.

Under suitable geometric and analytic hypotheses, moduli spaces of anti-self-dual instantons, monopoles, and solutions of Hitchin's equations admit hyperk\"ahler quotient descriptions \cite{HKLR87,Hitchin87SelfDuality},
\[
\mathcal{M}
=
\boldsymbol{\mu}^{-1}(0)/\mathcal{G},
\qquad
\boldsymbol{\mu}=(\mu_I,\mu_J,\mu_K).
\]
The moment-map equations impose the gauge-theoretic constraints, while division by $\mathcal{G}$ implements gauge equivalence. For Hitchin systems, the resulting moduli space additionally admits an algebraically completely integrable fibration, reorganizing non-abelian gauge data through spectral curves and commuting Hamiltonians~\cite{Hitchin87StableBundles}.

This suggests a direction for the geometric reconstruction program of GCFT: metric structure may arise on a constrained quotient of admissible configurations, provided the unreduced configuration space carries the structures necessary for such a reduction. The resulting geometry would describe deformations and, with an appropriate dynamical law, effective motion within the moduli space.

In protected supersymmetric sectors, BPS and wall-crossing data may further determine corrections to a semiflat approximation through the twistor reconstruction of hyperk\"ahler metrics \cite{GMN10WallCrossing,GMN13HitchinWKB}. ADHM-, Nahm-, and Hitchin-type constructions therefore provide natural benchmarks for the development of the GCFT evaluator, particularly where non-abelian gauge dynamics admit finite-dimensional moduli descriptions.

\begin{table}[ht]
\centering
\caption{Classification of computational regimes by data type and algebraic structure}
\label{tab:computational-regime-data-types}
\begin{tabular}{|p{5.5cm}|p{4.5cm}|p{4.5cm}|}
\hline
\textbf{Symmetry Regime} & \textbf{Algebraic Structures} & \textbf{Data Types} \\
\hline
Discrete / symbolic (finite cyclic $C_n$) & Finite rings/Boolean algebras & Bits, \textit{n}-its \\
\hline
Analog abelian ($U(1)$) & Real/complex fields, Lie algebra $\mathfrak{u}(1)$ & Circle phases, amplitudes \\
\hline
Analog non-abelian (($SU(2)$, $SU(3)$); gauge group actions) & Principal bundles, moduli spaces, $\infty$-groupoids; (co)homology operations & Global classes (characteristic classes/Chern, Floer/Donaldson-type) \\
\hline
\end{tabular}
\end{table}

\paragraph{Interactions of regimes within emergent gauge behavior.}
The presentations of the discrete and abelian regimes in~\cref{sec:geometrically-computable-manifolds} and \ref{sec:abelian-gauge-dynamics-and-phase-geometry} are intentionally given at the level of their \emph{readouts}---selected computational presentations that isolate the symbolic ($C_n$) and commutative ($U(1)$) components of the substrate. In the full interaction picture, where non-abelian transport and defect/gluing data are active, the resulting dynamics are \emph{not} adequately described by a standalone $C_n/U(1)$-valued cellular automaton. For expository purposes, we can collapse the final four-regime classification of~\cref{sec:classification-of-geometric-computational-field-theories} into the three-band summary of~\cref{tab:computational-regime-data-types}, and then indicate how emergent gauge behavior may reorganize the lower readouts.

\paragraph{Regimes as readouts of a single substrate.}
Table \ref{tab:computational-regime-data-types} should not be read as a list of unrelated theories, but as a collection of possible computational presentations of an underlying geometric substrate. Let $\mathcal S$ denote the space of substrate states (helical geometry, joins/defects, and transport data). On appropriate admissible sectors $\mathcal D_i\subseteq\mathcal S$, we may consider the decoding maps
\[
\pi_{C_n}:\mathcal D_{C_n}\to\mathcal S_{C_n},\qquad
\pi_{U(1)}:\mathcal D_{U(1)}\to\mathcal S_{U(1)},\qquad
\pi_{\mathrm{gauge}}:\mathcal D_{\mathrm{gauge}}\to\mathcal S_{\mathrm{gauge}}.
\]
The symbolic presentation retains local discrete degrees of freedom, the quasi--fluidic presentation retains commutative phase and flux data, and the gauge presentation retains the relevant non-abelian transport and defect/gluing structure. These reductions need not form a nested hierarchy or be defined on every admissible gauge configuration. In particular, the recovery of an abelian transport sector may require a reduction of structure group or a restriction to compatible commuting channels. Where the reductions preserve composition and admit consistent induced dynamics, the lower regimes survive as computational \emph{shadows} of the fuller geometric description.

\paragraph{Gauge back-reacts on lower readouts.}
Once non-abelian transport is active, the lower readouts may exhibit three systematic features: (a) \emph{sectorization} by global topological labels (bundle/defect classes); (b) \emph{twisting} of coefficients (fields become sections of associated bundles/local systems); (c) \emph{center/trace observables} (the surviving abelian data is typically class-function data of holonomy). Cohomology furnishes descriptions of invariant data, topological sectors, and global obstructions, while its variation over moduli may additionally encode monodromy and wall-crossing phenomena. The computational utility of these descriptions depends on the geometric constraints, admissible dynamics, and observables of the chosen sector, rather than on a fixed hierarchy of computational regimes.

\begin{ex}[A Three-band Toy Model on $T^3$: Abelian Ledger Twisted Gauge Readout]
\label{ex:three-band-torus-model}
This example makes explicit how a non-abelian gauge regime induces (a) sector labels, (b) twisted coefficients, and (c) trace/center observables in the lower abelian/quasi-fluidic readouts.

\noindent\textbf{Base.}
Let $X=T^3=\mathbb{R}^3/\mathbb{Z}^3$ with coordinates $x_1,x_2,x_3\in \mathbb{R}/\mathbb{Z}$. Then
\[
H^1(T^3;\mathbb{Z})\cong \mathbb{Z}^3,\qquad
H^2(T^3;\mathbb{Z})\cong \mathbb{Z}^3,\qquad
H^2(T^3;\mathbb{Z}_2)\cong (\mathbb{Z}_2)^3.
\]

\noindent\textbf{Band A: $U(1)$ ledger (commutative transport).}
For the selected constant-curvature reference connections on line bundles $L\to T^3$ and their flat shifts, the $U(1)$ ledger records topological flux and flat holonomy data:
\begin{enumerate}\itemsep2pt
\item \emph{Flux ledger ($H^2$).} The Chern class $c_1(L)\in H^2(T^3;\mathbb{Z})\cong \mathbb{Z}^3$
may be represented by an integral curvature form
\[
\frac{F}{2\pi}
=
n_1\, dx_2\wedge dx_3 \;+\; n_2\, dx_3\wedge dx_1 \;+\; n_3\, dx_1\wedge dx_2,
\qquad n_i\in\mathbb{Z},
\]
so $(n_1,n_2,n_3)$ is a literal cohomological ``ledger'' of $U(1)$ fluxes.
\item \emph{Holonomy ledger ($H^1$).} A flat connection may be written
\[
A_0 = 2\pi(\alpha_1\,dx_1+\alpha_2\,dx_2+\alpha_3\,dx_3),\qquad \alpha_i\in \mathbb{R}/\mathbb{Z},
\]
with holonomies around the coordinate 1-cycles $\gamma_i$ given by
\[
\mathrm{Hol}_{A_0}(\gamma_i)=e^{2\pi i \alpha_i}\in U(1).
\]
Thus, the abelian/quasi-fluidic readout is linear: integers in $H^2$ plus phases in $H^1(-;\mathbb{R}/\mathbb{Z})$.
\end{enumerate}

\noindent\textbf{Band B: Flat $SU(2)$ gauge moduli (commuting holonomy sector).}
A flat $SU(2)$-connection on $T^3$ is equivalent to a representation
\[
\rho:\pi_1(T^3)=\mathbb{Z}^3 \longrightarrow SU(2),
\]
i.e.\ a commuting triple
\[
(g_1,g_2,g_3)\in SU(2)^3
\]
modulo simultaneous conjugation.  Since commuting elements in $SU(2)$ lie in a common maximal torus $T\cong S^1$, any such triple may be simultaneously conjugated to
\[
g_i =
\begin{pmatrix}
e^{i\theta_i} & 0\\
0 & e^{-i\theta_i}
\end{pmatrix},
\qquad
\theta_i\in \mathbb{R}/2\pi\mathbb{Z}.
\]
The residual conjugation preserving the maximal torus is the Weyl group
\[
W=N(T)/T\cong \mathbb{Z}_2,
\]
which acts diagonally by simultaneous inversion,
\[
(\theta_1,\theta_2,\theta_3)
\longmapsto
(-\theta_1,-\theta_2,-\theta_3).
\]
Hence the coarse flat moduli space is
\[
\mathcal{M}_{\mathrm{flat}}(T^3,SU(2))
\;\cong\;
\mathrm{Hom}(\mathbb{Z}^3,SU(2))/SU(2)
\;\cong\;
T^3/W,
\]
where $W$ acts by simultaneous inversion.  Equivalently,
\[
\mathcal{M}_{\mathrm{flat}}(T^3,SU(2))
\;\cong\;
(S^1)^3/\bigl((z_1,z_2,z_3)\sim(z_1^{-1},z_2^{-1},z_3^{-1})\bigr).
\]
The important point is that the Weyl action is simultaneous: one does not independently identify each $\theta_i$ with $-\theta_i$, since gauge equivalence acts by a single simultaneous conjugation of the whole representation $\rho$.

This immediately exhibits two of the three claimed effects:

\begin{enumerate}\itemsep2pt
\item[\textbf{(c)}] \textbf{Trace/character observables.}
Gauge-invariant observables factor through simultaneous conjugacy classes, and hence through class functions of the holonomies.  For the coordinate generators one obtains
\[
\mathrm{tr}(g_i)=e^{i\theta_i}+e^{-i\theta_i}=2\cos(\theta_i).
\]
More generally, traces of words in the commuting holonomies, such as
\[
\mathrm{tr}(g_i g_j)=2\cos(\theta_i+\theta_j),
\]
define gauge-invariant class functions on the simultaneous conjugacy class.  Thus the ``abelian shadow'' of non-abelian transport is not the raw holonomy matrix, but character/class-function data extracted from holonomy.

\item[\textbf{(b)}] \textbf{Twisted coefficients.}
Fixing $\rho$, infinitesimal deformations of the flat connection are governed by cohomology with \emph{twisted} coefficients.  At a regular point of the flat moduli space, the reduced tangent directions are captured by
\[
T_{[\rho]}\mathcal{M}_{\mathrm{flat}}
\;\cong\;
H^1\bigl(T^3;\mathrm{ad}_\rho\bigr),
\]
where $\mathrm{ad}_\rho$ is the local system with fiber $\mathfrak{su}(2)$ and monodromy
\[
\mathrm{Ad}\circ\rho:\pi_1(T^3)\longrightarrow \mathrm{Aut}(\mathfrak{su}(2)).
\]
For a generic diagonal triple, the adjoint local system splits as
\[
\mathrm{ad}_\rho
\;\cong\;
\underline{\mathbb{R}}\cdot\sigma_3
\;\oplus\;
\mathcal{L}_{2\theta},
\]
where $\underline{\mathbb{R}}\cdot\sigma_3$ is the trivial rank-$1$ Cartan subsystem and $\mathcal{L}_{2\theta}$ is the real rank-$2$ local system on which the coordinate loops act by rotation through angles $2\theta_i$.  For generic holonomy, the rotating summand contributes no degree-$1$ cohomology, so one obtains
\[
H^1(T^3;\mathrm{ad}_\rho)
\;\cong\;
H^1(T^3;\mathbb{R})
\;\cong\;
\mathbb{R}^3.
\]
At a central triple the adjoint action is trivial, so $H^1(T^3;\mathrm{ad}_\rho)\cong\mathbb R^9$ instead. Thus the surviving linear behavior at generic holonomy is not ordinary untwisted cohomology from the outset; it is the Cartan component that remains after accounting for twisting by the background holonomy.
\end{enumerate}

\noindent\textbf{Band C: sector labels via $SO(3)$ and $w_2$.}
On $T^3$, every $SU(2)$-bundle is topologically trivial, so bundle-class sectorization is muted at the simply-connected level. Passing to the adjoint form $SO(3)\cong SU(2)/\{\pm I\}$ restores genuine topological sectors: principal $SO(3)$-bundles are classified by
\[
w_2(P)\in H^2(T^3;\mathbb{Z}_2)\cong (\mathbb{Z}_2)^3.
\]
Thus, the same $H^2$-type bookkeeping that served as an abelian ``flux ledger'' becomes, in the emergent gauge regime, a discrete \emph{sector label} (a lifting obstruction for holonomy data), i.e., \ cohomology functions as governance rather than ledger~\cite{van_Baal_1996}.

\noindent\textbf{Interpretation.}
This toy model distinguishes abelian ledgers from gauge-reduced moduli and global sector data. Band B has a non-abelian structure group, but commuting realized holonomies, since $\pi_1(T^3)$ is abelian; it does not exhibit noncommuting execution. Its Weyl quotient and twisted coefficient system nevertheless illustrate the structure retained after gauge reduction. Band C exhibits a further topological sector label. A genuinely order-sensitive transport example requires noncommuting realized holonomies, as in~\cref{prop:non-abelian-holonomy-from-independent-helical-rotation}.
\end{ex}

\paragraph{Diffeomorphism invariance and the forced move to moduli invariants.}
In the gauge regime, the relevant redundancy may extend beyond a compact structure group $G$ acting on fibers to include diffeomorphisms of the base and their induced actions on bundles and connections. The resulting gauge--diffeomorphism groupoid is generated by admissible bundle gauge transformations and those diffeomorphisms of $M$ that preserve, or compatibly transport, the designated geometric, boundary, and computational data as observational redundancies. Once computation is required to be invariant under these equivalences, its intrinsic readouts must descend to the corresponding moduli objects. This is precisely the setting in which Floer/Donaldson-type constructions become natural~\cite{Floer1988Morse, Donaldson1983GaugeTheory}, providing mechanisms for extracting deformation-stable information from suitable gauge-theoretic moduli spaces.

\paragraph{Index theory and Seiberg--Witten benchmarks.}
Index theory provides a standard mechanism by which analytic field data acquire stable topological content. For a suitable elliptic Dirac-type operator \(D\), the Atiyah--Singer theorem identifies its analytic index with a topological expression,
\[
\operatorname{ind}(D)
=
\dim\ker D-\dim\operatorname{coker}D
=
\operatorname{ind}_{\mathrm{top}}(D)
\]
\cite{Atiyah1963Index}. Spectral flow of a family of self-adjoint Dirac-type operators is likewise related to an index on an associated higher-dimensional operator. In gauge theory, the same index-theoretic machinery enters the analysis of zero modes and perturbative anomaly data.

For GCFT, these results should be regarded as reconstruction benchmarks rather than consequences of the present type system. A constructive evaluator may record boundary conditions, admissible gluing, conserved charges, and obstruction classes, but agreement with continuum field theory requires that the resulting compositional semantics reproduce the relevant index data when a Dirac operator or corresponding elliptic complex is present. In particular, anomaly coefficients or zero-mode counts should not be regarded as guaranteed merely by typing; they constitute invariant data that a successful continuum reconstruction must preserve.

The Seiberg--Witten equations provide a complementary four-dimensional benchmark~\cite{Seiberg1994Monopoles}. They couple a \(U(1)\) connection on a determinant line bundle to a spinor and, after quotienting by gauge and imposing the appropriate analytic hypotheses, give rise to moduli spaces from which smooth four-manifold invariants may be extracted. Their significance here is structural: a nonlinear gauge-theoretic PDE can admit a priori estimates, compactness properties, finite-dimensional moduli after elliptic reduction, and deformation-stable invariant output.

Seiberg--Witten theory thus supplies a benchmark for the analytic compression that a future GCFT reconstruction would need to reproduce:
\[
\text{field equations}
\longrightarrow
\text{gauge quotient}
\longrightarrow
\text{controlled moduli space}
\longrightarrow
\text{invariant readout}.
\]
A mature constructive gauge theory should therefore be judged in part by whether its geometric and compositional data can recover comparable index, compactness, and moduli-theoretic structures in regimes where the corresponding continuum theory is known.

\noindent\paragraph{Effective geometric layers.}
Geometric computation begins from a pre-metric configuration space, with propagation and readout structures supplying the first effective spacetime data.  In particular, causal and optical behavior may be organized by an effective constitutive tensor $\chi$; in near-equilibrium regimes, $\chi$ may become metric-induced, $\chi=\chi[g]$, thereby recovering Lorentzian geometry in the sense of pre-metric and constructive approaches to electromagnetism and gravity ~\cite{schuller2020constructivegravity}.  Once this Lorentzian regime is available, quantum fields and observers should be interpreted with the usual curved-spacetime discipline: local observable algebras, admissible states, and horizon effects are part of the effective semantics rather than external additions~\cite{wald1995qftcurved}.

At still larger scales, gravitational dynamics are expected to appear as thermodynamic relations among the coarse-grained degrees of freedom of the substrate.  This is consonant with Jacobson's derivation of the Einstein equation as an equation of state~\cite{Jacobson_1995}, and with Padmanabhan's broader emergent-gravity program, in which the horizon or spacetime degrees of freedom satisfy thermodynamic/equipartition relations~\cite{PADMANABHAN_2010}.  Thus Schuller, Wald, Jacobson, and Padmanabhan occupy distinct effective layers: propagation selects causal structure, local quantum observables live on the recovered Lorentzian background, and coarse-grained horizon thermodynamics supply the macroscopic gravitational equation of state.

Effective field theory is therefore understood as an emergent description, valid only within an appropriate coarse-grained regime. We do not assume a priori that the effective dynamics are Markovian or that infrared and ultraviolet degrees of freedom admit a clean separation. The scale dependence of non-abelian gauge interactions, exemplified by asymptotic freedom~\cite{GrossWilczek1973Ultraviolet}, underscores the importance of understanding the strongly coupled sector before attempting a complete reconstruction of macroscopic gravitational phenomena. Accordingly, we regard nonperturbative gauge dynamics as an intermediate problem in the emergence of spacetime thermodynamics and black-hole observables, whose detailed treatment is deferred to future work.\footnote{This caution is informed in part by~\cite{barandes2023stochasticquantumcorrespondence}, which develops the role of non-Markovian, indivisible stochastic dynamics in a stochastic reconstruction of quantum phenomena.}

\paragraph{Status of gravitons.}
Gravity is not quantized at the metric level in the present construction: we neither postulate a fundamental path integral over Lorentzian metrics nor take the metric itself to be a microscopic Yang--Mills-type field. Instead, a gravitational sector can arise only after coarse-graining produces an effective Lorentzian metric $g_{\mu\nu}$ together with a suitable long-wavelength action. If, in an appropriate regime, this effective action contains the Einstein--Hilbert term,
\[
S_{\mathrm{eff}}[g]
=
\frac{1}{16\pi G_{\mathrm{eff}}}
\int_M d^4x\,\sqrt{-g}\,
\bigl(R-2\Lambda_{\mathrm{eff}}\bigr)
+
S_{\mathrm{higher}}[g],
\]
then small fluctuations about a background solution,
\[
g_{\mu\nu}
=
\bar g_{\mu\nu}
+
h_{\mu\nu},
\]
are governed at leading order by the quadratic part of $S_{\mathrm{eff}}$. The perturbation $h_{\mu\nu}$ inherits the linearized diffeomorphism redundancy
\[
h_{\mu\nu}
\sim
h_{\mu\nu}
+
\bar\nabla_\mu\xi_\nu
+
\bar\nabla_\nu\xi_\mu ,
\]
and, on a suitable vacuum background, the corresponding constraint equations remove the gauge and nondynamical components, leaving the two transverse-traceless propagating polarizations of a massless spin-$2$ field. Quantizing these effective normal modes yields helicity-$\pm2$ excitations conventionally called gravitons. Thus GCFT does \emph{not} deny gravitons; it assigns them the status of quasiparticles of an emergent metric sector, analogous in logical status to phonons in an elastic medium, rather than fundamental constituents of the substrate.

\paragraph{Emergent gravity and the consistency of massless spin-two fields.} The interpretation of gravitons as quasiparticles of an emergent metric sector must respect the structural constraints governing interacting massless spin-$2$ fields. In particular, the Weinberg--Witten theorem excludes massless spin-$2$ particles carrying nonzero four-momentum in theories possessing a suitable conserved, Lorentz-covariant energy--momentum tensor~\cite{WeinbergWitten1980,Jenkins2009}. Within GCFT, neither Lorentzian spacetime nor its gravitational degrees of freedom are assumed to be primitive structures of the underlying geometric computational substrate. Rather, both are proposed to arise within a common effective regime. This provides a possible route outside the hypotheses of the theorem, analogous to the absence of a local, gauge-invariant gravitational energy--momentum tensor in general relativity, but does not constitute a demonstrated evasion of the obstruction.

The emergence of a symmetric tensor mode is not, by itself, sufficient to establish a gravitational sector. A satisfactory reconstruction must account for the masslessness and stability of the spin-$2$ excitation, the emergence of diffeomorphism gauge redundancy, and the absence of additional unphysical propagating polarizations. Furthermore, the universal coupling of gravity to energy--momentum and the nonlinear self-interaction of the gravitational field must follow from the effective dynamics, in accordance with the consistency conditions identified in the soft-graviton and spin-$2$ reconstruction programs~\cite{Weinberg1964,Deser1970}.

Closely related difficulties concern the relationship between microscopic computational locality and emergent spacetime locality, particularly in light of the boundary character of the gravitational Hamiltonian and the corresponding obstructions to emergent gravity from kinematically local systems~\cite{Marolf2015}. The reconstruction of gravitational dynamics must therefore explain not only the emergence of a metric but also the constraint structure and causal organization through which gravitational observables acquire their physical meaning.

Finally, the recovery of classical gravitational radiation does not, by itself, establish the existence of gravitons as quantum excitations. The emergence of an appropriate quantum state space, observable algebra, and excitation spectrum constitutes a further reconstruction problem~\cite{CarneyDomckeRodd2024}. Within GCFT, these considerations motivate a common research program: to derive the effective metric and its dynamical response from the underlying geometric configuration space, establish the conditions under which general relativity is recovered, and determine whether the resulting gravitational sector admits a consistent quantum description. No fundamental metric quantization, additional spacetime dimensions, or particular ultraviolet completion is assumed at the outset.

A substantive reconstruction problem therefore lies one level below perturbative graviton physics. First, one must explain how its underlying computational dynamics, boundary constraints, and gluing laws generate a Lorentzian metric readout whose infrared effective action has the required diffeomorphism symmetry and spin-$2$ kinetic structure. Only after such a limit has been established is the usual graviton description~\cite{Holstein_2006} warranted.


\subsection{Conditional Reconstruction of Internal Gauge Symmetry}
\label{sec:standard-model-gauge-factors}

The preceding sections develop a sequence of increasingly rich transport structures: finite symbolic symmetry, compact abelian phase transport, and non-abelian frame holonomy. We now ask how far this hierarchy can be pushed toward the local gauge structure of the Standard Model. The aim of this subsection is not to derive the full Standard Model from first principles. In particular, we do not derive the observed hypercharge assignments, the chiral matter spectrum, generation multiplicity, Yukawa matrices, or anomaly cancellation. The narrower question is whether the internal gauge factors of the Standard Model~\cite{PDG2024}
\[
SU(3)_c\times SU(2)_L\times U(1)_Y
\]
can arise from geometric and representation-theoretic structures already present, or naturally generated, in the GCT hierarchy.

The primitive $\omega$- and $\chi$-channels should not be identified directly with electroweak and color gauge groups. They belong to the symbolic geometry of the twin helix substrate: $\omega$ supplies a cyclic phase channel, while
$\chi$ supplies a signed geometric grading. The continuous gauge factors arise
only after passing to internal transport spaces, their connections, and the holonomy groups generated by admissible controls.

\paragraph{The abelian phase factor.}
The $U(1)$ sector is the most direct. The abelian phase geometry developed in
\cref{sec:abelian-lattice-gauge-dynamics} assigns to a one-dimensional complex
transport channel a Hermitian line. Its norm-preserving automorphism group is
\[
U(1)
=
\left\{
e^{i\theta}
\;\middle|\;
\theta\in\mathbb R/2\pi\mathbb Z
\right\}.
\]
Thus a compact phase ledger already carries the minimal continuous unitary gauge symmetry $U(1)$. In the Standard Model comparison below this supplies a candidate abelian factor; identifying its generator with physical hypercharge
$Y$ additionally requires the matter representation data introduced later.

\paragraph{Spinorial frame transport and the \(SU(2)\) factor.}
The candidate $SU(2)$ sector is motivated by the spinorial geometry of the moving frame. A regular helical spine with nonvanishing curvature carries a Frenet--Serret frame
\[
R(s)\in SO(3),
\]
whose rotations admit the spinorial double cover
\[
\operatorname{Spin}(3)\cong SU(2),
\qquad
SO(3)\cong SU(2)/\{\pm I\}.
\]
As established in
\cref{prop:spinorial-lift-of-helical-frame-transport}, the lifted
infinitesimal frame transport takes the form
\[
\widetilde R^{-1}
\frac{d\widetilde R}{ds}
=
-\frac{i}{2}
\left(
\tau(s)\sigma_1+\kappa(s)\sigma_3
\right),
\]
where $\kappa$ and $\tau$ are the curvature and torsion of the helical spine. The underlying geometry therefore supplies a natural two-dimensional complex spinorial representation of frame rotation.

A single rigid helix does not by itself generate non-abelian holonomy: its spinorial transport lies in a fixed one-parameter subgroup. The additional ingredient is independent control over distinct rotation directions. Since
\[
[\sigma_1,\sigma_3]=-2i\sigma_2,
\]
two independently controlled directions generate the full Lie algebra
$\mathfrak{su}(2)$. The explicit connection constructed in
\cref{prop:non-abelian-holonomy-from-independent-helical-rotation} realizes
a controlled model of this mechanism and has effective holonomy group $SU(2)$. Deriving the independent controls and their nonflat connection from a $\mathrm{THM}$ interaction law remains open. Alternatively, on a protected rank-two Hermitian internal state bundle, the traceless unitary transport sector is naturally $\mathfrak{su}(2)$-valued. The identification of this generic geometric $SU(2)$ transport with the physical weak-isospin factor $SU(2)_L$ additionally requires the chiral matter
representations discussed below.

\paragraph{The finite \(V_4\) skeleton and the origin of a three-channel internal space.}
The color factor is less immediate. Unlike $SU(2)$, it is not obtained from a spin double cover of the ordinary moving frame. The starting point is instead the finite symmetry already established for the canonical twin helix register,
\[
K\cong V_4\cong C_2\times C_2.
\]
The important object here is not an identification of the three nonidentity elements of $V_4$ with red, green, and blue. Rather, we use the representation theory of the finite symmetry as a possible finite skeleton for a later
internal transport space.

Let
\[
\widehat K:=\operatorname{Hom}(K,U(1))
\]
be the complex character group. Since $K\cong V_4$, one has
\[
\widehat K
=
\{1,\chi_1,\chi_2,\chi_3\},
\]
with three nontrivial one-dimensional characters. Moreover,
\[
\operatorname{Aut}(K)
\cong
GL(2,\mathbb F_2)
\cong
S_3,
\]
and this automorphism group acts transitively on the three nontrivial
characters.

\begin{prop}[Automorphism-symmetric Enrichment of the \(V_4\) Skeleton]
\label{prop:v4-three-channel-enrichment}
Let $K\cong V_4$. Suppose an internal complex enrichment of the symbolic
$K$-sector contains at least one nontrivial character line and is required to
remain closed under the full action of $\operatorname{Aut}(K)$. After removing the $K$-invariant singlet sector, the smallest such enrichment is
\[
V_c^{(0)}
:=
\bigoplus_{\chi\in\widehat K\setminus\{1\}}
\mathbb C_{\chi},
\]
and therefore
\[
\dim_{\mathbb C}V_c^{(0)}=3.
\]
Equivalently, $V_c^{(0)}$ is the reduced complex regular representation of
$V_4$.
\end{prop}

\begin{proof}
Because $K$ is finite abelian, every finite-dimensional complex representation decomposes into one-dimensional character spaces. The group
\[
\operatorname{Aut}(K)\cong S_3
\]
acts transitively on
\[
\widehat K\setminus\{1\}
=
\{\chi_1,\chi_2,\chi_3\}.
\]
Hence any $\operatorname{Aut}(K)$-stable representation containing one nontrivial character must contain all three. Removing the invariant trivial character leaves the direct sum of the three nontrivial character lines, which has complex dimension three. This is precisely the reduced regular
representation.
\end{proof}

This proposition supplies a possible origin for a three-dimensional internal space without identifying chirality, orientation, or any individual twin helix type with a color label. The assumption is instead a symmetry-completeness condition: if the continuous enrichment does not privilege one of the three nontrivial $V_4$ character sectors, then the minimal nontrivial internal multiplet on which the full finite automorphism symmetry acts has three complex components.

Choose the character basis of $V_c^{(0)}$. The $V_4$ action may then be
written as
\[
\rho(K)
=
\{I,D_1,D_2,D_3\},
\]
where
\[
D_1=
\begin{pmatrix}
1&0&0\\
0&-1&0\\
0&0&-1
\end{pmatrix},
\qquad
D_2=
\begin{pmatrix}
-1&0&0\\
0&1&0\\
0&0&-1
\end{pmatrix},
\qquad
D_3=
\begin{pmatrix}
-1&0&0\\
0&-1&0\\
0&0&1
\end{pmatrix}.
\]
Each nonidentity element reverses two character directions and preserves the
third, so
\[
\det D_i=1.
\]
Thus the finite $V_4$ skeleton already admits a canonical realization inside a determinant-one unitary three-channel space.

\paragraph{From the \(V_4\) skeleton to a rank-two torus and the \(A_2\) signature.}
The preceding finite representation has a useful continuous envelope. Consider the determinant-one diagonal torus
\[
T
:=
\left\{
\operatorname{diag}(z_1,z_2,z_3)
\;\middle|\;
z_i\in U(1),\;
z_1z_2z_3=1
\right\}
\cong U(1)^2.
\]
Its two-torsion subgroup is
\[
T[2]
:=
\{t\in T:t^2=I\}
=
\rho(K)
\cong V_4.
\]
The appearance of rank two is therefore not obtained by promoting geometric chirality itself to a second $U(1)$ phase. Rather, the finite $V_4$ symmetry is recovered as the complete two-torsion skeleton of a rank-two determinant-one torus acting on the symmetry-complete three-channel
enrichment.

The same construction carries the characteristic Weyl signature of type
$A_2$. The automorphism group
\[
\operatorname{Aut}(V_4)\cong S_3
\]
permutes the three nontrivial two-torsion elements, while the Weyl group of
$SU(3)$ is
\[
W(A_2)\cong S_3.
\]
Equivalently, the three weight directions are permuted while only two independent diagonal phases remain because
\[
\theta_1+\theta_2+\theta_3=0
\pmod{2\pi}.
\]
Among irreducible compact rank-two root systems, the possibilities
\[
A_2,\qquad B_2=C_2,\qquad G_2
\]
have Weyl groups of orders $6$, $8$, and $12$, respectively. Thus a rank-two semisimple continuous closure whose Weyl action is faithful on the
$V_4$ two-torsion skeleton and exhausts its full $S_3$ automorphism symmetry
has root system $A_2$ and Lie algebra
\[
\mathfrak{su}(3).
\]

This is a structural selection principle, not yet a dynamical derivation. The full automorphism-symmetric enrichment, the determinant-one restriction on three unitary channels, and the faithful Weyl action are additional conditions, not consequences of the abstract $V_4$ alone. In particular, every rank-two torus has two-torsion isomorphic to $V_4$, and the full $S_3$ image without faithfulness does not exclude $G_2$. The overlapping-mixer construction below gives a separate conditional route to the same closure. The abstract automorphism group of $V_4$ exists whether or not the microscopic geometry physically realizes all of its elements. In particular, chirality swap and orientation swap have distinct geometric meanings in the symbolic regime. A genuine color reconstruction therefore requires a higher regime in which the relevant coarse-grained transport no longer privileges these microscopic distinctions and realizes the required symmetry on the enriched
internal space.

\paragraph{Constructive \(SU(3)\) closure from overlapping \(SU(2)\) transport.}
A more direct conditional realization uses the $SU(2)$ control model developed in the theory. Write
\[
V_c^{(0)}
=
L_1\oplus L_2\oplus L_3
\]
for the three character lines. Suppose admissible geometric controls realize determinant-one unitary mixing on two overlapping pairs,
\[
L_1\oplus L_2,
\qquad
L_2\oplus L_3,
\]
while fixing the complementary line. These define the standard embedded
subgroups
\[
SU(2)_{12},
\qquad
SU(2)_{23}
\subset SU(3).
\]
These pairwise $SU(2)$ groups are subgroups of the candidate color transport sector; they should not be confused with the physical weak-isospin group
$SU(2)_L$.

\begin{prop}[\(A_2\) Closure from Overlapping Pairwise Mixers]
\label{prop:su3-from-overlapping-su2-mixers}
Let
\[
H\subseteq SU(V_c^{(0)})
\]
be a connected effective holonomy group. If its holonomy Lie algebra contains
the two embedded subalgebras
\[
\mathfrak{su}(2)_{12}
\qquad\text{and}\qquad
\mathfrak{su}(2)_{23},
\]
acting respectively on $L_1\oplus L_2$ and $L_2\oplus L_3$, then
\[
\mathfrak{hol}(H)=\mathfrak{su}(3)
\]
and consequently
\[
H=SU(3).
\]
\end{prop}

\begin{proof}
Let $E_{ij}$ denote the elementary matrix sending the $j$th basis vector to
the $i$th. For $i<j$, define
\[
X_{ij}:=E_{ij}-E_{ji},
\qquad
Y_{ij}:=i(E_{ij}+E_{ji}),
\qquad
H_{ij}:=i(E_{ii}-E_{jj}).
\]
Then
\[
\mathfrak{su}(2)_{12}
=
\operatorname{span}_{\mathbb R}
\{X_{12},Y_{12},H_{12}\},
\]
and
\[
\mathfrak{su}(2)_{23}
=
\operatorname{span}_{\mathbb R}
\{X_{23},Y_{23},H_{23}\}.
\]
Their commutators generate the missing $1$--$3$ mixing directions. For
example,
\[
[X_{12},X_{23}]
=
X_{13},
\]
while mixed commutators generate $Y_{13}$. The two diagonal elements
$H_{12}$ and $H_{23}$ span a rank-two Cartan subalgebra. Hence the Lie algebra
generated by the two overlapping $\mathfrak{su}(2)$ subalgebras contains
\[
X_{12},Y_{12},
\quad
X_{23},Y_{23},
\quad
X_{13},Y_{13},
\quad
H_{12},H_{23},
\]
which are eight linearly independent generators spanning
$\mathfrak{su}(3)$. Therefore
\[
\mathfrak{hol}(H)=\mathfrak{su}(3).
\]
Since $H$ is connected and lies in $SU(3)$ with the same Lie algebra, it
follows that
\[
H=SU(3).
\]
\end{proof}

The proposition isolates the precise dynamical burden of the color reconstruction. The rank-three internal space is supplied by the automorphism-symmetric enrichment of the finite $V_4$ skeleton, while the continuous non-abelian closure requires two overlapping pairwise mixing channels. The $SU(2)$ mechanism established earlier supplies the appropriate local model for each pair; the genuinely new requirement is that the substrate realize those pairwise mixers coherently on the three-channel space. Once this occurs, the $1$--$3$ channel is generated by Lie closure
rather than inserted independently. 

The proposed chain is therefore
\[
\boxed{
V_4
\longrightarrow
V_c^{(0)}\cong\mathbb C^3
\longrightarrow
T^2,\quad T[2]\cong V_4
\longrightarrow
\{SU(2)_{12},SU(2)_{23}\}
\longrightarrow
A_2
\longrightarrow
SU(3)
}.
\]
The first arrow is representation-theoretic and conditional on the automorphism-symmetry requirement; the pairwise-mixing step is dynamical.

\paragraph{Dynamical selection of internal transport channels.}
The preceding constructions establish algebraic sufficiency conditions for non-abelian holonomy, but leave open the physical origin of the required independent controls. The existence of suitable generators in an abstract representation is distinct from their physical accessibility as coupled geometric motions.

A complete dynamical account must identify an admissible evolution law, geometric action, or constraint system from which these control directions arise. In particular, it must determine which deformations, boundary conditions, or interactions activate the relevant transport channels; whether their combined evolution generates the required effective holonomy algebra; and whether the resulting structure persists under perturbation and coarse-graining. The distinction is one of dynamical selection rather than algebraic closure. Once the independent channels are physically realized, their non-abelian compositions follow from the established Lie-algebraic constructions. What remains to be derived is why the geometric substrate realizes those channels, with the required couplings and stability properties, rather than a reduced commuting subgroup or some alternative transport structure.

Accordingly, the passage from $V_4$ through $SU(2)$ to the candidate $SU(3)$ color sector should be understood as a hierarchy of conditional geometric realizations. The present results constrain the algebra of admissible transport; a future dynamical theory must determine which of those algebraic possibilities are physically selected.

\paragraph{From \(SU(2)\) Frame Transport to \(SU(3)\) Color Webs.}
The passage from the \(SU(2)\) to the \(SU(3)\) regime should not be understood as a simple enlargement of the four twin helix types, nor as another instance of the transition from commuting to noncommuting transport described in \cref{sec:algebra-of-flow}. The new ingredient is the organization of three internal transport channels into a common representation space, together with overlapping pairwise rotations whose Lie closure generates the \(A_2\) root system. Whereas the candidate \(SU(2)\) construction uses the spinorial lift of the helical moving frame together with independent controls, the proposed \(SU(3)\) construction proceeds through the automorphism-symmetric enrichment of the finite \(V_4\) skeleton and the subsequent closure of admissible non-abelian mixing operations.

Once this three-channel structure is realized, the familiar Hermitian-volume characterization of \(SU(3)\) becomes a consequence and consistency check rather than an independent assumption about the rank of the color fiber. Let
\[
(V_c,h_c),
\qquad
V_c\cong V_c^{(0)}\cong\mathbb C^3,
\]
carry the Hermitian form induced from the reduced regular representation, and choose a nonzero complex volume form
\[
\Omega_c\in\Lambda^3V_c^*.
\]
The unitary automorphism group of $(V_c,h_c)$ is $U(3)$, while
\[
U^*\Omega_c=(\det U)\Omega_c.
\]
Consequently,
\[
\operatorname{Aut}(V_c,h_c,\Omega_c)
=
\{U\in U(3):\det U=1\}
\cong SU(3).
\]
The volume form therefore records the determinant-one structure selected by the $A_2$ closure; it need not be postulated in order to manufacture the
number of color directions.

The corresponding Lie algebra is
\[
\mathfrak{su}(3)
=
\left\{
X\in\operatorname{End}(V_c)
\;\middle|\;
X^\dagger=-X,\;
\operatorname{tr}X=0
\right\},
\]
with
\[
\dim_{\mathbb R}\mathfrak{su}(3)=3^2-1=8.
\]
In the conventional physics normalization, these eight infinitesimal directions are represented by the Hermitian generators
\[
T_a=\frac{\lambda_a}{2},
\qquad
a=1,\ldots,8,
\]
where the $\lambda_a$ are the Gell--Mann matrices. The gluon connection is
therefore locally
\[
A
=
-ig_s A_\mu^aT_a\,dx^\mu
\in
\Omega^1(M;\mathfrak{su}(3)),
\qquad
T_a=\frac{\lambda_a}{2}.
\]
At the level of the local Lie algebra and fundamental representation, this is the standard color connection. Its identification with physical $SU(3)_c$ additionally requires that the resulting matter sector realize the observed fundamental and conjugate color representations and the correct global gauge
structure.

\paragraph{Color representations and gauge-field interactions.}
The conventional red, green, and blue labels are basis choices in $V_c$, not three independently observable geometric channels. A quark is represented by a spinorial matter mode valued in the fundamental representation,
\[
q\in\mathbf3\simeq V_c,
\]
while an antiquark transforms in the conjugate representation,
\[
\bar q\in\overline{\mathbf3}\simeq V_c^*.
\]
Anticolor is therefore not a second primitive alphabet. It is the conjugate representation of the same color transport space. The gluon field belongs to the adjoint connection sector. Representation-theoretically,
\[
\mathbf3\otimes\overline{\mathbf3}
\cong
\mathbf1\oplus\mathbf8,
\]
so the adjoint octet is obtained by removing the trace singlet from the
color--anticolor endomorphism space.

The preserved complex volume form supplies the familiar alternating invariant
\[
\epsilon_{abc}:
\mathbf3\otimes\mathbf3\otimes\mathbf3
\longrightarrow
\mathbf1,
\]
so a baryonic singlet may be written
\[
\epsilon_{abc}q_1^aq_2^bq_3^c.
\]
A mesonic singlet instead uses the binary evaluation pairing
\[
\overline{\mathbf3}\otimes\mathbf3
\longrightarrow
\mathbf1,
\qquad
\bar q_aq^a.
\]
Thus binary and trivalent invariant contractions coexist. In the baryonic color-flow sector, the alternating invariant may be represented geometrically by a trivalent $Y$-junction, but the junction is a representation-theoretic fusion vertex rather than an additional twin helix type.

The valence of perturbative gluon vertices belongs to yet another layer.
Writing
\[
F_{\mu\nu}^a
=
\partial_\mu A_\nu^a
-
\partial_\nu A_\mu^a
+
g_s f^{abc}A_\mu^bA_\nu^c,
\]
the Yang--Mills term
\[
-\frac14F_{\mu\nu}^aF^{a\mu\nu}
\]
contains schematically
\[
(\partial A)^2
+
g_s(\partial A)A^2
+
g_s^2A^4.
\]
QCD therefore contains both three-gluon and four-gluon self-interactions. Their valence follows from the non-abelian curvature term
\[
F=dA+A\wedge A
\]
and should not be confused with the dimension of the fundamental color fiber or with the trivalent baryonic invariant. Fundamental color rank, invariant matter fusion, and perturbative gauge-field vertex valence are distinct pieces
of structure.

\paragraph{Interaction vertices and geometric normal forms.}
Three distinct constructions must not be identified. First, the three- and
four-gluon vertices arise from the cubic and quartic terms of the Yang--Mills
action. They are perturbative interaction vertices of the adjoint connection,
not literal spatial junctions of three or four helical carriers. Second, the
baryonic $Y$-junction is governed by the invariant contraction
\[
\epsilon_{ijk}:
\mathbf3^{\otimes3}\longrightarrow\mathbf1,
\]
acting on three fundamental color lines, whereas the three-gluon interaction
is governed by the adjoint structure constants $f^{abc}$. These are different
invariant tensors acting on different representations.

Third, the Type~2 and Type~4 normal forms considered in
\cref{app:hidden-variables} concern proposed geometric representatives of
composite or extended field configurations. Their two-strand geometry does not
count constituent gluons, and their type numbers do not determine interaction-
vertex valence. A confined flux network may contain branching junctions while
individual segments admit local helical representatives, but no correspondence
between vertex valence and twin helix type follows. In particular, the
conditional reconstruction of $\mathfrak{su}(3)$ establishes neither confinement
nor a specific composite-field geometry.

The strong-force extension is consequently better summarized as
\[
\begin{aligned}
\mathrm{THM}
&\longrightarrow
\text{symmetry-complete internal enrichment}\\
&\longrightarrow
\text{non-abelian holonomy}\\
&\longrightarrow
\text{Wilson-line transport}\\
&\longrightarrow
SU(3)\text{ representation webs and invariant fusion}.
\end{aligned}
\]

The center
\[
Z(SU(3))\cong\mathbb Z_3
\]
supplies a still coarser representation-theoretic label, namely color triality. This $\mathbb Z_3$ should not be confused with the existence of three color basis states: the fundamental color space is the continuous
vector space
\[
V_c\cong\mathbb C^3,
\]
whereas triality records the action of the center on a representation.\footnote{Echoing our previous disclaimer on chirality and spinors, the word \emph{helicity} retains its standard meaning in QCD: the spin projection of a massless gauge excitation along its momentum. It should not be identified with geometric handedness of the twin helix substrate or with the three-channel construction above. Any relation is indirect, through the geometry of spin and gauge transport.}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabularx}{\textwidth}
{@{} >{\raggedright\arraybackslash}p{0.20\textwidth} Y Y @{}}
\toprule
\textbf{Gauge sector}
&
\textbf{Standard mode}
&
\textbf{GCFT interpretation}
\\
\midrule

$U(1)$: abelian phase transport; scalar holonomy and phase ledger.
&
Hypercharge before electroweak symmetry breaking; the surviving
electromagnetic direction after symmetry breaking is
$U(1)_{\mathrm{em}}$.
&
Interpreted as an abelian connection channel carrying phase and holonomy
data.
\\

\addlinespace
$SU(2)_L$: non-abelian internal frame transport.
&
Weak bosons $W^1$, $W^2$, $W^3$, which after mixing with hypercharge
produce $W^\pm$, $Z$, and the photon.
&
Interpreted as internal spinorial/frame-rotation modes whose effective
holonomy is generated by independently controlled noncommuting directions.
\\

\addlinespace
$SU(3)_c$: non-abelian color-frame transport.
&
Eight gluon fields $G_\mu^a$, $a=1,\dots,8$, valued in
$\mathfrak{su}(3)$.
&
Interpreted as connection modes on the automorphism-symmetric three-channel
internal space, with color-singlet readouts organized by invariant tensors,
Wilson lines, flux tubes, and confinement-scale observables.
\\

\bottomrule
\end{tabularx}
\caption{Gauge sectors and their geometric computational interpretation.
The $U(1)$ factor is associated with abelian phase transport; the $SU(2)$
factor with spinorial frame transport and noncommuting rank-two holonomy; and
the $SU(3)$ factor with the $V_4$-symmetric three-channel enrichment and its
$A_2$ closure. Gauge bosons are connection modes of the framed substrate
rather than additional helical bodies.}
\label{tab:standard-model-gauge-sectors}
\end{table}

\paragraph{Fermionic matter and weak chirality.}
Fermionic matter enters the present field theory not as an additional family of helical bodies, but as spinorial modes supported by the framed gauge-computational substrate. Let $M$ admit a spin structure with chiral
spinor bundles
\[
S=S_L\oplus S_R,
\qquad
P_{L,R}=\frac{1\mp\gamma^5}{2},
\]
and let $P\to M$ be a principal Standard Model gauge bundle. For a gauge
representation
\[
\rho:G_{\mathrm{SM}}\to GL(V_\rho),
\]
the corresponding matter fields are sections of the associated spinor bundle
\[
\psi\in\Gamma(S\otimes E_\rho),
\qquad
E_\rho=P\times_\rho V_\rho,
\]
with gauge-covariant Dirac operator
\[
\slashed D_{A,\rho}
=
\gamma^\mu
\left(
\nabla_\mu^{\mathrm{spin}}
+
\rho_*(A_\mu)
\right).
\]

The chiral character of the electroweak interaction is a representation-theoretic statement rather than a statement about visible geometric handedness. In the reconstructed Lorentzian theory, the Weyl representations of $SL(2,\mathbb C)$ are distinct from the internal weak-isospin representations of $SU(2)_L$. The left-handed quark and lepton sectors transform as
weak doublets,
\[
Q_L:(\mathbf3,\mathbf2)_{1/6},
\qquad
L_L:(\mathbf1,\mathbf2)_{-1/2},
\]
whereas the right-handed charged fermions transform as $SU(2)_L$ singlets,
\[
u_R:(\mathbf3,\mathbf1)_{2/3},
\qquad
d_R:(\mathbf3,\mathbf1)_{-1/3},
\qquad
e_R:(\mathbf1,\mathbf1)_{-1}.
\]

Thus $SU(2)_L$ acts nontrivially on the left-Weyl bundles while the corresponding right-Weyl sectors are weak singlets. GCFT does not yet derive this chiral representation content from the microscopic helix geometry. A successful derivation would require the spin-lifted defect sector to produce the appropriate chiral zero-mode multiplicities and gauge representations. In Euclideanized backgrounds, this may be formulated through a chiral Dirac
operator
\[
D_A^+:
\Gamma(S_L\otimes E_\rho)
\longrightarrow
\Gamma(S_R\otimes E_\rho),
\]
with index
\[
\operatorname{ind}(D_A^+)
=
\dim\ker D_A^+
-
\dim\ker D_A^-,
\]
so that nontrivial topology or defect data can distinguish left- and
right-chiral mode content (when the Dirac operator is Fredholm with the appropriate domain and boundary conditions).

At the level of the present geometric dictionary, propagating weak gauge bosons are therefore closest to Type~1-like connection waves (cf.~\ref{par:normal-form-gauge-dynamics}), but this is only a normal-form correspondence: the fields $W_\mu^a$ are $SU(2)_L$-valued non-abelian connection modes, and after electroweak symmetry breaking, the charged combinations \(W^\pm\) and the neutral mixed mode \(Z\) become massive, while the orthogonal photon remains massless. Type~3 geometry may instead occur in nonperturbative electroweak sectors such as instanton histories and sphaleron-mediated transitions~\cite{KlinkhamerManton1984Saddle}.

\paragraph{Open questions in fermionic matter and geometric flavor.}
Within GCFT, fermionic matter is provisionally interpreted as a class
of stable spinorial excitations supported by the underlying
geometric computational substrate. The multiplicity, representation
content, and statistical behavior of these excitations are
conjectured to depend upon the topology, framing, and admissible
composition of the associated geometric configurations.

The existence of three fermion generations presents a particularly
important reconstruction problem. A possible strategy is to interpret
generations as distinct, stable zero-mode sectors of a common
spinorial transport structure. In an appropriate defect or
compactified background, the spectrum of a twisted chiral Dirac
operator may admit multiple normalizable modes carrying identical
Standard Model gauge representations. Their multiplicity could be
constrained by topological indices, defect winding, and admissible
gluing conditions. The index, however, measures net chirality and
does not, by itself, select exactly three families.

This interpretation naturally motivates a spectral-geometric approach
to the broader flavor problem. Whereas the multiplicity of fermionic
generations may be constrained by topology, their differentiation
in mass and coupling strength may depend upon the finer differential
and spectral geometry of the corresponding modes. Effective Yukawa
operators could arise through geometric overlaps between spinorial
modes and the Higgs sector, with flavor mixing reflecting the relative
alignment of the resulting spectral eigenbases. Establishing the
observed generation multiplicity, its stability across fermionic
representations, and the resulting mass hierarchies and mixing
patterns remains an open reconstruction problem.

Beyond flavor, the origin of charge assignments and the cancellation
of anomalies motivate the study of global consistency conditions on
transport representations, bundle structures, and spinorial bordisms.
The nature and smallness of neutrino masses, the origin of weak CP
violation, the suppression of strong CP violation, and the cosmological
matter--antimatter asymmetry likewise remain open problems. These
phenomena may ultimately involve the interplay between spectral
geometry, global topology, and nonperturbative computational dynamics.
No particular grand unified group, additional flavor symmetry,
Majorana sector, or axionic mechanism is assumed to be fundamental.

\paragraph{The Higgs sector and fermion mass generation.}
The Higgs field is represented by a section of the electroweak bundle associated to the representation
\[
\Phi\in\Gamma(E_H),
\qquad
E_H
=
P_{\mathrm{EW}}
\times_{\mathbf2_{1/2}}
\mathbb C^2,
\]
with the usual electroweak symmetry-breaking potential
\[
V(\Phi)
=
-\mu^2\Phi^\dagger\Phi
+
\lambda(\Phi^\dagger\Phi)^2.
\]
For $\mu^2,\lambda>0$, the vacuum selects a nonzero orbit
\[
\langle\Phi\rangle
=
\frac{1}{\sqrt2}
\begin{pmatrix}
0\\
v
\end{pmatrix},
\]
thereby reducing
\[
SU(2)_L\times U(1)_Y
\longrightarrow
U(1)_{\mathrm{em}}.
\]
The broken gauge directions acquire masses
\[
m_W=\frac{gv}{2},
\qquad
m_Z=\frac{v}{2}\sqrt{g^2+g'^2},
\]
while the orthogonal electromagnetic combination remains massless.

Fermion masses arise through gauge-invariant Yukawa pairings,
\[
\mathcal L_Y
=
-\bar Q_LY_d\Phi\,d_R
-\bar Q_LY_u\widetilde\Phi\,u_R
-\bar L_LY_e\Phi\,e_R
+\mathrm{h.c.},
\qquad
\widetilde\Phi=i\sigma_2\Phi^*.
\]
After $\Phi$ acquires its vacuum expectation value, these terms become
\[
M_d=\frac{v}{\sqrt2}Y_d,
\qquad
M_u=\frac{v}{\sqrt2}Y_u,
\qquad
M_e=\frac{v}{\sqrt2}Y_e.
\]
Geometrically, the relevant structure is a gauge-equivariant trilinear
pairing
\[
E_L^*\otimes E_H\otimes E_R
\longrightarrow
\underline{\mathbb C},
\]
whose evaluation on the Higgs vacuum couples otherwise distinct chiral spinorial sectors. In GCFT language, the Higgs may therefore be interpreted as an order-parameter sector that changes the admissible gluing of internal frame and spinorial data. This interpretation does not determine the Yukawa matrices, flavor hierarchy, CKM/PMNS mixing, or generation multiplicity. Likewise, the minimal Standard Model contains no right-handed neutrino field, so observed neutrino masses require additional structure beyond the minimal construction.

\paragraph{The hierarchy problem and geometric naturalness.} The interpretation of the Higgs sector as an emergent geometric order parameter motivates a reconsideration of the electroweak hierarchy problem. Within GCFT, neither the electroweak scale nor the Planck scale is assumed to be a primitive parameter of the underlying geometric computational substrate. Rather, both are prospective effective scales associated with distinct dynamical sectors of a common geometric ontology. The hierarchy between them may therefore reflect a separation between effective geometric response scales, rather than necessarily a separation between an elementary scalar mass and a fundamental ultraviolet cutoff.

Naturalness is understood here as a criterion of structural explanation and stability, rather than as an a priori requirement for a particular microscopic particle spectrum. The relevant question is whether the observed separation of scales can arise robustly from the geometry and dynamics of the substrate without requiring comparably delicate adjustments of independent microscopic parameters. Possible mechanisms include symmetry protection arising from internal transport geometry, dynamical scale generation, collective critical phenomena, and the effective decoupling of distinct geometric sectors.

An emergent interpretation of the Higgs does not, by itself, eliminate radiative sensitivity to heavy physical degrees of freedom. A satisfactory resolution must account not only for the origin of the electroweak scale but also for its stability under quantum corrections and changes of resolution.

Closely related open questions concern the apparent minimality of the Higgs sector, the origin and coefficients of its effective potential, and the proximity of the extrapolated Standard Model vacuum to the boundary between stability and metastability~\cite{ButtazzoEtAl2013}. Within GCFT, these motivate a common reconstruction problem: to identify the admissible scalar modes of the underlying geometry, derive their effective potential, and establish the dynamical conditions governing their multiplicity, mass scales, and vacuum structure. No particular supersymmetric extension, additional elementary scalar sector, or protective mechanism is assumed at the outset.

\paragraph{Why the electroweak and strong sectors separate.}
The low-energy factorization should not be identified directly with the primitive $\omega$- and $\chi$-logic channels. Those labels demonstrate that independent geometric data can coexist at the substrate level, but the gauge-theoretic split occurs later, through a decomposition of the effective
internal transport algebra,
\[
\mathfrak g_{\mathrm{int}}
\simeq
\mathfrak{su}(3)_c
\oplus
\mathfrak{su}(2)_L
\oplus
\mathfrak u(1)_Y.
\]
The factors act on distinct components of the internal state space and therefore commute at the level of the direct-sum gauge algebra. The electroweak factors are distinguished dynamically from color because the Higgs order parameter transforms nontrivially under
\[
SU(2)_L\times U(1)_Y
\]
but is a singlet under $SU(3)_c$. Its vacuum therefore mixes and breaks only
the electroweak transport sector,
\[
SU(2)_L\times U(1)_Y
\longrightarrow
U(1)_{\mathrm{em}},
\]
while leaving color transport intact. In GCFT terms, the observed electroweak/strong split is thus interpreted as a stable decomposition of the effective holonomy structure into commuting internal transport modules.

\paragraph{Spacetime and internal symmetry.}
A common geometric origin for spacetime and internal gauge structure does not imply a nontrivial mixing of the corresponding effective physical symmetry algebras. Under the hypotheses of the Coleman--Mandula theorem~\cite{ColemanMandula1967}, the ordinary Lie algebra of continuous scattering symmetries decomposes as
\[
\mathfrak g_S\cong\mathfrak{iso}(1,3)\oplus\mathfrak g_{\mathrm{int}},
\]
where the internal summand acts on physical scattering states and commutes with the Poincar\'e algebra. Local gauge redundancies are not themselves the global scattering symmetries of this theorem. This factorization is a consistency requirement for a GCFT reconstruction satisfying the theorem's hypotheses, not a restriction on the possible symmetry or groupoid structure of the underlying geometric substrate.

\paragraph{Global form and the \(\mathbb Z_6\) quotient.}
The local Lie algebra does not by itself determine the global gauge group. For the Standard Model matter representations, the centers of the three local factors act with correlated phases. Writing
\[
t\in\mathbb Z_3
\]
for color triality,
\[
s\in\mathbb Z_2
\]
for weak-doublet parity, and
\[
y=6Y\in\mathbb Z
\]
for integer-normalized hypercharge, the observed representations satisfy
\[
2t+3s+y\equiv0\pmod6.
\]
Consequently, a diagonal $\mathbb Z_6$ subgroup acts trivially on the Standard Model matter content, so the maximal faithful quotient is
\[
G_{\mathrm{SM}}
=
\frac{
SU(3)_c\times SU(2)_L\times U(1)_Y
}{
\mathbb Z_6
}.
\]
The maximal faithful quotient on these local matter representations does not uniquely fix the physical global gauge group: quotients by subgroups of $\mathbb Z_6$ may be distinguished by their allowed line operators and global bundle data~\cite{Tong2017LineOperators}. This quotient is not derived from the finite $V_4$ skeleton alone. It is a compatibility condition on the joint matter representations and therefore belongs to the global reconstruction problem rather than to the local
Lie-algebra derivation.

\paragraph{Disclaimer regarding GUTs.}
The present theory does not exclude a GUT-like phase at higher energies. What it does \emph{not} presently anticipate is that such unification \emph{must} or \emph{would} take the form of a single primitive Lie-group embedding. A more natural GCFT possibility is a symmetry-enhanced locus
\[
\mathfrak M_{\mathrm{unif}}
\]
in the moduli of geometric computational states, equipped with a unified
transport or coherence structure
\[
\mathcal G_{\mathrm{unif}}
\rightrightarrows
\mathfrak M_{\mathrm{unif}}.
\]
The familiar low-energy gauge sectors could then arise through distinct reductions, projections, or stabilized readouts,
\[
\mathcal G_{\mathrm{unif}}
\longrightarrow
\mathcal G_3,
\qquad
\mathcal G_{\mathrm{unif}}
\longrightarrow
\mathcal G_2,
\qquad
\mathcal G_{\mathrm{unif}}
\longrightarrow
\mathcal G_1,
\]
with effective local descriptions modeled by $SU(3)$, $SU(2)$, and $U(1)$, respectively. A conventional simple group such as $SU(5)$ might still appear at a particularly symmetric point or chart---for example, as an isotropy
group
\[
G_m
=
\operatorname{Aut}_{\mathcal G_{\mathrm{unif}}}(m),
\qquad
m\in\mathfrak M_{\mathrm{unif}},
\]
but it would represent a local algebraic compression of the phase rather than necessarily its fundamental ontology.

\paragraph{Motivations and precedents for an alternative GUT.}The interpretation of grand unification in terms of symmetry-enhanced geometric configurations has several precedents in mathematical physics. Strobl~\cite{Strobl2004AlgebroidYM} demonstrated that Lie algebroid generalizations of Yang--Mills theory permit moduli-dependent gauge structures, with symmetry enhancement occurring at distinguished configurations. More recently,~\cite{FischerEtAl2024SymmetryBreaking} have formulated spontaneous symmetry breaking and vacuum degeneracy in terms of principal groupoid bundles and the singular foliations induced on the space of scalar vacuum configurations. These developments provide a natural mathematical setting in which the effective gauge symmetry may depend upon the geometric configuration rather than being specified by a single fixed Lie group throughout the theory.

Related mechanisms appear in geometric approaches to grand unification within string theory. In heterotic compactification, the emergence of an effective $E_6$ gauge sector and its net chiral matter content can depend upon the holonomy and topology of the internal geometry~\cite{CandelasEtAl1985Vacuum}. In F-theory, exceptional symmetry enhancements can be localized to matter and interaction loci, while the reduction of the unified gauge symmetry and the survival of particular field modes depend upon global bundle and flux data~\cite{BeasleyHeckmanVafa2009,DonagiWijnholt2011}. These constructions illustrate that the physical content of a unified phase is determined not merely by its symmetry algebra but also by the geometric and topological conditions governing its realization.

The distinction is particularly important for fermionic matter. Conventional grand unified theories organize chiral representations, hypercharge assignments, and anomaly cancellation within a common representation-theoretic structure. A groupoid-based reconstruction must recover the corresponding compatibility conditions without necessarily assuming such a structure to be primitive. The existence of an enhanced isotropy group is not sufficient: one must also construct its action on the spinorial sectors, establish the appropriate representation content under symmetry reduction, and account for the global consistency of the resulting quantum theory. The latter includes anomaly constraints not visible at the level of the local Lie algebra~\cite{GarciaEtxebarriaMontero2019}.

An important nonperturbative precedent is provided by~\cite{WangWen2020}, whose cobordism-theoretic
classification of anomalies and symmetric gapped-boundary arguments support local lattice realizations of the $15$-Weyl-fermion $SU(5)$ theory and the $16$-Weyl-fermion $\mathrm{Spin}(10)$ theory, with a possible bosonic/qubit realization in the latter case. Their work demonstrates how the representation-theoretic and anomaly-cancellation structures conventionally associated with grand unification may be retained within a nonperturbative microscopic description. From the present perspective, this lends plausibility to the interpretation of a GUT Lie group as the effective algebraic expression of a particularly coherent geometric locus or phase, rather than as the primitive symmetry of the underlying substrate. The significance of such a locus would therefore lie not merely
in the enlargement of the gauge algebra, but in the simultaneous realization of chiral matter, locality, anomaly cancellation, and compositional consistency.

Within GCFT, these considerations motivate a common reconstruction problem: to identify the symmetry-enhanced strata of the geometric computational moduli, determine their associated matter and transport representations, and establish the conditions under which their reduction yields the observed gauge structure and chiral spectrum. A satisfactory reconstruction must also account for the effective gauge couplings, the hierarchy of symmetry-breaking scales, and the selection rules governing interactions between the resulting matter sectors, including potentially baryon-number-violating processes. No particular simple or exceptional Lie group, symmetry-breaking chain, or additional high-energy particle spectrum is assumed at the outset.

\paragraph{What would count as success or failure?}
The framework should be evaluated by the mathematical stability of its proposed invariants and by its agreement with established physical constraints. It gains support if its phase distinctions yield stable and nontrivial differences in observables, if its abelian and quasi-fluidic regimes recover familiar gauge-theoretic behavior in a more unified way, and if its computational predictions continue to align with known constraints on expressiveness, verifiability, and reversibility. It would be weakened, or potentially falsified, if the proposed geometric strata fail to produce mathematically meaningful invariants, if the claimed transitions between regimes do not correspond to genuine differences in computational behavior, or if the framework proves unable to recover the standard structures it is intended to subsume.

\subsection{On the Classification of Geometric Computational Field Theories}
\label{sec:classification-of-geometric-computational-field-theories}

We can now classify \emph{geometric computational field theories} by specifying three layers of structure and composing the canonical maps between them:

\[
\begin{tikzcd}[row sep=1.4em, cells={nodes={align=center,text width=.78\linewidth}}]
\text{decorated state/transition groupoid}
  \arrow[d, "\text{\scriptsize higher rep.}"] \\
\text{fully dualisable object in a symmetric monoidal $(\infty,n)$-category}
  \arrow[d, "\text{\scriptsize Cobordism Hyp.}"] \\
\text{fully extended $(\infty,n)$\text{-TFT}}
\end{tikzcd}
\]

Existence–uniqueness~\cite{Baez_1995, Lurie2008Classification} identifies the last arrow once a fully dualizable object is supplied; the first arrow is where GCFT lives, turning helix–decorated paths and bordisms into higher representations with explicit operational semantics.

\paragraph{Operational layer (constructive evaluator).}
As in~\cref{sec:constructive-computational-gauge-theory}, the operational semantics is organized by typed boundary data and computational geometric bordisms between them, with composition given by gluing. Linearity supplies a resource-sensitive discipline on boundary data, while totality refers only to the termination and well-definedness of evaluation on the designated core fragment. Coarse-graining, renormalization, and related changes of scale or presentation enter as declared effects whose handlers must preserve the stated compositional and observational structure. Across the regimes below, the same general pattern persists: histories compose along compatible interfaces, while readout is taken through the appropriate invariant data---characters, holonomy classes, Wilson-type line or surface observables, or their higher analogues. The resulting topological theories should be understood as classification targets for the corresponding core structures; metric-dependent Yang--Mills dynamics enters separately through the evaluator.

\medskip

\noindent\emph{Regime ladder.}

\paragraph{(a) Symbolic.}
\emph{Input.} Finite decorated registers with relative type action $V_4^{\mathrm{rel}}$, microscopic flips $(C_2)^4$, and specified local update laws. \emph{Higher representation.} Finite-group $2$-representations, with twist sectors as objects and path homotopies as $1$-morphisms. \emph{Dualizability.} A suitable finite semisimple target may supply duals; full aualizability must still be checked in the chosen higher category. \emph{Topological target.} Two-dimensional Dijkgraaf--Witten theory \cite{Dijkgraaf1990Topological}. \emph{Operations.} Finite symbolic updates and readouts; commuting label transport in the chosen abelian truncation.

\paragraph{(b) Quasi-fluidic.}
\emph{Input.} Compact abelian phase transport and its gauge action groupoid; a candidate finite higher-form truncation uses $(C_2)^4$ with $1$- and $2$-form flux labels; this is a topological sector of, not a replacement for, the continuous quasi-fluidic $U(1)$ regime. \emph{Higher representation.} Discrete $3$-representations of a higher-group enrichment of $(C_2)^4$ (for example via a specified crossed module), with discrete surface-holonomy data. \emph{Dualizability.} Finite higher-group data are candidate inputs; duals and higher adjoints depend on the representation target and require verification. \emph{Topological target.} Three-dimensional higher-form Dijkgraaf--Witten/Yetter quantum double \cite{Yetter1993TQFT}. \emph{Operations.} Loops and surfaces serve as registers; higher Wilson observables provide readouts; coarse-graining is organized through $2$-sheafification.

\paragraph{(c) Fully fluidic.}
\emph{Input.} Non-abelian connections and transport groupoids with realized noncommuting holonomies (e.g. the controlled $SU(2)$ model), together with the microscopic configuration symmetry $(C_2)^2\rtimes D_4\cong(C_2)^4\rtimes C_2$. Here the $D_4$ factor contains chirality flips and strand exchange, acting on the two independent orientation flips by strand exchange. \emph{Higher representation.} Smooth holonomy representations of the decorated path groupoid, with $4$-representations or $2$-connections as candidate extensions when the requisite higher transport and coherence data are supplied. \emph{Dualizability.} Compactness alone supplies no full-dualizability theorem; one must choose a suitable finite or otherwise controlled target and construct the required higher adjoints. \emph{Topological target.} Four-dimensional BF theory is a candidate topological core; the Yang--Mills term is introduced separately through the evaluator. \emph{Operations.} Based transport composition can be noncommutative; class functions of holonomy supply readouts; renormalization is treated as a controlled handler.

\paragraph{(d) Emergent gauge.}
\emph{Input.} A bundle of simple Lie data, for example $SU(2)$, over helix-adapted charts. \emph{Higher representation.} Candidate algebraic or categorical objects associated with line bundle and boundary observables in $\mathsf{Alg}_\infty$, potentially including suitable $E_2$-algebras. \emph{Dualizability.} Full dualizability requires the appropriate duals and iterated adjoints in a fixed symmetric monoidal target; compactness, rigidity, or factorization data alone do not establish it. \emph{Topological target.} Candidate fully extended three-dimensional Chern--Simons (cf.~\cite{Witten1989Jones}) and four-dimensional BF/CS-like topological sectors; Yang--Mills again enters through the metric-sensitive evaluator. \emph{Operations.} The same boundary-compositional interface persists, while intertwiners in the corresponding representation category represent node constraints.

\paragraph{Scope of the dualizability entries.} A finite group, a compact Lie group, a rigid monoidal category, or a topological BF action does not by itself provide a fully dualizable object in an unspecified $(\infty,n)$-category. Full dualizability is a property of the chosen point datum \emph{in its target}, including the requisite iterated adjoints. Accordingly, the assignments in the ladder and table below are candidates to be realized after fixing the target and proving these conditions; their dimensions describe example topological cores, not dimensions deduced from the transport group or from the regime; they are not four established fully extended TFT constructions. In particular, the finite higher-form row describes a controlled topological truncation of the quasi-fluidic regime, not its full continuous $U(1)$ dynamics.

\begin{rem}[Conditional Cobordism-Hypothesis Classification]
\label{rem:conditional-cobordism-hypothesis-classification}
The preceding regime ladder should be read as a collection of candidate topological cores rather than as a completed classification theorem.

Suppose that, for a fixed computational regime, one has constructed:

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item a fully extended structured bordism
\((\infty,n)\)-category carrying the relevant geometric and
computational decorations;

\item a symmetric monoidal target \((\infty,n)\)-category
\(\mathcal{D}\);

\item a symmetric monoidal functor
\[
Z:
\operatorname{Bord}^{\mathrm{comp}}_n
\longrightarrow
\mathcal{D};
\]

\item a fully dualizable object
\[
X:=Z(\mathrm{pt})\in\mathcal{D},
\]
together with the equivariance data required by the chosen tangential or geometric structure.
\end{enumerate}

Under these hypotheses, the Cobordism Hypothesis identifies the fully extended topological theory \(Z\), up to the appropriate notion of equivalence, with the theory classified by \(X\). The present work does not construct all of this higher-categorical data. It identifies the decorated state, transition, bordism, gluing, and readout structures from which such a construction would have to proceed.
\end{rem}

\begin{table}[ht]
    \centering
    \caption{Candidate regime data and topological classification targets (conditional on full dualizability).}
    \label{tab:geometric-computation-regimes}
    \renewcommand{\arraystretch}{1.6} 
    \begin{tabularx}{\textwidth}{| >{\RaggedRight}p{2.2cm} | >{\RaggedRight}X | >{\Centering}p{2.2cm} | >{\RaggedRight}X | >{\RaggedRight}X |}
    \hline
    \textbf{Regime} & \textbf{Candidate point datum} & \textbf{Core $(n)$-TFT} & \textbf{Comments} & \textbf{Dualizability guardrails} \\
    \hline
    \hline
    \textbf{Symbolic}  
    & Finite-group \emph{2-representation} of the decorated groupoid ($V_4$)  
    & 2D Dijkgraaf-Witten 
    & Finite readouts; abelian transport truncation  
    & Finite separable algebra or appropriate finite semisimple target \\
    \hline
    \textbf{Quasi-fluidic}
    & Discrete \emph{3-representation} of a higher-group enrichment of $(C_2)^4$, with surface-holonomy data  
    & 3D DW / Yetter double
    & $\mathbb{Z}_2$ higher-form lattice models; surfaces as registers  
    & Finite higher-group truncation and suitable higher linearization; verify higher adjoints \\
    \hline
    \textbf{Fully fluidic}
    & Smooth non-abelian transport groupoid with $(C_2)^2\rtimes D_4$ configuration symmetry; candidate \emph{4-representation}
    & 4D BF; Yang-Mills via effect  
    & Noncommuting holonomies; renorm as certified handler  
    & Controlled finite or topological sector; specify a higher target admitting the required duality structure \\
    \hline
    \textbf{Gauge}
    & Gauge-reduced field histories; candidate point datum in $\mathsf{Alg}_\infty$ (e.g. $E_2$ of $SU(2)$ lines)
    & Chern-Simons / $(\infty,n)$-TFT; YM via effect
    & Conditional extension to a structured TFT  
    & Quantized categorical or factorization algebras; establish full dualizability in the selected target \\
    \hline
    \end{tabularx}
\end{table}

\noindent\paragraph{Guardrails in 4D: Topological Core vs.\ Metric Effects.}

In four dimensions, the Cobordism Hypothesis classifies \emph{fully extended} topological field theories by \emph{fully dualizable} objects in an appropriate symmetric monoidal $(\infty,n)$-category. This classification is inherently \emph{topological}: it is driven by local-to-global gluing, duals/evaluations, and functoriality under bordism composition, rather than by metric-dependent dynamics~\cite{Freed2012Cobordism}.

Pure Yang--Mills is therefore not an acceptable \emph{core} object for dualizability statements: the Yang--Mills action depends on a choice of metric through the Hodge operator $*$, and it carries propagating local degrees of freedom. To keep the 4D semantics fully compositional, we isolate a metric-free \emph{BF topological core}~\cite{BlauThompson1991BF} and treat the metric-sensitive Yang--Mills term as an \emph{effect} handled by the constructive evaluator. Concretely, one may regard Yang--Mills in first-order form as a deformation of BF theory:
\[
S_{\mathrm{BFYM}}(A,B)
\;=\;
\int_{M} \mathrm{tr}(B\wedge F_A)
\;+\;
\frac{g^{2}}{2}\int_{M}\mathrm{tr}(B\wedge *B),
\]
where $A$ is a connection with curvature $F_A$ and $B$ is an adjoint-valued $2$-form. The BF term is topological (metric-free), while the second term is precisely where metric/scale enters via $*$. In the formal ``topological limit'' $g\to 0$, one recovers BF theory; integrating out $B$ recovers the usual second-order Yang--Mills action.

This mirrors the Plebanski~\cite{Plebanski1977Separation} paradigm: four-dimensional gravity can be presented as \emph{constrained BF theory},~\cite{FreidelSpeziale2012BFGravity} where a BF-type action is supplemented by \emph{simplicity constraints} (or, equivalently, constraint potentials) to recover metric geometry and propagating modes. In our setting, the analogy is operational:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \textbf{Core (candidate for dualisable semantics).} BF-type topological data may support a Cobordism-Hypothesis classification only after a fully extended construction and the necessary dualizability checks.
\item \textbf{Effects (non-topological).} Metric-dependent dynamics (YM terms, constraint potentials, coarse-graining/RG)
implemented as controlled effect-handlers in the evaluator.
\item \textbf{Soundness criterion.} Effect-handlers must preserve symmetric monoidality (gluing/parallel composition)
and must respect boundary gauge-invariant observables (e.g., \ class functions of holonomy such as Wilson loop traces).
\end{itemize}

\paragraph{On the BF/Yang--Mills presentation.}
Any proposed full-dualizability statement in this paper concerns a suitably constructed topological core, not continuum BF theory merely by virtue of being topological; the Yang--Mills sector enters only after the additional dynamical structure described above is supplied. This separation should not be read as a new field-theoretic formulation of Yang--Mills theory. First-order and BF-type presentations of Yang--Mills are well established: Yang--Mills may be formulated as a deformation of topological BF theory \cite{martellini1996bfformalismyangmillstheory}, and the broader class of actions consisting of a BF sector together with a $B$-dependent deformation has long been used in state-sum and spin-foam constructions \cite{freidel1999spinfoamclassicalaction}. The relation is nevertheless subtler than the formal slogan ``BF plus a metric term'': in four dimensions the topological limit carries an enlarged gauge symmetry, and equivalent semi-topological formulations may require auxiliary fields and an enlarged BRST complex \cite{cattaneo1998fourdimensional}. Modern BV--BFV treatments sharpen this point further by showing that the equivalence between first- and second-order Yang--Mills can be formulated compatibly with boundary data and cutting/gluing \cite{cattaneo2014classicalbv,castelasimao2023bvequivalence}.

Our use of this established decomposition is therefore semantic rather than field-theoretically novel. We assign the BF-type and Yang--Mills-type structures different roles inside the geometric computational architecture, with the distinction organized by typed helical data, holonomy-sensitive readouts, and regime-dependent evaluation. The claim is not that BF theory is literally the microscopic theory from which Yang--Mills is obtained by a naive continuous limit, but that the known first-order decomposition provides a natural interface between the compositional structure of the geometric calculus and the additional data required for propagating gauge dynamics.

\paragraph{Geometric Computational Field Theory.}
GCFT organizes smooth geometric processes together with their computational structure through a compositional semantic architecture. In the language of \cref{sec:constructive-computational-gauge-theory}, boundary/interface specifications play the role of types, admissible geometric histories play the role of terms, and composition is realized by gluing. The corresponding field-theoretic structure is therefore organized by the sequence
\[
\text{typed geometric bordisms}
\longrightarrow
\text{semantic evaluation}
\longrightarrow
\text{gauge-invariant observable extraction}.
\]
We first specify the ambient smooth setting in which these objects and their moduli are interpreted.

\begin{defn}[Differentially Cohesive Ambient Topos for GCMs]
\label{def:differentially-cohesive-ambient-topos-for-gcms}

Let
\[
\mathcal E_{\mathrm{GCM}}
\]
be a higher differentially cohesive topos, for example a suitable smooth $\infty$-topos of sheaves on Cartesian spaces, in which smooth spaces, bundles, connections, curvature, differential cocycles, moduli stacks, and holonomy may be represented internally. We assume the usual cohesive adjoint modalities
\[
\Pi \dashv \flat \dashv \mathrm{id} \dashv \sharp
\]
together with a de Rham shape modality
\[
\mathrm{dR}:\mathcal E_{\mathrm{GCM}}
\longrightarrow
\mathcal E_{\mathrm{GCM}},
\]
so that the geometric and differential-cohomological structures used throughout the construction admit an internal formulation \cite{schreiber2013differentialcohomologycohesiveinfinitytopos}.
\end{defn}

The role of $\mathcal E_{\mathrm{GCM}}$ is ambient rather than computational: it is the semantic universe in which the relevant smooth, gauge, higher-geometric, and moduli data live. The computational structure is carried by distinguished boundary objects, histories, their composition laws, and the observables retained under readout.

\begin{defn}[GCM Boundary Type]
\label{def:gcm-boundary-type}

A \emph{GCM boundary type} is a pair
\[
\Sigma=(Y,\sigma),
\]
where $Y$ is a compact smooth $(n-1)$-manifold, possibly with the boundary or stratified structure required by the application, and $\sigma$ denotes the additional data needed to specify an admissible computational interface.

Depending on the regime, $\sigma$ may include bundle and connection data, framing, orientation or chirality sector data, phase or winding variables, conserved charges, allowed mode or defect sectors, regularity conditions, constraint data, obstruction or trivialization data, and a declared family of observable readouts.

The corresponding moduli object of admissible realizations of the boundary type is denoted
\[
\mathcal M(\Sigma)\in\mathcal E_{\mathrm{GCM}}.
\]
Gauge transformations, diffeomorphisms, and other automorphisms are retained in $\mathcal M(\Sigma)$ rather than removed by passage to a naive orbit space.
\end{defn}

\begin{defn}[GCM-structured Bordism]
\label{def:gcm-structured-bordism}

Let
\[
\Sigma_0=(Y_0,\sigma_0),
\qquad
\Sigma_1=(Y_1,\sigma_1)
\]
be GCM boundary types. A \emph{GCM-structured bordism}
\[
W:\Sigma_0\longrightarrow\Sigma_1
\]
is a compact $n$-dimensional smooth bordism with collared boundary
\[
\partial W
\cong
\overline{Y_0}\sqcup Y_1,
\]
equipped with geometric, gauge, computational, constraint, and readout data whose restrictions recover $\sigma_0$ and $\sigma_1$ and which satisfy the declared kinematic admissibility and descent conditions of the theory.

The moduli object of admissible realizations of $W$ is denoted
\[
\mathcal M(W),
\]
with restriction morphisms
\[
\mathcal M(\Sigma_0)
\xleftarrow{\ s\ }
\mathcal M(W)
\xrightarrow{\ t\ }
\mathcal M(\Sigma_1).
\]

A well-typed bordism need not, by definition, solve a chosen dynamical equation. As in \cref{sec:constructive-computational-gauge-theory}, we distinguish the kinematic judgment
\[
W:\Sigma_0\to\Sigma_1
\]
from a dynamical admissibility condition
\[
W\models\mathcal E,
\]
where $\mathcal E$ denotes the differential or variational law imposed in the physical sector under consideration.
\end{defn}

\begin{defn}[GCM Bordism Category]
\label{def:gcm-bordism-category}

Let
\[
\Bord^{\mathrm{GCM}}_n
\]
denote the symmetric monoidal higher category whose objects are admissible GCM boundary types and whose morphisms are GCM-structured bordisms, taken with the appropriate higher morphisms implementing gauge transformations, diffeomorphisms, homotopies, and coherence data.

Sequential composition is gluing along a matched typed interface:
\[
W_1:\Sigma_0\to\Sigma_1,
\qquad
W_2:\Sigma_1\to\Sigma_2
\]
compose to
\[
W_2\circ_{\Sigma_1}W_1:
\Sigma_0\longrightarrow\Sigma_2.
\]
Parallel composition is disjoint union,
\[
\Sigma\otimes\Sigma'
=
\Sigma\sqcup\Sigma',
\qquad
W\otimes W'
=
W\sqcup W',
\]
with the monoidal unit being the empty boundary.

At the level of moduli semantics, gluing is represented schematically by
\[
\mathcal M(W_2\circ_{\Sigma_1}W_1)
\simeq
\mathcal M(W_1)
\times^{h}_{\mathcal M(\Sigma_1)}
\mathcal M(W_2),
\]
where the ordinary fiber product may be replaced by the appropriate homotopy or derived fiber product when gauge automorphisms or higher coherence data are present.
\end{defn}

\begin{rem}[Locality, Descent, and Path Data]
\label{rem:locality-descent-and-path-data}

The notation $\Bord^{\mathrm{GCM}}_n$ does not mean that a single decoration group encodes all additional structure. Different components of a boundary type obey different composition laws: connections restrict and glue by descent, charges may add, defect sectors may compose through specified interface laws, and constraint or obstruction data may require higher coherence conditions.

Likewise, transport data need not factor through the ordinary fundamental groupoid. A connection with nonzero curvature naturally defines transport on the thin path groupoid
\[
\Pi^{\mathrm{thin}}_1(M),
\]
while higher connections may require higher path-groupoid or differential-cohomological refinements; ordinary homotopy data are recovered only in flat or topological reductions.
\end{rem}

\begin{defn}[GCM Semantic Target]
\label{def:gcm-semantic-target}

Let
\[
\mathcal C_{\mathrm{GCM}}
\]
be a symmetric monoidal higher category of GCM-structured states and processes, internal to or presented in $\mathcal E_{\mathrm{GCM}}$. Its objects are the semantic values assigned to admissible boundary types, and its morphisms are the corresponding semantic processes assigned to admissible geometric histories. Its symmetric monoidal product represents parallel composition of independent systems.

The purpose of $\mathcal C_{\mathrm{GCM}}$ is denotational: it records the geometric computational content of a process after gauge redundancy, moduli structure, descent, and the declared equivalence relations have been retained at the appropriate categorical level.
\end{defn}

\begin{defn}[Geometric Computational Field Theory]
\label{def:geometric-computational-field-theory}

An $n$-dimensional \emph{Geometric Computational Field Theory} is a symmetric monoidal functor
\[
Z:
\Bord^{\mathrm{GCM}}_n
\longrightarrow
\mathcal C_{\mathrm{GCM}}.
\]
Thus, to each admissible boundary type $\Sigma$, the theory assigns a semantic state object
\[
Z(\Sigma)\in\mathcal C_{\mathrm{GCM}},
\]
and to each computational geometric bordism
\[
W:\Sigma_0\to\Sigma_1,
\]
it assigns a morphism
\[
Z(W):
Z(\Sigma_0)\longrightarrow Z(\Sigma_1),
\]
with
\[
Z(W_2\circ W_1)
=
Z(W_2)\circ Z(W_1)
\]
up to the coherence data appropriate to the higher-categorical setting, and
\[
Z(W\sqcup W')
\simeq
Z(W)\otimes Z(W').
\]
\end{defn}

The functor $Z$ should not be identified with a quantum amplitude assignment. At the present stage it supplies compositional geometric semantics: it records how typed boundary data, moduli, transport, defects, constraints, and admissible histories compose. A subsequent quantization may act on suitable sectors of this semantic structure, but quantization is not built into the definition of GCFT.

\begin{defn}[Execution Ambient and Observable Extraction]
\label{def:execution-ambient-and-observable-extraction}

Let
\[
\mathcal D_{\mathrm{exec}}
\]
be a symmetric monoidal category with finite limits whose objects and morphisms admit effective external representation, for example through finite symbolic data, rational or algebraic quantities, computable reals, or other effectively represented observable structures.

Let
\[
\mathcal C^{\mathrm{obs}}_{\mathrm{GCM}}
\subseteq
\mathcal C_{\mathrm{GCM}}
\]
denote the subcategory generated by admissible gauge-invariant observables and observable-preserving transformations. An \emph{extraction functor} is a left-exact symmetric monoidal functor
\[
\operatorname{Ex}:
\mathcal C^{\mathrm{obs}}_{\mathrm{GCM}}
\longrightarrow
\mathcal D_{\mathrm{exec}},
\]
which sends gauge-invariant semantic observables---for example, class functions of holonomy, differential-cohomological quantities, conserved or topological invariants, and stable boundary readouts---to effectively representable outputs.
\end{defn}

The resulting semantic pipeline is therefore
\[
\Bord^{\mathrm{GCM}}_n
\xrightarrow{\ Z\ }
\mathcal C_{\mathrm{GCM}}
\supseteq
\mathcal C^{\mathrm{obs}}_{\mathrm{GCM}}
\xrightarrow{\ \operatorname{Ex}\ }
\mathcal D_{\mathrm{exec}},
\]
with all smooth, gauge, moduli, and higher-geometric data interpreted in the ambient universe
\[
\mathcal E_{\mathrm{GCM}}.
\]

\begin{rem}[Modalities as Semantic Projections]
\label{rem:modalities-as-semantic-projections}

The cohesive modalities organize several useful reductions of the ambient geometric semantics. Schematically,
\begin{itemize}
    \item $\Pi$ extracts homotopy-level or topological content;
    \item $\flat$ isolates flat or discrete structure, including sectors useful for symbolic verification;
    \item $\mathrm{dR}$ records de Rham and differential-cohomological information;
    \item $\sharp$ suppresses cohesive structure when codiscrete or externally controlled data are required.
\end{itemize}
These projections act on the ambient geometry and should not be identified with the executable extraction functor $\operatorname{Ex}$. The former reorganize internal semantic structure; the latter selects effectively accessible observables for external readout.
\end{rem}

Operationally, GCFT does not take a functional sum over arbitrary histories as primitive. Local geometric and gauge data are assembled by descent into globally admissible objects of $\mathcal E_{\mathrm{GCM}}$; the typing and constraint structure determines which bordisms belong to the computational process calculus; a chosen dynamical law further selects the physically realized histories; and $Z$ assigns their compositional semantic values. Gauge-invariant observables may then be passed through $\operatorname{Ex}$ to produce executable readouts. Sheafification and descent are therefore components of the constructive semantic architecture, not substitutes for quantum weighting, interference, positivity, or a measure on histories.

\begin{conj}[Computational Cobordism Hypothesis]
\label{conj:computational-cobordism-hypothesis}

In a fully extended version of the theory, such functors are expected to be controlled by appropriate dualizability data, namely by suitable fully dualizable objects in a symmetric monoidal higher-categorical completion of the GCM semantic target, equipped with the tangential, geometric, and computational structure required by the theory.

We therefore conjecture that fully extended GCFTs admit a classification principle analogous to the Baez--Dolan Cobordism Hypothesis: up to the relevant notion of equivalence, a fully extended GCFT is determined by the fully dualizable datum assigned to a point together with its geometric and computational decoration data \cite{Baez_1995}. When the additional computational structure is trivial, or when the relevant connection and decoration data are flat and factor through ordinary homotopy information, the construction should reduce to the corresponding topological or functorial field-theoretic case.
\end{conj}

\paragraph{Operational interpretation.}
The construction separates three semantic levels. At the local level, state and transport data are represented by the appropriate groupoid, Lie groupoid, moduli stack, or higher path object. At the process level, computational control flow is represented by typed GCM bordisms and their gluing. At the semantic level, the symmetric monoidal functor $Z$ assigns compositional meanings to these bordisms, while $\operatorname{Ex}$ selects those invariant outputs that admit effective external readout.

\begin{rem}[Reduction to Simpler Regimes]
\label{rem:reduction-to-simpler-regimes}

The general construction contains several familiar limits. If all additional structure is discrete and factors through ordinary homotopy data, the theory approaches the formal regime of finite-group or topological field theories. If the active transport data are continuous but abelian, such as a $U(1)$ connection or compact phase variable, the semantics remains order-independent at the level of the corresponding transport group. Non-abelian connection data instead introduce path ordering and history-sensitive holonomy, so that gauge-invariant class functions such as Wilson-loop traces become natural readouts. Higher differential or cohomological structure may be retained in $\mathcal E_{\mathrm{GCM}}$ without requiring it to be encoded by a single universal decoration group.
\end{rem}

\begin{ex}[Helical Bordism Computation]
\label{ex:helical-bordism-computation}

Let $I=[0,L]$, and let $M\cong D^2\times I$ be the tubular working region of a regular conical unit helix with core $\Gamma(s)=\gamma_{\chi,\omega}(s)$, cross-sectional radius $a(s)$, and fixed chirality $\chi\in C_2$, as in \cref{def:volumetric-helix}. Let $(N(s),B(s))$ be its smooth Frenet normal frame. The interval parameter $s$ runs from the base toward the apex end, and $r\in[0,1]$ denotes a normalized transverse radius; the physical transverse radius is $r a(s)$. The underlying space is a $3$-ball, while the framing, scale profile, connection, and chirality are additional geometric data.

Fix $0<r<1$. The surface $W_r=S^1\times I$ has the embedded representative
\[
\Phi_r(\varphi,s)=\Gamma(s)+r a(s)\bigl(\cos\varphi\,N(s)+\sin\varphi\,B(s)\bigr),
\]
with $\varphi\in\mathbb R/2\pi\mathbb Z$. Provided the thickness obeys the embedded-tube condition of Chapter~1, $W_r$ is a smooth $2$-dimensional bordism between the transverse circles $S^1_0$ and $S^1_L$. Its abstract topology is cylindrical, but its embedding inherits the conical scale profile.

Let $A$ be a $U(1)$ connection on the trivial circle bundle over $M$, with curvature $F_A=dA$. Its parallel transport defines a functor on the thin path groupoid,
\[
\Hol_A:\Pi^{\mathrm{thin}}_1(M)\longrightarrow BU(1).
\]
The label $\chi$ is retained as fixed geometric sector data, not multiplied as though it were another path holonomy. For $i\in\{0,L\}$ the boundary type $\Sigma_i=(S^1_i,\sigma_i)$ includes the restricted connection, framing, chirality sector, and chosen phase readout. The decorated cylinder determines an admissible GCM-structured bordism
\[
W_r:\Sigma_0\longrightarrow\Sigma_L.
\]

The gauge-invariant boundary holonomies are
\[
u_i=\exp\!\left(i\oint_{S^1_i}A\right)\in U(1),\qquad i\in\{0,L\}.
\]
With the boundary orientation $\partial W_r=\overline{S^1_0}\sqcup S^1_L$, Stokes' theorem gives the boundary compatibility law
\[
u_Lu_0^{-1}=\exp\!\left(i\int_{W_r}F_A\right).
\]
Consequently, for fixed curvature flux and compatible boundary data, its abelian phase-transfer component is the map
\[
\mathcal T_{W_r}:U(1)\longrightarrow U(1),\qquad
\mathcal T_{W_r}(u)=\exp\!\left(i\int_{W_r}F_A\right)u.
\]
Here $\mathcal T_{W_r}$ expresses the relation between boundary observables; for a fixed connection the input and output holonomies are constrained by that same connection, rather than being independent choices.

If two cylinders $W_{01}$ and $W_{12}$ have matching connection and boundary data at their common circle, curvature integrals add under gluing. Hence
\[
\mathcal T_{W_{12}\circ W_{01}}
=\mathcal T_{W_{12}}\circ\mathcal T_{W_{01}}.
\]
This is the explicit compositional law in the abelian readout sector. In the general notation of GCFT, $Z(W_r)$ denotes the semantic morphism of a proposed full theory, whereas $\mathcal T_{W_r}$ is only its phase-transfer component. The extraction functor $\operatorname{Ex}$ retains the gauge-invariant boundary phases when these observables are given effectively representable data. This example does not require a complete construction of $Z$ or a quantum amplitude assignment.

For a concrete smooth connection, use framed transverse polar coordinates $(\rho,\varphi)$ and take
\[
A=\frac{\beta}{2}\rho^2\,d\varphi,\qquad\beta\in\mathbb R.
\]
The $1$-form is smooth at the core because $\rho^2d\varphi$ is smooth in Cartesian disk coordinates. On $W_r$ we have $\rho=r a(s)$, so
\[
u_s=\exp\!\bigl(i\pi\beta r^2a(s)^2\bigr),\qquad
\int_{W_r}F_A=\pi\beta r^2\bigl(a(L)^2-a(0)^2\bigr).
\]
The scale profile therefore changes the boundary phase even though all transverse loops are contractible in $M$. For a flat connection those loop holonomies are trivial, illustrating that the nontrivial phase readout comes from differential-geometric transport rather than ordinary homotopy alone.
\end{ex}

\begin{rem}[Scope of the Categorical Formulation]
\label{rem:scope-of-the-categorical-formulation}

The preceding conjecture should be read as a proposed semantic envelope for GCFT and is not a complete proof of a classification theorem. The role of the categorical language is to organize the data already present in geometric computation: boundary states, admissible histories, gluing, holonomy, and gauge-invariant readout. The fully extended classification problem requires additional higher-categorical infrastructure, including a precise choice of target \(\mathcal{C}_{\mathrm{GCM}}\), a notion of decorated dualizability, and a treatment of higher morphisms between computational histories. These are left as part of the future formal development of the theory.
\end{rem}

\paragraph{Relation to geometric field theory and structured bordism.}
The use of the phrase ``geometric computational field theory'' is meant to distinguish the present construction from existing frameworks for \emph{geometric field theories}. In particular, Ludewig--Stoffel developed a general framework for geometric functorial field theories, in which bordisms are equipped with geometric structures and field theories are required to vary smoothly in families~\cite{LudewigStoffel2021}. Their one-dimensional classification, where geometric field theories over a manifold are related to vector bundles with connection, is especially close in spirit to the transport-theoretic intuition used here. In the present work, however, the emphasis is not on classifying geometric field theories in general, but on isolating a particular computational enrichment of such structures.

Similarly, Grady--Pavlov's Geometric Cobordism Hypothesis provides a broad classification framework for fully extended field theories on bordisms carrying geometric structure, including metrics, connections, complex and symplectic structures, principal bundles with connection, and geometric string structures~\cite{GradyPavlov2021}. This work should be viewed as complementary to that program rather than as a replacement for it. The role of GCFT is to specify a particular kind of geometric structure whose data are computational: helical state, local update laws, admissible interface gluing, holonomy readouts, regularity constraints, and resource-sensitive observational equivalence.

\subsection{From Geometric Semantics to Quantum Field Theory }\label{sec:from-geometric-semantics-to-quantum-field-theory}

The preceding sections have supplied a geometric and categorical semantics for computation: states are represented by structured boundary data, histories by admissible geometric processes, composition by gluing, and observable content by gauge-invariant readout. None of this, by itself, constitutes a quantum field theory. A GCFT may organize the geometry of fields and their compositional behavior while still lacking the additional analytic and probabilistic structures required of QFT: a suitable notion of quantization, a physical state space, locality and factorization, positivity, gauge reduction, continuum control, and a prescription for amplitudes or correlation functions. The purpose of this section is therefore to identify the precise point at which geometric semantics must be supplemented to recover conventional quantum field theory. We begin with geometric quantization and higher prequantum geometry, since these provide the most immediate mathematical comparison to the connection, curvature, holonomy, and moduli data already developed above.

\noindent\paragraph{Why geometric quantization is not taken as primitive.}
The use of the term \emph{prequantum geometry} in the present work requires some clarification. There is an established mathematical meaning of geometric prequantization and geometric quantization, originating in the Kostant--Souriau construction. Given a symplectic manifold
$$
(X,\omega),
$$
geometric prequantization asks for a Hermitian line bundle
$$
L\longrightarrow X
$$
equipped with a compatible unitary connection $\nabla$ whose curvature reproduces the symplectic form, up to the conventional normalization,
$$
F_{\nabla}=-\frac{i}{\hbar}\omega.
$$
Such a prequantization exists only when the corresponding cohomology class satisfies the appropriate integrality condition. Geometric quantization then introduces further structure, most notably a polarization and, where appropriate, metaplectic or half-form corrections, to pass from the prequantum data to a quantum state space and an operator representation of a suitable class of classical observables \cite{kostant1970quantization,souriau1970structure}.

We do not adopt this procedure as the foundational quantization mechanism of GCT. The reason is not an incompatibility with geometric quantization, but an ordering of structures. Ordinary geometric quantization begins with a classical phase space and its symplectic form already specified. In the present framework, however, the phase space itself is not regarded as primitive. The earlier sections instead begin with geometric computational substrates, local state bundles, admissible interfaces, transport laws, gauge identifications, and boundary readouts. Only after these structures have been assembled and reduced by the relevant equivalences may an effective symplectic or presymplectic state space emerge. To impose geometric quantization at the outset would therefore assume part of the structure that GCFT is intended to explain.

Schematically, the distinction is
\[
\text{geometric quantization:}
\qquad
(X,\omega)
\longrightarrow
\text{prequantum bundle}
\longrightarrow
\text{polarized quantum state space},
\]
whereas the present program proceeds through:
\[
\begin{aligned}
\text{helical types}
&\longrightarrow
\text{transport and gluing}
\\
&\longrightarrow
\text{gauge-reduced moduli/process geometry}
\\
&\longrightarrow
\text{effective phase-space data}
\longrightarrow
\text{possible quantization}.
\end{aligned}
\]
This distinction is already visible in the quasi-fluidic regime. There, a $U(1)$-connection on a helical module supplies a phase ledger through holonomy, and curvature measures the failure of phase transport to remain radially constant. These data resemble ordinary prequantum data, but the connection is introduced first as part of the computational transport structure, not as the prequantization of an independently specified symplectic manifold. A genuine identification with geometric prequantization requires an additional step: one must exhibit a closed integral $2$-form $\omega$ on the relevant effective state or moduli space and identify the connection as a differential refinement satisfying
$$
\operatorname{curv}(\nabla)=\omega
$$
with the appropriate normalization. Accordingly, the existence of phase, connection, or holonomy data alone should not be called a completed geometric quantization.

\noindent\paragraph{Covariant phase space as a dynamical bridge.}
A natural intermediate construction is the covariant phase space of a chosen local field theory. Given a Lagrangian $n$-form $L$ on a field bundle, its first variation has the local form
\[
\delta L=\mathcal E(\phi)\cdot\delta\phi+d\theta(\phi;\delta\phi),
\]
where $\mathcal E(\phi)=0$ denotes the Euler--Lagrange equations and $\theta$ is the presymplectic potential current. Its antisymmetrized field-space variation determines the presymplectic current
\[
\omega(\phi;\delta_1\phi,\delta_2\phi)
=\delta_1\theta(\phi;\delta_2\phi)
-\delta_2\theta(\phi;\delta_1\phi),
\qquad
\Omega_\Sigma=\int_\Sigma\omega,
\]
for a hypersurface $\Sigma$ and suitable tangent variations of solutions \cite{LeeWald1990LocalSymmetries}. On shell, $d\omega=0$ for linearized solutions; independence of $\Omega_\Sigma$ from the hypersurface requires the corresponding boundary symplectic flux to vanish or be accounted for. Gauge directions may lie in the presymplectic kernel, but transformations with nontrivial boundary charges need not do so.

This construction is pertinent to GCFT because a dynamically admissible bordism, together with an appropriate variational problem, can determine a relation between the presymplectic data on its incoming and outgoing boundaries. Under additional regularity, reduction, and flux hypotheses, such relations may be modeled by Lagrangian correspondences. The geometric computational typing and gluing rules do not themselves supply $L$, $\theta$, or $\Omega_\Sigma$: these emerge only after a specified dynamical theory and its boundary conditions have been introduced. Covariant phase space therefore provides a possible bridge from computational histories to the effective phase-space structures required by geometric quantization, without conflating prequantization with quantum reconstruction.

\noindent\paragraph{Higher prequantum geometry.}
A substantially closer point of contact is provided by higher prequantum geometry. In the formulation developed by Fiorenza, Rogers, and Schreiber, ordinary prequantization is expressed in terms of the moduli object
$$
\mathbf{B}U(1)_{\mathrm{conn}},
$$
which classifies principal $U(1)$-bundles, equivalently Hermitian line bundles, equipped with a connection. A prequantization of $(X,\omega)$ may then be represented by a differential cocycle
$$
\nabla:X\longrightarrow \mathbf{B}U(1)_{\mathrm{conn}}
$$
whose curvature is $\omega$. Higher prequantization replaces this by
$$
\nabla:X\longrightarrow \mathbf{B}^{n}U(1)_{\mathrm{conn}},
$$
where the target classifies higher $U(1)$-bundles, or gerbes and their higher analogues, with connection, and where the curvature is a closed $(n+1)$-form. In this way, symplectic prequantization becomes the lowest nontrivial member of a hierarchy of pre-$n$-plectic geometries \cite{fiorenzaRogersSchreiber2016,schreiber2016higherprequantum}.

This formulation is especially relevant to GCFT because it treats prequantum data globally and gauge-covariantly. In the cohesive formulation, differential cohomology simultaneously records the underlying topological class, its smooth refinement, connection data, and curvature. Higher Chern--Weil maps then relate moduli of gauge fields to higher differential cocycles and provide prequantum structures for Chern--Simons-type theories and their boundaries and defects \cite{schreiber2013differentialcohomologycohesiveinfinitytopos}. This is considerably closer to the language used here than a bare Hilbert-space quantization procedure: GCFT likewise organizes connections, curvature, holonomy, moduli, defects, and gluing before a Hilbert-space reconstruction has been chosen.

The appearance of $U(1)$ in higher prequantum geometry should not be confused with a restriction of the underlying physical gauge theory to an abelian gauge group. These are logically distinct structures. A non-abelian gauge field may have structure group
$$
G=SU(2),\ SU(3),\ldots,
$$
while a morphism encodes its prequantum data into a higher $U(1)$-connection object. In higher Chern--Weil theory one may, for example, have a differential characteristic morphism of the schematic form
$$
\mathbf{B}G_{\mathrm{conn}}
\longrightarrow
\mathbf{B}^{n}U(1)_{\mathrm{conn}}.
$$
Here $G$ governs the non-abelian field and transport degrees of freedom, while the higher $U(1)$ object records the differential-cohomological phase or action data used in prequantization. Consequently, the transition in GCT from abelian $U(1)$ transport to $SU(2)$- or $SU(3)$-type holonomy does not imply that higher prequantum geometry has ceased to apply. The two uses of group structure occur at different levels.

\noindent\paragraph{A possible GCFT realization.}
This suggests a more precise interpretation of the phrase \emph{prequantum geometry} in the present program. Let
$$
\mathcal{M}_{\mathrm{GCM}}
$$
denote an appropriate moduli object of geometric computational configurations, including the active geometric structure, connection data, boundary conditions, defects, and gauge equivalences of the regime under consideration. If this moduli object carries a closed integral differential form
$$
\Omega_{\mathrm{GCM}}\in\Omega_{\mathrm{cl}}^{n+1} (\mathcal{M}_{\mathrm{GCM}}),
$$
then a technical higher prequantization would consist of a differential refinement
$$
\nabla_{\mathrm{GCM}}: \mathcal{M}_{\mathrm{GCM}}
\longrightarrow
\mathbf{B}^{n}U(1)_{\mathrm{conn}}
$$
such that
$$
\operatorname{curv}(\nabla_{\mathrm{GCM}})
= \Omega_{\mathrm{GCM}}.
$$
Nothing in the present paper proves that such a refinement exists for every GCM or every computational regime. Rather, this equation records the additional structure required for the broad prequantum language used here to coincide with higher prequantum geometry in its established technical sense.

The relation to the earlier holonomy construction is then transparent. In the ordinary $n=1$ case, a connection classified by
$$
\nabla_A:M\longrightarrow \mathbf{B}U(1)_{\mathrm{conn}}
$$
induces parallel transport on the thin path groupoid and hence a holonomy functor
$$
\operatorname{Hol}_{A}:
\Pi^{\mathrm{thin}}_1(M)
\longrightarrow
BU(1).
$$
The latter is therefore a transport-level shadow of the richer differential cocycle: the connection object determines thin transport, thin transport determines loop holonomy, and holonomy supplies the phase readout used by the computational semantics. In schematic form,
$$
\mathbf{B}U(1)_{\mathrm{conn}}
\longrightarrow
\text{connection/transport}
\longrightarrow
\text{thin holonomy}
\longrightarrow
\text{gauge-invariant phase readout}.
$$
This places the phase-ledger construction of \cref{sec:connections-and-phase-ledgers} naturally inside the ordinary differential-geometric boundary of higher prequantum geometry without identifying the two formalisms prematurely.

\noindent\paragraph{What GCFT adds.}
Higher prequantum geometry and GCFT therefore address different parts of the construction. Higher prequantum geometry supplies a natural language for the differential-cohomological refinement of field and phase data: connections, higher connections, curvature, characteristic cocycles, transgression, and their organization over moduli stacks. GCFT adds a computational interpretation to the source geometry. Its primitive data include admissible updates, interfaces, boundary types, gluing laws, computational histories, regime changes, and executable gauge-invariant readouts. The central claim of GCFT is not merely that such geometric data exist, but that their compositional structure may itself constitute computation.

Accordingly, the intended relation is not GCT versus higher prequantum geometry but rather a bridge from computationally structured geometry to higher prequantum refinement to quantization and QFT reconstruction. When an appropriate higher prequantum cocycle exists, it should be regarded as part of the semantic data of the corresponding GCFT sector. The subsequent passage to a quantum theory still requires the additional structures listed below: a measure or weighting, locality and factorization, positivity, gauge resolution, continuum control, and ultimately a physical Hilbert space or equivalent quantum representation. Higher prequantization is therefore not itself the completion of the quantum theory, just as the existence of a connection and holonomy is not.

For this reason, we also refrain from identifying the extraction map
$$
\operatorname{Ex}:
\mathcal{C}^{\mathrm{obs}}_{\mathrm{GCM}}
\longrightarrow
\mathcal{D}_{\mathrm{exec}}
$$
with a polarization. A polarization in geometric quantization selects an admissible subspace of prequantum states from which the quantum state space is constructed. The extraction functor instead records which gauge-invariant geometric observables admit effective external readout. The two operations may eventually interact, but no equivalence between them is assumed here.

The conservative position of the present work is therefore as follows. Geometric quantization is not rejected; it is postponed until a GCFT sector has produced the phase-space structure on which geometric quantization acts. Higher prequantum geometry is closer to the present ontology and provides a natural candidate language for differential-cohomological refinement of GCFT moduli. GCT, however, addresses an earlier question: how the geometric, gauge, and compositional structures that are subsequently prequantized acquire physical and computational meaning in the first place.

\paragraph{Effects, semantic data, and QFT obligations.}
In the tradition of lattice gauge theory~\cite{PhysRevD.10.2445}, we may interpret the constructive tooling as a regulator with admissibility built in. Rather than beginning with an unrestricted formal path integral over all field histories and imposing gauge, locality, or regularity conditions only afterward, we restrict the space of admissible histories at the level of geometric formation rules. Boundary data, gluing constraints, transport data, and regime-dependent readouts are not external decorations; they are part of the syntax of the theory. In this sense, GCFT aims to reduce the space of possible histories before analytic or quantum-field-theoretic reconstruction begins.

This should not be misunderstood as avoiding the ordinary obligations of quantum field theory. A constrained geometric semantics must still supply, or make possible the construction of:

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item a local action or other weighting of admissible histories;
\item a gauge-reduced measure or equivalent quantization prescription;
\item a local and factorizing algebra of observables;
\item positivity conditions sufficient for Hilbert-space reconstruction;
\item unitary Lorentzian evolution or an equivalent unitary
representation of the reconstructed physical symmetries;
\item a nontrivial and controlled continuum limit;
\item a spectrum of physical excitations;
\item anomaly and global-symmetry data;
\item well-defined boundary, defect, and bulk observables.
\end{enumerate}

These are not effects in the programming-language sense, nor optional additions to an otherwise completed theory. They are the conditions by which a compositional geometric semantics becomes a physical quantum field theory rather than merely a kinematic or topological model.

In particular, the term \emph{effect} is not meant as a catch-all for every analytic or quantum-field-theoretic obligation. Effects are controlled operations internal to the semantic framework: examples include Wick rotation, coarse-graining, measurement-induced boundary updates, quotient/readout projections, renormalization-like scale changes, and the introduction of metric-sensitive Yang--Mills dynamics over a more topological compositional core. These operations may transform the semantic data of the theory, but they do not by themselves replace that data.

\begin{center}
\begin{tabular}{
p{0.25\textwidth}
p{0.67\textwidth}
}
\hline
\textbf{Structure}
&
\textbf{Role in GCFT}
\\
\hline

Action/local weight
&
Assigns dynamical preference, phase, or statistical weight to
admissible histories.
\\
\hline
Measure
&
Defines semantic weighting or integration over the reduced space of
histories.
\\
\hline
Locality/factorization
&
Controls how observables assigned to local regions compose, descend,
and reconstruct global observables.
\\
\hline
Positivity
&
Supplies the positivity condition required for Hilbert-space
reconstruction from Euclidean data.
\\
\hline
Unitarity
&
Requires the reconstructed Lorentzian evolution and symmetry action to
preserve the physical inner product.
\\
\hline
Gauge resolution
&
Removes or resolves redundant field descriptions, for example through
gauge fixing, BRST cohomology, or the BV formalism.
\\
\hline
Continuum limit
&
Provides a scaling or refinement theorem relating the regulated
geometric model to a continuum theory.
\\
\hline
Spectrum
&
Records the physical excitations and reconstructed dynamical
generators of the theory.
\\
\hline
Anomalies
&
Encode obstructions, inflow data, and global consistency conditions.
\\
\hline
Observables
&
Form the gauge-invariant readout algebra or semantic target of the
theory.
\\
\hline
Effects
&
Implement controlled changes of regime or presentation, such as Wick
rotation, coarse-graining, or readout projection.
\\

\hline
\end{tabular}
\end{center}

\paragraph{Wick rotation.} Wick rotation may be regarded as a controlled effect on suitable analytic classical data, bringing instanton-like sectors, compactness phenomena, and tunneling configurations into view. Such analytic continuation is not defined on arbitrary real geometric histories. At the quantum level the reconstruction effect instead takes a family of Euclidean correlation functions of the designated observables, with the appropriate Osterwalder--Schrader hypotheses as its admissibility conditions, to a Lorentzian quantum theory. Reflection positivity constrains the Euclidean input; it is not a consequence of changing signature. Classical moduli-space compactness and quantum reconstruction therefore remain distinct tasks.

\paragraph{A regulated gauge--Higgs example.} A concrete candidate for the Euclidean input can be obtained from the compact $U(1)$ interface energy~\eqref{eq:qf-interface-energy}. On a finite hypercubic Euclidean spacetime lattice, take one phase variable at each vertex and one independent link angle per unoriented edge (with the opposite orientation assigned its negative). The normalized Gibbs measure is
\[
 d\mu_\beta(\theta,A)=Z_\beta^{-1}e^{-\beta\mathcal E(\theta,A)}
 \prod_{i\in V}\frac{d\theta_i}{2\pi}\prod_{e\in E}\frac{dA_e}{2\pi},
 \qquad \beta>0,
\]
where $E$ now indexes the chosen independent links. Compactness makes the partition function $Z_\beta$ finite and positive. This measure gives a statistical evaluation of the same Wilson-type plaquette and gauge--Higgs link functional, distinct from the deterministic relaxation in~\eqref{eq:qf-gradient-flow}. With a time-reflection-symmetric lattice, standard reflection-positive Wilson and gauge--Higgs interaction weights and compatible boundary conditions, one obtains the lattice positivity condition
\[
 \int \overline{f(\vartheta x)}\,f(x)\,d\mu_\beta(x)\geq 0,
\]
for positive-time observables $f$, where $x=(\theta,A)$ and $\vartheta$ is the lattice time reflection (including its action on oriented links). The character expansion of the compact $U(1)$ weights $e^{c\cos\phi}$ has nonnegative Fourier coefficients for $c\geq0$, supplying the standard positivity mechanism for reflection-crossing Wilson interactions. The gauge--Higgs construction and positive transfer-matrix framework of Osterwalder and Seiler~\cite{OsterwalderSeiler1978} then supply a regulated route to a Hilbert space and Euclidean time evolution, with time-translation-invariant couplings in the transfer direction for a single transfer matrix. This example uses the usual reflection-positive lattice hypotheses, not an arbitrary GL or its gradient flow. A continuum quantum reconstruction would require control of the limiting correlations, including Euclidean covariance and the remaining reconstruction conditions; the correspondence between this Gibbs evaluation and the underlying deterministic geometry remains to be established.

\paragraph{Locality and factorization.}
The gluing law of GCFT supplies only the geometric skeleton of locality. A physical field theory must additionally assign observables to regions in a way that is compatible with inclusion, separation, and local-to-global composition. Schematically, for pairwise disjoint regions
\[
U_1,\ldots,U_k\subset V,
\]
one expects structure maps
\[
\mathcal{O}(U_1)\otimes\cdots\otimes\mathcal{O}(U_k)
\longrightarrow
\mathcal{O}(V)
\]
that are associative, symmetric up to the appropriate grading, and compatible with refinement of the chosen regions. A sufficiently strong descent or factorization condition then determines observables on a larger region from compatible local data~\cite{CG17}.

In a Lorentzian reconstruction, locality also includes causal compatibility. For spacelike-separated regions \(U\) and \(V\), the corresponding physical observables should commute, or graded-commute:
\[
[\mathcal{O}(U),\mathcal{O}(V)]_{\pm}=0.
\]
This is the familiar local-algebraic condition of quantum field theory~\cite{HK64}. It is stronger than the claim that geometric histories can be glued. The present GCM interface structure provides a candidate local decomposition, but one must still prove that the resulting observable assignment satisfies the required factorization, descent, and causal-commutativity properties.

This distinction is especially important in the gauge regime. Gauge constraints may prevent the physical Hilbert space or observable algebra from factorizing naively across a spatial boundary. Boundary charges, edge modes, and Gauss-law constraints can couple the two sides even when their microscopic carriers are spatially separated~\cite{DonnellyFreidel2016}. Accordingly, locality should be formulated at the level of the appropriate boundary and observable categories rather than assumed from a tensor-product decomposition of microscopic state spaces.

\paragraph{Unitarity and reconstruction.}
Reflection positivity is one route from a Euclidean presentation to a unitary Lorentzian theory, but positivity and unitarity should not be identified. Given Euclidean correlation functions satisfying the Osterwalder--Schrader conditions, one may reconstruct a Hilbert space, a vacuum, and Lorentzian fields with the corresponding unitary structure~\cite{OsterwalderSchrader1973,OsterwalderSchrader1975}. Reflection positivity is therefore a constraint on the Euclidean semantic data from which unitarity may be reconstructed.

Once a Lorentzian clock or time-translation structure has been identified, physical evolution should act by operators
\[
U(t):\mathcal{H}_{\mathrm{phys}}
\longrightarrow
\mathcal{H}_{\mathrm{phys}}
\]
satisfying
\[
U(t+s)=U(t)U(s),
\qquad
U(t)^{\dagger}U(t)=\operatorname{id},
\]
together with the relevant continuity and spectral conditions. More generally, the reconstructed spacetime and internal symmetries should act unitarily on the physical Hilbert space.

Neither reversibility of the microscopic geometric dynamics nor linearity of the proposed type system proves this condition. Linearity expresses a resource and composition discipline; microscopic reversibility says that an update can be inverted. Unitarity is an additional analytic statement about the physical inner product, probabilities, and reconstructed symmetry representation. GCFT must therefore show how its deterministic geometric evolution gives rise to a positive physical state space and unitary observable dynamics rather than treating unitarity as a consequence of compositionality alone.

\paragraph{Cluster decomposition and infrared independence.}
A further requirement of physical reconstruction is cluster decomposition: the recovery of effective independence between widely separated local observables. Geometric compositionality and causal locality do not by themselves guarantee this property. For gauge-invariant local observables $A(x)$ and $B(y)$ in a suitable vacuum sector, one expects the connected correlation function
\[
\langle A(x)B(y)\rangle_c
=
\langle A(x)B(y)\rangle
-
\langle A(x)\rangle\langle B(y)\rangle
\]
to vanish as the spacelike separation between $x$ and $y$ becomes large. In a massive theory, appropriate spectral assumptions may yield exponential clustering, whereas massless excitations can produce algebraically decaying correlations. The precise statement depends on the vacuum, spectrum, and choice of local observable algebra~\cite{StreaterWightman2000,GlimmJaffe1987QuantumPhysics}.

This requirement is especially relevant to GCFT because spatially separated geometric excitations may retain common holonomy, boundary constraints, or topological data. Such global relationships do not necessarily represent persistent connected correlations between local observables. Conversely, the existence of a common gauge configuration does not establish cluster decomposition. A successful low-energy reconstruction must therefore distinguish nonlocal topological information and gauge constraints from ordinary connected correlations, and demonstrate that the latter exhibit the appropriate long-distance behavior within the physical sector under consideration. Cluster decomposition is thus an additional infrared consistency condition, not an automatic consequence of geometric gluing, gauge invariance, or compositional closure.

\paragraph{Gauge fixing, BRST, and BV resolution.}
The quotient by gauge transformations also requires more than an informal declaration that gauge-equivalent histories represent the same state. A naive integral over the space of connections
\[
\mathcal{A}(P)
\]
overcounts entire gauge orbits. One must either integrate directly over an appropriate quotient object
\[
[\mathcal{A}(P)/\mathcal{G}(P)]
\]
or choose a resolution that handles the redundancy while preserving the physical observables.

In conventional perturbative gauge theory, gauge fixing introduces auxiliary fields and ghost variables, while BRST symmetry packages the residual gauge invariance cohomologically. Physical observables are represented by BRST cohomology classes rather than arbitrary gauge-dependent functions of the fields~\cite{BRS76}. For reducible, open, or field-dependent gauge symmetries, the Batalin--Vilkovisky formalism enlarges the field space by ghosts and antifields and replaces the naive quotient by a derived resolution. At the classical level, the extended action \(S_{\mathrm{BV}}\) satisfies the classical master equation
\[
\bigl(S_{\mathrm{BV}},S_{\mathrm{BV}}\bigr)=0,
\]
while quantization requires an appropriately regularized and renormalized solution of the quantum master equation~\cite{BV81}.

In GCFT terms, gauge fixing is not a physical effect that changes the computational state. It is an auxiliary choice of presentation used to evaluate a quotient by redundancy. BRST or BV data belong to the quantization and consistency layer: they ensure that the measure, renormalization prescription, and observable algebra descend correctly to gauge-invariant information. Different gauge choices must therefore produce equivalent boundary readouts and correlation functions.

A complete gauge-computational field theory would ultimately require one of two constructions:

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item a direct stacky or derived integration theory on the moduli of
geometric computational histories; or

\item a BRST/BV-type resolution whose cohomology computes the same
gauge-invariant observable content.
\end{enumerate}

The present paper supplies the underlying groupoid, boundary, and holonomy data, but does not yet construct this full quantum gauge resolution.

\paragraph{Relativistic particle sectors.}
In an effective Minkowski regime, stable one-particle sectors should carry positive-energy irreducible unitary representations of the covering Poincar\'e group, following Wigner's classification~\cite{Wigner1939}. In the ordinary particle sectors, invariant mass labels a momentum orbit, while spin or helicity is determined by the corresponding little-group representation: $SU(2)$ for massive particles and the double cover of the massless little group, with its translation subgroup acting trivially for finite-helicity representations. This supplies a kinematic classification independently of the microscopic constitution of an excitation. The identification of such representations with stable excitations of geometric computation, including the construction of the physical Hilbert space and symmetry action, remains an open reconstruction problem. Unstable resonances and sectors without isolated one-particle states require separate spectral treatment.

\paragraph{Spin and statistics as a reconstruction constraint.}
Recovering spinorial degrees of freedom is not by itself sufficient to recover fermionic matter. Spin specifies how a field transforms under the relevant spacetime symmetry, while statistics specifies how multiparticle states behave under exchange. In relativistic quantum field theory these structures are tied together by the spin--statistics connection: under the standard assumptions of relativistic covariance, positive energy, and causal locality, half-integer-spin fields obey fermionic statistics while integer-spin fields obey bosonic statistics~\cite{Pauli1940SpinStatistics}.

This distinction matters for GCFT. A geometric construction may produce spinor bundles, chiral modes, or defect sectors transforming in spinorial representations without yet establishing the exchange law of the corresponding excitations. A successful reconstruction must also show that multiparticle composition carries the appropriate
\(\mathbb{Z}_2\)-grading, so that spacelike-separated fields satisfy the
corresponding graded locality condition
\[
\mathcal{O}_1(x)\mathcal{O}_2(y)
=
(-1)^{|\mathcal{O}_1||\mathcal{O}_2|}
\mathcal{O}_2(y)\mathcal{O}_1(x),
\qquad
x\text{ and }y\text{ spacelike separated},
\]
for homogeneous observables of definite parity.

From the present viewpoint, spin--statistics is therefore a local-to-global consistency requirement. Local geometric data determine the transformation type of an excitation, but the statistics of identical excitations is a rule governing their global composition and exchange. GCFT does not presently derive this rule from helical microgeometry. It requires that any Lorentzian reconstruction claiming to recover ordinary fermionic and bosonic sectors reproduce the standard spin--statistics relation.

\paragraph{CPT symmetry as a reconstruction constraint.} The discrete geometric operations available in the helical substrate should not be identified directly with charge conjugation, parity, and time reversal in relativistic quantum field theory. In particular, spatial chirality reversal does not by itself implement conjugation of gauge representations, and reversal of a geometric history need not define a physical time-reversal symmetry. The present construction therefore neither assumes a primitive CPT symmetry nor predicts its violation. Rather, CPT invariance is required of any effective Lorentz-covariant, local quantum field theory reconstructed from the geometric computational substrate under the standard hypotheses of the CPT theorem~\cite{StreaterWightman2000}. Establishing those hypotheses, or equivalently constructing the corresponding effective CPT operation, remains an open obligation of the program.

\paragraph{Supersymmetry and the stability of the geometric vacuum.}
The present formulation of GCFT does not assume supersymmetry as a primitive symmetry of the helical type system. In conventional quantum field theory, supersymmetry is a graded extension of spacetime symmetry whose supercharges relate bosonic and fermionic degrees of freedom~\cite{HaagLopuszanskiSohnius1975}. In suitable supersymmetric theories, the associated algebra provides energy bounds, protected states, nonrenormalization properties, and powerful localization techniques (for a gauge-theoretic example, see~\cite{Pestun2012}). These results offer important mathematical models for constructing and evaluating constrained sectors of gauge dynamics. They do not, however, establish that supersymmetry is necessary for the existence of a stable vacuum.

Our proposed interpretation is that supersymmetric or cohomologically protected theories may occur as distinguished effective regimes of geometric computation rather than as mandatory properties of its microscopic ontology. In such regimes, special holonomy, preserved spinors, constrained moduli, or additional graded structures may restrict the admissible dynamics sufficiently to make selected observables exactly calculable. This is analogous, at the level of computational semantics, to restricting a general evaluator to a protected fragment whose invariant content survives specified deformations. The analogy must not be mistaken for a construction of supersymmetry: an actual supersymmetric sector requires a graded state space and supercharges satisfying the appropriate algebra. In particular, a cohomological or topological gauge construction does not become a supersymmetric localization theory merely because it possesses a constrained action or a finite-dimensional moduli space.

\paragraph{Nonsupersymmetric vacuum selection.}
In the absence of primitive supersymmetry, the proposed stabilization mechanism is variational and geometric. Let $\mathcal C_{\mathrm{adm}}$ denote a suitably regular space of admissible geometric configurations, including the relevant framing, connection, interface, and dynamical data, and let $\mathcal G$ denote its gauge redundancy. Once an effective dynamical theory has supplied a physically meaningful energy functional, we seek a distinguished gauge-equivalence class $[q_\star]\in\mathcal C_{\mathrm{adm}}/\mathcal G$ satisfying
\[
\delta E[q_\star]=0,
\qquad
\delta^2 E[q_\star](\eta,\eta)\geq 0
\]
for all admissible physical perturbations $\eta$, with gauge directions removed. A stronger local stability criterion would be a coercive estimate
\[
E[q]-E[q_\star]
\geq c\,d([q],[q_\star])^2,
\qquad c>0,
\]
in a neighborhood of the proposed vacuum, with the distance and function-space topology specified by the dynamical model. Such a bound must be understood modulo gauge and any genuinely unstabilized massless or symmetry directions. It would establish a controlled local energetic minimum, not automatically a quantum mass gap or an absolutely stable vacuum.

The quasi-fluidic $U(1)$ model of \cref{sec:abelian-lattice-gauge-dynamics} supplies an elementary example of this strategy. Its gauge-invariant interface energy is bounded below, and under the unforced gradient-flow dynamics one obtains
\[
\frac{dE}{dt}
=
-\gamma_\theta\sum_i
\left(\frac{\partial E}{\partial\theta_i}\right)^2
-\gamma_A\sum_e
\left(\frac{\partial E}{\partial A_e}\right)^2
\leq 0.
\]
Thus the chosen energy is a Lyapunov function for the finite-dimensional dissipative system: evolution cannot increase it. This demonstrates a limited nonsupersymmetric stability mechanism within the abelian computational corridor. It does not establish an isolated vacuum, a Lorentzian quantum ground state, or a corresponding theorem for the non-abelian continuum theory. In particular, the energy functional is presently a controlled model of interface dynamics, not a unique action derived from the helical substrate.

\paragraph{Topological protection and dynamical robustness.}
The geometry offers a second possible source of robustness through conserved winding, flux, defect, and holonomy data. When an admissible configuration space decomposes into dynamically inaccessible sectors, continuous evolution may be prevented from unwinding a specified charge without crossing a forbidden or singular configuration. Such restrictions can protect states or defects, but they do not by themselves select an energetic vacuum. The distinction is especially important for finite twin-helical modules, whose underlying topology is contractible: any claimed winding protection must arise from additional boundary conditions, defects, fields, or restrictions on admissible deformations, rather than from the topology of the carrier alone.

Even in a genuinely protected sector, energetic collapse, spreading, changes of scale, and transitions through other allowed histories must be controlled. We therefore distinguish topological conservation from energetic stabilization and from nonperturbative quantum stability. A successful construction would need both an appropriate invariant of admissible histories and an energy or action estimate preventing destabilizing deformations. The preservation of an invariant under geometric gluing is an important compositional requirement, but is not sufficient to establish the lifetime of a physical excitation.

\paragraph{Quantum corrections and the status of the vacuum.}
The ultimate vacuum problem belongs to the effective quantum theory, not only to the classical geometry. In a regime possessing physical moduli $m^i$, one would seek a renormalized effective potential satisfying
\[
\left.
\frac{\partial V_{\mathrm{eff}}}{\partial m^i}
\right|_{m=m_\star}=0,
\qquad
\left.
\frac{\partial^2 V_{\mathrm{eff}}}
{\partial m^i\partial m^j}
\right|_{m=m_\star}
\succeq 0
\]
on the physical moduli directions, with strict positivity where stabilization is required. Radiative corrections, scale dependence, and possible nonperturbative transitions must then be analyzed (cf.~\cite{ColemanWeinberg1973}). A local minimum may describe a metastable state rather than an absolute ground state; in that case, the decay channels and their suppression must be established separately~\cite{Coleman1977FalseVacuum}. The absence of supersymmetry also leaves questions of radiative naturalness and vacuum-energy renormalization open. Neither a stable geometric configuration nor a positive physical excitation gap alone explains the observed cosmological constant~\cite{Weinberg1989CosmologicalConstant}.

The intended GCFT program is therefore to derive stability from the dynamics of admissible geometric configurations, supplemented where appropriate by conserved charges, energetic barriers, and controlled reduction to physical observables. Supersymmetry remains a possible effective enhancement and a valuable source of protected comparison models, but is not imposed as the fundamental vacuum-protection principle. At present, GCFT has not derived a unique microscopic energy functional, established a globally stable physical vacuum, or shown that such stability survives quantum reconstruction and the continuum limit. These are independent dynamical obligations, rather than consequences of geometric regularity, computational totality, or compositional closure alone.

\paragraph{Measurement, continuum limits, and anomalies.}
Measurement may alter boundary conditions, admissible continuations, or the readout data available to an observer, and in this limited sense it may be represented by an effect-like operation. The probabilities of its outcomes, however, require additional semantic data: a measure, state, or weighting on the relevant space of admissible configurations or histories. Likewise, the observable algebra is not itself an effect. It specifies which features of the underlying process survive as physical readouts, including holonomy traces, Wilson-loop-type observables, defect charges, boundary operators, spectral quantities, and moduli invariants. Thus one should distinguish the change of presentation or boundary data from weighting of histories and extraction of physical observables.

The continuum limit has a similarly distinct status. Coarse-graining and renormalization may be implemented as transformations between regulated descriptions, but the existence of a nontrivial continuum theory is not an operation that can be postulated. It is a limiting statement to be established. A finite or regulated helical system may possess gaps, stable sectors, conserved quantities, or finite-dimensional readouts; the physical question is whether an appropriate family of such structures persists under refinement. One must therefore identify a directed family of regulated theories, specify the observables being compared, and show that their correlation, spectral, or transport data approach a well-defined continuum limit. In a Yang--Mills realization, for example, any proposed mass gap must remain separated from zero uniformly in the continuum limit rather than being merely a feature of a finite regulator (cf.~\cite{JaffeWitten2000YangMillsProblem}).

Anomalies play an even more structural role. Classically compatible local symmetry data need not admit a globally consistent quantum realization. An anomaly is precisely such an obstruction: the local gauge, symmetry, or gluing rules cannot be promoted to globally well-defined quantum data without additional structure \cite{AlvarezGaumeWitten1984GravitationalAnomalies,Freed2014Anomalies}. Accordingly, anomaly cancellation is not an optional consistency check performed after the theory has been constructed; it is a condition on whether the proposed local semantics can exist globally at all.

In geometric terms, the obstruction may appear through the failure of a partition function or state assignment to descend to an ordinary function on the quotient by gauge. Instead, it may transform as a section of a nontrivial line bundle, or more generally define higher cocycle data over the relevant moduli space. Local anomalies are detected infinitesimally, while global anomalies can remain even when the local anomaly polynomial vanishes. Anomaly inflow supplies a corresponding repair mechanism: an anomalous boundary theory may become consistent as the boundary of a higher-dimensional invertible theory whose variation cancels the boundary obstruction \cite{Freed2014Anomalies}.

This makes anomalies especially natural from the present viewpoint. GCFT is built around the passage
\[
\text{local geometric data}
\longrightarrow
\text{compatible gluing}
\longrightarrow
\text{global process semantics}.
\]
An anomaly records a failure of this passage after quantization. It is therefore closely related to failed descent, nontrivial cocycle data, boundary inflow, and obstructions to defining a globally consistent observable theory. Any proposed gauge-computational semantics must reproduce the anomaly structure of the effective field theory it claims to recover; otherwise the local geometric model and the quantum theory do not define the same global physics.

The intended architecture is therefore as follows:

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \textbf{Core geometry.}
Helical local normal forms, admissible interfaces, transport, connections, curvature, and defects.

\item \textbf{Compositional semantics.}
Boundary objects, geometric histories, gluing, disjoint union, and observational equivalence.

\item \textbf{Dynamical weighting.}
Local actions, statistical weights, or phase assignments on admissible histories.

\item \textbf{Gauge resolution.}
Quotient-stack, gauge-fixing, BRST, or BV data sufficient to remove redundant descriptions without changing physical observables.

\item \textbf{Observable locality.}
A local net or factorization structure for bulk, boundary, and defect observables, together with the required descent and causal-commutativity conditions.

\item \textbf{Effects.}
Wick rotation, measurement-induced boundary updates, coarse-graining, renormalization, and quotient/readout projection.

\item \textbf{Reconstruction and consistency.}
Positivity, unitarity, gauge invariance, covariance, anomaly cancellation or inflow, and compatibility with gluing.

\item \textbf{Scaling and outputs.}
A nontrivial continuum limit, reconstructed Hilbert spaces, spectra, gaps, correlation functions, scattering data, and deformation-stable invariants.
\end{enumerate}

This separation is essential. The effect structure organizes changes of presentation and regime, but it does not excuse the theory from reconstructing the physical content normally supplied by quantum field theory. Rather, the goal is to reorganize where these obligations enter. GCFT seeks to build admissibility into the geometric syntax of histories, then recover measures, observables, spectra, and continuum behavior from the resulting constrained semantic structure. If successful, the framework would not eliminate the analytic burdens of quantum field theory. Still, it would relocate them to a setting in which the allowed histories, boundary data, and gauge-compatible readouts are already geometrically disciplined.

\paragraph{On topological Lagrangians.}
A useful historical precedent for the present viewpoint is the Atiyah--Jeffrey~\cite{ATIYAH1990119} reinterpretation of Donaldson--Witten theory through the Mathai--Quillen formalism. In that setting, the topological gauge action is not merely a dynamical functional placed into a formal path integral. Rather, it may be understood as the field-theoretic realization of an infinite-dimensional Mathai--Quillen representative of a Thom or Euler class. Schematically, the relevant section is given by the anti-self-dual curvature condition
\[
s(A)=F_A^{+},
\]
so that the resulting cohomological theory localizes onto the zero locus
\[
F_A^{+}=0
\]
and hence onto the corresponding moduli space of gauge-equivalence classes of solutions. The action therefore packages geometric information about the solution space into a form suitable for invariant evaluation.

This provides a useful precedent for GCFT, but the analogy should be stated carefully. In the present field theory, compositional semantics, dynamical weighting, and observable extraction are distinct operations. The functor
\[
Z:\Bord_n^{\mathrm{GCM}}\longrightarrow\mathcal C_{\mathrm{GCM}}
\]
assigns semantic content to admissible geometric histories; a Lagrangian or analogous weighting selects or weights dynamically relevant histories; and the extraction functor
\[
\operatorname{Ex}:
\mathcal C_{\mathrm{GCM}}^{\mathrm{obs}}
\longrightarrow
\mathcal D_{\mathrm{exec}}
\]
records which gauge-invariant observables admit effective external readout. Atiyah--Jeffrey supplies a precise example in which the dynamical/cohomological weighting itself has a geometric localization interpretation, rather than functioning as an opaque weighting of arbitrary configurations.

The comparison is consequently strongest in topological and cohomological sectors, where localization compresses an infinite-dimensional field space onto deformation-stable moduli data. It does not imply that generic metric-dependent gauge dynamics can be replaced by topological localization, nor does it supply the constructive, typed, or executable semantics sought here. In particular, it does not resolve the genuinely dynamical problems of four-dimensional Yang--Mills. Its relevance is instead structural: it demonstrates that a gauge-theoretic action can, in an appropriate sector, encode a geometric localization mechanism whose output is invariant information associated with a moduli problem.

\paragraph{Why Lagrangians appear: local scoring, gluing, and invariance.}

Given the above comparison, a recurring question from the physics side is why, then, our dynamics are presented (in the fluidic/gauge regimes) via an ``action principle'' in the first place. In the present framework, this is not an aesthetic choice but a structural one. Once one insists that (a) evolution is \emph{local}, (b) composite processes are formed by \emph{gluing}, and (c) the description is \emph{coordinate/gauge invariant}, the natural notion of ``cost'' for a geometric process is provided by Lagrangian densities compatible with these requirements.

\paragraph{Local scoring and additivity under gluing.}
Let $M$ be a spacetime region (or computational bordism) and let $\phi$ denote the relevant geometric field data (e.g.\ a connection, framing field, or helix-state field) subject to prescribed boundary conditions on $\partial M$. We seek a functional
\[
S_M[\phi]\in \mathbb{R}
\]
interpreted as the score/cost of realizing the process $\phi$ on $M$. The minimal structural requirements are:

\begin{enumerate}
\item \textbf{Locality.} $S_M[\phi]$ depends on $\phi$ through its local jets (a finite number of derivatives), so that modifications supported in a small region only affect the score locally.
\item \textbf{Gluing additivity.} If $M=M_1\cup_\Sigma M_2$ is obtained by gluing along an interface $\Sigma$ and $\phi$ restricts compatibly, then
\[
S_{M}[\phi] \;=\; S_{M_1}[\phi|_{M_1}] \;+\; S_{M_2}[\phi|_{M_2}],
\]
up to boundary/interface terms that depend only on the glued data on $\Sigma$ (for a boundary-compatible variational formulation, cf.~\cite{LeeWald1990LocalSymmetries,cattaneo2014classicalbv}).
\item \textbf{Invariant symmetry.} $S$ is invariant under the relevant redundancy group: diffeomorphisms (when applicable) and gauge transformations for connection-valued data.
\end{enumerate}

For regular finite-jet local functionals of the Lagrangian class considered here, one uses a representation (up to boundary terms) as an integral of a \emph{local density},
\[
S_M[\phi] \;=\; \int_M \mathcal{L}(\phi,\nabla \phi,\ldots)\,,
\]
where $\mathcal{L}$ is built from coordinate- and gauge-invariant contractions of the available geometric tensors (metric, volume form, curvature, covariant derivatives, etc.). This is the precise sense in which a Lagrangian is the canonical ``local score'' compatible with gluing and invariance.

\paragraph{Stationarity, not optimization.}
The variational condition
\[
\delta S_M[\phi]=0
\]
does not assert that Nature ``minimizes'' $S$ in a global sense; rather, it singles out histories that are \emph{stable under first-order perturbations} with fixed boundary data, yielding Euler--Lagrange equations \cite{Arnold-ClassMech}. This stationarity principle is the natural compatibility condition between local scoring and compositional evolution, and it is the mechanism by which continuous field descriptions produce constraint equations and conservation laws via Noether-type arguments~\cite{Noether1918}.

\paragraph{Topological core versus evaluator.}
In the GCFT viewpoint, an action decomposes conceptually into a \emph{compositional core} that depends only on topological/geometric structure needed for gluing and typing of interfaces, and an \emph{evaluator term} that penalizes ``difficulty'' (curvature/strain/instability) and selects physically realizable histories. This mirrors our BF/Yang--Mills split. BF-type terms are first-order, local, and naturally compatible with gluing; they encode kinematic constraints (flatness, defect charges, coupling to sources). Yang--Mills-type terms introduce a metric-sensitive cost for curvature and thereby define an effective dynamics/regularization. Concretely, for a connection $A$ with curvature $F_A$, one has the paradigmatic pair
\[
S_{\mathrm{BF}}(A,B)=\int_M \mathrm{tr}(B\wedge F_A),
\qquad
S_{\mathrm{YM}}(A)=\int_M \|F_A\|^2\,\mathrm{vol}_g,
\]
where $S_{\mathrm{BF}}$ supports gluing-amenable constraint semantics and $S_{\mathrm{YM}}$ acts as an evaluator (a resource/energy functional) selecting stable configurations. In our setting, the ``fully fluidic'' regime corresponds to the existence of such a local invariant evaluator; lower regimes (quasi-fluidic, symbolic) arise when only coarser readouts of the geometry are verifiable or when dissipation/coarse-graining dominates.

\paragraph{Dissipation and arrows.}
Finally, many effective evolutions used in modeling (including ours in certain regimes) are not strictly Hamiltonian. This is compatible with the above: one may introduce a dissipation functional so that evolution follows a gradient-like flow for the evaluator (a Lyapunov monotone). In that case, the Lagrangian/action continues to serve as the correct local score compatible with gluing. At the same time, the \emph{effective} time evolution becomes a semigroup on the verifiable state space.

\paragraph{The role of the action.}
GCFT does not reject Lagrangian or action-based formulations. It rejects the stronger claim that an action functional, by itself, specifies the complete ontology and semantics of a physical theory.

Let
\[
\operatorname{Hist}_{\mathrm{adm}}(Y_0,Y_1)
\]
denote the space or groupoid of geometrically admissible histories between boundary data \(Y_0\) and \(Y_1\). The geometric formation rules determine which histories belong to this space. An action is then additional data
\[
S:
\operatorname{Hist}_{\mathrm{adm}}(Y_0,Y_1)
\longrightarrow
\mathbb{R}
\]
in either signature, with its Euclidean or Lorentzian interpretation determining the weighting prescription.

Classically, the stationary points of \(S\) select distinguished histories. In a quantum or statistical reconstruction, \(S\) contributes a weight such as
\[
e^{-S_E}
\qquad\text{or}\qquad
e^{iS/\hbar}.
\]
Thus the action weights or selects admissible geometry; it does not define admissibility, gauge equivalence, boundary composition, or the observable algebra by itself.

Compatibility with gluing requires locality of the action. For compatible histories \(W_1:Y_0\to Y_1\) and
\(W_2:Y_1\to Y_2\), one expects
\[
S(W_2\circ W_1)
=
S(W_1)+S(W_2),
\]
up to the boundary and corner terms required by the chosen variational problem. In this sense, Lagrangian data enter GCFT as a local weighting of the computational bordism semantics rather than as its primitive foundation.

\paragraph{Noether currents and Ward identities.}
The symmetry of the action must also survive in the observable dynamics. For an ordinary continuous global symmetry of a local action, Noether's theorem associates the invariance of the variational problem with a conserved current. Schematically,
\[
\delta_\epsilon S=0
\qquad\Longrightarrow\qquad
\nabla_\mu J^\mu=0
\]
on solutions of the equations of motion.

Local gauge symmetry requires a slightly different interpretation. Because gauge transformations represent redundancies of description, their infinitesimal invariance gives Noether identities among the field equations rather than an independent physical conserved charge for each gauge parameter. The distinction is important in GCFT: a symmetry that acts physically on boundary or observable data must be distinguished from a gauge transformation that merely changes the representative of the same physical configuration.

After quantization, the corresponding symmetry constraints appear as relations among correlation functions and amplitudes. In the abelian case these take the form of Ward--Takahashi identities \cite{Ward1950,Takahashi1957}; in non-abelian Yang--Mills theory the corresponding relations are encoded by the Slavnov--Taylor identities \cite{Taylor1971,Slavnov1972}. Their precise form depends on the fields, gauge-fixing prescription, and observable algebra, but their structural role is the same: the quantum theory must preserve the symmetry relations inherited from the classical local dynamics.

For GCFT this gives another reconstruction test. If a geometric symmetry or gauge redundancy is claimed to reproduce a symmetry of the effective field theory, then the induced correlation functions and boundary amplitudes must satisfy the corresponding Noether, Ward--Takahashi, or Slavnov--Taylor relations. It is not sufficient for the microscopic geometry merely to possess an analogous symmetry.

An anomaly occurs when a symmetry of the classical description cannot be preserved in the quantum theory with all of the required consistency conditions. Thus the sequence
\[
\text{geometric symmetry}
\longrightarrow
\text{classical Noether identity}
\longrightarrow
\text{quantum Ward identity}
\]
is itself part of the local-to-global reconstruction problem, while anomaly data record an obstruction to completing that sequence.

\noindent
\paragraph{Summary.} Lagrangians arise because they are the natural local, gluing-additive, symmetry-respecting scoring rules on geometric processes, and the variational principle expresses stability of admissible histories under perturbation. In our language, they are the evaluator layer that sits atop a compositional (often topological) core.

\subsection{Psi-Geometric}\label{sec:psi-geometric}

In light of the preceding construction, how might GCMs help inform an interpretation of quantum mechanics? 

It is plausible that a quantum state may admit an ontic realization in geometric data carried by a twin helix substrate, while a wavefunction $\psi$ supplies a representation of those data in a suitable chart. Connections, holonomy, admissible gluing, and invariant readouts provide a candidate language for interference and entanglement.

\paragraph{Kinematic ontology.}
Let $M$ be the relevant carrier region, with a time parameter and spatial configuration domain $X$ in the nonrelativistic setting; a relativistic extension would instead require suitable data on a globally hyperbolic spacetime and its Cauchy surfaces. The proposed beables are:
\begin{enumerate}[label=(O\arabic*)]
\item A twin helix bundle $\pi:\mathcal H\to M$ with oriented-strand and chirality data, together with an associated phase bundle carrying a $U(1)$ connection $A$ and a nonnegative geometric density $\rho_{\mathcal H}$ (helix--flux density). The connection specifies phase transport, while its description in a local trivialization is gauge-dependent.
\item Global linking, join, and holonomy data, subject to the admissible interface and gluing laws of the substrate. These are candidate geometric carriers of Aharonov--Bohm-type phases and nonfactorizing correlations; their identification with quantum entanglement remains to be established.
\end{enumerate}
Schematically, the space of complete physical configurations is a gauge quotient
\[
\Lambda
=\big\{(\mathcal H\!\to\!M,\,A,\,\rho_{\mathcal H};\,
\text{linking/holonomy and admissible field data})\big\}/\mathcal G,
\]
where $\mathcal G$ denotes the relevant gauge redundancies. This quotient should not be confused with the space of positions or other classical readout coordinates.

In a proposed scalar, nonrelativistic chart, write
\[
\psi_t(x)=R_t(x)e^{iS_t(x)/\hbar},\qquad
\rho_{\psi,t}(x):=|\psi_t(x)|^2=R_t(x)^2,
\]
with $x\in X$. The density $\rho_{\psi,t}$ is a density on $X$, whereas $\rho_{\mathcal H}$ denotes substrate data; identifying them requires a specified geometric reconstruction map. In the usual minimally coupled scalar model, the associated guidance velocity, away from nodes of $\psi$, is
\[
\mathbf v_{\psi,t}
=\frac{1}{m}\big(\nabla S_t-e\mathbf A_t\big).
\]
Here $e$ is the coupling and $\mathbf A_t$ is the local vector potential in the scalar quantum model. Treating this potential as a readout of the helix connection is a proposed identification, not a result of the present construction.

\paragraph{Dynamical ontology.}
\begin{enumerate}[label=(D\arabic*)]
\item \emph{Scalar Madelung correspondence.} For a sufficiently regular solution of the minimally coupled Schr\"odinger equation, writing $\psi=Re^{iS/\hbar}$ gives, where $R>0$, the standard continuity and Hamilton--Jacobi equations \cite{Madelung1927Quantentheorie}:
\[
\partial_t\rho_\psi+\nabla\!\cdot(\rho_\psi\mathbf v_\psi)=0,
\]
\[
\partial_tS+e\phi
+\frac{|\nabla S-e\mathbf A|^2}{2m}+V+Q_\psi=0,
\qquad
Q_\psi=-\frac{\hbar^2}{2m}\frac{\nabla^2R}{R}.
\]
The displayed equations give a reformulation of the scalar Schr\"odinger dynamics; by themselves they do not derive that dynamics from a helix bundle. The scalar potential $\phi$ and the additional potential $V$ are included here in the usual quantum-mechanical sense.
\item \emph{Proposed helix--geometric reconstruction.} A GCT realization would need to define a gauge-invariant scalar $Q_{\mathcal H}$ from the relevant amplitude geometry, connection, curvature, torsion, or other admissible data and prove, in an appropriate reduction, that $Q_{\mathcal H}=Q_\psi$. In particular, the identification of $Q_\psi$ with a shape-operator or curvature expression is not established by the Madelung decomposition. Likewise, a spinorial or Dirac reconstruction would require additional spin and Clifford data, appropriate field equations, and their compatibility with the proposed geometric flow.
\end{enumerate}

The guidance equation and continuity law have an important antecedent in
Bohm's deterministic account of quantum mechanics
\cite{Bohm1952HiddenVariablesI,Bohm1952HiddenVariablesII}.
Our proposal is not simply to assign Bohmian particle trajectories to a
helical background: its candidate beables are the coupled geometric
substrate, connections, and \emph{shared global holonomy} of composite
configurations. Bohmian guidance therefore supplies a mathematical
point of comparison, not an identification of the two ontologies.

\paragraph{Measurement as bordism surgery.}
We propose that measurement is a physical surgery on the decorated bordism of the coupled system--apparatus geometry:
\[
\mathfrak S_A: W_{SA}\longrightarrow W'_{SA}.
\]
Here $\mathfrak S_A$ modifies the admissible boundary identifications, join structures, and connection-compatible transport histories, without requiring a change in spacetime topology. The resulting dynamics is conjectured to select a stable outcome sector determined by the complete ontic state. Wavefunction collapse is then the effective restriction of the quantum description to that sector, rather than a primitive stochastic intervention.

The precise surgery operation, dynamical stabilization of outcomes, and recovery of Born statistics remain open reconstruction problems.

\paragraph{Probabilities and the Born rule.}
For the scalar model above, the density $\rho_{\psi,t}=|\psi_t|^2$ obeys a continuity equation under the standard guidance velocity. Consequently, if $\varphi_{t,t_0}:X\to X$ is the corresponding well-defined flow, then, under the usual regularity assumptions,
\[
(\varphi_{t,t_0})_*
\big(\rho_{\psi,t_0}\,d\mathrm{vol}_X\big)
=\rho_{\psi,t}\,d\mathrm{vol}_X.
\]
This is equivariance \emph{within the scalar guidance model}. It does not yet establish equivariance for measures on the complete GCT configuration space $\Lambda$.

To state the required relation without conflating state spaces, let $\mu_t$ be an ensemble probability measure on $\Lambda$ (assuming a suitable measurable structure), and let
\[
 q_t:\Lambda\longrightarrow X
\]
be a specified, gauge-invariant configuration projection for the preparation under consideration. A Born-compatible ensemble would satisfy the pushforward condition
\[
(q_t)_*\mu_t=|\psi_t|^2\,d\mathrm{vol}_X.
\]
If the complete dynamics is $\Phi_{t,t_0}$, this relation would be propagated from $t_0$ provided that
\[
\mu_t=(\Phi_{t,t_0})_*\mu_{t_0},
\qquad
q_t\circ\Phi_{t,t_0}
=\varphi_{t,t_0}\circ q_{t_0},
\]
and the initial pushforward equals $|\psi_{t_0}|^2d\mathrm{vol}_X$. The intertwining relation is a \emph{condition to be demonstrated} for a GCT realization, not a property established here.

Even such equivariance would not explain why physically prepared ensembles satisfy the initial Born condition. Within Bohmian mechanics, D\"urr, Goldstein, and Zangh\`i develop a quantum-equilibrium typicality account \cite{DurrGoldsteinZanghi1992QuantumEquilibrium}, whereas Valentini studies possible nonequilibrium distributions and their coarse-grained relaxation toward equilibrium \cite{Val91,VW05}. The present work adopts neither explanation. The geometric origin or statistical selection of the physically relevant measure, including its relation to observed frequencies, remains open.

\paragraph{PBR and the status of $\psi$.}
The ontic--epistemic distinction requires care. In the ontological-models framework, $\psi$-ontology is a technical condition on the probability measures associated with quantum-state preparations \cite{HarriganSpekkens2010}. For example, distinct pure states $\psi_1$ and $\psi_2$ are $\psi$-ontically distinct in the disjoint-support sense when their induced measures on the ontic state space are mutually singular:
\[
\mu_{\psi_1}\perp\mu_{\psi_2}.
\]
The PBR result derives restrictions on overlapping ontic distributions under its stated assumptions, including preparation independence \cite{Pusey:2012}. Neither the gauge quotient $\Lambda$ nor the assignment of a wavefunction chart alone proves the required disjointness, supplies the preparation measures, or establishes the response functions of a completed model.

The position proposed here is therefore \emph{structurally ontic but representationally chart-dependent}. The bundle, its admissible geometric data, and its gauge-invariant relations are proposed as physical; $\psi$ is a local description of an associated quantum state, analogous to a choice of trivialization or gauge. Distinct formulae related by a change of representation need not describe distinct physical quantum states. This does not mean that arbitrary inequivalent quantum states are merely different charts of the same ontic configuration. Whether the completed model is $\psi$-ontic in the precise support-theoretic sense, and whether it satisfies the assumptions relevant to PBR, must be checked after its state-preparation and measurement maps have been constructed. The possibility of epistemic restrictions in other ontological models remains relevant background \cite{Spekkens2007Toy,KochenSpecker1967}.

\paragraph{Contextuality and local-to-global reconstruction.}
The operational layer of a completed $\psi$-geometric model must also recover quantum contextuality. The sheaf-theoretic formulation of contextuality identifies an obstruction to global assignments compatible with the measurement contexts~\cite{AbramskyBrandenburger2011}; the spectral-presheaf approach to noncommutative geometry similarly organizes the classical spectra of commuting observable algebras~\cite{deSilvaBarbosa2019}. These provide natural mathematical tests for the proposed local-to-global semantics. An underlying geometric state need not assign context-independent values to all quantum observables: the coupled apparatus and admissible measurement history enter the response. The reconstruction of the contextual empirical distributions is an additional requirement, not a consequence of the choice of geometric ontology alone.

\paragraph{Bell correlations and nonseparability.}
The intended GCT position is to retain operational no-signalling and Bell measurement independence while permitting a failure of Bell-local factorization. For a Bell experiment, let $a,b$ denote settings, $\alpha,\beta$ denote outcomes, and $\lambda_{\mathrm{src}}$ denote the complete source/preparation data relevant to the experiment. We distinguish $\lambda_{\mathrm{src}}$ from a retrospectively specified \emph{entire spacetime history} that already includes the chosen settings. Measurement independence is the condition
\[
P(\lambda_{\mathrm{src}}\mid a,b)=P(\lambda_{\mathrm{src}}).
\]
For entangled configurations, the proposed completion would instead have to demonstrate a failure of Bell-local factorization, in the sense that the following identity does not hold generally:
\[
P(\alpha,\beta\mid a,b,\lambda_{\mathrm{src}})
\not\equiv
P(\alpha\mid a,\lambda_{\mathrm{src}})
P(\beta\mid b,\lambda_{\mathrm{src}}).
\]
This is a proposed dynamical feature, not a consequence already proved from holonomy \cite{Bell1964}. This distinction is independent of the operational no-signalling conditions (see~\cite{BrunnerEtAl2014})
\[
P(\alpha\mid a,b)=P(\alpha\mid a),
\qquad
P(\beta\mid a,b)=P(\beta\mid b).
\]
For a deterministic completion with free settings and a complete relevant ontic specification, violation of Bell factorization requires the appropriate ontic dependence on a distant setting (or a failure of some other assumption used in the Bell-model formulation); no-signalling must then follow after averaging over inaccessible ontic data. Merely positing shared holonomy or a globally glued configuration does not prove either the observed Bell correlations or this no-signalling property. Locality in~\cref{def:geometrically-computable-manifold} is locality with respect to the underlying computational interfaces, not a postulate of Bell-local causality in emergent spacetime. A deterministic completion retaining measurement independence would require substrate interactions or global constraints that permit the requisite dependence on distant settings in the emergent description. If the detector events were instead causally separated also in the substrate, with outcomes determined by local responses to complete preparation data, the Bell bound would still apply. These are explicit reconstruction tests, not results claimed in the present section.

\paragraph{\emph{A Summary of Postulates.}}
The following are proposed interpretive commitments and reconstruction targets rather than established consequences of the preceding GCM constructions.
\begin{enumerate}[label=\textbf{P\arabic*.},leftmargin=*]
\item \textbf{Ontology.} The candidate physical substrate is a twin helix bundle with connection, geometric density, and admissible linking/holonomy data, considered modulo genuine gauge redundancy.
\item \textbf{Dynamics.} Evolution is proposed to be deterministic and geometric. In a restricted scalar chart it should recover the Schr\"odinger/Madelung correspondence, while the helix origin of $Q_\psi$ and any Dirac or interacting-field reconstruction remain open.
\item \textbf{Equivariance.} The usual scalar density $|\psi|^2$ is equivariant under its standard guidance flow. A GCT derivation requires the appropriate configuration projection and measure-intertwining law; selecting Born equilibrium is a further problem.
\item \textbf{Measurement.} Apparatus coupling induces a proposed bordism surgery on the coupled geometry, yielding a dynamically selected, stable outcome sector without primitive stochastic collapse.
\item \textbf{Nonlocality.} Shared global holonomy and linking data are proposed as geometric carriers of nonseparability; Bell violations additionally require non-Bell-local measurement dynamics. The completed theory must reproduce Bell correlations while preserving measurement independence and operational no-signalling.
\item \textbf{Relativity.} A relativistic completion must admit covariant, compatible evolution across Cauchy surfaces---potentially of Tomonaga--Schwinger type \cite{Tomonaga1946RelativisticQuantumMechanics,Schwinger1948QuantumElectrodynamics}---without an empirically distinguished preferred frame.
\end{enumerate}

\paragraph{Future work.}
The psi-geometric interpretation is a minimal orienting outline, \emph{not} a completed reconstruction of quantum theory. A full account requires, among other things, a well-defined geometric quantum-state map and amplitude prescription; a suitable measure on gauge-reduced configuration spaces and a derivation or independent justification of Born statistics; explicit coupled detector dynamics, decoherence, metastable records, and outcome selection; an account of multiparticle composition, identical particles, and spin--statistics; Bell-violating correlations with no-signalling and measurement independence; a covariant, foliation-independent treatment of interacting quantum fields; recovery of quantum optics, scattering, and perturbative QFT in controlled limits; and agreement with the applicable coupling, renormalization, and anomaly constraints. The present section fixes only the direction of a possible interpretation and separates what follows from established scalar quantum mechanics from what remains to be derived from GCT.

\paragraph{Summary.}
The proposed ontology is geometric and gauge-invariant; $\psi$ is a representation of an associated physical state rather than a primitive substance or a merely subjective probability assignment. Scalar equivariance is a useful consistency condition, but neither the relevant GCT ensemble measure nor Born equilibrium has been derived. Measurement is proposed to involve bordism surgery on the coupled geometry, while shared global holonomy supplies a candidate geometric carrier for entanglement, to be supplemented by measurement dynamics violating Bell-local factorization. The relevant surgical dynamics, outcome statistics, and Bell correlations remain to be derived. Accordingly, the present interpretation is a research hypothesis, not an alternative completed quantum theory.

\noindent\paragraph{Closing Remarks on $\mathrm{THM}_4$ and the role of $V_4$.}
We do not identify $\mathrm{THM}_4$ with particular Standard Model particle families, nor do we claim that it directly realizes continuous gauge groups. Its significance is more primitive. At the kinematic level, the twin helix substrate carries two independent relative involutive operations:
\[
\chi:\text{(chirality flip)},\qquad \omega:\text{(orientation flip)},
\]
with
\[
\chi^2=\omega^2=\mathrm{id},\qquad \chi\omega=\omega\chi.
\]
Hence, the substrate supports the minimal abelian group generated by two independent commuting involutions,
\[
\langle \chi,\omega \rangle \;\cong\; \mathbb Z_2\times \mathbb Z_2 \;\cong\; V_4.
\]
Equivalently, if one labels the four helical sectors by
\[
\mathcal H_4=\{\mathrm{THM}_4^{(\epsilon,\delta)}:\epsilon,\delta\in\{\pm1\}\},
\]
where $\epsilon$ records relative chirality and $\delta$ records relative orientation, then $\mathcal H_4$ is naturally a $V_4$--torsor: the group acts freely and transitively by toggling these two binary invariants. In this sense, $V_4$ should be understood not as an incidental symmetry, but as the minimal algebraic skeleton of the twin helix substrate.

This perspective may also help clarify the relation to quantum nonlocality. Historically, Einstein, Podolsky, and Rosen \cite{EPR1935} identified a potential incompleteness in any theory satisfying locality and separability; Bell \cite{Bell1964} later showed that the corresponding local-causal package is incompatible with the observed quantum correlations.  A deterministic but globally constrained theory would aim to preserve no-signalling and measurement independence while abandoning Bell-local factorization: a nonseparable configuration alone is insufficient, and the outcome dynamics must exhibit the requisite dependence on distant settings.  Thus the EPR impulse toward a deeper completion may survive, while, in the spirit of Bohm, the specific assumption of local separability would be abandoned.

\medskip

Our universe may be built from the smallest groups, not just the richest.

\appendix

\section{Appendix}\label{app:appendix}

\subsection{``Hidden'' Variables?}\label{app:hidden-variables}

It should be noted that two canonical join patterns for twin helices lead to distinct gauge–geometric behaviors.

\begin{defn}[Apex Twin Helix]
\label{def:apex-twin-helix}

An \emph{apex--joined} configuration is a singular limiting configuration, distinct from the finite capped units of~\cref{def:volumetric-helix}, in which tapered helical branches approach a common apex $p$. A conical cross-sectional model $C(S^1)$ may have a distinguished metric or stratified apex, although it is topologically a disk. To model monopole charge, equip a surrounding oriented three-dimensional gauge region $X$ punctured at $p$ with a gauge bundle and connection. Its small linking sphere is in the ambient region, not in the union of the two helical bodies. Such a decorated apex models a source/sink or defect core, as in optical vortices and, most prominently, \textbf{Dirac cones}; where monopole charge is present, it is supplied by the ambient gauge data.
\end{defn}

By contrast, our $\mathrm{THM}$ as in \cref{def:twin-helical-manifold-and-unit-helices} is the object used for deterministic logic flow, as in the \textbf{Schrödinger equation}. The operational distinction is \emph{holonomic}:

\begin{prop}[Base Transport versus Apex Charge]
\label{prop:base-transport-versus-apex-charge}

Let \(A\) be a connection on the relevant gauge bundle, with curvature
\(F\).

\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=*]
    \item \textbf{Base--joined case.}
Suppose the join lies in a simply connected neighborhood \(U\) on which the connection is smooth. If \(F|_U=0\), then parallel transport around every contractible loop
    \(\gamma\subset U\) has trivial holonomy. More generally, when
    \(F\) is smooth but nonzero, sufficiently small contractible loops
may acquire nontrivial holonomy determined locally by the enclosed curvature, but this holonomy approaches the identity as the loop is shrunk. Thus no singular topological charge is concentrated at the smooth join.

    \item \textbf{Apex--joined case.}
    Suppose instead that the apex lies at an isolated defect point
    $p$ of an oriented three-dimensional ambient gauge region $X$. The gauge bundle is defined on $X\setminus\{p\}$, and the boundary of a sufficiently small ambient ball is a linking sphere
    \[
    S^2_p=\partial B^3_\varepsilon(p)\subset X\setminus\{p\}.
    \]
    In a four-dimensional ambient geometry the analogous construction applies transversely to a codimension-three defect, for instance a defect line.
In the \(U(1)\) case, the topologically protected datum is the quantized flux
    \[
    c_1
    =
    \frac{1}{2\pi}
    \int_{S^2_p}F
    \in\mathbb Z,
    \]
with the conventional coupling-dependent normalization understood. This integer is the first Chern number of the restricted line bundle over \(S^2_p\).

Individual loop holonomies may still be computed locally. If a contractible loop \(\gamma=\partial\Sigma\) lies in a trivializing patch, then
    \[
    \operatorname{Hol}_{\gamma}(A)
    =
    \exp\!\left(
        i\int_{\Sigma}F
    \right).
    \]
However, the monopole charge is carried by the flux through the closed linking sphere rather than by a distinguished Aharonov--Bohm-type loop around the point. In particular,
    \[
    \exp\!\left(
        i\int_{S^2_p}F
    \right)
    =
    e^{2\pi i c_1}
    =
    1,
    \]
    even when \(c_1\neq0\).

For a non-abelian structure group, the corresponding defect data are encoded by the topology of the restricted bundle and its clutching or characteristic data on \(S^2_p\); loop holonomies provide conjugacy-class-valued transport observables but are not, in general, determined by a single scalar flux.
\end{enumerate}
\end{prop}

\paragraph{Resolution by blow-up.}
An ambient isolated defect may be resolved geometrically by the real blow-up of
$X$ at $p$, which replaces the point by its sphere of normal directions \(S^2_p\). The gauge data on the punctured neighborhood may then be represented by bundle data on this new boundary component.  In the \(U(1)\) case, the stored magnetic charge is measured by
\[
c_1
=
\frac{1}{2\pi}
\int_{S^2_p}F.
\]
More generally, the exceptional sphere carries the corresponding clutching or characteristic data appropriate to the structure group. In this sense, an isolated defect may be replaced by a boundary carrying the same topological charge data, while the smooth base-joined case contains no analogous point-supported charge.

\begin{center}
\small
\begin{tabular}{p{2cm}|p{6cm}|p{6cm}}
\textbf{Feature} & \textbf{Twin Helical Manifolds} & \textbf{The Apex Twin Helix} \\
\hline
Join point & Smooth base join & Singular apex join \\
\hline
Topology & Globally smooth manifold & Manifold with geometric singularity \\
\hline
Flow & Bidirectional transport along an annulus & Radial (source/sink) around a defect core \\
\hline
Chirality & Controlled by local geometry & Associated with defect geometry \\
\hline
Singularities & Avoided (non-singular) & Essential (e.g.\ Dirac monopoles) \\
\hline
Field role & Symbolic/geometric logic (ordered joins) & Physical spinor dynamics \\
\hline
Purpose & Analog computational flow & Topological charge carriers \\
\end{tabular}
\end{center}

\paragraph{Summary.} The “duality’’ is a clean dichotomy of join conditions: \emph{smooth} joins emphasize programmable transport (deterministic logic), while \emph{singular} joins emphasize conserved charges (defect logic). Thus the proposed paired-helical configurations distinguish transport and defect roles. Holonomy conjugacy classes and, where the ambient linking geometry and bundle are supplied, curvature flux provide the corresponding readouts.

\paragraph{Emergence of helical normal forms.} As illustrated in~\cref{fig:complex-wave}, a complex plane wave
\[
\Psi(x,t)=A e^{i(kx-\omega t)},\qquad
\Re\Psi=A\cos(kx-\omega t),\quad
\Im\Psi=A\sin(kx-\omega t),
\]
has two quadrature components which, plotted transversely against a linear propagation coordinate at fixed time, describe a cylindrical phase helix of constant amplitude. The Type~1 normal form represents this abelian phase rotation on the paired conical screw--dilation geometry, with scale and relative chirality/orientation supplied by the geometric substrate. In Maxwell's $U(1)$ sector, it serves as a proposed normal form for abelian phase transport (and, with vector polarization data, polarization transport), not a literal spatial trajectory of a photon.

\paragraph{Question.} \emph{But why the difference? Why do photons appear as Type~1 while Yang–Mills instantons (\cref{fig:bpst-instanton}) present as Type~3 dual-cone configurations?}

\paragraph{Helical normal forms for Type~1 and Type~3.}

We say a localized geometric computational configuration on the twin helix substrate is:
\begin{itemize}
    \item \textbf{Type~1 (Helical Orb Normal Form).} A coaxial pair of oppositely handed, phase-locked helices representing abelian phase transport along a common propagation axis; joints are equal-phase loci in this normal form.
    \item \textbf{Type~3 (Symmetric Flow Normal Form).} A compact, oriented cobordism in spacetime whose incoming/outgoing faces carry oppositely oriented helical frames, visualized as two opposed cones joined along a finite 3-volume.
\end{itemize}

\paragraph{Gauge-Sector Boundary Normal-Form Correspondence.}\label{prop:symmetry-energetics-boundary-selection-principle}

Given a gauge sector $G$ and boundary data:
\begin{enumerate}
\item \textbf{Abelian, propagating waves} (e.g.\ transverse electromagnetic waves in $U(1)$) admit a proposed \emph{Type~1} helical phase-transport normal form, with a common propagation axis and paired transverse-frame geometry.
\item \textbf{Non-abelian, (anti)self-dual finite-action events}
(e.g.\ instantons in \(SU(2)\) or \(SU(3)\)) are represented by localized Euclidean gauge configurations carrying nonzero topological charge
\[
k
\propto
\int_{\mathbb R^4}
\operatorname{tr}(F\wedge F).
\]
For standard finite-action instantons the curvature decays at infinity and the connection approaches a pure-gauge configuration asymptotically. After one-point compactification
\[
\mathbb R^4\cup\{\infty\}\simeq S^4,
\]
the corresponding bundle data carry the quantized topological class. Within the present geometric semantics, the incoming/outgoing orientation data of such a vacuum-to-vacuum event are represented by the Type~3 dual-cone normal form.
\end{enumerate}

\noindent\emph{Motivation.}
\noindent\textup{(1)} In the abelian case, holonomy takes values in a commuting phase group. A monochromatic traveling wave has equal-amplitude quadratures that yield a cylindrical phase-helix representation. The Type~1 conical twin supplies an additional screw--dilation representative for the abelian phase channel, including the paired geometric structure; that representative is not fixed by the plane-wave equation alone.

\noindent\textup{(2)} For non-abelian (anti)self-dual solutions, the relevant invariant is the instanton number
\[
k
=
\frac{1}{8\pi^2}
\int_{\mathbb R^4}
\operatorname{tr}(F\wedge F)
\in\mathbb Z,
\]
up to the conventional choice of sign and trace normalization. For the BPST family, this integer is represented by a localized curvature profile with algebraically decaying tails and nontrivial bundle data over the compactified space \(S^4\).

Equivalently, when Euclidean time is used to describe the interpolation, an instanton connects asymptotic gauge vacua whose Chern--Simons or winding numbers differ by \(k\).  In the GCT normal-form picture, the two faces of the Type~3 dual cone encode these oppositely oriented asymptotic boundary data.

\paragraph{Summary.} Abelian propagating waves admit a proposed Type~1 geometric phase-transport normal form; instantons are non-abelian, topological \emph{events}---represented here by Type~3 dual-cone cobordisms---not particles. The distinct pictures are motivated by (a) symmetry (abelian vs.\ non-abelian), (b) energetics (wave transport vs.\ self-dual soliton), and (c) boundary class (open propagation vs.\ vacuum-to-vacuum interpolation).

\paragraph{Question.} \emph{But what about the weak bosons? Why do the $W^\pm$ and $Z$ admit Type~1-like propagation while the $SU(2)_L$ gauge sector also supports Type~3 topological configurations?}

The distinction is between the geometric normal form of a propagating excitation and the global field configurations admitted by its gauge theory. The photon and the weak bosons are all spin-$1$ excitations, and their transverse polarization modes may exhibit similar local helical wave profiles. Thus, Type~1-like geometry is not exclusive to an abelian gauge group: it may also describe the transverse propagation of a non-abelian connection in an appropriate linearized regime.

The physical weak bosons nevertheless differ from the photon. Following electroweak symmetry breaking,
\[
SU(2)_L\times U(1)_Y
\longrightarrow U(1)_{\mathrm{em}},
\]
the photon remains massless with two transverse polarizations, whereas $W^\pm$ and $Z$ become massive and possess an additional longitudinal polarization. Their transverse modes may admit Type~1-like representatives, but the complete massive vector field requires further polarization, Higgs, and dynamical data.

The same non-abelian electroweak theory also admits nonperturbative configurations, including instanton-like Euclidean histories and sphaleron-mediated transitions. The former motivate the Type~3 dual-cone normal form through their topological boundary data. A sphaleron is instead an unstable energy-barrier configuration, not itself a self-dual instanton. Its relation to Type~3 is therefore an analogy at the level of nonperturbative transition geometry.

Hence the weak sector does not require a fifth twin helix type. Rather, it illustrates the distinction established in \ref{par:normal-form-gauge-dynamics}:
\[
\text{propagating weak-field excitations}
\;\longrightarrow\;
\text{Type~1-like geometry},
\]
\[
\text{nonperturbative electroweak histories}
\;\longrightarrow\;
\text{Type~3-like geometry}.
\]
These are different configurations of the same underlying gauge sector, not two competing geometric identities assigned to an individual weak boson.

\paragraph{Question.} \emph{But what about the Type~2 and Type~4 twin helix configurations? What might they represent, and how do they relate to gluonic interactions and junctions?}

\paragraph{Helical normal forms for Type~2 and Type~4.} Unlike Type~1-like propagating waves and Type~3-like topological events, Type~2 and Type~4 are proposed normal forms for paired or extended configurations of gauge-theoretic flow. Their distinction is primarily one of cancellation versus reinforcement of the relevant geometric transport data:

\begin{enumerate}
\item[(a)] \textbf{Type~2 (Twisted Pair Normal Form).} Oppositely organized helical components produce a cancellation-dominated configuration. In QCD, this suggests a possible geometric representative for selected scalar and pseudoscalar gluonic channels, where correlated field components contribute to a gauge-invariant composite observable.

\item[(b)] \textbf{Type~4 (Co-propagating Twins Normal Form).} Coherently aligned helical components produce a reinforcement-dominated configuration. In QCD, this suggests a possible geometric representative for twisted confining flux tubes and selected tensorial gluonic channels, where coherent winding or aligned transport persists across an extended field configuration.
\end{enumerate}

\noindent\emph{Heuristic justification.} For Type~2, the proposed correspondence is with gauge-invariant scalar and pseudoscalar gluonic operators, schematically
\[
\mathcal O_{0^{++}}
=
\operatorname{tr}(F_{\mu\nu}F^{\mu\nu}),
\qquad
\mathcal O_{0^{-+}}
=
\operatorname{tr}
(F_{\mu\nu}\widetilde F^{\mu\nu}).
\]
These operators distinguish parity sectors and provide natural probes of the corresponding glueball channels. However, cancellation of a designated helicity or twist readout does not alone determine the total $J^{PC}$ quantum numbers. Nor does a two-strand geometric representative imply the existence of exactly two constituent gluons: physical glueball states are determined through gauge-invariant dynamics and correlation functions, with constituent-gluon descriptions furnishing effective models \cite{Mathieu_2008}.

For Type~4, the proposed correspondence is instead with coherent winding and reinforcement of transport. Helically twisted confining flux tubes provide one possible effective geometric realization, although such geometry is not implied by $SU(3)$ symmetry alone \cite{Todorova_Nov__2014}. A complementary comparison arises in tensorial gluonic channels, which may be probed by the symmetric traceless gauge-invariant operator
\[
\mathcal O_{\mu\nu}^{(2)}
=
\operatorname{tr}
(F_{\mu\rho}F_{\nu}{}^{\rho})
-
\frac14 g_{\mu\nu}
\operatorname{tr}
(F_{\alpha\beta}F^{\alpha\beta}),
\]
with the appropriate spin projection. Its spin-$2$ projection probes tensorial gluonic channels, for which the proposed Type~4 representative emphasizes coherent extended transport.

\paragraph{Relation to gluon junctions.} Three- and four-gluon interaction vertices arise from the cubic and quartic terms of the non-abelian gauge-field action, while the baryonic $Y$-junction organizes three fundamental color lines through an invariant contraction. These are interaction and flux-network structures; Types~2 and~4 instead label proposed extended transport patterns. A composite field configuration may contain several vertices or branching flux segments while retaining the same macroscopic geometric normal form.

\paragraph{Summary.} Type~2 and Type~4 are interpreted as distinct composite or extended geometric regimes: Type~2 is cancellation-dominated and admits possible comparisons with scalar and pseudoscalar gluonic channels, whereas Type~4 is reinforcement-dominated and admits possible comparisons with coherent flux tubes and tensorial channels. The selection of either representative depends on the dynamics and boundary data of the gauge sector.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\textwidth}{
@{}
p{0.15\textwidth}
X
X
X
p{0.10\textwidth}
@{}}
\toprule
\textbf{Sector} &
\textbf{Object} &
\textbf{Dominant functional} &
\textbf{Boundary class} &
\textbf{Form} \\
\midrule

$U(1)_{\mathrm{em}}$ &
Photon &
Transverse spin-$1$ propagation &
Massless, asymptotic &
Type~1 \\
\hline
\addlinespace
$SU(2)_L\times U(1)_Y$ &
$W^\pm$, $Z$ bosons &
Transverse spin-$1$ propagation;
additional longitudinal mode &
Massive, unstable excitations &
Type~1-like \\
\hline
\addlinespace
$SU(2)_L$, $SU(3)_c$ &
Instanton &
(Anti)self-dual topological event &
Vacuum-to-vacuum history
($k\neq 0$) &
Type~3 \\
\hline
\addlinespace
$SU(3)_c$ &
Scalar/pseudoscalar gluonic channel &
Proposed cancellation-dominated paired geometry &
Gauge-invariant, confined composite &
Type~2-like \\
\hline
\addlinespace
$SU(3)_c$ &
Twisted flux tube/tensor channel &
Proposed reinforcement-dominated geometry &
Extended, confined or composite &
Type~4-like \\

\bottomrule
\end{tabularx}
\caption{Proposed helical normal-form correspondences classified by gauge
sector, dynamical behavior, and boundary data.}
\label{tab:selection-of-helical-normal-forms-by-symmetry-energetics-and-boundary-data}
\end{table}

\paragraph{An alternative perspective: the compositional structure of helical transport.} Independently of the preceding field-theoretic interpretations, the four twin helix configurations can admit an alternative classification according to the organization of their transport and the invariant quantities retained under composition.

Recall from \cref{sec:twin-helix-construction} that the joined spine of a THM is traversed from the apex of $H_A$ toward its base, across the joining region, and subsequently from the base of $H_B$ toward its apex. The axial signs along the two branches of this traversal are therefore
\[
(-\omega_A,\omega_B).
\]
Writing the relative type labels as
\[
c=\chi_A\chi_B,\qquad o=\omega_A\omega_B,
\]
we distinguish two organizations of the joined carrier:

\begin{enumerate}
    \item \textbf{Through-going transport ($o=-1$).} The axial directions of advance along the two branches agree under the joined traversal. Types~1 and~3 consequently admit a boundary-to-boundary organization of transport.

    \item \textbf{Folded transport ($o=+1$).} The axial direction of advance reverses under the joined traversal. Types~2 and~4 consequently admit a paired-channel organization relative to a common axial slicing.
\end{enumerate}

The distinction concerns the decorated geometry of the carrier rather than its underlying topology. In particular, folded transport does not require a closed trajectory, nor does it imply a reversal of physical time.

\paragraph{Oriented crossings and invariant pairings.} Let $\Sigma$ be a transverse axial slice of the canonical configuration, chosen away from the joining region, and let $\gamma$ denote the oriented joined spine. Define the signed intersection count
\[
I_\Sigma(\gamma)
=
\sum_{p\in\gamma\cap\Sigma}\epsilon_p,
\qquad
\epsilon_p\in\{-1,+1\},
\]
where $\epsilon_p$ records the direction in which the spine crosses the oriented slice.

For a through-going placement, a slice intersecting one branch records a single oriented crossing. For a folded placement, a slice through the common axial range of both branches records two crossings of opposite orientation. Thus, for the respective canonical slices,
\[
\begin{array}{c|cc}
 & \#(\gamma\cap\Sigma) & |I_\Sigma(\gamma)|\\
\hline
\text{Types 1 and 3} & 1 & 1\\
\text{Types 2 and 4} & 2 & 0
\end{array}
\]
The signed count is invariant under deformations for which the endpoints do not cross the observation surface, including deformations that create or remove pairs of oppositely oriented crossings.

The folded geometry therefore permits two individually nontrivial transport channels with vanishing net oriented crossing number. This suggests a natural interpretation in the representation calculus of \cref{sec:spin-network-coordinates}. If the joined spine carries an oriented representation-labelled line with representation $V$, a transverse cut through both branches exposes, under the usual duality convention, the paired boundary space
\[
V^*\otimes V.
\]
Upon comparison of the fibers at a common reference point, this space admits the invariant evaluation
\[
\operatorname{ev}:V^*\otimes V\longrightarrow\mathbb C,
\qquad
\ell\otimes v\longmapsto\ell(v).
\]
For irreducible $V$, its invariant endomorphism sector is
\[
\operatorname{End}_G(V)\cong\mathbb C.
\]

Thus the distinction between through-going and folded geometry provides a natural setting for comparing individual transport with paired transport admitting invariant contraction. The latter need not be exhausted by its invariant scalar channel.

\paragraph{Collective and differential transport.} The distinction between Types~2 and~4 may be made more precise through their holonomy readouts. Consider the canonical conical spine of \cref{eq:conical-helix-spine}, with transverse coordinates relative to its marked axis given by
\[
x(t)=r(t)\cos\alpha(t),\qquad
y(t)=r(t)\sin\alpha(t),
\]
where
\[
r(t)=Re^{-\lambda t},
\qquad
\alpha(t)=\chi\omega t+\phi_0.
\]

As a controlled abelian model, equip the ambient region with the uniform axial curvature
\[
F=b\,dx\wedge dy,\qquad b>0,
\]
represented by the connection one-form
\[
A=\frac{b}{2}(x\,dy-y\,dx).
\]
For the separated Type~2 realization in $\mathbb R^4$, these forms may be pulled back from the canonical three-dimensional projection.

Close the helical segment by radial paths to its marked axis and a return path along that axis. Denote the resulting oriented loop by $\gamma_H$. Since
\[
x\,dy-y\,dx=r^2\,d\alpha,
\]
the accumulated Wilson phase is
\[
\begin{aligned}
\Phi(H)
&=\oint_{\gamma_H}A\\
&=\frac{b}{2}\int_0^L
r(t)^2\alpha'(t)\,dt\\
&=\frac{bR^2}{4\lambda}
\left(1-e^{-2\lambda L}\right)\chi\omega.
\end{aligned}
\]
The closing segments contribute no additional phase in coordinates centered on the marked axis. Moreover, translation of the axis leaves the closed-loop integral unchanged in the uniform curvature background, accommodating the offset canonical configurations.

For matched radial profiles and parameter intervals, set
\[
\Phi_0=
\frac{bR^2}{4\lambda}
\left(1-e^{-2\lambda L}\right),
\]
so that the individual holonomies are
\[
U_i=\exp(i\Phi_0\chi_i\omega_i),
\qquad i=A,B.
\]

Two gauge-invariant readouts of the paired configuration are then furnished by
\[
U_{\mathrm{col}}=U_AU_B,\qquad
U_{\mathrm{rel}}=U_BU_A^{-1}.
\]
The former records collective phase accumulation, while the latter records differential phase accumulation, extending the phase-ledger viewpoint of \cref{sec:connections-and-phase-ledgers}.

In the folded sector, these readouts give
\[
\begin{array}{c|cc}
 & U_{\mathrm{col}} & U_{\mathrm{rel}}\\
\hline
\text{Type 2} & 1 & e^{\pm 2i\Phi_0}\\
\text{Type 4} & e^{\pm 2i\Phi_0} & 1
\end{array}
\]
where the sign depends on the absolute chirality and orientation of the representative.

We find that Type~2 suppresses collective phase accumulation while retaining differential holonomy, whereas Type~4 suppresses differential holonomy while retaining collective accumulation. For generic values of the curvature flux, the retained channel is nontrivial.

Cancellation and reinforcement are therefore complementary properties of the two readouts: cancellation in one channel need not entail the disappearance of the transport information carried by the other.

\paragraph{Non-abelian extension.} In the non-abelian regime, differential transport requires comparison of the internal frames of the respective branches. Let
\[
P_A:E_0\longrightarrow E_A,\qquad
P_B:E_0\longrightarrow E_B
\]
denote transports from a common reference fiber, and let $C:E_A\longrightarrow E_B$ denote transport along a transverse comparison path. The resulting based holonomy
\[
K=P_B^{-1}CP_A
\]
transforms by conjugation under a gauge transformation of $E_0$. Consequently, its character
\[
W_V(K)=\operatorname{tr}_V(K)
\]
provides an invariant readout of the relative transport geometry.

Unlike the abelian phase ledgers, such comparisons must retain the ordering of transport and the relative internal alignment of the two channels. The folded geometry thus provides a natural setting in which to investigate non-abelian relational observables, even when the individual branch readouts are insufficient to describe their combined transport.

\paragraph{The algebra of helical normal forms.} The two distinctions developed above are encoded by an invertible change of coordinates on the relative type register,
\[
(c,o)\longmapsto(o,co).
\]
The first coordinate records the axial organization of the joined carrier, while the second records the relative sense of canonical azimuthal rotation, since
\[
(\chi_A\omega_A)(\chi_B\omega_B)=co.
\]

Thus the Klein four-group admits an alternative interpretation in the continuous transport regime:
\[
\begin{array}{c|cc}
 & \text{Axial organization}
 & \text{Phase organization}\\
\hline
\text{Type 1} & \text{Through-going} & \text{Collective}\\
\text{Type 2} & \text{Folded} & \text{Differential}\\
\text{Type 3} & \text{Through-going} & \text{Differential}\\
\text{Type 4} & \text{Folded} & \text{Collective}
\end{array}
\]
Here collective and differential refer to the complementary holonomy readouts of the matched abelian model constructed above.

This interpretation organizes the helical normal forms according to two independent structural properties: how their transport channels are exposed at a boundary, and how information is retained through the comparison or composition of those channels. It thereby provides a compositional perspective on the preceding physical interpretations, without restricting any of the four geometric forms to a particular gauge group or excitation species.

\paragraph{Geometric normal forms, gauge structure, and dynamics.}\label{par:normal-form-gauge-dynamics}

A helical normal form does not, by itself, uniquely determine a particle species, an internal gauge group, or a dynamical field configuration. To distinguish these levels, we may describe an effective geometric computational field configuration schematically by the structured datum
\[
\mathcal C
=
\bigl(
\mathcal N,\,
(E,\nabla^E),\,
\mathcal D
\bigr),
\]
where $\mathcal N$ denotes a selected geometric or kinematic normal form, $(E,\nabla^E)$ denotes the associated internal representation bundle and gauge connection, and $\mathcal D$ denotes the relevant dynamical structure, including field equations, boundary conditions, vacuum data, and excitation spectrum.

This notation is a distinction between descriptive layers, not an assertion of a canonical factorization or three independent microscopic constituents. In particular,
$\mathcal N$ may depend on a specified framing, projection, or geometric readout and need not uniquely reconstruct the underlying gauge field. Consequently, different gauge sectors may admit the same local geometric normal form without possessing equivalent internal transport.

As previously stated, transverse polarizations of a non-abelian spin-$1$ connection may exhibit a Type~1-like helical wave profile, even though their connection has noncommuting holonomy and nonlinear self-interactions. This is relevant to the electroweak sector: the photon is a massless excitation of the unbroken $U(1)_{\mathrm{em}}$ connection, whereas the physical $W^\pm$ and $Z$ bosons arise from the $SU(2)_L\times U(1)_Y$ gauge theory after Higgs symmetry breaking. Their transverse modes can possess similar local wave geometry, but the massive weak bosons additionally carry longitudinal polarization modes that are not captured by the transverse Type~1 analogy.

Conversely, a single non-abelian gauge sector may support different geometric normal forms according to its dynamical and boundary data. Propagating gauge-field excitations and finite-action instanton histories need not share the same geometric representative, despite belonging to the same underlying gauge theory.

Accordingly, the Type~1--Type~4 classification is understood as a classification of selected geometric normal forms and computational carrier structures, not as a one-to-one classification of elementary particles or gauge groups. Any physical identification requires the accompanying gauge, representation, and dynamical data.

\paragraph{Question.} \emph{Proof of Yang--Mills instantons being composed of holonomic helices has so far not been confirmed. How then can we safely verify their existence?}

The issue is that the helical structure we posit resides in the \emph{connection} $A$ (parallel transport in the internal bundle). In contrast, direct observables are gauge-invariant functionals of the \emph{curvature} $F=dA+A\wedge A$ or of holonomies (Wilson loops). A gauge transformation can alter the local appearance of $A$ without changing its gauge-invariant content; what survives to observation includes scalar densities such as $\operatorname{tr}F_{\mu\nu}F^{\mu\nu}$ and characteristic forms such as $\operatorname{tr}(F\wedge F)$, whose densities may appear as localized lumps or extended envelopes in field visualizations. The micro--handedness of a helical $A$ may thus be reflected indirectly in gauge-invariant \emph{envelopes} rather than visible corkscrews.

The proposed helical winding concerns transport in the \emph{fiber} (the $G$ internal directions) over spacetime. Detectors and standard lattice diagnostics live on the base manifold and access only gauge-invariant combinations. Projecting fiber twist onto base scalars discards internal orientation data but retains information concerning energy and topological charge. The dual-cone profile motivating our instanton interpretation appears at the level of a particular connection component, rather than as a gauge-invariant curvature density. Real instruments and lattice operators often average over space, time, and ensembles. Without a phase-locked reference to the internal connection, orientation-sensitive contributions may cancel under such averaging, leaving quadratic or topological signals. Hence, the proposed helical microstructure may be washed out, while $\operatorname{tr}F^2$ and $\operatorname{tr}(F\wedge F)$ remain accessible.

Many diagnostic solutions (instantons, calorons) are Euclidean saddles. The proposed helix resides in the Euclidean connection; in real time, one measures its \emph{consequences} (selection rules, rates, envelopes), not the helical motion itself. The appropriate diagnostics are therefore sensitive to the geometry of gauge transport:
\begin{itemize}
  \item \textbf{Wilson--loop tomography.} Families of loops $\mathcal{W}(\gamma)=\operatorname{tr}\,\mathcal{P}
    \exp\!\int_\gamma A$ detect non-abelian holonomy; systematic studies of loop shape and orientation may help reconstruct transport data and test for local twist consistent with $\operatorname{tr}F^2$ envelopes~\cite{Faraji_2026}.
  \item \textbf{Gauge--fixed diagnostics.} In a fixed gauge, one may visualize the Chern--Simons 3--form, or its dual current $K^\mu$, to investigate handedness (useful for diagnosis, though not itself gauge invariant).
  \item \textbf{Analog platforms.} Phase--locked probes in $SU(2)$ optical media, cold atoms with synthetic gauge fields, or superconducting circuits access non-abelian holonomy directly, providing experimental surrogates for helical transport~\cite{Chen_2019, Goldman_2014}.
\end{itemize}

\paragraph{Summary.}
The helical structure is not expected to appear directly as a gauge-invariant observable. Rather, it manifests as the framed geometry of transport (path-ordered phases) encoded by connections, phase accumulation, curvature, and holonomy. Local field plots therefore display gauge-dependent representatives or coarse geometric envelopes. At the same time, physical observables are constructed from gauge-invariant quantities such as curvature densities, characteristic data, and class functions of holonomy. In this sense, the underlying helical organization may be visible only indirectly: either through a chosen gauge or trivialization in which the framed transport admits a helical representative, or through nonlocal observables that retain the corresponding transport data after quotienting by gauge.

\paragraph{Topological boundary readout in classical Maxwell theory.}
A useful comparison is provided by~\cite{BliokhEtAl2019Topological}, who showed that surface Maxwell waves at interfaces between homogeneous isotropic media admit a bulk--boundary description in terms of the complex spectrum of the helicity operator. Their topological invariant may be presented either as
\[
w\in\mathbb{Z}_4
\]
or as a pair of binary indices
\[
\bigl(w^{\mathrm{TM}},w^{\mathrm{TE}}\bigr)
\in
\mathbb{Z}_2\times\mathbb{Z}_2,
\]
and the change of this invariant across an interface determines the corresponding surface modes.

The relevance to GCT is not an identification of these four Maxwell sectors with the four canonical elements of \(\mathrm{THM}_4\). The Maxwell sectors belong to a common abelian wave regime and differ through constitutive and spectral data. They are therefore better interpreted as differently decorated realizations of a common geometric canonical form. The structural parallel lies instead in the sequence
\[
\text{continuous bulk dynamics}
\longrightarrow
\text{finite invariant readout}
\longrightarrow
\text{interface-localized mode}.
\]

The two presentations of the Maxwell invariant are also instructive. The pair-valued form retains two independently readable channels, whereas the \(\mathbb{Z}_4\)-valued form records their cyclic organization through helicity-spectrum winding. Thus, the same four bulk sectors admit distinct algebraic descriptions depending on which relations the readout preserves. This supplies a physical example of a general principle used throughout GCT: the canonical geometry of a substrate does not by itself determine its observable alphabet; finite information appears only after geometric or spectral data are passed through a specified invariant readout.

From this perspective, a surface Maxwell mode is not a new fundamental geometric atom. It is a robust boundary excitation produced by the mismatch between two decorated bulk sectors. The comparison therefore supports the broader GCT picture in which discrete, topologically stable observables can emerge from continuous deterministic field geometry.

\paragraph{Question.} \emph{Why conical helices?}
In contrast to cylindrical helices (orbits of screw isometries), conical helices are orbits of a screw--dilation flow in $\mathrm{Sim}(3)$. This additional similarity symmetry makes the radial direction a genuine scale coordinate. Along a conical helix, the Frenet invariants $(\kappa,\tau)$ scale inversely with length, while their ratio remains invariant. The corresponding trajectory in curvature--torsion space therefore follows a ray, interpolating between the straight-rod limit (IR) and a high-curvature apex (UV).

This structure suggests an analogy with the scale modulus of Yang--Mills instantons. As an instanton shrinks toward zero size, its curvature concentrates, and the Uhlenbeck compactification records the degeneration through ideal-instanton boundary strata. At the curve level, the conical helix models the corresponding scale-dependent concentration. For volumetric tubes, the conical profile also accommodates geometric self-contact constraints (see Fig.~3 of \cite{Chouaieb2006Helices}), providing an additional physical motivation for the construction.

\paragraph{Question.} \emph{Why require smooth end caps rather than allowing singular tips?} Smooth caps enforce regularity at the terminal boundary and prevent concentration of curvature, energy, or gauge flux at a conical or cuspidal endpoint. Charge-like data in the regular model must arise from holonomy, twist, gluing, or explicitly introduced defects. The cap also fixes a terminal closure and framing condition, thereby constraining the admissible global holonomy classes.

\paragraph{Question.} \emph{But why does nature even bother with gluing helices?}
An isolated helix may undergo rigid rotation about its screw axis without longitudinal propagation or interaction with another carrier. In the absence of an external phase reference, this rotation supplies no distinguishable relative state. With a twin, however, the shared interface furnishes a common reference against which relative geometric information may be encoded.

Let $\mathcal S_A$ and $\mathcal S_B$ denote the state spaces of two unit helices carrying compatible actions of a symmetry group $G$. If the common action is an observational redundancy, the composite state space is described by the diagonal quotient
\[
\mathcal S_{\mathrm{rel}}=(\mathcal S_A\times\mathcal S_B)/G_{\mathrm{diag}}.
\]
In general,
\[
(\mathcal S_A\times\mathcal S_B)/G_{\mathrm{diag}}
\not\cong
(\mathcal S_A/G)\times(\mathcal S_B/G).
\]
Quotienting the components independently can therefore erase relational information that survives under a common reference. For axial phases $\theta_A,\theta_B\in S^1$, the common action $(\theta_A,\theta_B)\mapsto(\theta_A+\alpha,\theta_B+\alpha)$ preserves the relative phase $\Delta\theta=\theta_B-\theta_A\pmod{2\pi}$. The relative-phase map is surjective, and two phase pairs have the same relative phase if and only if they belong to the same diagonal orbit. Hence
\[
(S^1\times S^1)/U(1)_{\mathrm{diag}}\cong S^1,
\]
whereas independently quotienting the two phases yields a single point. This identifies the available relational phase before imposing further interface constraints. The relative chirality and orientation labels $\chi_{\mathrm{rel}}=\chi_A\chi_B$ and $\omega_{\mathrm{rel}}=\omega_A\omega_B$ of $\mathrm{THM}_4$ exhibit a corresponding discrete structure, carrying the $C_2\times C_2$ action established in \cref{prop:twin-helix-klein-four-action}.

Likewise, a joined interface may stabilize the relative framing through torsional coupling. For example, an interfacial energy
\[
V(\Delta\theta)=K\bigl(1-\cos(\Delta\theta-\theta_0)\bigr),\qquad K>0,
\]
produces equal and opposite internal torques $Q_A=-\partial_{\theta_A}V$ and $Q_B=-\partial_{\theta_B}V$, with $Q_A=-Q_B$. It admits a strict relative energy minimum at $\Delta\theta=\theta_0$, where $V''(\theta_0)=K$. Common axial rotation remains unconstrained by this interaction, while relative rotation is subject to a restoring torque. Gluing thus furnishes a gauge-invariant baseline for the computational state space and a possible mechanism for stabilizing its framing. The particular mechanical stability of a twin helix depends upon its constitutive and dynamical laws; this model concerns relative twist rather than the Frenet torsion of the centerline.

\paragraph{The locus of compositional closure.}
We distinguish the constitutive gluing through which
a twin helix acquires its relational computational
structure from the subsequent composition of such
structures into larger computational systems.
The transition between computational regimes need
not dissolve the underlying geometric unit; rather,
it enlarges or modifies the compatibility conditions
governing its interactions.

Let $\mathcal{H}_A$ and $\mathcal{H}_B$ denote the
admissible history spaces of two GCM components,
with restriction maps
\[
r_A:\mathcal{H}_A\to\mathcal{B}_{\Sigma},
\qquad
r_B:\mathcal{H}_B\to\mathcal{B}_{\Sigma},
\]
where $\mathcal{B}_{\Sigma}$ denotes the space of
data exposed at a common interface $\Sigma$.
At the level of representatives, compatible
composition is described by the fiber product
\[
\mathcal{H}_A\times_{\mathcal{B}_{\Sigma}}
\mathcal{H}_B
=
\left\{
(h_A,h_B)\mid r_A(h_A)=r_B(h_B)
\right\}.
\]
Whenever both restriction maps realize at least
two common interface states, this is a proper
subset of $\mathcal{H}_A\times\mathcal{H}_B$.
The composite is therefore subject to constraints
not imposed upon its constituents independently.
The realization of such compatible histories
as a global admissible history additionally
requires the relevant geometric and dynamical
gluing conditions.

In the symbolic regime, these constraints concern
discrete geometric labels and interface symmetries.
The quasi--fluidic regime extends them to continuous
phase relations, fluxes, and winding data, while
the fluidic regime incorporates ordered transport,
mode compatibility, and coupled evolution.
In the gauge regime, compositional closure acquires
a local-to-global character through descent and
the compatibility of connections, transition
functions, and topological sectors.

The distinction between the regimes thus concerns
the structure of compositional compatibility,
rather than the presence or absence of geometric
attachment. This construction matches the
moduli semantics of
\cref{sec:constructive-computational-gauge-theory},
where the fiber product is promoted to its
homotopy or derived counterpart when required
by gauge redundancy and higher coherence.
Note that the join commutator of
\cref{sec:gauge-transport-and-computational-memory}
addresses the complementary question of whether
the resulting transport operations commute.

\paragraph{Question.} \emph{What is the point of helices carrying such large amounts of framing data?} \label{par:cross-section-particle-pheno}
The physical role of varying cross-sectional geometry on tubular helices is not merely to enlarge the local state space. Upon reaching the fully fluidic regime (\ref{sec:algebra-of-flow}), the cross-section determines which internal modes and flow channels exist, which degeneracies can be maintained, and which localized defects can remain coherent under transport. Gauge transport governs how these modes are carried through the helical frame, while cross-sectional geometry governs what can be carried. Gluing (\ref{sec:logic-of-geometry}) then imposes the interaction grammar: boundary data must agree in framing, phase, mode content, and conserved defect structure before two local configurations can compose smoothly. Matter-like excitations may therefore be interpreted, at this level, not as primitive point objects but as persistent soliton, defect, or obstruction sectors of the helical moduli space. Their physical identity is encoded by the deformation-stable data that survive transport, gluing, and coarse-graining.

The analogy with language is useful provided it is read structurally. The cross-section supplies an alphabet of local modes; gluing supplies the syntax of admissible composition; holonomy supplies an invariant semantics; and persistent soliton sectors are the resulting ``words'' that remain recognizable under deformation. This does not yet identify particular particles with particular cross-sectional contours, nor does it supply a phenomenological mass spectrum. It instead isolates the mathematical problem that must precede such identifications: determining which regions and strata of the helical moduli space support localized composite sectors, how these sectors transform under transport, and which transitions between them are permitted by the gluing laws.

\paragraph{Continuous logic and the proliferation of solitonic composites.}
A continuous geometric substrate need not produce a continuously observed particle spectrum. Stable, metastable, and resonant sectors may appear as discrete readouts of an underlying continuous moduli problem, much as vortices, solitons, and normal modes form distinguishable objects within continuous media. The continuing proliferation of composite states in collider spectroscopy makes such a picture conceptually natural. By June 2026, CERN referred to eighty-five composite particles discovered at the LHC~\cite{CERN2026CompositeParticles}, while many additional excited and heavy-flavor states remained to be sought. This empirical abundance does not establish the present model, but it cautions against treating the observed particle catalog as a finite primitive alphabet. A sufficiently expressive continuous geometry should instead be naturally expected to support a large family of effective composites whose discreteness arises from stability, symmetry, and invariant readout rather than from an underlying discrete ontology.

\paragraph{Psi--geometric semantics and ``quantum quandaries''.}
Our program does not attempt to explain \emph{why} helices in nature behave as they do or \emph{where} they came from; such work is best left to our colleagues in \emph{adjacent departments}. Rather, it takes seriously what their behavior appears to implement: something simultaneously ordinary and mildly unsettling---they enforce global consistency in a world that, operationally, only permits local access.

A useful way to read this is through the categorical perspective advocated by Baez~\cite{baez2006quantum}: many familiar ``quantum quandaries'' are not additional physical mysteries, but structural consequences of working in a non-Cartesian, process-theoretic setting (closer in spirit to $\mathbf{nCob}$ than to $\mathbf{Set}$).  In such a setting, composition is \emph{gluing} rather than pairing; one should not expect a canonical diagonal (``copying'') nor a cartesian product that cleanly models independent subsystems.  From this viewpoint, interference and AB-type phenomena are the generic signatures of phase transport and holonomy: the relevant compatibility data is global (encoded in connections and their path-dependence), while local descriptions are related by gauge.  Entanglement, likewise, motivates the failure of factorization of the underlying glued state: two distant ``systems'' may be boundary ports of a single nonseparable geometry. Though such shared constraints are not by themselves sufficient for Bell-violating correlations; the measurement dynamics must violate Bell-local factorization while recovering operational no-signalling and measurement independence, as discussed in~\cref{sec:psi-geometric}.

\subsection{Invariant Content Across Gauge and Duality Frames}
\label{app:invariant-content-across-gauge-and-duality-frames}

A recurring danger in any geometric formulation is to confuse a useful representative with the invariant object it represents. In the present framework, the twin helix is not intended to be a privileged shape in isolation. Its role is to provide a local normal form in which several computationally relevant structures become simultaneously visible: chirality, orientation, phase, winding, framing, transport, and admissible gluing. The invariant content of the theory must therefore be sought in the data that survive the appropriate changes of description.

The phrase ``change of description'' has several meanings in field theory. A coordinate transformation changes the presentation of the same geometric object. A gauge transformation changes the local representative of the same gauge configuration. A deformation may move within a fixed topological or protected sector. More radically, a duality may relate descriptions whose fields, couplings, operator coordinates, or even gauge groups are different while preserving the same long-distance physics. These notions should not be conflated, but they suggest a hierarchy of questions:
\[
\text{What survives coordinate/gauge change?}
\longrightarrow
\text{What survives deformation?}
\longrightarrow
\text{What survives duality?}
\]

For GCT and GCFT, this hierarchy is important because the microscopic helical presentation is only the beginning of the construction. A candidate physical theory must ultimately be characterized by observable and compositional data that do not depend on accidental choices of coordinates, gauge, embedding, or effective field variables.

\paragraph{From gauge representatives to differential cocycles.}
The simplest gauge-theoretic lesson is already familiar from holonomy. For a connection \(A\) and closed loop \(\gamma\),
\[
U_\gamma
=
\mathcal{P}
\exp\left(
\int_\gamma A
\right)
\]
depends on a choice of local representative, while its conjugacy class and class functions such as
\[
\operatorname{tr}_{\rho}(U_\gamma)
\]
are gauge invariant. Curvature and characteristic classes provide further information, but none of these ingredients separately captures the complete global gauge field.

For abelian gauge fields, differential cohomology provides a natural framework in which topology, differential form data, and holonomy are retained simultaneously~\cite{Freed2000DiracChargeQuantization}. A differential cohomology class
\[
\widehat{h}
\in
\widehat{H}^{n}(M;\mathbb{Z})
\]
carries, schematically, three compatible pieces of information:
\[
\begin{aligned}
I(\widehat{h})
&\in
H^{n}(M;\mathbb{Z}),
\\
\operatorname{curv}(\widehat{h})
&\in
\Omega^{n}_{\mathbb{Z}}(M),
\\
\operatorname{hol}_{\widehat{h}}
&:
Z_{n-1}(M)
\longrightarrow
U(1).
\end{aligned}
\]
Here \(I(\widehat{h})\) is the underlying integral characteristic class, \(\operatorname{curv}(\widehat{h})\) is a closed differential form with the required integral periods, and
\(\operatorname{hol}_{\widehat{h}}\) evaluates the corresponding
transport data on cycles. The essential point is that
\[
\text{topological class}
+
\text{curvature}
+
\text{holonomy}
\]
are not three unrelated invariants, but different shadows of one global differential object.

This is close to the invariant package required by geometric computation. A phase ledger without its curvature data is incomplete; a curvature form without its global quantization condition is incomplete; a topological charge without differential transport data is too coarse to describe the process that realizes it. Differential cohomology therefore provides a standard model for the kind of local-to-global organization that GCFT eventually requires.

Ordinary differential cohomology is fundamentally abelian. Genuinely non-abelian gauge fields require corresponding non-abelian or higher-geometric refinements, naturally expressed through bundles, gerbes, higher stacks, and differential non-abelian cocycles. We do not develop that machinery here. The relevant lesson is simply that the invariant gauge object is generally richer than a connection one-form or a characteristic number considered in isolation.

\paragraph{Extended observables and generalized symmetries.}
The same principle becomes more apparent when the observable algebra is allowed to contain extended operators. Gauge theory is not determined only by local gauge-invariant functions. Wilson lines, 't~Hooft lines, surface operators, defects, and boundary conditions may distinguish theories that appear identical at the level of their local Lie algebras.

This viewpoint is organized systematically by generalized global symmetry~\cite{GaiottoKapustinSeibergWillett2015, SchaferNameki2024ICTPLectures}. A
\(p\)-form global symmetry acts on \(p\)-dimensional charged operators,
while its topological symmetry operators have codimension \(p+1\). Ordinary global symmetry is the case \(p=0\); a one-form symmetry acts naturally on line operators. Schematically, if a topological symmetry operator \(U_g(\Sigma)\) links a charged extended operator \(W(C)\), then
\[
U_g(\Sigma)\,W(C)
=
\chi_g(W)\,W(C)
\]
inside correlation functions, with the linking geometry encoding the action.

For pure \(SU(N)\) Yang--Mills theory, the center
\[
Z(SU(N))
\cong
\mathbb{Z}_N
\]
provides the canonical electric one-form symmetry, acting on Wilson lines according to their center charge. This immediately shows why the global form of a gauge group is physical information. The groups
\[
SU(N)
\qquad\text{and}\qquad
PSU(N)=SU(N)/\mathbb{Z}_N
\]
have the same Lie algebra but different allowed line operators, one-form symmetries, and global sectors. Thus the infinitesimal gauge algebra does not by itself determine the complete theory.

In the present terminology, generalized symmetries identify deformation-stable information stored in extended readouts. They therefore fit naturally with the GCFT emphasis on paths, surfaces, defects, boundaries, and gluing. A local field may fluctuate while a line or defect charge remains protected; conversely, the spectrum of admissible extended operators may distinguish theories whose local equations have the same form.

For continuous abelian higher-form symmetries, their background gauge fields may themselves be organized by differential cohomological data. More generally, generalized symmetries may carry 't~Hooft anomalies, which obstruct gauging and impose anomaly-matching conditions across renormalization-group flow. Differential cocycles, extended operators, generalized symmetry, and anomalies are therefore not separate decorations: they are different aspects of the global organization of gauge data.

We restrict attention here to the invertible part of this structure. An invertible generalized symmetry is implemented by a topological defect possessing an inverse under fusion. Modern field theory admits more general non-invertible symmetry defects, but their full categorical structure is not required for the present argument.

\paragraph{The Polyakov loop as a compactified readout.}
A useful concrete bridge between holonomy and generalized symmetry is provided by the Polyakov loop. On a Euclidean spacetime with a compact thermal direction
\[
S^1_\beta,
\]
the untraced thermal holonomy at spatial position \(\vec{x}\) is
\[
U_\beta(\vec{x})
=
\mathcal{P}
\exp\left(
\int_0^\beta
A_0(\tau,\vec{x})\,d\tau
\right).
\]
A gauge-invariant Polyakov-loop observable is obtained by taking a character, for example
\[
P_R(\vec{x})
=
\operatorname{tr}_R
U_\beta(\vec{x})
\]
in a representation \(R\)~\cite{Polyakov1987GaugeFieldsAndStrings}.

In pure Yang--Mills theory, the Polyakov loop is charged under the center symmetry and provides the familiar probe of confinement and center-symmetry realization. With dynamical matter in representations carrying nontrivial center charge, this symmetry may be explicitly broken, so the Polyakov loop need not remain an exact order parameter.

For geometric computation, the Polyakov loop is useful for a different but compatible reason. It is an invariant readout of transport around a compact direction:
\[
\text{local connection data}
\longrightarrow
\text{compact holonomy}
\longrightarrow
\text{class-function readout}.
\]
It therefore supplies a standard field-theoretic example of the ``phase ledger'' principle developed earlier, while generalized symmetry explains why such a loop may also carry information about global sectors that cannot be reconstructed from local curvature alone.

\paragraph{Symmetry is not duality.}
Gauge invariance and generalized symmetry still compare states or operators within a specified theory. Duality is more radical. Two dual descriptions may possess different elementary fields, different couplings, different weakly coupled variables, or even different gauge groups, while describing the same physical system in the regime where the duality applies.

This distinction is central in modern gauge and string theory. The invariant object is not always a particular Lagrangian presentation. One may instead have a web of presentations related by nontrivial maps among observables, defects, charges, moduli, and couplings.

The Seiberg--Witten solution of four-dimensional
\(\mathcal{N}=2\) supersymmetric Yang--Mills theory provides a
canonical example~\cite{Seiberg1995Duality}. The low-energy description is organized over a moduli space on which electric and magnetic variables transform nontrivially under monodromy. No single electric coordinate system provides a globally preferred description of the effective theory. Near appropriate singular loci, magnetic monopoles or dyons become the natural light degrees of freedom. The physical information is therefore encoded not in one fixed choice of electric variables, but in the globally compatible family of duality frames and their monodromy data.

This lesson is especially close to the geometric viewpoint adopted here. A local trivialization of a gauge bundle need not extend globally; analogously, a useful field-theoretic description need not constitute a globally preferred coordinate system on theory space. Duality may therefore be regarded as a higher-level change of presentation: not a gauge transformation of one connection, but a transition between different effective descriptions of the same physics.

\paragraph{Seiberg duality and invariant infrared content.}
An even sharper example is Seiberg duality in four-dimensional
\(\mathcal{N}=1\) supersymmetric gauge theory. In its canonical form, an ``electric''
\(SU(N_c)\) gauge theory with \(N_f\) flavors admits a magnetic
description with gauge group
\[
SU(N_f-N_c),
\]
dual quarks \(q,\widetilde q\), gauge-singlet mesons \(M\), and a superpotential coupling schematically of the form
\[
W
=
M q\widetilde q.
\]
The two descriptions have different microscopic gauge fields and different elementary variables, yet in the appropriate regime they flow to the same long-distance physics.

This gives a much stronger meaning to invariant content than ordinary gauge invariance. The gauge group itself is no longer invariant under the change of description. Instead one compares structures such as
\[
\begin{aligned}
&\text{global symmetry groups},\\
&\text{'t~Hooft anomalies},\\
&\text{moduli spaces of vacua},\\
&\text{chiral operator rings},\\
&\text{maps of baryonic and mesonic operators},\\
&\text{protected indices and infrared observables}.
\end{aligned}
\]
Agreement of such quantities provides evidence that two apparently different microscopic theories belong to the same infrared universality class.

This is particularly important for GCFT. If the eventual physical content of a geometric computational field theory depended on the literal appearance of its microscopic helical variables, then it would be too presentation-dependent to behave like an ordinary quantum field theory. Modern duality instead suggests that the physically meaningful object may be an equivalence class of descriptions whose microscopic state spaces look very different.

\paragraph{Duality, line operators, and global structure.}
The comparison becomes still more restrictive once extended operators and generalized symmetries are included. A proposed duality must map not only local gauge-invariant operators, but the appropriate spectrum of lines, defects, charges, background fields, and anomalies. The global form of the gauge group and the allowed line-operator lattice therefore matter.

In this sense, generalized symmetry provides a refinement of the traditional duality test. Two theories with the same perturbative Lie algebra and similar local correlation functions may nevertheless differ because their extended operator sectors or higher-form symmetries are different. Conversely, a genuine duality may exchange electric and magnetic extended operators while preserving the complete relational structure among them.

For a geometric theory organized by gluing, this observation is especially natural. Extended operators are themselves geometrically supported objects, and duality may be implemented by interfaces or walls relating two descriptions. Composition of such interfaces then becomes part of the invariant field-theoretic data. This is one reason that bordisms, defect categories, and higher morphisms arise so persistently in modern gauge and string theory: equivalence of physical descriptions is itself a compositional geometric phenomenon.

\paragraph{Implications for GCFT.}
The hierarchy developed above suggests progressively stronger notions of invariant content:
\[
\begin{array}{rcl}
\text{gauge equivalence}
&:&
\text{same configuration, different local representative},
\\[4pt]
\text{differential cohomology}
&:&
\text{one global object combining topology, curvature, and holonomy},
\\[4pt]
\text{generalized symmetry}
&:&
\text{stable extended operators, defects, charges, and anomaly data},
\\[4pt]
\text{duality}
&:&
\text{same effective physics in different microscopic variables}.
\end{array}
\]

These levels should not be collapsed into a single quotient. They identify different kinds of redundancy or equivalence. Nevertheless, they point toward an important requirement for any mature GCFT: physical content cannot be identified solely with a particular embedded helix, a particular connection, or even a particular Lagrangian presentation.

A candidate equivalence between two GCFT presentations should eventually be tested against the data that ordinary field theory treats as robust: holonomy and differential cocycles, extended observable sectors, generalized symmetries, anomalies, boundary data, and infrared observables. At a still stronger level, one would ask whether apparently different geometric computational substrates can flow to the same reconstructed field theory.

The comparison gives a methodological criterion: gauge theory teaches that local representatives are not physical objects; differential cohomology teaches that topology and differential transport must be packaged together; generalized symmetry teaches that extended defects and operator sectors are part of the invariant theory; and duality teaches that even the microscopic fields and gauge group may fail to be fundamental invariants.

Accordingly, the invariant content of geometric computation should be sought not in the visual form of its generators but in the full local-to-global structure they induce:
\[
\boxed{
\begin{gathered}
\text{transport}
+
\text{cocycle data}
+
\text{extended observables}
\\
+
\text{symmetry/anomaly structure}
+
\text{duality-compatible readout}
\end{gathered}
}
\]
The twin helix is a proposed geometric generator of this structure. The structure itself is what must survive.

\subsection{Higher Dimensional Algebra and Geometric Computational Field Theory}\label{app:higher-dimensional-algebra}

\noindent
To our knowledge, no single algebraic framework presently captures computation in GCMs across the full symbolic–to–fluidic range. By this we mean a framework that simultaneously (a) composes systems under joins---both commuting and non-commuting, (b) handles local–to–global propagation through interfaces, and (c) couples continuous transport (flows/phases) with discrete readout. Lie groupoids (and stacky variants) currently provide the most serviceable language for local symmetry, defects, and gluing. However, a general categorical semantics that bridges a GCM’s geometry with its computability is still lacking.

As one passes from discrete to fluidic regimes, finite combinatorial descriptions cease to capture the full process structure. Continuous phase, path-dependent transport, curvature, and deformation enlarge the space of admissible histories beyond what can be encoded by a finite transition algebra alone. Accordingly, we use ``algebra'' here in a programmatic sense: the aim is a compositional language in which discrete operations, continuous transport, non-abelian flow, and topological gluing appear as different regimes of the same process structure.

\paragraph{What is needed?} A viable semantics for GCMs must be simultaneously symbolic and geometric: it must (a) compose discrete states and interfaces (information–theoretic layer), (b) transport phases and flows continuously (geometric layer), (c) express gluing along boundaries and track joins, and (d) specify how update laws transform the underlying geometry (chirality/orientation/topological data).

The key obstacle is nonlocal constraint propagation across helices: interface compatibility is not decided on a single patch, and path–dependence (holonomy) persists under coarse discretization. Global states are therefore not simple products of local states but solutions of descent/compatibility conditions along the interface groupoid (as in~\cref{sec:gauge-transport-and-computational-memory}). Consequently, naive local linearization or discretization erases the very invariants that govern computation.

A workable mathematical language for GCMs must support four capabilities and tie each to a concrete compositional device.

\begin{enumerate}
  \item \textbf{Continuous transformation.} Represent smooth deformations (tube radius, phase, twist) and their flows.
  \item \textbf{Local-to-global behavior.} Track how interface–local updates assemble to global states and constraints.
  \item \textbf{Structural invariance and laws.} Express conservation and controlled change of chirality, orientation, and topological charges.
  \item \textbf{Rich morphism structure.} Compose fragments along boundaries; allow deformations as higher morphisms.
\end{enumerate}

\begin{defn}[Minimal Compositional Spine for GCMs]
\label{def:minimal-compositional-spine-for-gcms}
Let $\mathbb{G}$ be a symmetric monoidal double category of open GCMs, defined as follows:
\begin{itemize}\itemsep3pt
  \item \textbf{Objects} (0-cells). Interfaces/boundary components equipped with the declared readout structure.
  \item \textbf{Horizontal 1-cells}. Open GCM fragments with specified input/output interfaces, i.e., \ gluable bordisms equipped with interface rules $\mathcal{I}$.
  \item \textbf{Vertical 1-cells}. Structure-preserving maps of interfaces (refinements, relabelings, or symmetry-compatible identifications).
  \item \textbf{2-cells}. Commuting squares of GCM data, interpreted as compatible deformations/flows/homotopies between fragments.
  \item \textbf{Monoidal product}. Disjoint union $\otimes$ (parallel composition), with horizontal composition given by gluing along matching interfaces.
\end{itemize}
\end{defn}

Decorate $\mathbb{G}$ by a stack (or higher stack) $\mathcal{S}$ of local state objects on the site of open GCMs, valued in the geometric ambient category $\mathcal{E}_{\mathrm{GCM}}$. Thus, each open region $U$ is assigned a local state object $\mathcal{S}(U)$ together with descent data along overlaps and interfaces. Dynamics consists of:

\begin{itemize}\itemsep2pt
  \item \textbf{Pulses.} Distinguished endo-2-cells representing discrete update steps.
  \item \textbf{Flows.} Connections or transport laws on $\mathcal{S}$ representing continuous evolution.
\end{itemize}

The point of~\cref{def:minimal-compositional-spine-for-gcms} is to separate the \emph{compositional skeleton} from the choice of local state model. The double-category structure records how GCM fragments glue and deform; the stack $\mathcal{S}$ records what state data live on those fragments. The minimal semantics above should be read as a workable core rather than a final synthesis. A fuller algebraic account of GCM behavior appears to radiate outward in several tightly related directions. We group by function:

\paragraph{Local-to-global semantics.}
The first extension concerns how local computational states glue into global geometric configurations. Here, the natural language is that of \emph{stacks}, \emph{descent}, and \emph{higher gauge theory}~\cite{Lurie2011DAGXI,baez2006highergaugetheory}. One should assign to each open set $U$ a higher groupoid of local states and transports, then recover global configurations as descent data rather than as naive products of local coordinates. In this setting, the quotient or stack language is not merely a formal decoration. Passing to a coarse orbit space may identify gauge-equivalent representatives while forgetting residual automorphisms; these automorphisms can remain physically operative as higher, global, or non-invertible symmetries of gauge data~\cite{HsinKobayashi2026Automorphism}. Hence, when local computational states are glued, the relevant global object is not only a set of equivalence classes but a structured descent object retaining the symmetries by which those equivalences are realized. In the abelian/quasi-fluidic band, this collapses to familiar local systems (our $B/T/Z$-type readouts, torus phases, and integer charges), but in the fluidic and gauge regimes, the gluing problem becomes genuinely non-abelian: one must track connections, holonomies, and coherent homotopies of gauge data under refinement and recombination~\cite{SchreiberWaldorf2009Connections}. This is exactly the setting in which higher gauge theory becomes the minimal bookkeeping required for non-abelian transport and defect fusion. From this perspective, global GCM states are not tuples of local values but \emph{glued objects in a differential cohesive geometric semantics}. 

\paragraph{Differential dynamics and update laws.}
The second extension concerns the internal mechanics of updates. Here \emph{synthetic differential geometry}, \emph{jet bundles}, and the \emph{Cartan--Spencer formalism}~\cite{Kock2006SDG, Spencer1969Overdetermined} provide the natural language for finite-order control, prolongation, and integrability. Working internally to our differential cohesive $\infty$-topos allows vector fields, flows, infinitesimals, and differential modalities (e.g.\ $\int,\;\flat,\;\sharp$) to be treated as first-class objects rather than external analytic artifacts. In parallel, a future \emph{bordism type theory} could package the same ideas proof-theoretically: types as stacks of decorated manifolds, terms as global sections or configured geometries, identity types as homotopies/deformations, and $\Pi$– and $\Sigma$–types as homotopy right/left Kan extensions along fibrations modeling parameterized families and gluing. Followed by a sequent calculus whose cut/elimination rules match horizontal/monoidal composition in the double category of open GCMs. Our aim is not to multiply formalisms for their own sake, but to isolate a setting in which update laws, prolongations, phase slips, and defect motion can be represented as executable geometric rules rather than described informally.

\paragraph{Observables, defects, and stable invariants.}
The third extension concerns observables in the genuinely higher regimes. Once one allows defects, interfaces, and nontrivial operator insertions, ordinary bundle language quickly becomes too coarse. Here \emph{stratified topological field theory}, \emph{factorization homology}, \emph{$K$-theory}, and \emph{noncommutative geometry}~\cite{waas2025presentingtopologicalstratifiedhomotopy, Connes1994NCG, AyalaFrancis2019Primer} enter naturally. Stratified/extended TFT organizes computations by defect type and gluing pattern; factorization homology provides the corresponding local-to-global integration of observables; (possibly twisted) $K$-theory classifies stable sectors and conserved charges; and noncommutative geometry becomes relevant when quotienting by holonomy/gauge data destroys any useful ordinary space of states. In the abelian subtheories, these tools reduce to comparatively tame flux and phase bookkeeping, but in the fluidic/gauge band, they are the natural repositories of the data that survive after passing to moduli and quotienting by symmetry. In other words, once the geometry is sufficiently expressive, the correct outputs cease to be ``numbers at points'' and become stable invariants of operator-valued or defect-decorated structures.

\paragraph{Equivariant and Floer-type refinements.}
The final extension concerns the onset of genuinely equivariant and cohomological phenomena. Our base symmetry $V_4\simeq C_2\times C_2$ embeds in $O(2)$ as the diagonal sign-change subgroup, and in regimes sensitive to spinorial or orientation-reversing data one may consider a lift along $\mathrm{Pin}^{-}(2)\to O(2)$; the corresponding preimage of $V_4$ is the quaternion group $Q_8\subset \mathrm{Pin}^{-}(2)\subset SU(2)$. If realized by the geometric operations, such a lift would make chirality and orientation reversal part of a richer equivariant structure, connecting the fluidic/gauge band with the Pin(2)-equivariant viewpoint that has become central in modern Floer theory, particularly in Manolescu’s work~\cite{Manolescu2016Pin2SWFHTriangulation}. Practically, the abelian/quasi-fluidic analysis still sees only the $V_4$ projection, while the higher gauge regime may admit the $\mathrm{Pin}^{-}(2)$ refinement. This is one reason that Floer-type and Donaldson-type refinements appear not as optional embellishments, but as the likely endpoint of any serious attempt to extract stable computational invariants from the highest regime.

\begin{rem}
\label{rem:future-directions-for-helical-defects}

There are, of course, many further directions, but these four themes already indicate the scale of the task. A full algebraic description of GCM behavior likely requires a synthesis beyond the reach of any single mathematician---something closer to a coordinated language than a solitary breakthrough. Grothendieck famously spoke of a rising sea in which difficult problems might eventually be submerged and simplified. Yet when nature insists on phenomena such as quantum mechanics, sometimes no ocean is deep enough. To counter this, we may need to carve a new path, one with a river of flow.
\end{rem}

\paragraph{Loop-space transgression and higher holonomy.} A particular extension of the Algebra of Flow concerns the relationship between periodic gauge transport and higher holonomy. For a Lie group $G$, the smooth loop group
\[
LG := C^\infty(S^1,G)
\]
consists of group-valued fields on a circle, with pointwise multiplication. This should be distinguished from the free loop space $LM=C^\infty(S^1,M)$ of a manifold $M$, and from the holonomy of a connection around a closed path, which produces a single element of $G$. In the present field theory, loop groups are \emph{not} primitive geometric objects: they become relevant when a helical transport system admits a genuine periodic gauge direction, such as a compactified coordinate, a cyclic boundary field, or a periodic gauge history.

An important bridge to higher gauge theory is provided by \emph{transgression}. A $U(1)$ bundle gerbe with connection $\mathcal G$ over $M$, classified up to connection-preserving stable isomorphism by a differential cohomology class
\[
[\mathcal G]\in\widehat H^3(M;\mathbb Z),
\]
determines a principal $U(1)$-bundle with connection over the free loop space $LM$. Its curvature is obtained, up to conventions, by integrating the gerbe curvature $H\in\Omega^3_{\mathrm{cl}}(M)$ along the circle:
\[
F_{\mathscr L}
=
\int_{S^1}\operatorname{ev}^{*}H,
\qquad
\mathscr L\longrightarrow LM,
\]
where $\operatorname{ev}:S^1\times LM\to M$ is the evaluation map. With suitable fusion and compatibility structures, regression reverses this construction, yielding an equivalence between the corresponding categories of gerbes and loop-space bundles. The transgression of bundle gerbes with connection to fusion bundles over free loop spaces, together with its inverse regression construction, provides a precise relationship between surface holonomy and ordinary loop-space transport~\cite{Waldorf2012TransgressionI,Waldorf2016TransgressionII}.

When $M=G$ is itself a Lie group and $\mathcal G$ carries a compatible multiplicative structure, transgression relates higher geometric data over $G$ to central extensions of its loop group. For example, the basic multiplicative gerbe on $SU(2)\cong S^3$, at integral level $k$, gives the familiar extension
\[
1\longrightarrow U(1)
\longrightarrow\widehat{LSU(2)}_k
\longrightarrow LSU(2)
\longrightarrow1,
\]
whose infinitesimal counterpart is an affine Kac--Moody central extension. For multiplicative gerbes over Lie groups, this construction is related to central extensions of loop groups~\cite{Waldorf2010Multiplicative,Waldorf2017LoopExtensions}. A complementary stack-theoretic formulation using smooth loop groupoids and gerbes is developed by~\cite{RobertsVozzo2018LoopStacks}. Thus, gerbe geometry, periodic gauge transport, and current algebra are related by a concrete mathematical construction rather than merely by analogy.

For GCFT, this suggests a conditional extension of the existing path-holonomy semantics. A controlled family of helical configurations equipped with periodic group-valued transport may admit a loop-group description; if its gauge data additionally support a gerbe with connection, surface holonomy can supply an invariant readout not captured by a single path holonomy. The relevant research problem is to construct such data from admissible helical histories and determine whether transgression preserves the specified interface, composition, and refinement laws. In particular, the geometry of a conical helix does not itself define a closed loop or a loop-group action: the periodic identification and associated gauge field must be supplied explicitly. No claim is made that ordinary GCM transport requires gerbes or affine current algebras. Rather, loop-space transgression provides a mathematically established model for how higher-dimensional transport information can be represented in an ordinary bundle geometry over an enlarged configuration space.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{p{0.25\linewidth}p{0.45\linewidth}p{0.20\linewidth}}
\hline
\textbf{Physical domain} &
\textbf{Potential GCFT application} &
\textbf{Research status} \\
\hline

Superconductivity and superfluidity &
Quantized vortices, phase slips, winding ledgers,
defect transport, and flux conservation. &
First benchmark \\

\hline

Magnetic textures and topological matter &
Skyrmion charges, boundary modes, defect histories,
and topological information transport. &
Early application \\

\hline

Cold atoms and photonics &
Controlled phase geometry, synthetic gauge fields,
holonomy, and geometric readout. &
Early application \\

\hline

Strongly correlated and topologically ordered matter &
Emergent gauge sectors, extended excitations,
string-net-like structures, and categorical
classification of admissible processes. &
Intermediate \\

\hline

Lattice gauge theory and constructive QFT &
Non-abelian holonomy, Wilson observables,
topological-sector tracking, and BF/YM composition. &
Long-term target \\

\hline

Quantum gravity &
Computational bordisms, geometric histories,
emergent metric sectors, and nonperturbative
spacetime reconstruction. &
Foundational horizon \\

\hline
\end{tabular}
\caption{Prospective applications of GCFT, ordered by
the accessibility of initial benchmarks rather than
their ultimate foundational significance.}
\label{tab:gcft-applications}
\end{table}

\paragraph{Uses and abuses of GCFT.}
Geometric Computational Field Theory is intended primarily as a compositional and computational semantics for geometric field processes, rather than a replacement for established dynamical theories. Its natural domain consists of systems in which boundary conditions, defects, holonomy, conserved charges, and admissible gluing determine the information retained under physical evolution. The immediate objective is not to compute the full solution space of a Hamiltonian or field equation, but to organize its admissible histories into composable processes with invariant, physically interpretable readouts.

The most promising initial applications therefore lie in condensed matter, atomic physics, and topological media, where vortices, skyrmions, phase textures, and emergent gauge structures already admit experimentally accessible or mathematically controlled descriptions \cite{Blatter1994,Nagaosa2013,LevinWen2005}. In these settings, GCFT could provide a formal language for defect transport, topological charge bookkeeping, interface composition, and the preservation or loss of information under coarse-graining. A subsequent objective is the treatment of nonperturbative gauge theories, where the BF/Yang--Mills separation may provide a useful distinction between topological composition and metric-sensitive dynamics. Quantum gravity remains a longer-term foundational motivation rather than a prerequisite for these applications. Conversely, GCFT should \emph{not} be mistaken for a numerical solver, a substitute for quantum field theory, or established derivations of quantum mechanics, particle spectra, or spacetime dynamics. Its utility will be demonstrated through explicit models, well-defined composition laws, and reproducible physical readouts.

\subsection{Topological Kleene Field Theories and Computational Geometric Bordisms }\label{app:topological-kleene-field-theories-and-computational-geometric-bordisms}

Gonz\'alez-Prieto, Miranda, and Peralta-Salas~\cite{gonzalezprieto2025topologicalkleenefieldtheories} have recently introduced \emph{Topological Kleene Field Theory} (TKFT) as a smooth-topological realization of classical computability. In this field theory, computation is encoded by a \emph{dynamical bordism}: a manifold with boundary equipped with a suitably well-behaved vector field, together with embeddings of discrete input and output data into distinguished boundary components. The associated reaching map recovers a partial recursive function. In this sense, TKFT should be read as a model of computability in the Kleene--Turing sense, not merely as an analogy with it.

What is especially relevant for the present work is that, in TKFT, the topology of the bordism is not ornamental. Branching and iteration are reflected in the topology of the underlying manifold: pair-of-pants type decompositions model conditional branching, while nontrivial handles encode iterative or looping behavior. TKFT, therefore, offers a precise way to view program structure through smooth topology and dynamical flow.

Our use of bordism is related, but conceptually distinct. In TKFT, the bordism is primarily the ambient geometric stage through which a computation is routed between designated boundary components. In GCT, by contrast, the computational content is intended to be carried more intrinsically by the decorated geometry itself: by the manifold, its local interfaces, its admissible deformations, and the algebraic or gauge-theoretic structures placed upon it. This motivates the following definition.

\begin{defn}[Computational Geometric Bordism]
\label{def:computational-geometric-bordism}
Let $\mathcal{S}$ be a class of computational structures on smooth manifolds (for example, principal $G$-bundles with connection, decoration functors, or other geometric state data). An $n$-dimensional GCM is a pair $(M,\sigma)$, where $M$ is an oriented smooth $n$-manifold, possibly with boundary, and $\sigma \in \mathcal{S}(M)$.

A \emph{computational geometric bordism} from $(M_0,\sigma_0)$ to $(M_1,\sigma_1)$ is a compact oriented smooth $(n+1)$-manifold $W$ with boundary, equipped with a collar-preserving identification
\[
\partial W \;\cong\; \overline{M_0}\ \sqcup\ M_1,
\]
together with a structure $\Sigma \in \mathcal{S}(W)$ whose restrictions along the collars recover the endpoint data:
\[
\Sigma|_{M_0} = \sigma_0,
\qquad
\Sigma|_{M_1} = \sigma_1.
\]
Two such bordisms are regarded as equivalent if they are related by a boundary-fixing diffeomorphism together with an isomorphism in $\mathcal{S}$.
\end{defn}

\begin{ex}[A Helical Cylinder as Bordism]
\label{ex:a-helical-cylinder-as-bordism}

Let
\[
C := S^1 \times I,
\qquad I=[0,1],
\]
so that
\[
\partial C = S^1 \times \{0\} \;\sqcup\; S^1 \times \{1\}.
\]
For any fixed parameter $\lambda \in \mathbb{R}$, the map
\[
F_\lambda(\theta,t)
=
\bigl(\cos(\theta+\lambda t),\ \sin(\theta+\lambda t),\ t\bigr),
\qquad
(\theta,t)\in S^1\times I,
\]
is an embedding into $\mathbb{R}^3$. Its image is the ordinary embedded cylinder for every $\lambda$. Retain the longitudinal foliation by curves of constant domain coordinate $\theta$, together with the boundary markings: their images are helices for $\lambda\neq0$ and carry the twist as additional geometric data. Thus the bordism is a helically decorated cylinder, not a chiral bare surface. In the present setting, the point is not that the bordism class changes, but that the geometric structure carried by the bordism can itself become computationally meaningful.
\end{ex}

TKFT provides a smooth-topological language in which dynamical bordisms may organize classical computable functions; GCT seeks a more intrinsic implementation in which computational state is carried directly by decorated geometry. The two frameworks should therefore be viewed as complementary rather than competing. Heuristically, one may prototype a computation in the TKFT setting and then seek a geometric implementation of the same computational content within a GCFT, where the relevant data are borne by the manifold itself rather than by an external symbolic encoding alone.

\paragraph{Decategorification and Kleene recursion.}

The role of classical computability in the present framework is best expressed indirectly. Rather than rebuilding Kleene recursion as an autonomous layer, we place it inside TKFT, and then regard TKFT itself as a decategorified shadow of GCT.

The point is structural. TKFT already shows that smooth dynamical bordisms can realize classical partial recursive computation. What GCT adds is not a different notion of classical computability, but a richer one, geometric semantics in which the computational content is carried intrinsically by decorated geometry: interfaces, local symmetries, holonomy, gauge data, and higher compositional structure.

\paragraph{From computational bordisms to their shadow.}
Let
\[
\mathbf{CGBrd}
\]
denote the geometric bordism category whose objects are decorated computational states
\[
(M,\sigma),
\]
with \(M\) a smooth manifold (possibly with boundary) and \(\sigma\) the geometric computational structure carried by \(M\) (for example, interface data, bundle data, connection data, chirality/orientation labels, or local state decorations). Morphisms are computational geometric bordisms
\[
(W,\Sigma):(M_0,\sigma_0)\to(M_1,\sigma_1),
\]
composed by gluing.

Let
\[
\mathbf{TKFT}
\]
denote the bordism category underlying topological Kleene field theory, in which one remembers only the smooth bordism together with the dynamical data needed to define the associated reaching map.

Restrict $\mathbf{CGBrd}$ to a composition-closed sector $\mathbf{CGBrd}_{\mathrm{TK}}$ whose objects and bordisms carry specified TKFT-compatible input/output and dynamical data, with equivalences preserving those data and gluing inducing TKFT composition. We define the \emph{TKFT shadow functor}
\[
\Sh:\mathbf{CGBrd}_{\mathrm{TK}}\longrightarrow \mathbf{TKFT}
\]
by forgetting geometric decorations while retaining the specified TKFT dynamical bordism data. Concretely, \(\Sh\) retains the underlying manifold with boundary, the input/output boundary components, the ambient dynamical flow needed to define the induced computation and discards, or passes to \(\pi_0\), local gauge or bundle structure, holonomy and curvature data, defect and higher-form labels,  nontrivial interface groupoid structure, distinctions visible only up to higher homotopy or higher representation data.

In this sense, \(\Sh\) is a \emph{decategorification}: it passes from decorated geometric computation to the smooth-topological computation visible at the TKFT level.

\begin{defn}[TKFT-shadow Equivalence]
\label{def:tkft-shadow-equivalence}

Two geometric computational bordisms in $\mathbf{CGBrd}_{\mathrm{TK}}$
\[
(W,\Sigma),\ (W',\Sigma')
\]
are said to have the same TKFT shadow if
\[
\Sh(W,\Sigma)\cong \Sh(W',\Sigma')
\]
in \(\mathbf{TKFT}\). In particular, they induce equivalent reaching maps; equality of reaching maps alone need not imply equivalence of the dynamical bordisms.
\end{defn}

\begin{prop}[TKFT as Symbolic Boundary of GCT]
\label{prop:tkft-as-symbolic-boundary-of-gct}

In the sector containing the minimally decorated lifts of TKFT bordisms, every TKFT computation is realized by a geometric computational bordism whose additional decorations are trivial or invisible under the shadow functor \(\Sh\). Thus TKFT is recovered as the shadow of this sector.
\end{prop}

\begin{proof}[Proof sketch]
A TKFT computation is given by a smooth bordism equipped with a sufficiently well-behaved vector field and designated input/output embeddings. This data can be regarded as a special case of a geometric computational bordism by equipping the same manifold with only the minimal decoration needed to recover that flow. Applying \(\Sh\) then returns the original TKFT object. Thus, TKFT appears as the image of the minimally decorated sector of GCT.
\end{proof}

\begin{prop}[Strict Enrichment Beyond TKFT]
\label{prop:strict-enrichment-beyond-tkft}

If the compatible sector admits inequivalent decorations of a fixed dynamical bordism with the same decorated boundary data, the shadow functor \(\Sh\) is not faithful. Such distinct GCT computations have the same TKFT shadow.
\end{prop}

\begin{proof}[Reason]
The two inequivalent decorated morphisms have identical underlying TKFT dynamical data, hence identical images under $\Sh$. For example, a sector allowing independently specified spectator line-bundle connections can distinguish a flat connection from one with nonzero curvature supported in the interior of the same dynamical bordism, with identical boundary data and unchanged TKFT flow. Genuine gauge redundancies are already identified in the decorated domain.
\end{proof}

\paragraph{What GCT adds.}
The excess of GCT over TKFT is precisely the part of the computation carried by decorated geometry rather than by the underlying smooth dynamical bordism alone.

\begin{cor}[Containment of Classical Computability]
\label{cor:containment-of-classical-computability}

Since TKFT recovers partial recursive computation, and since its minimally decorated lifts lie in the domain of the shadow functor
\[
\Sh:\mathbf{CGBrd}_{\mathrm{TK}}\to\mathbf{TKFT},
\]
classical Kleene computability is contained in GCT as a special case.
\end{cor}

In this way, classical recursion-theoretic computation is recovered within geometric computation through the TKFT-compatible sector of the theory. The genuine novelty of GCT begins exactly where the shadow functor forgets computationally relevant distinctions: namely, where geometric decoration, gauge structure, and higher composition contribute computational content beyond the underlying TKFT reaching-map semantics.

\subsection{Reversible Computing and Gauge Processes}\label{app:reversible-computing-and-gauge-processes}

Reversible computation provides a natural point of contact between classical computation and the geometric process semantics developed in this paper. In the discrete setting, a reversible computational step is a bijection of configurations. Bennett showed that irreversible computations may be embedded into reversible ones by retaining sufficient history information~\cite{Bennett1973LogicalReversibility}, while Fredkin--Toffoli gates provide familiar universal reversible primitives \cite{FredkinToffoli1982ConservativeLogic}; see also~\cite{Morita2017ReversibleComputing} for a modern treatment.

In continuous physics, the corresponding notion is not a particular gate set but invertibility of evolution. A well-posed Hamiltonian flow on a symplectic phase space consists of symplectomorphisms
\[
\phi_t:M\longrightarrow M,
\qquad
\phi_{t+s}=\phi_t\circ\phi_s,
\qquad
\phi_{-t}=\phi_t^{-1},
\]
while closed quantum evolution is implemented by a unitary family
\[
U_t=e^{-itH},
\qquad
U_{-t}=U_t^\dagger.
\]
GCT does not identify these examples with one another. Their common feature is that the fine-grained evolution admits an inverse.

\paragraph{The reversible core of geometric computation.}
Let
\[
\mathcal{C}_{\mathrm{GCT}}
\]
denote schematically a category, groupoid, or higher category whose objects are admissible geometric computational states and whose morphisms are admissible processes. Its \emph{core}
\[
\mathcal{C}_{\mathrm{GCT}}^{\simeq}
\hookrightarrow
\mathcal{C}_{\mathrm{GCT}}
\]
is the wide subcategory containing all objects and only the invertible morphisms.

This reversible core appears differently in the computational regimes considered above. In the symbolic regime it contains permutations of the microscopic geobit state space. In the quasi-fluidic regime, gauge transformations and parallel transports are invertible even when an effective dynamical realization also contains dissipative relaxation. In the non-abelian regime, ordered transports remain invertible while their composition becomes history-sensitive. Thus reversibility is not identified with commutativity, simplicity, or absence of computational structure.

The distinction is important because the full GCT process category need not be a groupoid. Threshold events, coarse-grainings, dissipative effective dynamics, boundary updates, and later field-theoretic effects may be represented by noninvertible morphisms. The claim is therefore not that every GCM evolution is reversible, but that the theory contains a natural reversible transport sector whose relation to noninvertible readout and effective dynamics can be stated explicitly.

\paragraph{Gauge transport: reversibility without commutativity.}
Let \(P\to M\) be a principal \(G\)-bundle equipped with connection
\(A\). Parallel transport along a path \(\gamma\) determines
\[
U_\gamma
=
\mathcal{P}
\exp\left(
\int_\gamma A
\right)
\in G.
\]
For the oppositely oriented path \(\gamma^{-1}\),
\[
U_{\gamma^{-1}}
=
U_\gamma^{-1}.
\]
Thus transport itself is invertible.

In an abelian \(U(1)\) regime one additionally has
\[
U_{\gamma_2}U_{\gamma_1}
=
U_{\gamma_1}U_{\gamma_2},
\]
so reversible transport may be summarized by an additive phase ledger. In a non-abelian regime,
\[
U_{\gamma_2}U_{\gamma_1}
\neq
U_{\gamma_1}U_{\gamma_2}
\]
in general, even though each factor possesses an inverse. Reversibility therefore survives the transition into order-sensitive computation. What is gained is not information destruction but an intrinsic memory of composition order.

This gives a useful distinction within the Algebra of Flow:
\[
\text{reversible}
\quad\not\Longrightarrow\quad
\text{commutative}.
\]
A process can preserve its complete microscopic information while nevertheless acquiring nontrivial holonomy, path dependence, and history-sensitive computational semantics.

\paragraph{Readout and effective irreversibility.}
The more characteristic GCT issue arises when an invertible microscopic process is viewed through a non-injective readout. Let
\[
U:X\longrightarrow X
\]
be a bijective microscopic update and let
\[
\rho:X\longrightarrow B
\]
be a chosen observable map. Define the observational equivalence relation
\[
x\sim_\rho y
\qquad\Longleftrightarrow\qquad
\rho(x)=\rho(y).
\]

The microscopic dynamics need not induce a closed dynamics on the observable alphabet \(B\). For such an induced update
\[
\overline{U}:B\longrightarrow B
\]
to exist, observationally indistinguishable states must remain observationally indistinguishable after applying \(U\).

\begin{prop}[Reversible Descent Criterion]
\label{prop:reversible-descent-criterion}

Let \(U:X\to X\) be a bijection and
\(\rho:X\to B\) a surjective readout map.

The microscopic update \(U\) descends to a well-defined map
\[
\overline{U}:B\longrightarrow B
\]
satisfying
\[
\rho\circ U
=
\overline{U}\circ\rho
\]
if and only if
\[
x\sim_\rho y
\quad\Longrightarrow\quad
U(x)\sim_\rho U(y).
\]

The induced map \(\overline{U}\) is itself reversible if and only if the observational equivalence relation is preserved in both directions:
\[
x\sim_\rho y
\quad\Longleftrightarrow\quad
U(x)\sim_\rho U(y).
\]
\end{prop}

\begin{proof}
If \(\overline{U}\) exists and \(x\sim_\rho y\), then
\[
\rho(Ux)
=
\overline{U}(\rho(x))
=
\overline{U}(\rho(y))
=
\rho(Uy),
\]
so \(Ux\sim_\rho Uy\).

Conversely, suppose \(U\) preserves the equivalence relation. Define
\[
\overline{U}(\rho(x))
:=
\rho(Ux).
\]
The assumed implication makes this independent of the representative
\(x\), so \(\overline{U}\) is well defined.

Finally, \(\overline{U}\) is invertible precisely when the same construction applies to \(U^{-1}\), which is equivalent to preservation of \(\sim_\rho\) in both directions.
\end{proof}

This proposition separates microscopic reversibility from observable reversibility. Even when \(U\) is perfectly invertible, three cases are possible:

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \(U\) preserves the readout fibers in both directions, so the
observable dynamics is itself reversible;

\item \(U\) preserves the fibers only in the forward direction, so an
observable dynamics exists but need not retain the full reversible structure;

\item \(U\) fails to preserve the fibers, so no autonomous update on
the chosen observable alphabet exists at all.
\end{enumerate}

For a \emph{finite} observable alphabet $B$, the second case cannot occur when $U$ is a bijection of the entire microscopic state space and $\rho$ is surjective: any descended $\overline U$ is surjective, hence bijective. The forward-only possibility is relevant for infinite readout spaces or for a proper forward-admissible sampled domain on which the restricted dynamics need not be surjective, as in~\cref{def:local-qf-return-maps-and-induced-symbolic-dynamics}.

The third case is particularly important for geometric computation. Two microscopic configurations may initially produce the same geobit readout while carrying hidden geometric information that later affects their evolution. The coarse state then fails to be dynamically closed: predicting its future requires restoring information discarded by the readout.

For example, the relational twin helix readout
\[
\rho_{\mathrm{rel}}:
C_2^4
\longrightarrow
C_2^2
\]
forgets the absolute chirality and orientation labels of the two unit helices while retaining only their relative values. A microscopic update on \(C_2^4\) induces a genuine four-state dynamics on the
\(\mathrm{THM}_4\) readout only when it respects the fibers of
\(\rho_{\mathrm{rel}}\). Otherwise, two configurations represented by
the same visible \(\mathrm{THM}_4\) state may evolve to different visible outputs. The information was not destroyed by the microscopic update; it had already been omitted by the chosen description.

Thus,
\[
\text{microscopic reversibility}
\;\not\Longrightarrow\;
\text{reversible readout dynamics}.
\]
This is the reversible-computation counterpart of the distinction made throughout the paper between microscopic state, gauge redundancy, and observable quotient.

\paragraph{Reversibility and computational bordisms.}
A second distinction becomes necessary in GCFT. Let
\[
W:Y_0\longrightarrow Y_1
\]
be a decorated computational bordism. Reversing its orientation gives an opposite bordism
\[
\overline{W}:Y_1\longrightarrow Y_0.
\]
This operation should not be confused with taking a categorical inverse. In general,
\[
\overline{W}\circ W
\not\simeq
\operatorname{id}_{Y_0},
\qquad
W\circ\overline{W}
\not\simeq
\operatorname{id}_{Y_1}.
\]
The composite may contain nontrivial topology, defects, gauge data, or other internal structure and need not reduce to a cylinder.

Accordingly, the existence of duals in a bordism category is weaker than invertibility of its morphisms. The Cobordism Hypothesis is organized around \emph{dualizability}, not around the assertion that every bordism is reversible. This distinction is essential for GCFT, whose general process semantics must accommodate topology change, defect creation, gluing, and other processes lying outside the reversible core.

One should therefore distinguish path reversal from process duality or categorical inversion. For gauge transport along a fixed path, reversal supplies an inverse. For a general geometric history, reversing its orientation supplies a dual history but not necessarily an inverse computation.

\paragraph{Effective irreversibility in GCFT.}
The resulting architecture separates several levels that are often collapsed into the single word ``irreversibility.'' At the fine-grained level, geometric transport may lie inside
\(\mathcal{C}_{\mathrm{GCT}}^{\simeq}\). At the effective level, one
may introduce dissipative relaxation, thresholding, or coarse-grained evolution. At the observational level, a many-to-one readout
\[
\rho:X\longrightarrow B
\]
forgets distinctions present in the microscopic state. At the field-theoretic level, measurement, renormalization, boundary restriction, and other effects may likewise be represented by maps that are not invertible on the chosen semantic target.

This viewpoint is compatible with the quasi-fluidic normal forms used earlier. Their gradient-flow dynamics are intentionally dissipative and are not claimed to belong to the reversible core. They provide stable effective realizations of the abelian computational corridor. The underlying gauge transport, by contrast, remains invertible. GCT therefore does not require every level of description to possess the same reversibility structure.

The principal lesson is that reversibility is a property of a \emph{specified process at a specified level of description}. A microscopic geometric computation may be reversible while its observable quotient is irreversible; an order-sensitive non-abelian transport may be reversible without being commutative; and a GCFT bordism may possess a natural opposite without being an invertible morphism.

Reversible computation in GCT is therefore not merely the importation of classical reversible gate theory into geometry. It is the study of how invertible geometric transport sits inside a larger process category, and of how coarse-graining, readout, gluing, and field-theoretic effects modify or destroy that invertibility.

\subsection{Comparison with Real and Quantum Computation}\label{app:comparison-with-real-quantum-computation}

The Blum--Shub--Smale (BSS) model~\cite{BlumEtAl1989Real} provides a natural comparison point for continuous computation. A BSS machine replaces the discrete registers of an ordinary register machine by elements of a field such as $\mathbb{R}$, and permits exact field operations together with algebraic branching tests. In this way, the model develops a theory of computability and complexity directly over continuous numerical domains rather than first encoding them into strings or natural numbers.

GCT shares with BSS the refusal to identify computation exclusively with a discrete alphabet, but the two frameworks enlarge classical computation in different directions. BSS retains an essentially algebraic machine semantics while changing the domain on which that machine operates. GCT instead changes the operational substrate itself: states are geometric configurations, processes are admissible deformations or transports, composition is implemented through interfaces and gluing, and outputs are specified by geometric or gauge-invariant readouts.

Schematically,
\[
\begin{aligned}
\mathrm{BSS}:&\quad
\text{continuous numerical registers}
+\text{exact algebraic operations},\\
\mathrm{GCT}:&\quad
\text{geometric state space}
+\text{admissible processes}
+\text{structured readout}.
\end{aligned}
\]

The comparison is therefore contextual rather than reductive: GCT is not obtained by replacing the BSS registers with manifolds, and the BSS model is not asserted to be a special case of GCFT.

\paragraph{Continuous state does not imply an exact-real oracle.}
This distinction is especially important in the continuous regimes. The appearance of smooth configuration spaces, compact phases, connections, or moduli does not imply that a physical GCM is granted unit-cost access to an arbitrary exact real number. Continuous state belongs to the geometry of the substrate; computational access is determined separately by the allowed preparations, controls, transformations, and readouts.

For example, the quasi-fluidic regime may contain a phase
\[
\theta\in S^1
\]
whose evolution is continuous, while the operational information retained from that phase may consist only of a finite partition, a winding number, a phase difference, or another invariant readout. Likewise, a smooth differential evolution may explore an infinite-dimensional solution or configuration space even though only a small family of boundary and observable data participates in the computation.

This is the same separation used in the ``computation by structure'' viewpoint developed in \cref{sec:a-new-kind-of-computation}. The cardinality of the underlying state space therefore does not by itself determine the computational power of the physical device. What matters is which portions of that space are reachable, how they may be composed, and which distinctions can be operationally extracted.

In this respect, BSS and GCT ask complementary questions. BSS studies what changes when exact continuous quantities are admitted as primitive computational values. GCT asks how a continuous physical substrate can acquire computational semantics without identifying its complete geometric state with an exact numerical register. The BSS model shows that continuous domains can support a rigorous theory of computation without reducing every value to a discrete symbol. GCT accepts this lesson but relocates the primitive computational structure from exact field arithmetic to geometric reachability, composition, and readout.

\paragraph{Quantum computation and geometric transport.}
Quantum computation provides a second, distinct comparison. Deutsch's universal quantum computer~\cite{Deutsch1985} and the standard circuit model~\cite{NielsenChuang2010} formulate computation through states in complex Hilbert spaces, unitary transformations, tensor-product composition, and probabilistic measurement. Unlike BSS computation, the continuous quantities appearing in quantum amplitudes are not arbitrary exact-real registers equipped with unit-cost arithmetic. Their computational role is constrained by coherent evolution, interference, entanglement, and physically admissible preparation and measurement.

The relationship to geometry becomes more explicit in holonomic quantum computation (HQC). Zanardi and Rasetti~\cite{ZanardiRasetti1999} showed that adiabatic loops in a manifold of classical control parameters can induce non-abelian geometric holonomies on degenerate quantum eigenspaces, thereby implementing computational gates. With a suitable connection $A$, the resulting transport takes the form
\[
U_\gamma
=
\mathcal{P}\exp\left(-\oint_\gamma A\right).
\]
Separately, Nielsen and collaborators~\cite{NielsenDowlingGuDoherty2006} related quantum circuit synthesis to shortest paths in a penalty-weighted Riemannian geometry on the unitary group, connecting computational gate complexity to geometric distance.

These approaches establish that geometric paths, connections, and transport can play operational roles in quantum computation. Their explanatory direction nevertheless differs from that of GCT: conventional quantum computation assumes the quantum state space and its unitary semantics, while HQC and geometric circuit synthesis exploit additional structures within that framework. GCT instead investigates whether suitable state spaces, transport laws, and computational readouts can arise from the geometry of a more primitive substrate. The present construction does not claim to derive quantum Hilbert-space composition, universal quantum gates, Born probabilities, or the complexity class BQP. Its relationship to quantum computation is therefore a structural comparison and a prospective reconstruction problem, not an established equivalence.

\subsection{Fourier Mode Calculations}
\label{app:fourier-mode-calculations}

We examine how rotational symmetry constrains the angular degrees of freedom available to a helical cross-section and to the continuous fields carried by it. These are kinematic selection rules: they determine which geometric modes and couplings are admissible under a prescribed symmetry, without by themselves establishing a corresponding increase in computational expressive power.

\paragraph{Cross-sectional shape modes.}
Consider a smooth, star-shaped cross-section represented in polar coordinates by
\[
\Gamma_r(\theta)
=
r(\theta)
\begin{pmatrix}
\cos\theta\\
\sin\theta
\end{pmatrix},
\qquad
r(\theta)>0.
\]
Its radial profile admits the Fourier expansion
\[
r(\theta)
=
a_0+
\sum_{k=1}^{\infty}
\left(
a_k\cos(k\theta)
+
b_k\sin(k\theta)
\right).
\]

Suppose the cross-section is invariant under a rotation of order \(n\), so that
\[
r\left(\theta+\frac{2\pi}{n}\right)
=
r(\theta).
\]
Fourier orthogonality then requires
\[
a_k=b_k=0
\qquad
\text{whenever }n\nmid k.
\]
Consequently, the admissible profile has the form
\[
r(\theta)
=
a_0+
\sum_{m=1}^{\infty}
\left(
a_{nm}\cos(nm\theta)
+
b_{nm}\sin(nm\theta)
\right).
\]

For a fixed angular cutoff \(K\), let
\[
\mathcal F_K
=
\operatorname{span}_{\mathbb R}
\left\{
1,\cos(k\theta),\sin(k\theta)
\;\middle|\;
1\leq k\leq K
\right\}.
\]
Then
\[
\dim\mathcal F_K=2K+1.
\]
Its \(C_n\)-invariant subspace has dimension
\[
\dim\mathcal F_{n,K}
=
2\left\lfloor\frac{K}{n}\right\rfloor+1.
\]

We therefore define the relative angular-mode fraction
\[
E_K(n)
:=
\frac{\dim\mathcal F_{n,K}}
{\dim\mathcal F_K}
=
\frac{
2\lfloor K/n\rfloor+1
}{
2K+1
}.
\]

For example, when \(K=8\) and \(n=4\), the permitted angular frequencies are
\[
k=0,\pm4,\pm8,
\]
so
\[
E_8(4)=\frac{5}{17}.
\]

For fixed \(K\), the mode fraction is nonincreasing with \(n\), and
\[
E_K(n)
=
\frac{1}{2K+1}
\qquad
\text{whenever }n>K.
\]
Thus,
\[
\lim_{n\to\infty}E_K(n)
=
\frac{1}{2K+1},
\]
rather than zero: the angular zero mode survives.

For fixed finite \(n\), however,
\[
\lim_{K\to\infty}E_K(n)
=
\frac{1}{n}.
\]
Accordingly, a finite rotational symmetry restricts the permitted harmonics without making the unrestricted smooth shape space finite-dimensional.

Full continuous rotational symmetry imposes the stronger condition
\[
r(\theta+\varphi)=r(\theta)
\qquad
\text{for every }\varphi\in S^1.
\]
It follows that
\[
r(\theta)=a_0,
\]
so the cross-sectional contour is circular.

Hence the transition from a fully rotationally symmetric cross-section to a general smooth cross-section releases infinitely many independent angular shape parameters. The finite-cutoff formula \(E_K(n)\) quantifies this restriction at a chosen resolution.

\paragraph{Angular modes of continuous flow.}
A related calculation applies to continuous fields defined on a circular reference cross-section.

Let
\[
\mathbf v(r,\theta)
=
v_r(r,\theta)\,\mathbf e_r
+
v_\theta(r,\theta)\,\mathbf e_\theta
\]
be a smooth planar vector field, expressed in the rotating polar basis.

Its scalar components admit expansions
\[
v_r(r,\theta)
=
\sum_{k\in\mathbb Z}
a_k(r)e^{ik\theta},
\]
and
\[
v_\theta(r,\theta)
=
\sum_{k\in\mathbb Z}
b_k(r)e^{ik\theta},
\]
with the usual conjugate-symmetry conditions ensuring that the velocity field is real.

Rotational equivariance of order \(n\) requires
\[
\mathbf v(R_{2\pi/n}x)
=
R_{2\pi/n}\mathbf v(x).
\]
Because the polar basis itself rotates covariantly, this is equivalent to
\[
v_r\left(r,\theta+\frac{2\pi}{n}\right)
=
v_r(r,\theta),
\]
and
\[
v_\theta\left(r,\theta+\frac{2\pi}{n}\right)
=
v_\theta(r,\theta).
\]

It follows that
\[
a_k(r)=b_k(r)=0
\qquad
\text{for }k\notin n\mathbb Z.
\]
Thus the flow components admit only the angular harmonics
\[
k=0,\pm n,\pm2n,\ldots.
\]

If the flow is additionally incompressible, then
\[
\nabla\cdot\mathbf v
=
\frac{1}{r}\frac{\partial(rv_r)}{\partial r}
+
\frac{1}{r}\frac{\partial v_\theta}{\partial\theta}
=
0.
\]
Substitution of the Fourier expansions gives, for each angular frequency \(k\),
\[
\frac{d}{dr}\bigl(ra_k(r)\bigr)
+
ik\,b_k(r)
=
0.
\]

Hence incompressibility imposes a differential relation between the radial coefficient functions within each permitted angular sector. The number of angular sectors therefore must not be confused with the number of independent degrees of freedom of an incompressible velocity field.

Under full rotational equivariance, only \(k=0\) survives:
\[
v_r=v_r(r),
\qquad
v_\theta=v_\theta(r).
\]
Incompressibility then gives
\[
\frac{d}{dr}\bigl(rv_r(r)\bigr)=0,
\]
and therefore
\[
v_r(r)=\frac{C}{r}.
\]

On a disk containing the origin, smoothness requires
\(C=0\). Nevertheless, nontrivial azimuthal flow
\(v_\theta(r)\) may remain. For instance,
\[
\mathbf v(r,\theta)
=
\Omega r\,\mathbf e_\theta
\]
is a smooth, incompressible, rotationally equivariant solid-body rotation.

Thus full rotational symmetry eliminates nonzero angular harmonics, but does not force a continuous flow to be uniform or dynamically trivial.

\paragraph{Mode coupling and symmetry breaking.}
The preceding calculations can be extended from permitted modes to permitted interactions between modes.

Let \(L\) be a linearized transport or coupling operator acting on angular fields. Suppose \(L\) commutes with the action of \(C_n\). Then the angular function space decomposes into invariant sectors classified by angular momentum modulo \(n\).

A simple example is an angular coupling profile
\(w(\theta)\) acting by multiplication:
\[
(M_wf)(\theta)=w(\theta)f(\theta).
\]
Write
\[
w(\theta)
=
\sum_{q\in\mathbb Z}
w_qe^{iq\theta}.
\]
In the Fourier basis, its matrix elements satisfy
\[
\left\langle e^{im\theta},
M_we^{im'\theta}\right\rangle
=
w_{m-m'},
\]
where the inner product is normalized over \(S^1\).

If \(w\) is \(C_n\)-invariant, then
\[
w_q=0
\qquad
\text{unless }q\in n\mathbb Z.
\]
Consequently,
\[
\left\langle e^{im\theta},
M_we^{im'\theta}\right\rangle
=0
\qquad
\text{unless }
m\equiv m'\pmod n.
\]

The coupling operator therefore preserves the angular-momentum classes modulo \(n\). Breaking the \(C_n\) symmetry permits additional Fourier coefficients \(w_q\), and consequently additional off-diagonal couplings between angular sectors. This is the precise sense in which cross-sectional anisotropy can enlarge the family of admissible transport channels.

The selection rule does not imply that transport operators within an invariant sector commute. If a sector contains multiple internal states, the corresponding operator blocks may be matrix-valued and noncommuting. Whether these blocks generate non-abelian holonomy depends on the realized connection and admissible control operations, not on the Fourier decomposition alone.

\paragraph{Interpretation for geometric computation.}
These calculations establish a distinction between the symmetry of the geometric carrier and the algebra of its transport. Continuous rotational symmetry strongly restricts the angular shape of a helical cross-section. Finite residual symmetry permits additional modes subject to harmonic selection rules, while removal of rotational constraints admits the full infinite-dimensional family of smooth angular profiles. The resulting geometric freedom supplies potential degrees of control: anisotropies, deformations, coupled angular channels, and changes in the internal geometry of the helical cell. It does not follow that every newly admitted shape implements a distinct computational operation, or that symmetry breaking automatically produces non-abelian gauge dynamics. The latter requires an internal representation and connection whose realized holonomies fail to commute, as examined in \cref{sec:algebra-of-flow}.

\subsection{Disclaimers}\label{app:disclaimers}

\subsection*{Regarding Scope and Fundamental Assumptions}

This paper does not challenge the empirical validity of quantum field theory, Quantum Chromodynamics, Yang-Mills theory, or the Standard Model. Its purpose is instead to investigate whether some of the geometric and computational structures underlying gauge theory can be reformulated in terms of prequantum geometry. Our work here is best viewed as a candidate semantics for organizing known physical structures, rather than as a competing phenomenological theory.

\subsection*{Glossary and Scope of Terminology}\phantomsection\label{app:glossary-of-terminology}

To avoid ambiguity, we distinguish three related but non-identical layers of the present program.

\begin{enumerate}
    \item \textbf{Geometric Computability Theory (GCT).}
    The broad research program concerns computation realized through geometric, topological, and gauge-theoretic structures, as well as the logical, complexity-theoretic, and physical consequences of such realizations. In this sense, GCT is the umbrella field of study more concerned with pure mathematics. It includes, for example, the classification of computational regimes, the role of helicoidal substrates, the EVT hypothesis, and \emph{possible} future connections to number theory/arithmetic geometry (e.g., Berry-Keating).

    \item \textbf{Constructive Computational Gauge Theory (CCGT).}
    The constructive formalism developed within GCT (\ref{sec:constructive-computational-gauge-theory}), in which geometric histories are interpreted as typed, composable computational processes. Boundaries carry state data, gluing supplies composition, and controlled effects admit specified handlers. Totality concerns evaluation within the designated constructive core of the theory.

    \item \textbf{Geometric Computational Field Theory (GCFT).}
    The field-theoretic semantic framework developed within GCT, organizing computational geometric bordisms, boundary states, gauge transport, and their higher compositional structure. Its physical reconstruction program is subject to the additional geometric, dynamical, and quantum consistency conditions discussed in the present work. It is to GCT what a functorial field theory is to the broader study of field-theoretic phenomena.
\end{enumerate}

\subsection*{Author's Note on Naming Conventions}\phantomsection\label{app:author-naming-conventions}

If the twin helix manifold ($\mathrm{THM}$) described here ultimately proves to be of lasting foundational significance, the author would prefer that it not be given an eponymous name. This preference is not intended as a rejection of historical naming conventions. Still, it reflects the view that \emph{geometric} objects of genuinely fundamental scope are often better served by descriptive terminology that emphasizes mathematical content rather than personal attribution. This is in contrast to \emph{theorems}, \emph{conjectures/hypotheses}, and \emph{lemmas}, which would be more appropriate.

Still, the emphasis of this paper is therefore not on personal legacy, but on the development of Geometric Computability Theory and its possible mathematical, physical, and pedagogical consequences. The work is written from the perspective of the computational sciences, and readers are encouraged to interpret its terminology in that spirit. Likewise, the author must disclose that he is not a classically trained physicist, and as such, it would be inappropriate to identify him in this manner. The best term of description for the author would be ``physical mathematician and/or computer scientist''~\cite{moore2014physical}.

\subsection*{Funding Sources}
None.

\subsection*{Conflicts of Interest}
None.

\subsection*{Data Availability}
There is no associated data with this manuscript.

\subsection*{AI Contributions and Acknowledgments}

Google Gemini and OpenAI ChatGPT were used as research and writing assistants during the development of this work. Their use included assistance with literature navigation, mathematical and conceptual discussion, checking and refining formulations, editorial revision, LaTeX typesetting, exploratory experimental design, and the generation of GAP and Sage code for $\mathrm{THM}$ models and geobit state spaces.

The author directed the research program, determined which suggestions and formulations were incorporated, and assumes full responsibility for the mathematical claims, interpretations, errors, and conclusions presented in this manuscript.

\newpage

\bibliographystyle{alpha} 
\bibliography{bib} 

\end{document}